\ifdefined\XeTeXrevision\else\pdfoutput=1\fi
\documentclass[11pt]{article}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xr-hyper}%
\usepackage{qc2-article}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\ind}[1]{\mathbf 1[#1]}
\providecommand{\ket}[1]{|#1\rangle}
\providecommand{\bra}[1]{\langle#1|}
\usepackage{placeins}\usepackage{refcount}\newcounter{savethm}%
\makeatletter\let\Sv@section\section\let\Sv@subsection\subsection\let\Sv@paragraph\paragraph
\let\Sv@thplain\th@plain\let\Sv@thdefinition\th@definition\let\Sv@maketitle\maketitle
\let\Sv@@maketitle\@maketitle\let\Sv@title\title\let\Sv@author\author\let\Sv@date\date
\let\Sv@thanks\thanks\let\Sv@and\and\makeatother
\usepackage{thmtools,thm-restate}%
\usepackage{tabularx}
\usepackage{needspace}
\usepackage{float}
\hypersetup{hypertexnames=false}
\providecommand{\Ex}{\mathbb E}
\makeatletter
\newcommand{\qc@Vsup}[1]{\def\qc@Va{#1}\def\qc@Vj{j}\ifx\qc@Va\qc@Vj j\else\mathrm{#1}\fi}
\DeclareRobustCommand{\VC}{V_{\mathrm C}}
\DeclareRobustCommand{\VQ}{V_{\mathrm Q}}
\DeclareRobustCommand{\VP}[1]{V_{\mathrm P}^{\qc@Vsup{#1}}}
\DeclareRobustCommand{\VPQ}[1]{V_{\mathrm{PQ}}^{\qc@Vsup{#1}}}
\makeatother
\providecommand{\Kp}{K_p}
\providecommand{\pbar}{\bar p}
\usetikzlibrary{patterns,decorations.pathreplacing}
\definecolor{fAlice}{HTML}{0072B2}
\definecolor{fPred}{HTML}{CC79A7}
\definecolor{fBob}{HTML}{4D4D4D}
\tikzset{
  every node/.append style={execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000}},
  alice/.style={draw=fAlice, fill=fAlice!12, thick, rounded corners=2pt, minimum width=1.25cm, minimum height=0.7cm,
    align=center},
  bob/.style={draw=fBob, fill=fBob!10, thick, rounded corners=2pt, minimum width=1.25cm, minimum height=0.7cm,
    align=center},
  smallalice/.style={alice, minimum width=1.0cm, minimum height=0.5cm, font=\footnotesize},
  smallbob/.style={bob, minimum width=1.0cm, minimum height=0.5cm, font=\footnotesize},
  pred/.style={draw=fPred, fill=fPred!10, thick, dashed, rounded corners=2pt, minimum height=0.7cm, align=center,
    inner sep=3pt, text=black},
  referee/.style={draw=black, rounded corners=2pt, minimum height=0.6cm, align=center, inner sep=3pt},
  io/.style={-{Stealth[length=5pt]}, semithick},
  fc/.style={-{Stealth[length=5pt]}, semithick, fPred, dash pattern=on 3pt off 2pt},
  ent/.style={decorate, decoration={snake, amplitude=1.3pt, segment length=5pt}, thick},
  seed/.style={densely dotted, thick},
  note/.style={font=\scriptsize, align=center, inner sep=1pt},
}
\newcommand{\nocomm}[2]{%
  \draw[thick] ($(#1)+(-0.05,0)$) -- ($(#2)+(-0.05,0)$);
  \draw[thick] ($(#1)+(0.05,0)$) -- ($(#2)+(0.05,0)$);}

\qcdate{2026-12-12}
\theoremstyle{plain}
\newtheorem{assumption}[theorem]{Assumption}
\newcommand{\proofin}[3][]{\par\noindent{\small\emph{Proof:} in the Supplement, #3, as #2.\if\relax\detokenize{#1}\relax\else\ #1\fi}\par\smallskip}
\renewcommand{\topfraction}{0.9}\renewcommand{\bottomfraction}{0.5}\renewcommand{\textfraction}{0.08}\renewcommand{\floatpagefraction}{0.85}
\newcommand{\qcbrand}{\textit{QC}\textsuperscript{2}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.1ex \@plus -.8ex \@minus -.2ex}{1.1ex \@plus .2ex}{\normalfont\Large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-1.7ex \@plus -.6ex \@minus -.2ex}{0.8ex \@plus .2ex}{\normalfont\large\bfseries}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{1.6ex \@plus .6ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\g@addto@macro\th@plain{\thm@preskip=4.5pt plus 2pt minus 1pt \thm@postskip=\thm@preskip
  \@endparpenalty\@M}%
\g@addto@macro\th@definition{\thm@preskip=4.5pt plus 2pt minus 1pt \thm@postskip=\thm@preskip}
\makeatother
\AtBeginDocument{\abovedisplayskip=5pt plus 2pt minus 2pt \belowdisplayskip=5pt plus 2pt minus 2pt
  \abovedisplayshortskip=2pt plus 2pt \belowdisplayshortskip=5pt plus 2pt minus 2pt}
\begin{document}
\title{A Pair of Qubits or an AI Predictor?\\[2pt] \large When Predictive Intelligence Replaces\\ or Complements Quantum Entanglement}
\author{Hossein Azari Soufiani}
\affiliation{Quantum Coherence Capital (\qcbrand)\thanks{QC2 LLC. Contact: \href{mailto:hossein@quantumcoherence.capital}{\texttt{hossein@quantumcoherence.capital}}}}
\maketitle

\begin{abstract}
Two players who cannot talk coordinate better if they share entangled qubits. Real systems, from trading and network routing
to satellites and power grids, add structure. The nodes still cannot talk within a round, but past data and shared
signals let each learn an AI predictor of the other side's private input or answer. A practical comparison must
account for what such a forecast already does. When does the predictor replace entanglement, when do the two complement each
other, and what does entanglement still add once the predictor is there? In CHSH a forecast right with probability
$p$ matches a Bell pair once $p\ge1/\sqrt2$ (known: Paw{\l}owski et al.; P\"utz et al.). There, with an idealized, binary
symmetric forecast of Bob's answer, no shared quantum state beats the better of the two resources alone; a forecast of
Bob's private input combines with a Bell pair. For any finite two-player game with a common payoff, Doeblin's
minorization splits a predictor into a part that ignores its target, which cannot help, and an informative part. What
the predictor adds, alone or beside entangled qubits, is then at most its informative share times what a perfect
forecast would add. Even a perfect forecast of Bob's answer can be worth nothing. These bounds give a test that sorts many
coordination problems: the predictor suffices, entanglement adds, the two combine, or neither is needed. We also touch on
predictors that report doubt, noisy entangled qubits and a two-server routing case study. Throughout, quantum advantage
is measured against classical agents that already hold such predictors.
\end{abstract}

\section{Introduction}\label{sec:intro}

Players who cannot talk can still share entanglement and win some games more often than any classical
team~\citep{bell1964,chsh1969,tsirelson1980,BrassardBroadbentTapp2005,Gardiner2026Learning},
with proposed uses in trading~\citep{DingJiang2024Telepathy,DingXu2026Telepathy,Ding2025Latency}, servers~\citep{FerreiraDaSilvaWehner2026}
and control~\citep{DeshpandeKulkarni2022,Anantharam2025}. Another route needs no quantum hardware: a \emph{digital
twin}, an AI model of the partner built from his rules, past behavior and
data~\citep{AlbrechtStone2018,NashedZilberstein2022,Rabinowitz2018ToM}. A twin needs only data and ordinary computers, so
teams will reach for it first. What does a Bell pair still add? In CHSH the best classical team wins $3/4$, a Bell pair $0.854$, and a twin right
with probability $p=0.8$ wins $0.9$ (\cref{fig:c-question}).

\begin{figure}[!t]
\centering
\newcommand{\qpanel}[3]{%
\begin{tikzpicture}[font=\small]
  \node[smallalice] (A) at (0,0) {Alice};
  \node[smallbob] (B) at (3.5,0) {Bob};
  \draw[io] (0,0.85) node[above, inner sep=1pt] {$x$} -- (A.north);
  \draw[io] (3.5,0.85) node[above, inner sep=1pt] {$y$} -- (B.north);
  \draw[io] (A.south) -- (0,-1.05) node[below, inner sep=1pt] {$a$};
  \draw[io] (B.south) -- (3.5,-1.05) node[below, inner sep=1pt] {$b$};
  \ifnum#1=1
    \draw[ent] (0.15,-0.62) -- node[below=1pt, font=\scriptsize] {Bell pair} (3.35,-0.62);
  \fi
  \ifnum#2=1
    \node[pred, minimum height=0.5cm, font=\scriptsize, inner sep=2pt] (P) at (1.75,0) {AI predictor};
    \draw[fc] (B.west) -- (P.east);
    \draw[fc] (P.west) -- node[above, font=\scriptsize, text=black, inner sep=1.5pt] {$z$} (A.east);
  \fi
  \node[font=\footnotesize, align=center] at (1.75,-1.75) {#3};
\end{tikzpicture}}
\begin{tabular}{@{}c@{\hspace{1.2em}}c@{\hspace{1.2em}}c@{}}
\qpanel{1}{0}{(a) a Bell pair: wins $0.854$} &
\qpanel{0}{1}{(b) an AI predictor of Bob,\\ right with probability $p$} &
\qpanel{1}{1}{(c) both: do they collide\\ or combine?}
\end{tabular}
\caption{Three ways to coordinate without talking: (a) a Bell pair (wavy line); (b) an AI predictor of Bob (dashed)
forecasts his answer or private bit for Alice; (c) both.}\label{fig:c-question}
\end{figure}

A team may hold no resource, an AI predictor, a shared quantum state, or both. Its best winning probabilities
are then the classical value $\VC$, the predictive value $\VP{}$, the quantum value $\VQ$ and the hybrid value
$\VPQ{}$. The
forecast targets either Bob's answer (\emph{case~1}) or Bob's private input bit (\emph{case~2}). Three questions follow.
\emph{Replacement}: when is $\VP{}\ge\VQ$? \emph{Complementarity}: when is $\VPQ{}>\max\{\VP{},\VQ\}$?
\emph{Residual quantum advantage}: how large is $\VPQ{}-\VP{}$, what a shared state adds to a team that already
predicts? The third is the one a practitioner faces. Classical agents will hold predictive models, so a quantum
advantage is worth what it adds to them.

The CHSH value of a forecast alone, and so the threshold $1/\sqrt2$, follows from known bounds. We add exact values
with both resources, for forecasts of the answer, of the input, and with reported doubt. We also give bounds for every
finite two-player game that separate what a predictor knows from what the game needs, as well as XOR certificates and a test.

\paragraph{Related work.}\label{sec:related}
\emph{The known value.} A forecast alone is worth $(1+p)/2$ in CHSH, by bounds of Paw{\l}owski et al.\ on
the information a CHSH violation needs about the distant setting and outcome~\citep{pawlowski2010setting}, and of
P\"utz et al.\ on measurement dependence~\citep{putz2014}. Given the forecast, case~2 is the biased CHSH game
of Lawson, Linden and Popescu~\citep{lawson2010}.
\emph{With entanglement.} The closest work is Baruah, Teli and Kulkarni~\citep{BaruahTeliKulkarni2026}: their second
player sees the first's bit plus action (mod~2) through a binary symmetric channel. For qubit measurements on one
fixed Bell state they obtain the numbers of our max law (\cref{thm:c-maxlaw}). We prove the law for every state and measurement, and set it
against a forecast of the input.
Sengupta and Wooltorton show that quantum correlations stay nonlocal when one party holds a noisy copy of the
other's input~\citep{SenguptaWooltorton2026}; we ask for winning values with the state and the copy used together.
\emph{Outcome communication.} A perfect forecast of the answer is outcome communication: Brask and Chaves show which
correlations it simulates~\citep{brask2017}, Chaves et al.\ measure the least causal influence a CHSH violation
needs~\citep{chaves2015}, and Vieira et al.\ ask when it can explain nonlocality~\citep{Vieira2025outcome}. Our
warning game (\cref{prop:c-relabel}) has the antipodal structure of their open question and does not settle it.
\emph{Decision theory.} The frame is Blackwell's comparison of experiments~\citep{blackwell1953}, team decision
theory~\citep{marschak1972,radner1962,witsenhausen1968} and the comparison of information structures in games by
Bergemann and Morris~\citep{BergemannMorris2016}. Among binary-input symmetric-output channels of equal Doeblin coefficient, the erasure
and the binary symmetric channel are the two ends of Blackwell's order~\citep{HircheShaya2025}; we give the values
of both beside a shared state. Algorithms with predictions~\citep{MitzenmacherVassilvitskii2020} bound what a forecast
buys one algorithm by its error; ours is a team's resource, set against entanglement. More: Section~S14.\looseness=-1

\noindent \Cref{sec:model} sets the model, \cref{sec:chsh} answers the three questions exactly in CHSH, \cref{sec:games}
bounds a predictor's value in every finite two-player game, and \cref{sec:c-test} turns the bounds into a test. \Cref{sec:real}
turns to practice: reported doubt, noisy pairs, and server routing.

\section{The model}\label{sec:model}

A referee gives Alice and Bob independent, fair private bits $x$ and $y$. Each answers one bit, $a$ and $b$, and they win the \emph{CHSH game} when
\begin{equation}\label{eq:c-win}
a\oplus b=x\cdot y ,
\end{equation}
that is, the answers must agree unless both bits are $1$. They can share a plan and coins, but cannot
talk once the bits arrive. The best classical team wins with probability
$\VC=3/4$~\citep{chsh1969}; with any shared quantum state the best is
$\VQ=(2+\sqrt2)/4\approx0.854$, reached with one Bell pair~\citep{tsirelson1980,cleve2004}.
Quantum values are over all shared states unless one is fixed.
Alice's predictor gives her a forecast $z$, unseen by Bob, of a target $t$: Bob's answer $b$ (case~1) or
Bob's private input bit $y$ (case~2) (Figure~S1).

\begin{definition}[AI predictor]\label{def:c-kernel}
An AI predictor of the target $t$ draws its forecast $z$, in a finite set, from a kernel $K(z\mid t)$. Given the
inputs, all coins and the outcome of any measurement made before the forecast is produced, the forecast depends on
them only through $t$. The \emph{binary symmetric} predictor with accuracy $p\in[\tfrac12,1]$ has the kernel
$K_p(z\mid t)=p$ if $z=t$ and $1-p$ otherwise; the \emph{perfect} one, $\mathrm{id}$, has $z=t$.
\end{definition}

\noindent Let the team share a state $\rho$; Bob measures a POVM $\{F^b_y\}$, and Alice one, $\{E^a_{xz}\}$, picked after
seeing $z$. A round of a game with input law $\mu$ then has the joint law
\begin{equation}\label{eq:c-law}
\Pr(x,y,b,z,a)=\mu(x,y)\,K(z\mid t)\,\Tr\bigl[\rho\,(E^a_{xz}\otimes F^b_y)\bigr],
\end{equation}
and, classically, shared coins and plans replace the state and the measurements (Definition~S29).

\begin{assumption}[what the predictor supplies]\label{ass:c-fixed}
(i) Alice receives only $z$. (ii) The kernel is the same for every strategy of either player, including every
unilateral deviation. (iii) In case~1 the target is the answer Bob actually gives in the round, including the outcome
of any quantum measurement he makes.
\end{assumption}

\noindent So in CHSH the predictor $K_p$ is a binary symmetric channel from Bob to Alice. A bare hit rate $\Pr[z=t]=p$ is
not enough: a forecast whose error bit the players share wins every round (Remark~S4). Part (iii) is
the idealized step: on a Bell pair Bob's answer can be a fair coin that no twin built in advance can know, and we grant
the channel without deriving it (Remarks~S6 and~S57). Bob measures first, the forecast is drawn
from his outcome, and Alice measures last (Lemma~S2).
Classically, a twin that knows Bob's plan and estimates his bit with independent error realizes the
case-2 predictor and, when his plan reveals his bit, the case-1 one (Proposition~S5).

\paragraph{Notation.} A value $V$ is a best winning probability. Its subscript names the resources ($\mathrm C$
shared coins only, $\mathrm Q$ a shared quantum state, $\mathrm P$ the AI predictor, $\mathrm{PQ}$ both), its
superscript $j$ the predictor's target ($\mathrm A$ Bob's answer, $\mathrm I$ Bob's input, the private bit in CHSH). The
game, the kernel and any fixed state are arguments, as in $\VPQ{I}(G,K,\rho)$; $\VP{A}(p)$ is short for CHSH with
$K_p$, and $\VP{j}(G,\mathrm{id})$ is the value with the perfect predictor. What the context fixes is dropped, the superscript included.

\section{The CHSH game: replace, collide, combine}\label{sec:chsh}

In CHSH with $K_p$ all three questions have exact answers.

\subsection{Replace}\label{sec:c-replace}

A forecast cannot remove the classical team's loss, only move it to where the forecast errs.

\begin{theorem}[value alone; known~\citep{pawlowski2010setting,putz2014}]\label{thm:c-alone}
In either case, every classical plan, with any coins, wins with probability at most
\begin{equation}\label{eq:c-alone}
\VP{A}(p)=\VP{I}(p)=\frac{1+p}{2},
\end{equation}
and this is reached. In case~1: Bob answers $b=y$, Alice copies the forecast when $x=0$ and answers $0$ when $x=1$. In
case~2: Bob answers $0$, Alice answers $0$ when $x=0$ and copies the forecast when $x=1$.
\end{theorem}

\noindent Why: the forecast's error is a hidden bit $e$, so a fixed plan meets eight cells $(x,y,e)$, four of
weight $p$ ($e=0$) and four of weight $1-p$. Without a forecast every plan loses a whole column $(x,y)$. Where Alice
uses the forecast, her two answers differ, so only one of the two cells of each column there is won. At most six cells
are won, and the best plan puts both losses where the forecast errs: $\tfrac14\bigl(4p+2(1-p)\bigr)=(1+p)/2$
(\cref{fig:c-count}; Theorems~S11 and~S15).

\begin{figure}[!htbp]
\centering
\newcommand{\cntcell}[3]{%
  \ifx w#3\fill[green!55!black!22] (#1*0.95,-#2*0.75) rectangle ++(0.85,-0.65);
    \node at (#1*0.95+0.425,-#2*0.75-0.325) {\color{green!45!black}\large$\checkmark$};
  \else\fill[red!20] (#1*0.95,-#2*0.75) rectangle ++(0.85,-0.65);
    \node at (#1*0.95+0.425,-#2*0.75-0.325) {\color{red!70!black}\large$\times$};\fi}
\newcommand{\cntpanel}[3]{%
  \begin{tikzpicture}[font=\small]
    \node[anchor=south west, font=\small\bfseries] at (-2.5,0.75) {#1};
    \node[anchor=east, font=\footnotesize] at (-0.1,0.3) {$(x,y)$};
    \foreach \lab [count=\i from 0] in {00,01,10,11} \node[font=\footnotesize] at (\i*0.95+0.425,0.3) {$\lab$};
    \node[anchor=east, align=right, font=\footnotesize] at (-0.1,-0.325) {right, $e=0$\\[-2pt] weight $p$};
    \node[anchor=east, align=right, font=\footnotesize] at (-0.1,-1.075) {wrong, $e=1$\\[-2pt] weight $1-p$};
    \cntrow{0}#2
    \cntrow{1}#3
  \end{tikzpicture}}
\def\cntrow#1#2#3#4#5{\cntcell{0}{#1}{#2}\cntcell{1}{#1}{#3}\cntcell{2}{#1}{#4}\cntcell{3}{#1}{#5}}
\begin{tabular}{@{}c@{\hspace{1.2em}}c@{}}
\cntpanel{(a) classical plan, $a=b=0$}{wwwl}{wwwl} &
\cntpanel{(b) copying the forecast at $x=0$, case 1}{wwww}{llww}\\[2pt]
\footnotesize lost: column $(1,1)$, in both rows &
\footnotesize lost: $x=0$, only when the forecast is wrong\\
\footnotesize $\Pr[\text{win}]=\tfrac34$ &
\footnotesize $\Pr[\text{win}]=p+\tfrac12(1-p)=\tfrac{1+p}{2}$
\end{tabular}

\caption{The eight cells of a fixed plan's table. (a) Without a forecast the rows are equal, and every plan loses at least one
column. (b) The example: copying the forecast at $x=0$ (\cref{thm:c-alone}) wins the whole first row and moves both losses
into the second, which has probability $1-p$. Both tables have six wins, the most any plan can have (Lemma~S7).}\label{fig:c-count}
\end{figure}

\begin{corollary}[replace]\label{cor:c-match}
In either case the AI predictor does at least as well as a Bell pair, or any shared state, exactly when
$(1+p)/2\ge(2+\sqrt2)/4$, that is $p\ge1/\sqrt2\approx0.7071$.
\end{corollary}
\proofin[Known value~\citep{pawlowski2010setting,putz2014}, with Tsirelson's bound~\citep{tsirelson1980}.]{Corollary~S13}{Section~S5}

\noindent So accuracy alone sets the price, and in case~1 Bob makes himself predictable. For $p>\tfrac12$ his
answer reveals his private bit in every optimal classical plan, given the shared coins (Theorem~S12). The
predictor changes his play, not only Alice's: he plays into it, and her forecast of his answer becomes one of his bit, though
he sends her nothing.

\subsection{Collide}\label{sec:c-collide}

Now give the team both. It matters what is forecast: Bob's answer or Bob's input bit (\cref{fig:c-values}).

\begin{figure}[!t]
\centering
\includegraphics[width=0.49\linewidth]{figures/fig_v214_value1.pdf}\hfill
\includegraphics[width=0.49\linewidth]{figures/fig_v214_value2.pdf}\\[4pt]
\includegraphics[width=\linewidth]{figures/fig_v214_angle.pdf}
\caption{Collide or combine. Gray (hatched): the pair alone beats the predictor alone; pink: the reverse. (a) Case~1:
the team gets only the larger of the two (\cref{thm:c-maxlaw}). (b) Case~2: more than either; blue: the gain
(\cref{thm:c-complement}). Circles: Navascu\'es--Pironio--Ac\'in (NPA) upper bounds~\citep{npa2007,npa2008}
(Section~S25.2). (c, d) One Bell pair at $p=0.75$, as the angle between Bob's two
measurements turns, Alice replying best.}\label{fig:c-values}
\end{figure}

\begin{theorem}[the max law]\label{thm:c-maxlaw}
Let the team hold an AI predictor of Bob's answer plus Bell pairs, or any shared state, pure or mixed, in any
dimension, with shared coins and any measurements (ancillas, unsharp; Alice's may depend on the forecast). In the
tensor-product and in the commuting-operator model, the best winning probability is
\begin{equation}\label{eq:c-maxlaw}
\VPQ{A}(p)=\max\Bigl\{\frac{2+\sqrt2}{4},\ \frac{1+p}{2}\Bigr\}.
\end{equation}
The first term is reached by one Bell pair with Alice ignoring the forecast, the second by the plan of \cref{thm:c-alone}.
So a Bell pair adds below $p=1/\sqrt2$ and nothing from there on.
\end{theorem}
\proofin[Once Alice replies best, only Bob's two observables remain, and their bound has the two peaks of
\cref{fig:c-values}(c); sketch: Section~S37. For qubit measurements on one fixed Bell state the numbers are
due to Baruah, Teli and Kulkarni~\citep{BaruahTeliKulkarni2026}.]{Theorem~S14}{Section~S18.2}

\noindent The residual advantage $\VPQ{A}-\VP{A}$ is $\max\{0,(2+\sqrt2)/4-(1+p)/2\}$.
The two peaks are two mechanisms (\cref{fig:c-values}(c), $p=0.75$). When Bob's two
measurements are at a right angle, the pair gives the needed correlation for both of Alice's inputs, and she
ignores the forecast. When they are opposite, his answer is his private bit flipped by a random bit that Alice
reads off her qubit: she follows the forecast when $x=0$ and reads that bit when $x=1$, as shared coins would let
her. The dip between the peaks is the cost of switching, not a gain from mixing. Nor is collision general: in one XOR
game a forecast of the answer and a Bell pair together beat either alone (Proposition~S54).

\subsection{Combine}\label{sec:c-combine}

\begin{theorem}[complements; given the forecast, the value is that of Lawson, Linden and Popescu~\citep{lawson2010}]\label{thm:c-complement}
With an AI predictor of Bob's private bit plus any shared state (same generality as \cref{thm:c-maxlaw}), the best
winning probability is
\begin{equation}\label{eq:c-complement}
\VPQ{I}(p)=\frac{1+\sqrt{p^2+(1-p)^2}}{2},
\end{equation}
reached by one Bell pair with Bob's two observables at a right angle. It exceeds both $\VQ$ and $(1+p)/2$ at
every $\tfrac12<p<1$.
\end{theorem}
\proofin[It uses Tsirelson's theorem for XOR games~\citep{tsirelson1980,cleve2004}.]{Theorem~S16}{Section~S19.2}

\noindent Here the AI changes the measurement, not the decision to measure (\cref{fig:c-values}(d)). The
forecast does not compete with the qubit as a source of answers; it tells Alice how to measure it. Bob keeps his two
measurements at a right angle, and Alice tilts hers toward the one his likely bit calls for, the more so the
stronger the forecast. The residual advantage is small, $0.012$ at $p=0.8$, but positive at every $\tfrac12<p<1$: a predictor can
steer the quantum resource, not only replace it.

\section{Beyond CHSH: the value of predictive information}\label{sec:games}

In a general game we ask how much of a predictor's output carries information, and how much the game can use.
Let $G$ be a finite
two-player game with a common payoff in $[0,1]$ and values $\VC(G)$ and $\VQ(G)$, now best expected payoffs. An \emph{action predictor}
forecasts Bob's answer, an \emph{input predictor} Bob's input, through a kernel $K$ as in \cref{def:c-kernel,ass:c-fixed};
the values with it are $\VP{j}(G,K)$ and, with a shared state too, $\VPQ{j}(G,K)$, for $j\in\{\mathrm A,\mathrm I\}$.

\paragraph{The common mass.}\label{sec:general} How much of a predictor's output tells its targets apart? Its
\emph{common mass}
\begin{equation}\label{eq:c-delta}
\delta(K)=\sum_z\min_tK(z\mid t)
\end{equation}
is the largest mass that the kernel puts on signals in the same way for every target, and $1-\delta(K)$ is
the rest; for $K_p$ on a bit, $\delta=2(1-p)$. For $0<\delta<1$,
\begin{equation}\label{eq:c-split}
K(z\mid t)=\delta\,K_0(z)+(1-\delta)\,K_1(z\mid t),\qquad K_0(z)=\frac{\min_sK(z\mid s)}{\delta},
\end{equation}
with $K_1$ the normalized remainder: a coin that tells Alice nothing, mixed with a kernel that may tell her something.
For an $80\%$-accurate predictor of a bit (rows: the target),
\[
\begin{pmatrix}0.8&0.2\\0.2&0.8\end{pmatrix}=0.4\begin{pmatrix}0.5&0.5\\0.5&0.5\end{pmatrix}+0.6\begin{pmatrix}1&0\\0&1\end{pmatrix}:
\]
$40\%$ of its output ignores the target and $60\%$ reveals it. In general $K_1$ need not reveal the target, and no
signal says which part produced it: the split is a representation. It is Doeblin's
minorization~\citep{doeblin1940}, a known technique~\citep{Beguinot2024Doeblin,HircheShaya2025}, with $\delta(K)$ the Doeblin coefficient; here it values a
predictor, alone and beside a state.
Below, $\VP{j}(G,\mathrm{id})$ and $\VPQ{j}(G,\mathrm{id})$ are the values with the perfect predictor, $K=\mathrm{id}$, $z=t$
(\cref{def:c-kernel}): Alice knows exactly Bob's answer ($j=\mathrm A$) or Bob's input ($j=\mathrm I$).

\begin{theorem}[what a predictor adds]\label{thm:c-resource}
For every finite two-player common-payoff game $G$ and every action or input kernel $K$, with $j$ its target and
$\delta=\delta(K)$,
\begin{align}
\VC(G)\ \le\ \VP{j}(G,K)\ &\le\ \delta\,\VC(G)+(1-\delta)\,\VP{j}(G,\mathrm{id}),\label{eq:c-mass}\\
\VQ(G)\ \le\ \VPQ{j}(G,K)\ &\le\ \delta\,\VQ(G)+(1-\delta)\,\VPQ{j}(G,\mathrm{id}),\label{eq:c-massq}
\end{align}
and $\VPQ{j}(G,K)\ge\max\{\VP{j}(G,K),\VQ(G)\}$. \Cref{eq:c-massq} also holds on each fixed state $\rho$, with
$\VQ(G,\rho)$, $\VPQ{j}(G,K,\rho)$ and $\VPQ{j}(G,\mathrm{id},\rho)$; and $\VPQ{I}(G,\mathrm{id},\rho)=\VP{I}(G,\mathrm{id})$.
\end{theorem}
\proofin[It combines Theorem~S34 and Proposition~S50. Quantum values are suprema over finite-dimensional states (Section~S9).]{Theorem~S64}{Section~S26}

\begin{proof}[Proof sketch]
For a fixed strategy the payoff is linear in the kernel, so by \eqref{eq:c-split} it is $\delta$ times the payoff
with $K_0$ plus $1-\delta$ times the payoff with $K_1$. With $K_0$ the signal is a coin independent of the round, so
the first part is at most $\VC$, or $\VQ(G,\rho)$ on the state used. With $K_1$ Alice could draw the signal herself
if she saw the target, so the second part is at most the value with a perfect predictor. Maximizing over strategies
gives the upper bounds; ignoring a resource gives the lower ones. A perfect input predictor tells Alice both inputs,
so each of her measurements meets only one of Bob's, and a state adds nothing (Proposition~S50(b)).
\end{proof}

\noindent So a predictor is worth at most a mix: no predictor on its common mass, a perfect predictor of its
target on the rest. It can fail because it knows too little, or because it predicts something the game cannot use. For an input
predictor, $\VPQ{I}(G,K)\le\delta\,\VQ(G)+(1-\delta)\,\VP{I}(G,\mathrm{id})$. Three examples place numbers in these bounds (values: Theorem~S39 and Proposition~S41):
\begin{center}\footnotesize
\renewcommand{\arraystretch}{1.15}\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llccccl@{}}
\toprule
 & game & $\delta$ & no predictor & perfect & bound & exact\\
\midrule
A & CHSH, alone & $2(1-p)$ & $\VC=\tfrac34$ & $1$ & $\tfrac{1+p}2$ & $\tfrac{1+p}2$\\
 & CHSH + Bell pair, $p=0.8$ & $0.4$ & $\VQ=\tfrac{2+\sqrt2}4$ & $1$ & $0.9414$ & $0.9000$ (A), $0.9123$ (I)\\
B & biased CHSH, $q=0.1$, $p=0.8$ & $0.4$ & $\VC=0.95$ & $1$ & $0.98$ & $0.95$\\
C & magic square & $\delta$ & $\VC=\tfrac89$ & $1$ & $1-\tfrac\delta9$ & $1-\tfrac\delta9$ (I) $\le\VQ=1$\\
\bottomrule
\end{tabular}
\end{center}
\noindent A. The bound is attained alone; beside a pair, \cref{thm:c-maxlaw,thm:c-complement} find the point inside it.

\noindent B. Bob's bit is $1$ with probability $q\le\tfrac12$. An informative forecast adds nothing until $p>1-q$; beside a Bell
pair the max law holds and a forecast of the input combines (Proposition~S53 and Corollary~S52).

\noindent C. Every table of Bob's has a row Alice cannot copy, so without a forecast she loses one cell in nine:
$\VC=\tfrac89$. A perfect forecast of Bob's column (or answer) lets her give up a cell he does not hold and win
surely, as two Bell pairs do~\citep{mermin1990,peres1990,aravind2002}: the perfect value is $1$, not $\tfrac89$. A
real forecast of the column keeps its common part, so it wins exactly $1-\delta/9$ (Proposition~S41); one
with $\delta=0$, naming a column Bob does \emph{not} hold, wins surely.

\noindent For symmetric forecasts the bound is also attained in the chained games~\citep{pearle1970,braunstein1990,wehner2006},
and, with a third player, as $1-\delta/4$ in the GHZ game~\citep{ghsz1990,mermin1990ajp}. Matching entanglement needs accuracy tending to $1$ as the chain grows, and in GHZ
equal to $1$ (Theorem~S40, Proposition~S42, and Table~S6).

\paragraph{When a perfect forecast is worthless.} One relabeling, of the kind Vieira et al.\
use~\citep{Vieira2025outcome}, removes the value of a perfect forecast of the answer (\cref{fig:c-relabel}).

\begin{figure}[!t]
\centering
\newcommand{\rpanel}[3]{%
\begin{tikzpicture}[font=\small]
  \node[smallalice] (A) at (0,0) {Alice};
  \node[smallbob] (B) at (4.8,0) {Bob};
  \draw[io] (0,0.95) node[above, inner sep=1pt] {$x$} -- (A.north);
  \ifnum#1=1
    \draw[io] (4.8,0.95) node[above, inner sep=1pt] {$y,\ h$} -- (B.north);
  \else
    \draw[io] (4.8,0.95) node[above, inner sep=1pt] {$y$} -- (B.north);
  \fi
  \draw[io] (B.south) -- (4.8,-0.75) node[below, inner sep=1pt] {$b$};
  \draw[io] (A.south) -- (0,-0.75) node[below, inner sep=1pt] {$a$};
  \node[pred, minimum height=0.45cm, font=\scriptsize, align=center] (P) at (2.5,0.0) {perfect forecast};
  \draw[fc] (4.8,-0.55) -| (P.south);
  \draw[fc] (P.west) -- node[above, font=\scriptsize, text=black, inner sep=1pt] {$z=b$} (A.east);
  \node[font=\footnotesize, align=center] at (2.4,-1.45) {Alice must answer $a=#2$};
  \node[font=\footnotesize, align=center] at (2.4,-1.95) {#3};
\end{tikzpicture}}
\begin{tabular}{@{}c@{\hspace{1.5em}}c@{}}
\rpanel{0}{b\oplus xy}{Bob plays $b=y$, so $z$ tells her $y$: a sure win} &
\rpanel{1}{(b\oplus h)\oplus xy}{$h$ is Bob's fair private key: knowing $b$ does not help}\\[2pt]
\footnotesize (a) CHSH & \footnotesize (b) the warning game $G_h$
\end{tabular}
\caption{A warning. (a) In CHSH a perfect forecast
$z=b$ wins surely. (b) In $G_h$ Bob's fair key $h$ masks his answer like a one-time pad: no forecast of it helps
(\cref{prop:c-relabel}); a perfect forecast of $(y,h)$ wins surely.}\label{fig:c-relabel}
\end{figure}

\begin{proposition}[perfect action prediction fails]\label{prop:c-relabel}
Let $G_h$ give Alice a fair bit $x$ and Bob two fair bits $(y,h)$, all independent, and let the team win when $a\oplus b=xy\oplus h$.
Then $\VC(G_h)=\tfrac34$ and $\VQ(G_h)=(2+\sqrt2)/4$. For every action kernel $K$, the perfect one
included, $\VP{A}(G_h,K)=\tfrac34$ and, over all shared states, $\VPQ{A}(G_h,K)=(2+\sqrt2)/4$: a forecast of Bob's
answer, however accurate, adds nothing alone and nothing to a shared state. A perfect forecast of his input wins surely.
\end{proposition}
\proofin[The upper bound reduces to Tsirelson's~\citep{tsirelson1980}.]{Proposition~S55}{Section~S25.1}

\noindent In the terms of \cref{thm:c-resource}: the perfect forecast of the answer is worth nothing,
$\VP{A}(G_h,\mathrm{id})=\VC(G_h)=\tfrac34$ and $\VPQ{A}(G_h,\mathrm{id})=\VQ(G_h)$, so for every kernel, whatever its
$\delta$, both bounds collapse:
\[
\VP{A}(G_h,K)\le\delta\cdot\tfrac34+(1-\delta)\cdot\tfrac34=\tfrac34,\qquad
\VPQ{A}(G_h,K)\le\delta\,\VQ(G_h)+(1-\delta)\,\VQ(G_h)=\VQ(G_h).
\]

\noindent Alice can know Bob's answer perfectly and still not know what to do: his key changes what his answer
means for the win. Predicting a partner's behavior is not the same as holding the information needed to coordinate
with him. The limit is the problem's information structure, not the AI's accuracy.

\section{Testing a coordination problem}\label{sec:c-test}

A practitioner holds a coordination problem rather than a named game: a game $G=(\mu,u)$ (input law $\mu$, payoff $u$), a kernel $K$ measured across the
partner's plans (not a hit rate, Remark~S4), its target $j$, and perhaps a state $\rho$. Which
resource does it need? A team may ignore a resource, so $\VC\le\VP{}\le\VPQ{}$ and $\VC\le\VQ\le\VPQ{}$, and exactly
one of four outcomes holds (\cref{tab:c-outcomes}). A test names the outcome if its bounds
decide; otherwise it returns \emph{inconclusive}, which concerns the evidence, not the problem.

\begin{table}[!t]
\centering\footnotesize
\caption{The outcomes of a test. The first four are exhaustive and exclusive; a tie $\VP{}=\VQ=\VPQ{}>\VC$ counts as
``AI sufficient''.}\label{tab:c-outcomes}
\renewcommand{\arraystretch}{1.1}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{0.17\linewidth}>{\raggedright\arraybackslash}p{0.24\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Outcome & Values & Example\\
\midrule
neither needed & $\VPQ{}=\VC$ & a game won surely by fixed answers ($\VC=1$)\\
AI sufficient & $\VPQ{}=\VP{}>\VC$ & CHSH, forecast of the answer, $p\ge1/\sqrt2$ (\cref{thm:c-maxlaw})\\
quantum adds value & $\VPQ{}=\VQ>\VP{}$ & the same at $p<1/\sqrt2$; $G_h$ with any forecast of the answer (\cref{prop:c-relabel})\\
hybrid better & $\VPQ{}>\max\{\VP{},\VQ\}$ & CHSH, forecast of the input, $\tfrac12<p<1$ (\cref{thm:c-complement}); the flagged forecast of the answer at $\pbar=0.8$ (\cref{sec:c-limits})\\
inconclusive & the bounds do not decide & chained game $C_3$ (three inputs each), forecast of the answer, $p=0.8$; numerically AI sufficient, not certified (Definition~S66 and Remark~S51)\\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{General certificates.} \Cref{thm:c-resource} decides many cases from three numbers, $\VC$, $\VQ$ and the
value of a perfect predictor, without solving the game with $K$ (Corollary~S65). If
$\delta(K)\,\VC+(1-\delta(K))\,\VP{j}(G,\mathrm{id})<\VQ$, the predictor cannot replace entanglement. So when
$\VP{j}(G,\mathrm{id})>\VC$, matching $\VQ$ needs
\begin{equation}\label{eq:c-necessary}
\delta(K)\ \le\ \frac{\VP{j}(G,\mathrm{id})-\VQ}{\VP{j}(G,\mathrm{id})-\VC},
\end{equation}
a condition on the whole kernel, not on a hit rate. In CHSH it is $\delta\le2-\sqrt2$, that is $p\ge1/\sqrt2$, exact; in
biased CHSH at $q=0.1$ it asks only $p\ge0.5277$, against the exact matching accuracy $\sqrt{q^2+(1-q)^2}\approx0.9055$
(Theorem~S39). If
$\VP{j}(G,\mathrm{id})=\VC$, no kernel of that target adds anything alone; if $\VPQ{j}(G,\mathrm{id})=\VQ$, none adds
anything beside entanglement. An upper bound on $\VPQ{}$ minus a lower bound on $\VP{}$ bounds the residual
advantage; if it is at most $\varepsilon$, the AI is sufficient up to $\varepsilon$. The procedure runs from the general bounds to the structure of the game
(Supplement, Figure~S6).

\paragraph{Limits.} No algorithm approximates the quantum value of every finite game
to within less than $\tfrac14$~\citep{ji2020mipre}, so none returns the four values to that accuracy, or decides whether
$\VPQ{}\ge\tfrac34$, for every game and kernel (Proposition~S73). A test is exact on some classes of games; elsewhere explicit strategies bound the values from below
and the NPA hierarchy~\citep{npa2007,npa2008} from above, numerically unless certified.

\paragraph{XOR games: the row sums.} In an XOR game the team wins when $a\oplus b=\tau(x,y)$ on inputs of law $\mu$.
Let $W=(w_{xy})$ with $w_{xy}=\mu(x,y)(-1)^{\tau(x,y)}$, let $m_x=\sum_yw_{xy}$ be its row sums and $R_{\mathrm
A}(G)=\sum_x|m_x|$.

\begin{theorem}[the row-sum test]\label{thm:c-rowsum}
In every XOR game $G$ with binary answers, a forecast of Bob's answer with kernel $K$ adds at most
$(1-\delta)R_{\mathrm A}(G)/2$ with $\delta=\delta(K)$, alone and beside any shared state:
\begin{equation}\label{eq:c-rowsum}
\VC(G)\le\VP{A}(G,K)\le\VC(G)+\tfrac12(1-\delta)R_{\mathrm A}(G),\qquad
\VQ(G)\le\VPQ{A}(G,K)\le\VQ(G)+\tfrac12(1-\delta)R_{\mathrm A}(G).
\end{equation}
The second bound also holds on each fixed state. If every row sum is zero, no forecast of the answer adds anything,
however accurate.
\end{theorem}
\proofin[Closest prior work: perfect copies of the outcome~\citep{Vieira2025outcome,pawlowski2010setting}.]{Theorems~S69 and~S70}{Section~S28}

\noindent A row sum is the net pull, at one of Alice's inputs, toward agreeing or disagreeing with Bob; a forecast of
his answer helps only where it is nonzero. CHSH has
$W=\tfrac14\begin{psmallmatrix}1&1\\1&-1\end{psmallmatrix}$, so $m=(\tfrac12,0)$ and the bound is $(2p-1)/4$, what the
forecast adds alone (\cref{thm:c-alone}). The warning game, with Bob's inputs $(y,h)$ in the order $00,01,10,11$, has
$W_h=\tfrac18\begin{psmallmatrix}1&-1&1&-1\\1&-1&-1&1\end{psmallmatrix}$: both row sums vanish, and
\cref{prop:c-relabel} is a special case. The case $\delta=0$ of \cref{thm:c-rowsum} bounds the gain of a perfect forecast by $R_{\mathrm A}/2$; with
\cref{thm:c-resource} this gives the bound for every kernel, so it is never tighter than \cref{thm:c-resource} with the exact value of
a perfect forecast. Its use is a closed form read off the payoff matrix, with no optimization. The Supplement adds a one-angle formula, a
known certificate for input forecasts~\citep{RamanathanKayMurtaHorodecki2014}, and robustness: values move by at most
$\varepsilon$ when the kernel moves by at most $\varepsilon$ in total variation at every target
(Theorem~S71 and Propositions~S56 and~S72).

\section{Practice: reported doubt, noisy pairs, a case study}\label{sec:real}

\subsection{Reporting doubt}\label{sec:c-limits}

In CHSH so far the predictor had one reliability and the pair was ideal; in practice neither holds. Should an AI beside
quantum hardware only be accurate, or also say when it is unreliable? A twin often knows when it does not know. Let its output $z$ be any finite signal, with kernel $K(z\mid t)$
of a binary target, and let
\begin{equation}\label{eq:c-kz}
k_z=\tfrac12\bigl(K(z\mid0)+K(z\mid1)\bigr),\qquad
\gamma_z=\frac{K(z\mid0)-K(z\mid1)}{K(z\mid0)+K(z\mid1)}\in[-1,1];
\end{equation}
signals with $k_z=0$ never occur. The \emph{confidence} $\Gamma$ is $|\gamma_z|$ for
$z$ drawn from $k=(k_z)$, and the accuracy is $\pbar=(1+\Ex\Gamma)/2$. Constant reliability $p$ means
$\Gamma=2p-1$; the \emph{flagged} predictor is certain ($\Gamma=1$) in a fraction
$2\pbar-1$ of rounds and says that it knows nothing ($\Gamma=0$) in the rest. A kernel of Bob's answer is
\emph{flip-symmetric} if a relabeling $z\mapsto\bar z$ of its signals exchanges the two answers, $K(\bar z\mid t)=K(z\mid1\oplus t)$; both predictors are.

\needspace{5\baselineskip}
\begin{theorem}[the exact test]\label{thm:c-conf}
In CHSH, with an AI predictor of Bob's answer with a flip-symmetric kernel $K$ plus any shared state (same generality as
\cref{thm:c-maxlaw}), the best winning probability is
\begin{equation}\label{eq:c-conf}
\VPQ{A}(K)=\frac{1+\pbar}{2}+\frac14\max_{0\le C\le1}\Bigl[\Ex(C-\Gamma)^+-\bigl(1-\sqrt{1-C^2}\bigr)\Bigr],
\end{equation}
reached by one Bell pair, with $c^+=\max\{c,0\}$. Bob measures at an angle set by $C$. Alice measures her qubit when $x=1$; when $x=0$
she follows the forecast if its confidence exceeds $C$ and measures her qubit otherwise. So a Bell pair adds to the predictor exactly when
\begin{equation}\label{eq:c-test}
\Ex(C-\Gamma)^+\ >\ 1-\sqrt{1-C^2}\qquad\text{for some }C\in(0,1].
\end{equation}
\end{theorem}
\proofin{Theorem~S22}{Section~S21.3}

\noindent The first term of the bracket is what relying on the qubit gains, the second what Bob's geometry costs.
Alice chooses, round by round, between classical and quantum information, while Bob fixes his measurements for the
whole spread of confidence. Her threshold $C=\cos(\varphi/2)$, with $\varphi$ the angle between Bob's two measurements,
ties a statistical property of the predictor to his geometry, and the AI's doubt becomes useful information (Supplement, Figure~S3(b)). Take two predictors of accuracy
$0.8$: one equally reliable in every round, one certain in $60\%$ of rounds and admitting ignorance in the rest.
Alone, both win $0.9$; beside a Bell pair, $0.9$ and $0.9193$: the gain comes from
telling Alice when to rely on the forecast, not from a better average. Both have common mass $0.4$, so
\cref{thm:c-resource} gives them the same bounds: the common mass bounds the hybrid value but does not fix it.
Among flip-symmetric predictors of equal accuracy these two are the extremes (Theorem~S25). Spread alone
is not enough: if every signal is right with probability at least $1/\sqrt2$, the pair adds nothing; it adds whenever
the forecast sometimes admits ignorance (Corollaries~S23 and~S27).

\subsection{Noisy Bell pairs and published experiments}\label{sec:c-noisy}

Does a real pair add to a predictor the team already has? In the standard model~\citep{werner1989} a round's pair is
\begin{equation}\label{eq:c-werner}
\rho_v=v\,\lvert\Phi^+\rangle\langle\Phi^+\rvert+(1-v)\,\frac{I}{4},\qquad
\lvert\Phi^+\rangle=\frac{\lvert00\rangle+\lvert11\rangle}{\sqrt2},
\end{equation}
the Bell pair with probability $v$ (the \emph{visibility}), white noise otherwise. With one such pair per round and local measurements (Proposition~S17),
\begin{equation}\label{eq:c-noisy}
\VPQ{A}(p,\rho_v)=\max\Bigl\{\frac12+\frac{\sqrt2\,v}{4},\ \frac{1+p}{2}\Bigr\},\qquad
\VPQ{I}(p,\rho_v)=\max\Bigl\{\frac{1+p}{2},\ \frac{1+v\sqrt{p^2+(1-p)^2}}{2}\Bigr\},
\end{equation}
so the pair adds only while $p<v/\sqrt2$ (case~1) or $p<v/(v+\sqrt{1-v^2})$ (case~2), and nothing at
$v\le1/\sqrt2$. Noise weakens only the pair, so every boundary moves toward the predictor
(Figure~S5). A forecast of the answer still collides with the pair (for these states, not for
every fixed one: Remark~S19).
A pair with CHSH sum $S$ wins with probability $\tfrac12+S/8$, so a forecast wins at least as often once
$p\ge S/4$: $0.605$~\citep{hensen2015}, $0.555$~\citep{rosenfeld2017} and
$0.519$~\citep{storz2023} in three loophole-free CHSH tests, $0.700$ in one ion trap~\citep{tan2017}
(Section~S40 and Table~S2). These are reported values, not the best the same states could give
(Remark~S18), and white noise is one model of noise among many.
So hardware quality changes the division of labor. A predictor too weak to replace an ideal pair may replace
a real one, and a forecast of the private bit stops gaining from a noisy pair once it is accurate enough.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,
  server/.style={draw=black, thick, rounded corners=2pt, minimum width=1.25cm, minimum height=0.5cm,
    font=\footnotesize, inner sep=2pt},
  slot/.style={draw=black!55, minimum width=0.2cm, minimum height=0.36cm, inner sep=0pt},
  jobA/.style={draw=fAlice, fill=fAlice!35, minimum width=0.3cm, minimum height=0.24cm, inner sep=0pt},
  jobB/.style={draw=fBob, fill=fBob!35, minimum width=0.45cm, minimum height=0.24cm, inner sep=0pt},
  mini/.style={draw=black, rounded corners=1.5pt, minimum width=0.4cm, minimum height=0.34cm,
    font=\scriptsize, inner sep=1pt}]
  \node[note, align=center] (J) at (-2.4,0) {a pair\\of jobs};
  \node[smallalice] (A) at (0,0.9) {Alice};
  \node[smallbob] (B) at (0,-0.9) {Bob};
  \draw[io] (J.north east) to[out=40,in=180] node[above, pos=0.5, inner sep=2pt] {$x$} (A.west);
  \draw[io] (J.south east) to[out=-40,in=180] node[below, pos=0.5, inner sep=2pt] {$y$} (B.west);
  \draw[ent] (-0.38,0.63) -- node[left=3pt, note] {Bell\\pair} (-0.38,-0.63);
  \node[pred, minimum height=0.36cm, font=\scriptsize, inner sep=2pt] (P) at (0.34,0) {AI};
  \draw[fc] (0.34,-0.65) -- (P.south);
  \draw[fc] (P.north) -- node[right, note, inner sep=2pt] {$z$} (0.34,0.65);
  \foreach \k/\yy in {0/0.9,1/-0.9}{
    \node[server] (S\k) at (5.35,\yy) {server \k};
    \foreach \i in {0,1,2}{\node[slot] (q\k\i) at (4.42-0.2*\i,\yy) {};}
  }
  \draw[io, fAlice] (A.east) -- node[above, pos=0.5, note, text=black] {$a=0$} (q02.west);
  \draw[io, fAlice, dash pattern=on 1.5pt off 1.5pt] (A.east) -- node[pos=0.8, above right=-2pt, note, text=black] {$a=1$} (q12.north west);
  \draw[io, fBob] (B.east) -- node[below, pos=0.5, note, text=black] {$b=1$} (q12.west);
  \draw[io, fBob, dash pattern=on 1.5pt off 1.5pt] (B.east) -- node[pos=0.8, below right=-2pt, note, text=black] {$b=0$} (q02.south west);
  \draw[black!35] (6.45,1.3) -- (6.45,-1.3);
  \begin{scope}[shift={(6.8,0.72)}]
    \node[note, anchor=west] at (0,0.36) {\textbf{split} ($a\ne b$)};
    \node[mini] (m0) at (1.15,-0.08) {0};
    \node[mini] (m1) at (1.15,-0.48) {1};
    \node[jobA, anchor=east] at ($(m0.west)+(-0.07,0)$) {};
    \node[jobB, anchor=east] at ($(m1.west)+(-0.07,0)$) {};
    \node[note, anchor=west, align=left] at (1.5,-0.28) {one job (block) per server (box):\\neither waits, both are interrupted};
  \end{scope}
  \begin{scope}[shift={(6.8,-0.62)}]
    \node[note, anchor=west] at (0,0.36) {\textbf{same server} ($a=b$)};
    \node[mini] (n0) at (1.15,-0.08) {0};
    \node[mini] (n1) at (1.15,-0.48) {1};
    \node[jobA, anchor=east] (ja) at ($(n0.west)+(-0.07,0)$) {};
    \node[jobB, anchor=east] at ($(ja.west)+(-0.05,0)$) {};
    \node[note, anchor=west, align=left] at (1.5,-0.28) {both jobs at one server: one waits,\\the other server keeps to its work};
  \end{scope}
\end{tikzpicture}
\caption{The two-server model of Ferreira da Silva and Wehner~\citep{FerreiraDaSilvaWehner2026} (our drawing).}\label{fig:c-servers}
\end{figure}

\subsection{Case study: routing jobs to two servers}\label{sec:c-routing}

Two routers, Alice and Bob, each send one job of a pair to one of two servers, without talking
(\cref{fig:c-servers}). On the same server, one job waits for the other; split, neither waits, but both servers
interrupt their background work. Ferreira da Silva and Wehner prove that a shared entangled pair improves this
trade-off~\citep{FerreiraDaSilvaWehner2026}. With the parameters of Gardiner et
al.~\citep{Gardiner2026Learning}, one round is an XOR game on the job sizes $x$, $y$: a split ($a\oplus b=1$) earns
$w(x,y)-\beta$, where $w(x,y)$ is the wait it saves and $\beta$ prices throughput (Proposition~S74); workloads are
synthetic. The forecast of Bob's job is noisy, of the quality of learned predictors, not an oracle.

\begin{figure}[H]
\centering
\includegraphics[width=0.8\linewidth]{figures/fig_v223_routing_a.pdf}
\caption{The routing result, on the axes of Gardiner et al.~\citep{Gardiner2026Learning}: excess wait over routers that see both jobs (lower is better); markers: simulated queues; $\sigma$: noise; pair strategies are those we found (Section~S34).}\label{fig:c-routing}
\end{figure}

\Cref{fig:c-routing} tells the story of CHSH again. A forecast of Bob's job does the pair's work: even a rough one
nearly matches the ideal pair. At the quality of published job-size predictors~\citep{tsafrir2007,fu2024,park2018}
a pair beside it lowers the forecast's excess wait by about $4\%$ (throughput $1.6$, forecast noise $\sigma=1$;
Table~S4): the residual quantum
advantage we found is small. A forecast of Bob's routing
choice helps far less: it matters what is forecast. Noise costs more than in CHSH. A pair as noisy as those of three
loophole-free Bell tests~\citep{hensen2015,rosenfeld2017,storz2023} adds nothing in the strategies we found; two ions
in one trap~\citep{tan2017} would help only without a forecast or beside a rough one (Table~S7).

\section{Conclusion}\label{sec:conclusion}

Predictive intelligence and entanglement are not simply competing resources, so a quantum advantage should be judged
not against classical play alone but against classical agents that already hold an AI predictor, by the residual
advantage $\VPQ{}-\VP{}$.

In CHSH a forecast replaces a Bell pair
at accuracy $1/\sqrt2$, collides with it as a binary symmetric forecast of Bob's answer, and combines with it
as a forecast of Bob's input. In any finite two-player common-payoff game \cref{thm:c-resource} separates what a predictor knows (one minus its common mass)
from what the game can use (the gain of a perfect forecast).
A perfect forecast of the wrong target can be worth nothing; these bounds become a test. Reported doubt and
hardware quality shift the division of labor.

The Supplement proves more: why Bob reveals his bit; the order of kernels by garbling; the standard nonlocal games;
reductions to ordinary Bell scenarios; robustness; and the routing formulas and bounds. All results hold for the stated
model, a kernel fixed whatever the partner plays, and compare values only. Open: non-flip-symmetric
forecasts of the answer with a shared state, the max law in the chained games, many noisy pairs per round, an adaptive
twin, and the cost of each resource (Section~S15).

\paragraph{Verification.}\label{sec:verify} Every theorem, proposition and corollary we claim has a written proof in
the Supplement (Table~S1); results of others are cited. Routing values come from strategies found by
search, not certified optima; NPA values are numerical evidence (Sections~S25.2 and~S35).

\paragraph{Use of AI tools.} This paper is based on the author's research, conducted from October to December 2026,
on one question: how far can AI prediction take two parties before they need a quantum resource? He focused the study
on coordination without communication, the setting of Bell's theorem. He then developed the cases and bounds step by
step: the two targets of a forecast, reported doubt, the general bounds, the test, noisy pairs and the routing case
study. The author formulated the questions, directed the research and drew the conclusions over many iterations. AI
assistants (ChatGPT and Claude) assisted with three tasks: performing simulations and developing the code underlying
every reported number; proposing, drafting and checking proofs; and searching the literature.

\label{core:end-main}
\setlength{\bibsep}{0.4pt plus 0.3ex}
\begingroup\interlinepenalty=10000

\endgroup

\clearpage\thispagestyle{empty}\pdfbookmark[0]{Supplementary Material}{supp-divider}
\vspace*{\fill}\begin{center}
{\Huge\bfseries Supplementary Material}\\[14pt]\rule{0.55\linewidth}{0.6pt}\\[14pt]
{\large\itshape A Pair of Qubits or an AI Predictor?\\[3pt] When Predictive Intelligence Replaces
or Complements Quantum Entanglement}\\[30pt]
\begin{minipage}{0.7\linewidth}\centering\small
The complete written proof of every result of the main text, each result restated under its number.
Results, equations, figures, tables and pages are numbered S1, S2, \dots
\end{minipage}\end{center}\vspace*{\fill}
\clearpage
\makeatletter
\let\section\Sv@section\let\subsection\Sv@subsection\let\paragraph\Sv@paragraph
\let\th@plain\Sv@thplain\let\th@definition\Sv@thdefinition\let\maketitle\Sv@maketitle
\let\@maketitle\Sv@@maketitle\let\title\Sv@title\let\author\Sv@author\let\date\Sv@date
\let\thanks\Sv@thanks\let\and\Sv@and\let\Sv@secB\section\renewcommand\section{\FloatBarrier\Sv@secB}
\makeatother
\setlength{\textfloatsep}{20pt plus 2pt minus 4pt}\setlength{\floatsep}{12pt plus 2pt minus 2pt}
\renewcommand{\bottomfraction}{0.3}\captionsetup{skip=10pt}\setlength{\bibsep}{\itemsep}
\setcounter{section}{0}\setcounter{theorem}{0}\setcounter{equation}{0}\setcounter{figure}{0}
\setcounter{table}{0}\setcounter{footnote}{0}\renewcommand{\thepage}{S\arabic{page}}\setcounter{page}{1}
\normalsize
\newcommand{\ttlbob}{Bob should reveal, given the shared coins}
\newcommand{\ttlbothone}{forecast of Bob's answer plus Bell pairs}
\newcommand{\ttlvtwo}{forecast of Bob's private bit alone: value and plans; the value is known~\citep{S:putz2014,S:lawson2010}}
\newcommand{\ttlbothtwo}{forecast of Bob's private bit plus Bell pairs; the value is known from Lawson, Linden and Popescu~\citep{S:lawson2010}}
\newcommand{\ttlwerner}{AI predictor plus a noisy Bell pair}
\newcommand{\ttlmodlaw}{the two joint laws are probability laws}
\newcommand{\ttlmodtwin}{a classical digital twin that is the AI predictor of case~1}
\newcommand{\ttlgentv}{robustness in total variation}
\newcommand{\ttlconfalone}{AI predictor alone, with regimes}
\newcommand{\ttlconfaction}{case 1 with Bell pairs, any flip-symmetric AI predictor}
\newcommand{\ttlconfanychannel}{case 1, any AI predictor of Bob's answer}
\newcommand{\ttlconfinput}{case 2 with Bell pairs, any AI predictor of Bob's private bit}
\newcommand{\ttlconforder}{equal accuracy, ordered by confidence}
\newcommand{\ttlconferasure}{the flagged AI predictor}
\newcommand{\ttlconfflag}{an AI predictor that sometimes knows nothing}
\newcommand{\ttlgamesxor}{binary-input XOR games}
\newcommand{\ttlgamesbiased}{biased CHSH; the quantum value is known from Lawson, Linden and Popescu~\citep{S:lawson2010}}
\newcommand{\ttlgameschained}{chained games; the quantum value is known from Wehner~\citep{S:wehner2006}}
\newcommand{\ttlgamesmagic}{magic square; the quantum sure win is known~\citep{S:mermin1990,S:peres1990,S:aravind2002}}
\newcommand{\ttlgamesghz}{GHZ game; the quantum sure win is known~\citep{S:mermin1990ajp}}
\newcommand{\ttlgamesxorvq}{quantum value of a binary-input XOR game, from Tsirelson's theorem~\citep{S:tsirelson1980,S:cleve2004}}
\newcommand{\ttlqbbiasedinput}{AI predictor of Bob's bit plus Bell pairs in biased CHSH}
\newcommand{\ttlgamessynergy}{a Bell pair and an AI predictor together beat both}
\newcommand{\ttlqbbiasedaction}{AI predictor of Bob's answer plus Bell pairs in biased CHSH}
\newcommand{\ttlqbrelabel}{a forecast of the answer that is worth nothing; outcome relabeling as in Vieira et al.~\citep{S:Vieira2025outcome}}
\newcommand{\ttlconfspread}{a spread confidence can help, but need not}
\newcommand{\ttlgenlaw}{the joint laws}
\newcommand{\ttlgendet}{coins do not help}
\newcommand{\ttlgenpolicy}{Bob's plan sets Alice's kernel}
\newcommand{\ttlgenlikelihood}{only the kernel matters}
\newcommand{\ttlworthmass}{common-mass bound}
\newcommand{\ttlworthnecessary}{necessary accuracy}
\newcommand{\ttlworthtelepathy}{no sure win with positive common mass}
\newcommand{\ttlunivinclusion}{inclusion criterion; standard polytope duality, see Brunner et al.~\citep{S:brunner2014}}
\newcommand{\ttlunivthreshold}{one accuracy for every game}
\newcommand{\ttlunivpstar}{no symmetric forecast below accuracy one on CHSH alphabets}
\newcommand{\ttlunivexclude}{ruling an input out}
\newcommand{\ttlunivbiased}{erasure in biased CHSH}
\newcommand{\ttlunivcorr}{value versus correlation}
\newcommand{\ttlqbreduction}{reduction to ordinary Bell scenarios}
\newcommand{\ttlqbconvex}{convexity and the common-mass bound with Bell pairs}
\newcommand{\ttlsidehorodecki}{matching any two-qubit state; the CHSH value for sharp measurements is known from Horodecki, Horodecki and Horodecki~\citep{S:horodecki1995}}
\hypersetup{hypertexnames=false}%
\providecommand{\cC}{\mathcal C}%
\providecommand{\cF}{\mathcal F}%
\providecommand{\cA}{\mathcal A}%
\providecommand{\Qset}{\mathcal Q}%
\providecommand{\Ex}{\mathbb E}
\makeatletter
\makeatother
\providecommand{\Kp}{K_p}%
\providecommand{\dTV}{d_{\mathrm{TV}}}
\providecommand{\cR}{\mathcal R}%
\providecommand{\pbar}{\bar p}%
\providecommand{\restateshared}[2]{\setcounter{savethm}{\value{theorem}}%
  {\renewcommand{\thetheorem}{\getrefnumber{#1}}#2}\setcounter{theorem}{\value{savethm}}}
\date{}
\renewcommand{\topfraction}{0.9}\renewcommand{\textfraction}{0.08}\renewcommand{\floatpagefraction}{0.85}
\newcommand{\step}[1]{\par\smallskip\noindent\textit{Step #1.}\ }
\newcommand{\qcpart}[1]{\par\addvspace{3ex}\needspace{6\baselineskip}\noindent{\Large\bfseries #1}\par
  \nobreak\vspace{0.4ex}\noindent\rule{\linewidth}{0.4pt}\par\nobreak\addvspace{1.5ex}}
\renewcommand{\thesection}{S\arabic{section}}\renewcommand{\thetheorem}{S\arabic{theorem}}
\renewcommand{\theequation}{S\arabic{equation}}\renewcommand{\thefigure}{S\arabic{figure}}
\renewcommand{\thetable}{S\arabic{table}}\renewcommand{\theassumption}{S\arabic{theorem}}
\newcommand{\coremap}[1]{\par\smallskip\needspace{3\baselineskip}\noindent{\small\itshape Main text: \cref{#1}.}\par\nobreak}
\newcommand{\coremapx}[2]{\par\smallskip\needspace{3\baselineskip}\noindent{\small\itshape Main text: in words in \cref{#1}.}\par\nobreak}
\newcounter{qcsavefig}%
\title{Supplementary Material for\\[2pt] A Pair of Qubits or an AI Predictor?\\[2pt] \large When Predictive Intelligence Replaces\\ or Complements Quantum Entanglement}
\author{Hossein Azari Soufiani}
\affiliation{Quantum Coherence Capital (\qcbrand)\thanks{QC2 LLC. Contact: \href{mailto:hossein@quantumcoherence.capital}{\texttt{hossein@quantumcoherence.capital}}}}
\maketitle

\begin{abstract}
This supplement contains the model, every result of the main text with its complete written proof, the results those
proofs use, the material behind the claims that the main text makes in words, and the numerical checks, for the paper
``A Pair of Qubits or an AI Predictor? When Predictive Intelligence Replaces or Complements Quantum Entanglement''.
\Cref{sec:supp-guide} explains how it is organized and maps each result of the main text to its statement and proof
here.
\end{abstract}

\section{About this supplement}\label{sec:supp-guide}

This supplement accompanies the paper of the same title (the \emph{main text}). The main text is a short
narrative: the CHSH game, where prediction and entanglement replace, collide or combine; the value of predictive
information in any finite game; a test of a coordination problem; and practice (reported doubt, noisy pairs, a routing
case study), with diagrams and short proof sketches. Here are the model, every result
of the main text with its complete written proof, the results those proofs use, and the numerical checks. Results,
equations, figures and tables are numbered S1, S2, \dots; a reference without the letter S, such as
\cref{thm:c-maxlaw}, is to the main text.

\paragraph{How the two documents fit.} Each result of the main text is restated here before its proof, under its
number in this supplement, and a line in italics before it gives its number in the main text or, for a result that
the main text gives in words, the section that does so. \Cref{tab:supp-map} lists them all, with the results here
that each one states or condenses and where each is proved. Part~I below treats the CHSH game, Part~II other games and
the general case, and Part~III collects the proofs that are not given in place, the details of the model and the
numerical checks. Part~IV arranges the results as a test of a given coordination problem, and Part~V applies them to
routing jobs between two servers. Part~VI discusses at more length the claims that the main text makes in words; it
restates no result.

\paragraph{What the model grants.} We grant the AI predictor its accuracy also when Bob's answer comes from measuring
a quantum system, as an idealized capability (\cref{rem:mod-quantum}). In case~1 the forecast is then one use of a
binary symmetric channel that carries Bob's outcome to Alice before she measures: a Bell scenario with noisy
communication of outputs~\citep{S:brask2017,S:chaves2015}, not one without communication. The paper compares winning
probabilities only; it does not count the cost of training a predictor or of preparing and distributing entanglement.

\begin{table}[!htbp]
\centering\scriptsize
\caption{Each result of the main text, the results of this supplement that it states or condenses, and where they are
proved. $^\dagger$In words there.}\label{tab:supp-map}
\renewcommand{\arraystretch}{1.1}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{0.17\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{0.3\linewidth}@{}}
\toprule
Main text & Here & Proved in\\
\midrule
\cref{def:c-kernel}, \cref{ass:c-fixed} & \cref{def:mod-kernel,def:gen-game,ass:fixed}; the joint laws, \cref{lem:mod-law,lem:gen-law} & definitions and assumption; \cref{app:mod,app:gen-model}\\
\cref{sec:model}\smash{$^\dagger$} (the twin) & \cref{prop:mod-twin} & \cref{app:mod-twin}\\
\cref{thm:c-alone} & \cref{cor:bound,thm:v1,thm:v2} & \cref{sec:count,sec:case1}, \cref{app:v2}\\
\cref{cor:c-match} & \cref{cor:match1} & \cref{sec:case1}\\
\cref{sec:c-replace}\smash{$^\dagger$} & \cref{thm:bob1} & \cref{app:bob1}\\
\cref{thm:c-maxlaw} & \cref{thm:both1} & \cref{app:both1}\\
\cref{thm:c-complement} & \cref{thm:both2} & \cref{app:both2}\\
\cref{thm:c-resource} & \cref{thm:resource}, from \cref{thm:worth-mass,prop:qb-convex}; in CHSH, \cref{ex:worth-chsh} & \cref{sec:resource}; \cref{app:gen-mass,app:qb}\\
\cref{sec:games}\smash{$^\dagger$} (examples) & \cref{thm:games-biased,prop:games-magic,cor:worth-telepathy,thm:games-chained,prop:games-ghz} & \cref{app:games-biased,app:games-magic,app:gen-mass,app:games-chained,app:games-ghz}\\
\cref{sec:c-collide} (XOR game) & \cref{prop:games-xor-synergy}, \cref{rem:qb-computed} & \cref{app:games-qb}\\
\cref{prop:c-relabel} & \cref{prop:qb-relabel} & \cref{app:games-qb}\\
\cref{sec:c-test}\smash{$^\dagger$} & \cref{def:test-outcomes}; \cref{cor:certificates,cor:worth-necessary}; \cref{prop:test-limits} & definition; \cref{sec:resource}, \cref{app:gen-mass}; \cref{sec:test-limits}\\
\cref{thm:c-rowsum} & \cref{thm:test-zero,thm:test-bound} & \cref{sec:test-struct}\\
\cref{sec:c-test}\smash{$^\dagger$} (further tests) & \cref{thm:test-onedim,prop:test-cert}; \cref{rem:mod-accuracy}, \cref{prop:gen-tv} & \cref{app:test-onedim}, \cref{sec:test-input}; \cref{sec:game}, \cref{app:mod-tv}\\
\cref{thm:c-conf} & \cref{thm:conf-action} & \cref{app:conf-action}\\
\cref{sec:c-limits}\smash{$^\dagger$} & \cref{thm:conf-alone,cor:conf-erasure,cor:conf-flag,cor:conf-spread,thm:conf-order} & \cref{app:conf-alone,app:conf-order}, \cref{sec:conf}\\
\cref{sec:c-noisy} & \cref{prop:werner}; \cref{rem:hardware,rem:side-partial} & \cref{app:werner}; \cref{sec:side}\\
\cref{sec:c-routing}\smash{$^\dagger$} & \cref{prop:sr-formulas,prop:sr-classical,prop:sr-quantum,prop:sr-dual} & \cref{sec:sr-model,sec:sr-bounds}\\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Notation for the values.} One notation is used throughout, as in the main text. A value $V$ is a best
winning probability (in a general game, a best expected payoff). Its subscript names the resources, its superscript the
predictor's target, and its arguments the game, the kernel and, if one is fixed, the state:
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
$\VC(G)$ & neither resource: classical plans with shared coins\\
$\VQ(G)$, $\VQ(G,\rho)$ & a shared quantum state: any state; the state $\rho$\\
$\VP{A}(G,K)$, $\VP{I}(G,K)$ & the AI predictor with kernel $K$: of Bob's answer (case~1); of his input (case~2)\\
$\VPQ{j}(G,K)$, $\VPQ{j}(G,K,\rho)$ & both, for a target $j\in\{\mathrm A,\mathrm I\}$: any state; the state $\rho$\\
$\VP{j}(G,\mathrm{id})$ & a perfect predictor: the kernel $\mathrm{id}$, $z=t$ surely\\
\bottomrule
\end{tabular}
\end{center}
For CHSH with the binary symmetric kernel $K_p$ the arguments are shortened to the accuracy, $\VP{A}(p)$,
$\VPQ{I}(p)$, and with the Werner state to $\VPQ{A}(p,\rho_v)$. An argument, or the superscript, is dropped where the
context fixes it: $\VC$, $\VQ$, $\VPQ{A}(K)$, $\VQ(\rho)$ for CHSH on the state $\rho$ (\cref{prop:side-horodecki}),
and in Parts~IV and~V and in \cref{prop:gen-tv} $\VP{}$ and $\VPQ{}$ for the problem at hand. A best reply to a fixed plan of the partner is
not a value of the game; its winning probability is written $W$.

\section{Known values and the closest work}\label{sec:intro-related}

\paragraph{Known values.} The classical value $(1+p)/2$ is known: it can be read off the bounds of Paw{\l}owski,
Kofler, Paterek, Seevinck and Brukner~\citep{S:pawlowski2010setting} (case~1, with one short step) and of P\"utz, Rosset,
Barnea, Liang and Gisin~\citep{S:putz2014} (case~2); \cref{app:numerics} shows how. Given the forecast, case~2 is a biased
CHSH game of Lawson, Linden and Popescu, whose classical value~\citep[Eq.~(7)]{S:lawson2010} also gives $(1+p)/2$, and
whose quantum value~\citep[Eqs.~(14)--(16)]{S:lawson2010} (their region~2, Alice's input being fair given the
forecast) is the value of \cref{thm:both2}; we prove both directly. So the
threshold $1/\sqrt2$ follows from known values. Our proofs give, in addition, where an optimal plan must win and Bob's best
play. Reading the forecast as a noisy channel is standard (\cref{app:channel}), and we
do not claim the general idea of trading information for entanglement. That the quantum gain depends on who knows what
is in line with Deshpande and Kulkarni~\citep{S:DeshpandeKulkarni2022,S:DeshpandeKulkarni2023}. A perfect forecast of
the answer is outcome communication, whose power to explain nonlocality Brask and Chaves and Vieira et al.\
study~\citep{S:brask2017,S:Vieira2025outcome}; \cref{S-sec:related} compares.

\paragraph{A related team problem.} Baruah, Teli and Kulkarni~\citep{S:BaruahTeliKulkarni2026} study the CHSH cost as a
team problem in which the second player sees $y_2=y_1\oplus u_1\oplus v$: the first player's source bit and action,
through a binary symmetric channel of accuracy $p_c$. For qubit two-outcome measurements on one fixed Bell state they
give the optimal cost~\citep[Thms.~3.2 and~3.9]{S:BaruahTeliKulkarni2026}; for a fair source and $p_c=p$ it is the
winning probability $\max\{(2+\sqrt2)/4,(1+p)/2\}$, the numbers of \cref{thm:both1} (at $p=0.8$: $0.9$ and
$0.854$~\citep[Remark~3.11]{S:BaruahTeliKulkarni2026}). The problems differ. In ours each player has his own bit and
Alice receives the forecast in addition to hers; our bound holds for every state and every measurement, in the
tensor-product and the commuting-operator models; and with a biased source the classical values already differ
($0.85$ in our game and $0.91$ in theirs, for $\Pr[y=0]=0.3$ and $p=0.7$; checked numerically). Their questions concern
strategy classes: whether projective strategies stay team optimal and person-by-person optimal. Ours compares a
forecast of the partner's action with a forecast of his input.

\noindent \Cref{S-sec:related} places the model among sequential and instrumental structures, Bell scenarios with
communication, noisy entanglement, and models of the partner and of information structures.

\qcpart{Part I\quad The CHSH game}

\section{The model}\label{sec:game}

We define the game, the AI predictor, and what we compare.

\paragraph{The CHSH game.} A referee gives each of two players one random private bit: $x$ to Alice and $y$ to Bob,
independent and fair. Each answers with one bit, $a$ and $b$. They win when
\begin{equation}\label{eq:win}
a\oplus b=x\cdot y ,
\end{equation}
that is, the answers must agree unless both private bits are $1$ (\cref{fig:games}a). The players may agree on a plan and share
random coins in advance, but cannot talk once the bits arrive. Bell showed that the correlations of entangled particles cannot be reproduced by any such plan~\citep{S:bell1964}. In this game of Clauser, Horne,
Shimony and Holt, the best classical team wins with probability $\VC$~\citep{S:chsh1969} and the best team with
any quantum state with probability $\VQ$~\citep{S:tsirelson1980,S:cleve2004},
\begin{equation}\label{eq:classical}
\VC=\frac34 ,\qquad \VQ=\cos^2\frac\pi8=\frac{2+\sqrt2}{4}\approx0.854 ,
\end{equation}
the second reached with one Bell pair. More Bell pairs, or any other shared state, do no better (also with commuting operators~\citep{S:tsirelson1980}). (In the usual terms: private bits are inputs, plans are
strategies, coins are randomness, and the best winning probability is the game's value; we say \emph{plan} for a classical
strategy.)

\begin{figure}[!htbp]
\centering
\begin{minipage}[b]{0.25\linewidth}\centering\begin{tikzpicture}[font=\small]
  \fill[black!14] (1.4,-1.2) rectangle (2.8,-1.8);
  \draw[black!60] (0,0) rectangle (2.8,-1.8);
  \draw[black!60] (1.4,0) -- (1.4,-1.8);
  \draw[black!60] (0,-0.6) -- (2.8,-0.6);
  \draw[black!60] (0,-1.2) -- (2.8,-1.2);
  \node at (0.7,-0.3) {$y=0$};
  \node at (2.1,-0.3) {$y=1$};
  \node[left] at (0,-0.9) {$x=0$};
  \node[left] at (0,-1.5) {$x=1$};
  \node at (0.7,-0.9) {$a=b$};
  \node at (2.1,-0.9) {$a=b$};
  \node at (0.7,-1.5) {$a=b$};
  \node at (2.1,-1.5) {$a\neq b$};
  \node[note, font=\footnotesize, text width=3.8cm, align=center] at (0.95,-2.6) {win rule; no fixed\\answers meet all four};
\end{tikzpicture}\\[2pt]
\footnotesize (a) CHSH\end{minipage}\hfill
\begin{minipage}[b]{0.36\linewidth}\centering\begin{tikzpicture}[font=\small]
  \node[alice] (A) at (0,0) {Alice};
  \node[bob] (B) at (4.3,0) {Bob};
  \draw[io] (0,1.15) node[above] {$x$} -- (A.north);
  \draw[io] (4.3,1.15) node[above] {$y$} -- (B.north);
  \draw[io] (A.south) -- (0,-1.15) node[below] {$a$};
  \draw[io] (B.south) -- (4.3,-1.15) node[below] {$b$};
  \nocomm{1.0,-0.6}{1.0,-1.05}
  \node[pred, minimum width=1.6cm, font=\footnotesize] (P) at (2.3,0.12) {AI predictor\\[-2pt]of $b$};
  \draw[fc] (4.3,-0.8) -| (P.south);
  \draw[fc] (P.west) -- node[above=2.5pt, font=\footnotesize, inner sep=0pt, text=black] {$z$} (A.east |- P.west);
  \node[note, font=\footnotesize] at (2.15,-1.8) {$z=b$ with probability $p$};
\end{tikzpicture}\\[2pt]
\footnotesize (b) case 1: forecast of Bob's answer\end{minipage}\hfill
\begin{minipage}[b]{0.36\linewidth}\centering\begin{tikzpicture}[font=\small]
  \node[alice] (A) at (0,0) {Alice};
  \node[bob] (B) at (4.3,0) {Bob};
  \draw[io] (0,1.15) node[above] {$x$} -- (A.north);
  \draw[io] (4.3,1.15) node[above] {$y$} -- (B.north);
  \draw[io] (A.south) -- (0,-1.15) node[below] {$a$};
  \draw[io] (B.south) -- (4.3,-1.15) node[below] {$b$};
  \nocomm{2.3,-0.6}{2.3,-1.05}
  \node[pred, minimum width=1.6cm, font=\footnotesize] (P) at (2.3,0.0) {AI predictor\\[-2pt]of $y$};
  \draw[fc] (4.3,0.8) -| (P.north);
  \draw[fc] (P.west) -- node[above=2.5pt, font=\footnotesize, inner sep=0pt, text=black] {$z$} (A.east |- P.west);
  \node[note, font=\footnotesize] at (2.15,-1.8) {$z=y$ with probability $p$};
\end{tikzpicture}\\[2pt]
\footnotesize (c) case 2: forecast of Bob's private bit\end{minipage}
\caption{(a) The CHSH game. (b, c) The game with an AI predictor (dashed). It forecasts Bob's answer (b) or his
private bit (c) and gives Alice a forecast $z$, right with probability $p$. $\|$: no direct communication between the players.}\label{fig:games}
\end{figure}

\paragraph{The game with an AI predictor.} Alice also holds an AI predictor of Bob. We have in mind a digital twin
of Bob: a model of his decision rule, trained on past rounds and on the data he reacts to, and fixed during the
round. Bob sends no explicit message. At the moment she decides, the AI predictor gives Alice one forecast bit $z$,
which Bob does not see. Alice answers knowing $x$ and $z$. In \textbf{case 1} the AI predictor forecasts Bob's answer
$b$; in \textbf{case 2}, his private bit $y$ (\cref{fig:games}b,c). Let $t$ denote its \emph{target} ($b$ or $y$).
The private bits are fresh and fair in every round, so past rounds alone would forecast his private bit, or any
answer that depends on it, only with probability $\tfrac12$. A constant or biased answer can be forecast from prior knowledge alone; on a fresh,
unpredictable target the forecast beats a coin only because the AI predictor also
observes, in the round, information correlated with its target: the market data, grid state or telemetry that Bob
himself reacts to. We model the AI predictor by what it outputs, not by how it is built.

\coremap{def:c-kernel}
\begin{definition}[AI predictor]\label{def:mod-kernel}
An AI predictor of the target $t$ with accuracy $p\in[\tfrac12,1]$ draws its forecast $z$ from the binary symmetric
kernel
\begin{equation}\label{eq:channel}
K_p(z\mid t)=\begin{cases}p,& z=t,\\ 1-p,& z\ne t.\end{cases}
\end{equation}
That is, given the inputs, all coins and the outcome of any measurement made before the forecast is
produced, the forecast has law $K_p(\cdot\mid t)$: it depends on all of these only through $t$. The
noise is exogenous, added by the AI predictor, and the AI predictor supplies nothing to Alice beyond $z$.
\end{definition}

\noindent Equivalently, $z=t\oplus e$ with an error bit $e$, $\Pr[e=0]=p$, drawn independently
of $x$, $y$, all coins and Bob's answer. The error is not independent of everything in the round: Alice's answer
depends on $z$, so with $b=y$ and $a=z$ at $x=0$ the error $e=a\oplus b$ can be read from the two answers. The
definition says more than $\Pr[z=t]=p$, and the difference matters (\cref{rem:mod-accuracy}). The game, including the
kernel $K_p$, is common knowledge.

\paragraph{The joint laws.} The referee's bits $x$ and $y$ are fair and independent. In a classical plan the players
share coins: a seed $\lambda$ with law $P(\lambda)$, independent of $x$ and $y$ (we say \emph{shared coins} for $\lambda$
from now on); Bob answers by a behavioral strategy
$P_B(b\mid y,\lambda)$ and Alice by $P_A(a\mid x,z,\lambda)$, private coins absorbed into them. The joint law is
\begin{equation}\label{eq:mod-claw}
P(x,y,\lambda,b,z,a)=\tfrac14\,P(\lambda)\,P_B(b\mid y,\lambda)\,K_p(z\mid t)\,P_A(a\mid x,z,\lambda),
\qquad t=b\ \ \text{(case 1)},\quad t=y\ \ \text{(case 2)}
\end{equation}
(for a seed with a continuous law, $P(\lambda)$ is a density and sums over $\lambda$ are integrals). With a shared
quantum state $\rho$ on $H_A\otimes H_B$, Bob measures a two-outcome POVM $\{F^b_y\}$ and Alice a two-outcome POVM
$\{E^a_{xz}\}$, which may depend on the forecast; the joint law is
\begin{equation}\label{eq:mod-qlaw}
P(x,y,b,z,a)=\tfrac14\,K_p(z\mid t)\,\Tr\bigl[\rho\,(E^a_{xz}\otimes F^b_y)\bigr],
\end{equation}
and in the commuting-operator model the trace is replaced by $\omega(E^a_{xz}F^b_y)$ for a state $\omega$, with
Alice's effects commuting with Bob's. Shared coins average such laws. In case 1 the forecast depends on Bob's outcome
and Alice's measurement on the forecast, so \cref{eq:mod-qlaw} describes a sequence: Bob measures, the AI predictor
reads $b$ and draws $z$, and Alice measures $\{E^a_{xz}\}$. Bob's measurement does not change Alice's unconditional
statistics. It does change her state conditional on his outcome $b$ (steering), and the forecast, which depends on
$b$, lets her use this; but her conditional state depends only on Bob's effect $F^b_y$, so the law does not depend on
how Bob's measurement disturbs the state.

\begin{restatable}[\ttlmodlaw]{lemma}{lemmodlaw}\label{lem:mod-law}
In both cases, \cref{eq:mod-claw,eq:mod-qlaw} are probability laws: their entries are nonnegative, and for each
$(x,y)$ the entries sum to $\tfrac14$, so all of them sum to $1$. In case 1, \cref{eq:mod-qlaw} is the law of the
sequence just described, for any instrument that realizes Bob's measurement (in the commuting-operator model, any
instrument whose Kraus operators commute with Alice's effects).
\end{restatable}

\noindent The proof is in \cref{app:mod}. Bob's strategy may change; the kernel $K_p$ may not. Alice conditions on
$z$; the AI predictor gives her nothing else; and the players share the coins $\lambda$ and no other correlated
randomness. In case 1 Bob chooses the very answer the AI predictor reads, so we state what stays fixed when he
changes his plan:

\coremap{ass:c-fixed}
\begin{assumption}[what the AI predictor supplies, and what stays fixed]\label{ass:fixed}
\leavevmode
\begin{enumerate}[label=(\roman*),nosep,leftmargin=*]
\item Alice receives only the forecast $z$. Information internal to the AI predictor (in case 1, for example, its
estimate of Bob's private bit or its simulation state) is not available to her and is not part of her decision
rule. (A reported reliability, as in \cref{sec:conf}, is then part of the forecast.)
\item The kernel $K_p(z\mid t)$ of \cref{def:mod-kernel} is the same for every admissible strategy of either player,
including every unilateral deviation.
\item In case 1 the target is the answer Bob actually gives in the round, including the outcome of any quantum
measurement he uses to produce it. When Bob's answer contains randomness that nothing outside his lab sees (his own
coins, or a quantum outcome), a forecast with this accuracy must be produced after Bob has answered and before Alice
answers.
\end{enumerate}
\end{assumption}

\noindent Part (i) is what separates the two cases: an AI predictor of Bob's answer that also showed Alice its
estimate of $y$ would be a predictor of case 2, and Bob would no longer need to reveal (\cref{thm:bob1,thm:v2}).
Part (ii) is what the results on best replies rest on (\cref{thm:bob1}(b)); an AI predictor that reacts to a
deviation would change them. In case 2, (ii) says only that the forecast
of the referee's bit does not depend on how the players play.

\noindent In case~1 Bob's answer can carry something fresh: his private bit, his own coins, or the outcome of
measuring his half of a Bell pair. The last cannot be forecast by simulating Bob; \cref{ass:fixed}(iii) grants the AI
predictor that capability (\cref{rem:mod-quantum}). A forecast of such an answer, right with probability $p>1/2$, must
see it in the round, so for any plan in which Bob reveals, with or without a Bell pair, the forecast is in effect a
noisy channel that carries Bob's answer to Alice (\cref{rem:channel}): the outcome information of
Paw{\l}owski et al.~\citep{S:pawlowski2010setting}, and the communication of outputs studied by Chaves, Kueng, Brask and
Gross~\citep{S:chaves2015} and by Brask and Chaves~\citep{S:brask2017}, here through a noisy channel.

\begin{remark}[accuracy alone does not fix the value]\label{rem:mod-accuracy}
\Cref{def:mod-kernel} asks more than $\Pr[z=t]=p$: given its target, the forecast is independent of everything else
Alice knows. Accuracy alone is not enough, even with errors that are symmetric given Bob's answer. Let the players
share a bit $s$ with $\Pr[s=0]=p$, let Bob answer $b=y$, and let the forecast be
\begin{equation}\label{eq:mod-sharedR}
z=b\oplus s .
\end{equation}
Then $\Pr[z=b]=p$ and $\Pr[z\ne b\mid b]=1-p$ for both values of $b$, but Alice computes $b=z\oplus s=y$, answers
$y\oplus x\cdot y$, and the team wins every round. Given the shared coins, which contain $s$, this forecast is not drawn from
$K_p(\cdot\mid b)$, so \cref{eq:mod-claw} excludes it.
\end{remark}

\paragraph{A digital twin that is this AI predictor.} The kernel of \cref{def:mod-kernel} is an abstraction. Here is
one classical mechanism that realizes it. Suppose Alice's AI predictor is a digital twin of Bob: it knows his plan,
and it reads the data Bob reacts to well enough to estimate his private bit correctly with probability $p$. To
forecast Bob's answer it runs his plan on its estimate. Given the seed $\lambda$, a plan of Bob without coins is a map
$g_\lambda:\{0,1\}\to\{0,1\}$, and there are four: answer $0$, answer $1$, answer $y$, answer $1\oplus y$. Each is
\begin{equation}\label{eq:mod-affine}
g_\lambda(y)=d\,y\oplus k,\qquad d=g_\lambda(0)\oplus g_\lambda(1),\quad k=g_\lambda(0),
\end{equation}
with $d=1$ for the two plans that reveal $y$ and $d=0$ for the two constant ones ($d$ and $k$ depend on $\lambda$).

\begin{restatable}[\ttlmodtwin]{proposition}{propmodtwin}\label{prop:mod-twin}
Let Bob's plan be fixed given the seed, $b=g_\lambda(y)$ as in \cref{eq:mod-affine}. Let the twin know $g_\lambda$ and
hold an estimate $\hat y=y\oplus e$ of Bob's private bit, where the error $e$ is $1$ with probability $1-p$ and is
independent of $x$, $y$, $\lambda$ and all coins. Alice receives only the twin's output $z$.
\begin{enumerate}[label=(\alph*),nosep,leftmargin=*]
\item The \emph{simulating twin} outputs $z=g_\lambda(\hat y)$. Its error is
\begin{equation}\label{eq:mod-twin-err}
z\oplus b=d\,e .
\end{equation}
So on a revealing plan ($d=1$) it is the AI predictor of case~1, $\Pr[z\mid x,y,\lambda,b]=K_p(z\mid b)$; on a constant
plan ($d=0$) it is always right, $z=b$, and $z$ is a function of $\lambda$.
\item The twin with one more coin $e'$, distributed as $e$ and independent of everything else, outputs
$z=g_\lambda(\hat y)\oplus(1\oplus d)\,e'$. Then $z\oplus b=d\,e\oplus(1\oplus d)\,e'$ and
\begin{equation}\label{eq:mod-twin-law}
\Pr[z\mid x,y,\lambda,b]=K_p(z\mid b)\qquad\text{for each of Bob's four plans,}
\end{equation}
so the joint law of the round is the law~\eqref{eq:mod-claw} of case~1, for every plan of Alice that reads only
$x$, $z$, $\lambda$ and her own coins.
\item Against each plan of Bob, Alice's best winning probability is the same with either twin as with the AI
predictor of case~1: $(1+p)/2$ against a revealing plan and $3/4$ against a constant one. So both twins give the
value $\VP{A}(p)=(1+p)/2$ of \cref{thm:v1}, reached by the same plans.
\item The twin's estimate has $\Pr[\hat y\mid y]=K_p(\hat y\mid y)$ whatever Bob's plan. An interface that also shows
$\hat y$ to Alice gives her the AI predictor of case~2, against which each of Bob's four plans, the constant ones
included, reaches $(1+p)/2$ (\cref{thm:v2}).
\item No twin does better, even when Bob uses his own coins (this part does not need his plan to be fixed): however
the twin computes $z$ from $\hat y$, the seed and its own coins, the team wins with probability at most $(1+p)/2$.
\end{enumerate}
\end{restatable}

\begin{proof}[Proof sketch]
Equation~\eqref{eq:mod-twin-err} is $d(y\oplus e)\oplus k\oplus d\,y\oplus k=d\,e$. In (b)
the error is $e$ on a revealing plan and $e'$ on a constant one, a coin of bias $1-p$ in both cases. In (e),
Alice's forecast is a processing of $\hat y$, so the pair is a pair of plans of case~2. The full proof is in \cref{app:mod-twin}.
\end{proof}

\noindent So the AI predictor of case~1 is not an exotic object: against every plan that \cref{thm:bob1} calls optimal, a twin that estimates Bob's private bit with accuracy $p$ and simulates his plan \emph{is} that AI predictor. What the proposition does not show (Bob's own coins, quantum answers, deviations, the interface) is listed after its proof in \cref{app:mod-twin}.

\begin{remark}[the AI predictor's accuracy on a quantum answer is granted]\label{rem:mod-quantum}
When Bob measures his half of a Bell pair with an unbiased measurement, $\Tr F^0_y=\Tr F^1_y$ (for example a
rank-one projective measurement, as in a Bell test), no classical twin, whatever it holds,
can forecast it better than a fair coin unless it reads the outcome in the round; a biased or deterministic measurement, such as $F^0_y=I$, is predictable. The pair's state is pure, so the
pair is uncorrelated with every outside system, the twin included. Given Bob's private bit $y$, his outcome therefore
has law $\Tr[F^b_y]/2$ whatever the twin observes: a fair coin for the traceless observables of a Bell test (with an
ancilla, $\Tr[F^b_y]/2$ is replaced by the reduced effect on the qubit; see \cref{app:werner}). A forecast of this outcome that is right
with probability $p>\tfrac12$ must therefore read Bob's answer in the round, as \cref{ass:fixed}(iii) says. So in case~1 with a shared state (\cref{thm:both1}, \cref{prop:werner}) we grant the AI predictor this
accuracy as a capability of the model; we do not derive it from a classical twin. This lets us characterize how
entanglement and predictive information interact without fixing how the predictor is built: the predictive
information is supplied by the model, not generated from the Bell pair by simulation. For a mixed shared state,
\cref{def:mod-kernel} also excludes an AI predictor that holds part of a purification of $\rho$: given $b$, its forecast
is independent of Alice's system.
\end{remark}

\paragraph{What we compare.} A reader may object that the forecast relaxes an assumption behind the bound $\tfrac34$:
read as a channel it is communication, and read as a prediction it is outcome information
(case~1)~\citep{S:pawlowski2010setting} or, formally, a relaxation of measurement independence
(case~2)~\citep{S:hall2010local,S:barrett2011,S:putz2014}, though the physical description differs: there the settings
depend on the hidden variable, here Bob's setting is free and Alice holds a noisy copy of it.
That is the point: $p$ measures how much is relaxed, a Bell pair relaxes nothing, and we ask how the two compare and
combine. We compare winning probabilities only. Unless a state is explicitly fixed, every quantum value is the best
over all admissible shared states and measurements; a bound for every state need not be reached on each fixed state
(for example, at $p=0.6$ a separable state gives the team $0.8$, below the value $0.853553$ of \cref{thm:both1};
fixed states: \cref{rem:side-partial}).

\section{What an AI predictor is worth: eight cells}\label{sec:count}

What an AI predictor is worth is the same in both cases. We start with an example.

\paragraph{An example.} Let $p=0.8$, in case~1. Bob answers $b=y$; Alice copies the forecast when $x=0$ and answers
$0$ when $x=1$. When the forecast is right, all four pairs $(x,y)$ are won; when it is wrong, only the two with
$x=1$. So the team wins $0.8\cdot1+0.2\cdot\tfrac12=0.9$, more than a Bell pair's $0.854$ (\cref{fig:count}b).
Intuitively, the forecast did not remove the classical loss; it moved it to the rounds where the forecast is wrong.
We now show that this is all an AI predictor can do.

\paragraph{The error as a hidden bit.} Let $e=0$ when the forecast is right and $e=1$ when it is wrong:
\begin{equation}\label{eq:zte}
z=t\oplus e,\qquad \Pr[e=0]=p .
\end{equation}
By \cref{def:mod-kernel} the error is exogenous: $e$ is independent of $x$, $y$, all coins and Bob's answer (though
not of Alice's answer, which depends on $z$). So we may think of $e$ as drawn by the referee together with $x$ and
$y$ and shown to no one (\cref{fig:ext-count}). This is the usual step of moving a channel's noise into a hidden input;
it uses nothing special about CHSH.

\paragraph{Eight cells.} A \emph{fixed plan} is a rule $b(y)$ for Bob and a rule $a(x,z)$ for Alice; a plan with coins
picks a fixed plan at random, from finitely many. Fix both plans. Given $(x,y,e)$ everything is determined, so each of
the eight triples $(x,y,e)$ is won or lost: a table of eight cells, with four columns, one for each $(x,y)$, and two
rows, forecast right and wrong (\cref{fig:count}). With $N_0$ and $N_1$ the wins in the two rows,
\begin{equation}\label{eq:N}
\Pr[\text{win}]=\frac{p\,N_0+(1-p)\,N_1}{4},\qquad 0\le N_0,N_1\le4 .
\end{equation}
By \cref{eq:win}, the team wins when Alice's answer equals her \emph{target},
\begin{equation}\label{eq:target}
a=b(y)\oplus x\cdot y .
\end{equation}
Without a forecast the two rows are equal, and by \cref{eq:classical} every plan loses at least one column. With a
forecast the count stays the same, but the forecast decides \emph{where} the losses fall.

\begin{figure}[!htbp]
\centering
\newcommand{\cntcell}[3]{%
  \ifx w#3\fill[green!55!black!22] (#1*0.95,-#2*0.75) rectangle ++(0.85,-0.65);
    \node at (#1*0.95+0.425,-#2*0.75-0.325) {\color{green!45!black}\large$\checkmark$};
  \else\fill[red!20] (#1*0.95,-#2*0.75) rectangle ++(0.85,-0.65);
    \node at (#1*0.95+0.425,-#2*0.75-0.325) {\color{red!70!black}\large$\times$};\fi}
\newcommand{\cntpanel}[3]{%
  \begin{tikzpicture}[font=\small]
    \node[anchor=south west, font=\small\bfseries] at (-2.5,0.75) {#1};
    \node[anchor=east, font=\footnotesize] at (-0.1,0.3) {$(x,y)$};
    \foreach \lab [count=\i from 0] in {00,01,10,11} \node[font=\footnotesize] at (\i*0.95+0.425,0.3) {$\lab$};
    \node[anchor=east, align=right, font=\footnotesize] at (-0.1,-0.325) {right, $e=0$\\[-2pt] weight $p$};
    \node[anchor=east, align=right, font=\footnotesize] at (-0.1,-1.075) {wrong, $e=1$\\[-2pt] weight $1-p$};
    \cntrow{0}#2
    \cntrow{1}#3
  \end{tikzpicture}}
\def\cntrow#1#2#3#4#5{\cntcell{0}{#1}{#2}\cntcell{1}{#1}{#3}\cntcell{2}{#1}{#4}\cntcell{3}{#1}{#5}}
\begin{tabular}{@{}c@{\hspace{1.2em}}c@{}}
\cntpanel{(a) classical plan, $a=b=0$}{wwwl}{wwwl} &
\cntpanel{(b) copying the forecast at $x=0$, case 1}{wwww}{llww}\\[2pt]
\footnotesize lost: column $(1,1)$, in both rows &
\footnotesize lost: $x=0$, only when the forecast is wrong\\
\footnotesize $\Pr[\text{win}]=\tfrac34$ &
\footnotesize $\Pr[\text{win}]=p+\tfrac12(1-p)=\tfrac{1+p}{2}$
\end{tabular}

\caption{The eight cells of a fixed plan's table. (a) Without a forecast the rows are equal, and every plan loses at least one
column. (b) The example: copying the forecast at $x=0$ (\cref{thm:v1}) wins the whole first row and moves both losses
into the second, which has probability $1-p$. Both tables have six wins, the most any plan can have (\cref{lem:count}).}\label{fig:count}
\end{figure}

\begin{lemma}[eight cells, at most six wins]\label{lem:count}
In either case, for every pair of fixed plans,
\begin{equation}\label{eq:six}
N_0+N_1\le6 .
\end{equation}
\end{lemma}

\begin{proof}
\step{1} Fix Alice's private bit $x$: two columns of the table. Within a column $t$ is fixed, so the two rows give the
forecast $z=t\oplus e$ its two values, and a cell is won when her answer $a(x,z)$ equals her target, \cref{eq:target}.
\step{2} If Alice \emph{uses} the forecast at $x$, that is $a(x,0)\ne a(x,1)$, her two answers in each column differ,
so exactly one is right: $2$ wins at this $x$.
\step{3} So if she uses it at some $x$, that $x$ gives exactly $2$ wins and the other $x$ at most $4$.
\step{4} Otherwise she \emph{ignores} it at both values of $x$. Then the table is a classical plan written twice, and by
\cref{eq:classical} it loses a whole column: again $N_0+N_1\le6$.
\end{proof}

\begin{corollary}[a full row leaves two wins in the other]\label{cor:cnt-full}
In either case, a pair of fixed plans with $N_0=4$ has $N_1=2$. This is a property of the table, so it holds for
every $p$, including $p=1$.
\end{corollary}

\begin{proof}
Write Bob's fixed plan as $b=d\cdot y\oplus k$, with bits $d$ and $k$. With $N_0=4$, in the row where the forecast is
right Alice's answer equals her target (\cref{eq:target}) in all four columns.
\step{1} \emph{She ignores the forecast at some $x$.} In case 1 the forecast in this row is $z=b=d\cdot y\oplus k$. If
$d=0$, then $z=k$ in both columns with $x=1$, where the targets $k\oplus y$ differ, so one is lost; hence $d=1$, and at
$x=1$ the target is $b\oplus y=k$ in both columns while $z=y\oplus k$ takes both values: $a(1,0)=a(1,1)=k$. In case 2
the forecast in this row is $z=y$, and the targets $d\cdot y\oplus k$ at $x=0$ and $(1\oplus d)\cdot y\oplus k$ at
$x=1$ are such that one of them is the constant $k$; at that $x$ both values of $z$ must give $k$.
\step{2} \emph{She uses it at the other $x$.} If she ignored it at both, the right row would be a classical plan
winning all four columns, which \cref{eq:classical} rules out.
\step{3} \emph{Counting the other row.} At the $x$ where she ignores the forecast, the two rows agree, so the wrong
row wins both columns there. At the $x$ where she uses it, exactly one row wins each column (Step 2 of the proof of
\cref{lem:count}), and it is the right row, so the wrong row wins none there. So $N_1=2$.
\end{proof}

\begin{lemma}[coins do not help]\label{lem:avg}
A pair of plans with coins wins with probability at most that of the best pair of fixed plans; if it is optimal,
so is every pair of fixed plans it uses with positive probability.
\end{lemma}

\begin{proof}
The forecast's error is independent of all coins (\cref{def:mod-kernel}). So a pair of plans with coins wins with the average, over the
fixed pairs it picks (there are finitely many), of their winning probabilities, and an average is at
most its largest term. If the average equals the best value $V$ of a fixed pair, then every term with positive weight
equals $V$, since each term is at most $V$.
\end{proof}

\coremap{thm:c-alone}
\begin{corollary}[what an AI predictor can be worth; the bound is known~\citep{S:pawlowski2010setting,S:putz2014}]\label{cor:bound}
In either case, every classical plan, with any coins, wins with probability at most $(1+p)/2$. For $p>1/2$ a fixed
plan that reaches it has $N_0=4$, and so $N_1=2$ (\cref{cor:cnt-full}).
\end{corollary}

\begin{proof}
By \cref{lem:avg} take fixed plans, and rewrite \cref{eq:N} as
\begin{equation}
\Pr[\text{win}]=\frac{(2p-1)\,N_0+(1-p)\,(N_0+N_1)}{4}\ \le\ \frac{4(2p-1)+6(1-p)}{4}=\frac{1+p}{2},
\end{equation}
using $N_0\le4$ and \cref{eq:six}, both coefficients being nonnegative. For $p>1/2$ equality needs $N_0=4$, since
the coefficient $2p-1$ is positive; then $N_1=2$ by \cref{cor:cnt-full}.
\end{proof}

\noindent \Cref{cor:bound} tells us that the forecast cannot remove the column a classical plan must lose. It can only
move that loss into the row where the forecast is wrong, which has probability $1-p$. The count also says where an
optimal plan must win ($N_0=4$, and then $N_1=2$), and \cref{thm:bob1} uses this. Reading the forecast as a channel
gives the bound only (\cref{rem:channel}).

\section{Case 1: an AI predictor of Bob's answer}\label{sec:case1}

Here the AI predictor forecasts Bob's answer. If his rule $b(y)$ ignores $y$, Alice already knows his answer and its
forecast tells her nothing. So should Bob let his answer carry his private bit? The example of \cref{sec:count}
suggests yes, and \cref{thm:bob1} shows that every optimal classical plan does so.

\coremap{thm:c-alone}
\begin{theorem}[forecast of Bob's answer alone: value and plan; the value is known~\citep{S:pawlowski2010setting}]\label{thm:v1}
With an AI predictor of Bob's answer and classical plans (with any coins), the best winning probability is $\VP{A}(p)$
below. It is reached when Bob answers
his private bit and Alice copies the forecast at $x=0$:
\begin{equation}\label{eq:v1}
\VP{A}(p)=\frac{1+p}{2},\qquad b=y,\quad a=\begin{cases} z,& x=0,\\ 0,& x=1.\end{cases}
\end{equation}
\end{theorem}

\begin{proof}
By \cref{cor:bound} no plan does better. With this plan, as in the example, the right row wins all four columns
($z=b$ meets the target $b$ at $x=0$, and $0$ meets $b\oplus y=0$ at $x=1$) and the wrong row still wins the two
columns with $x=1$. So $N_0=4$, $N_1=2$, and \cref{eq:N} gives $(1+p)/2$.
\end{proof}

\needspace{6\baselineskip}
\coremapx{sec:c-replace}{sec:ext-chsh}
\begin{restatable}[\ttlbob]{theorem}{thmbobone}\label{thm:bob1}
\leavevmode
\begin{enumerate}[label=(\alph*),nosep,leftmargin=*]
\item For $p>1/2$, in every optimal classical plan (with any coins) Bob answers
\begin{equation}\label{eq:condreveal}
b=y\oplus k(\lambda)\qquad\text{almost surely},
\end{equation}
with a bit $k(\lambda)$ that depends on the shared coins $\lambda$ alone. So, given the shared coins, his answer
determines his private bit: $H(Y\mid B,\Lambda)=0$. Without the shared coins it need not: if $k(\lambda)$ is a fair
bit, Bob's answer is independent of $y$.
\item Under \cref{ass:fixed}, the plan of \cref{thm:v1} is an \emph{equilibrium} for every $p$: neither player can raise the winning
probability by changing only their own plan. Bob strictly loses by deviating: on either private bit, the other answer
lowers the winning probability given that bit by one half.
\end{enumerate}
\end{restatable}

\begin{proof}[Proof sketch]
(a) By \cref{cor:bound} an optimal fixed plan wins every column while the forecast is right. A Bob who ignores $y$ cannot:
the forecast of his answer tells Alice nothing new, and a classical plan loses a column. So $b=y\oplus k$ for a bit $k$, and since
Alice must answer $k$ at $x=1$, $k$ cannot depend on Bob's own coins: the shared coins decide it. Given them, Alice
knows $k$ and Bob's answer gives away $y$; without them it need not. (b) Against
Alice's plan, $x=0$ is won when the forecast is right and $x=1$ exactly when $b=y$. Full proof in \cref{app:bob1}.
\end{proof}

\noindent \Cref{thm:bob1} tells us that Bob should play \emph{into} the forecast: given the shared coins, his answer
carries $y$. Here \cref{ass:fixed} matters twice: by (ii) the AI predictor stays accurate whatever Bob plays, and by
(i) Alice sees only the forecast of his answer, not the AI predictor's own estimate of $y$; it is through Bob's answer
that $y$ reaches Alice. Both players receive the same payoff, so every optimal pair of plans is an equilibrium;
part~(b) adds that Bob's best reply is strict. This is not incentive compatibility in the sense of mechanism design:
Bob has no private payoff to protect, and revealing is what the common goal asks of him. The other equilibria are
coordination failures, which we do not classify here.

\coremap{cor:c-match}
\begin{corollary}[AI predictor versus Bell pair]\label{cor:match1}
In either case, the AI predictor does at least as well as a Bell pair, or any shared quantum state, exactly when
\begin{equation}\label{eq:match}
\frac{1+p}{2}\ \ge\ \frac{2+\sqrt2}{4}\quad\Longleftrightarrow\quad p\ \ge\ \frac1{\sqrt2}\approx0.707 .
\end{equation}
\end{corollary}

\begin{proof}
By \cref{thm:v1} (case~1) and \cref{thm:v2} (case~2) the AI predictor is worth $(1+p)/2$, and by \cref{eq:classical} the best shared quantum state is worth
$(2+\sqrt2)/4$, and $(1+p)/2\ge(2+\sqrt2)/4$ exactly when $p\ge1/\sqrt2$.
\end{proof}

\noindent \Cref{cor:match1} compares winning probabilities only. At $p=1/\sqrt2$ the AI predictor matches the Bell
pair's optimal winning probability, not the full correlation of the Bell pair with Tsirelson's measurements; in case~1
reproducing that correlation needs accuracy exactly $(3-\sqrt2)/2\approx0.793$ (\cref{prop:univ-corr}).

\noindent Now give the team both resources: an AI predictor plus Bell pairs. (\Cref{rem:channel} relates the
threshold to Pironio's communication cost~\citep{S:pironio2003}.) Intuitively, one might expect them to add up. In this
case they do not.

\coremap{thm:c-maxlaw}
\begin{restatable}[\ttlbothone]{theorem}{thmbothone}\label{thm:both1}
Take an AI predictor of Bob's answer plus Bell pairs, or indeed any shared quantum state.
\begin{enumerate}[label=(\roman*),nosep,leftmargin=*]
\item \emph{Upper bound.} Every strategy, with any shared state, pure or mixed, in any dimension, shared coins and any
measurements (with ancillas, or unsharp; Alice's may depend on the forecast), in the tensor-product model and also in
the commuting-operator model, wins with probability at most
\begin{equation}\label{eq:both1}
\VPQ{A}(p)=\max\Bigl\{\frac{2+\sqrt2}{4},\ \frac{1+p}{2}\Bigr\}.
\end{equation}
\item \emph{Attainment.} The first term is attained by one Bell pair with Tsirelson's measurements, Alice ignoring the
forecast; the second by the classical plan of \cref{thm:v1}.
\end{enumerate}
So $\VPQ{A}(p)$ is the value: a Bell pair adds something below $p=1/\sqrt2$, and nothing from there on. The
bound is over all states; a fixed state need not reach it, and a separable state reaches at most $(1+p)/2$. This is a value with noisy one-way communication of
Bob's output (\cref{sec:supp-guide}, \cref{rem:channel}), not a nonlocal-game value.
\end{restatable}

\begin{proof}[Proof sketch]
The full proof is in \cref{app:both1}; here are its steps. The forecast depends on Bob's answer, so this is not an
XOR game, and Tsirelson's theorem~\citep{S:tsirelson1980}, in its form for XOR games~\citep{S:cleve2004}, does not apply directly.
We work with the operators themselves, in any dimension.
\step{1} \emph{The winning probability as one operator.} Each answer is a bit, so each measurement has two outcomes and
is described by its observable, the difference of its two elements: $A_{xz}$ for Alice on input $x$ and forecast $z$,
$B_y$ for Bob on private bit $y$, with $-I\le A_{xz},B_y\le I$. Alice's operators commute with Bob's (they act on
different tensor factors, or commute by assumption in the commuting-operator model). Write $\langle T\rangle=\Tr[\rho T]$, $c=2p-1$ and $B_\pm=B_0\pm B_1$. Summing over the
forecast, Bob's own outcome probabilities cancel, and
\begin{equation}\label{eq:sk-J}
\Pr[\text{win}]=\frac12+\frac{\langle J\rangle}{16},\qquad J=A_{00}\,(B_++2cI)+A_{01}\,(B_+-2cI)+(A_{10}+A_{11})\,B_- .
\end{equation}
The forecast enters only through the terms $\pm2c$, that is, only when $x=0$.
\step{2} \emph{A bound on Alice's reply.} If $-I\le T\le I$ commutes with a Hermitian $K$, then $TK\le|K|$. So
\begin{equation}\label{eq:sk-reply}
J\ \le\ |B_++2cI|+|B_+-2cI|+2\,|B_-| .
\end{equation}
\step{3} \emph{Bob alone.} $B_+^2+B_-^2=2(B_0^2+B_1^2)\le4I$, and the square root is monotone for operators~\citep{S:loewner1934,S:heinz1951}, so
\begin{equation}\label{eq:sk-bob}
|B_-|\ \le\ \sqrt{4I-B_+^2} .
\end{equation}
The right side of \cref{eq:sk-reply} is now a function of the one Hermitian operator $B_+$, whose eigenvalues $s$ lie
in $[-2,2]$.
\step{4} \emph{One number.} For $|s|\le2$,
\begin{equation}\label{eq:sk-scalar}
|s+2c|+|s-2c|+2\sqrt{4-s^2}\ \le\ 4\max\{\sqrt2,\ 1+c\}.
\end{equation}
If $|s|\le2c$, the left side is $4c+2\sqrt{4-s^2}\le4(1+c)$; otherwise it is $2\bigl(|s|+\sqrt{4-s^2}\bigr)\le4\sqrt2$,
by the Cauchy--Schwarz inequality. In words: the forecast pays in the regime where the spectrum of $B_+$ lies in
$[-2c,2c]$ (for example $B_1=-B_0$, $B_+=0$), while the ordinary CHSH advantage comes from Bob's observables at a right angle, which give
$|s|=\sqrt2$ on a Bell pair; the scalar bound shows that no configuration in between beats the better of the two
(this is a bound, not a rigidity statement; the optimal strategies up to local isometries are open
problem~(i) of \cref{sec:scope}).
\step{5} \emph{Collecting.} With $1+c=2p$, Steps 1--4 give
\begin{equation}\label{eq:sk-both1}
\Pr[\text{win}]\ \le\ \frac12+\frac14\max\{\sqrt2,\ 2p\}=\max\Bigl\{\frac{2+\sqrt2}{4},\ \frac{1+p}{2}\Bigr\}.
\end{equation}
\step{6} \emph{Both values are attained.} The first is Tsirelson's bound~\citep{S:tsirelson1980}: with any shared quantum
state the CHSH team wins with probability at most $\cos^2(\pi/8)=(2+\sqrt2)/4$, and a Bell pair attains it, with
Alice ignoring the forecast. Steps 2--4 reprove this bound with the forecast present. The second value
is attained by the plan of \cref{thm:v1}, ignoring the state. A separable state acts as shared coins, so it attains
at most $(1+p)/2$ (\cref{app:both1}, Step 7).
\end{proof}

\noindent Why no gain? In the regime that favors the forecast, $B_1=-B_0$, Bob's answer is $y\oplus r$, with $r$ the
outcome of $B_0$. To anyone who sees only Bob's answer, $r$ is a fair coin and the answer says nothing about $y$ (on a
Bell pair, $B_0=Z$ and $B_1=-Z$ give $B_+=0$ and an answer independent of $y$); but Alice learns $r$ from her half of
the Bell pair, just as the shared coins tell her $k$ in \cref{thm:bob1}. So the forecast pays through revelation given
a shared coin, now a quantum one, and earns the same $(1+p)/2$, while the CHSH advantage needs Bob's observables at a
right angle (\cref{fig:c-values}(c)). Two separate questions remain. The substitution is a property of the CHSH payoff
and of the best state, not of action prediction: on a fixed, partially entangled state an angle in between beats both
resources (\cref{rem:side-partial}), and in one binary-input XOR game a Bell pair and an action predictor together beat
both alone (\cref{prop:games-xor-synergy}). And the matching accuracy depends on the game: on the same alphabets, for
every $p<1$ some biased CHSH game has a Bell pair alone beat the action predictor alone (\cref{cor:univ-pstar}).

\paragraph{One Bell pair, Bob's angle.} On one Bell pair with Bob's two sharp observables at angle $\varphi$ and
Alice's best reply to each $(x,z)$, the winning probability is, in case~1, $\tfrac12+\tfrac14\bigl(\max\{\cos
\tfrac\varphi2,c\}+\sin\tfrac\varphi2\bigr)$ (\cref{eq:sk-mech} at $v=1$, where Step~3 of that proof is attained),
and, in case~2, $\tfrac12+\tfrac14\bigl(\sqrt{s_p+2d_p\cos\varphi}+\sqrt{s_p-2d_p\cos\varphi}\bigr)$
(\cref{eq:sk-xor}). For $c<1/\sqrt2$ the first has two peaks, at a right angle (the Bell pair's value) and at opposite observables
($\varphi=\pi$, the value $(1+p)/2$), and nothing above them; the second peaks at a right angle, above both. The main
text draws both at $p=0.75$ (\cref{fig:c-values}(c, d)); the code that accompanies the paper computes them directly
from the joint law and checks them against these closed forms.

\section{Case 2: an AI predictor of Bob's private bit}\label{sec:case2}

Now the AI predictor forecasts $y$ itself, so nothing ties Bob's play to it. The example of \cref{sec:count}
works with $x=0$ and $x=1$ exchanged and Bob always answering $0$.

\coremap{thm:c-alone}
\begin{restatable}[\ttlvtwo]{theorem}{thmvtwo}\label{thm:v2}
With an AI predictor of Bob's private bit and classical plans (with any coins), the best winning probability is the
same again, and every one of Bob's
four fixed plans reaches it. For example, with Bob always answering $0$,
\begin{equation}\label{eq:v2}
\VP{I}(p)=\frac{1+p}{2},\qquad b=0,\quad a=\begin{cases} 0,& x=0,\\ z,& x=1.\end{cases}
\end{equation}
\end{restatable}

\begin{proof}[Proof for the plan shown]
By \cref{cor:bound} no plan does better. With this plan the column $x=0$ is always won, and at $x=1$ Alice's $z$ meets
her target $y$ exactly when the forecast is right: $N_0=4$, $N_1=2$. The proof for all four plans of Bob is in
\cref{app:v2}.
\end{proof}

\noindent \Cref{thm:v2} tells us that in case 2 Bob need not reveal anything: the forecast tells Alice about $y$
whatever he does. Since $\VP{I}=\VP{A}$, the threshold is again $p\ge1/\sqrt2$.

\coremap{thm:c-complement}
\begin{restatable}[\ttlbothtwo]{theorem}{thmbothtwo}\label{thm:both2}
Take an AI predictor of Bob's private bit plus Bell pairs, or indeed any shared quantum state.
\begin{enumerate}[label=(\roman*),nosep,leftmargin=*]
\item \emph{Upper bound.} Every strategy, with any shared state, pure or mixed, in any dimension, shared coins and any
measurements (with ancillas, or unsharp), in the tensor-product model and also in the commuting-operator model, wins
with probability at most
\begin{equation}\label{eq:both2}
\VPQ{I}(p)=\frac{1+\sqrt{p^2+(1-p)^2}}{2}.
\end{equation}
\item \emph{Attainment.} One Bell pair attains it, with Bob's two observables at a right angle and Alice's along the
vectors $\omega_{xz}$ of \cref{eq:sk-omega}.
\end{enumerate}
So $\VPQ{I}(p)$ is the value. It is larger than both $\VQ$ and $\VP{I}(p)$ at every $1/2<p<1$.
\end{restatable}

\begin{proof}[Proof sketch]
The full proof is in \cref{app:both2}; here are its steps.
\step{1} \emph{A biased CHSH game.} The forecast depends only on $y$. So Alice's input is the pair $(x,z)$, Bob's is
$y$, and the inputs have probabilities
\begin{equation}\label{eq:sk-pi}
\pi(x,z,y)=\tfrac14\Pr[z\mid y].
\end{equation}
Given $z$, Alice's bit $x$ is fair and Bob's bit $y$ equals $z$ with probability $p$: a CHSH game with one biased
input. The team wins when $a\oplus b=x\cdot y$, so this is an XOR game.
\step{2} \emph{From operators to vectors.} For XOR games, Tsirelson's theorem~\citep{S:tsirelson1980,S:cleve2004} gives
the best winning probability as $\tfrac12+\tfrac12\varepsilon^*$, with a maximum over real unit vectors:
\begin{equation}\label{eq:sk-vec}
\varepsilon^*=\max\sum_{x,z,y}\pi(x,z,y)\,(-1)^{xy}\,\langle \hat a_{xz},\hat b_y\rangle .
\end{equation}
Vectors in one real plane are realized by measurements on a Bell pair at the same angles.
\step{3} \emph{Alice aligns; Bob picks an angle.} For fixed $\hat b_0,\hat b_1$, Alice points each $\hat a_{xz}$ along
\begin{equation}\label{eq:sk-omega}
\omega_{xz}=\tfrac14\sum_y\Pr[z\mid y](-1)^{xy}\hat b_y
\end{equation}
(full proof in \cref{app:both2}). With $\kappa=\langle\hat b_0,\hat b_1\rangle$ the sum becomes (\cref{lem:vectors})
\begin{equation}\label{eq:sk-xor}
\sum_{x,z}|\omega_{xz}|=\frac12\Bigl(\sqrt{s_p+2d_p\kappa}+\sqrt{s_p-2d_p\kappa}\Bigr)\ \le\
\sqrt{s_p},\qquad s_p=p^2+(1-p)^2,\quad d_p=p(1-p).
\end{equation}
The square root is concave, so the best choice is $\kappa=0$: Bob's two vectors at right angles. This holds
whichever way the bias points, so one choice of Bob's serves both values of $z$, which he does not see.
\step{4} \emph{Value and comparison.} So $\varepsilon^*=\sqrt{s_p}$, which gives \cref{eq:both2}, reached with a
Bell pair. This is the known value of the biased CHSH game, of Lawson, Linden and Popescu~\citep[Eqs.~(14)--(16)]{S:lawson2010}
(their region~2, with Alice's input fair).
Finally,
$s_p-p^2=(1-p)^2>0$ and $s_p-\tfrac12=\tfrac12(2p-1)^2>0$ for $1/2<p<1$, so $\VPQ{I}$ beats both
$\VP{I}$ and $\VQ$.
\end{proof}

\noindent \Cref{thm:both2} tells us that here the two resources combine, because the forecast informs Alice whatever
Bob measures. The gain over the AI predictor alone is small at high accuracy: $0.012$ at $p=0.8$ and $0.003$ at $p=0.9$
(\cref{fig:c-values}(b)).

\section{Noisy entanglement}\label{sec:side}

Real Bell pairs are noisy. A standard model is the Werner state~\citep{S:werner1989}: the Bell
pair with probability $v$, its \emph{visibility}, and white noise otherwise. With $\Phi^+$ the Bell pair's projector,
\begin{equation}\label{eq:werner}
\rho_v = v\,\Phi^+ + (1-v)\,\frac{I}{4} .
\end{equation}

\begin{restatable}[\ttlwerner]{proposition}{propwerner}\label{prop:werner}
Let the players share one copy of $\rho_v$ per round, unflagged (nobody learns whether a round's copy is the Bell pair
or noise), and use any local measurements on it, with local ancillas, private and shared coins, and no further
entanglement, no postselection, and no communication besides the forecast. With an AI predictor of Bob's answer (case~1) or private bit
(case~2), every such strategy wins with probability at most the following, and these values are attained:
\begin{align}
\VPQ{A}(p,\rho_v)&=\max\Bigl\{\frac12+\frac{\sqrt2\,v}{4},\ \frac{1+p}{2}\Bigr\},\label{eq:w1}\\
\VPQ{I}(p,\rho_v)&=\max\Bigl\{\frac{1+p}{2},\ \frac{1+v\sqrt{p^2+(1-p)^2}}{2}\Bigr\}.\label{eq:w2}
\end{align}
So the noisy pair helps only while
\begin{equation}\label{eq:wthr}
p<\frac{v}{\sqrt2}\ \ \text{(case 1)},\qquad p<\frac{v}{v+\sqrt{1-v^2}}\ \ \text{(case 2)}.
\end{equation}
\end{restatable}

\begin{proof}[Proof sketch]
The full proof is in \cref{app:werner}; here are its steps.
\step{1} \emph{Bob's measurements may be taken extreme.} A two-outcome measurement on a qubit has an observable
$A=s\,I+u\cdot\vec\sigma$ with $|s|+|u|\le1$. For fixed Alice, the winning probability is affine in each of Bob's
observables $B_y$ (by \cref{eq:sk-J} in case 1, which holds for mixed states and unsharp measurements too, and by the
XOR form of case 2). An affine function on this convex set is largest at an extreme point, so we may take $B_y=\pm I$ or
a sharp observable $B_y=m_y\cdot\vec\sigma$ with $|m_y|=1$, that is, a qubit measurement along the direction $m_y$.
\step{2} \emph{Noise shortens the correlations.} For any observables $A$ of Alice and $B$ of Bob, one of them
traceless,
\begin{equation}\label{eq:sk-wscale}
\Tr\bigl[(A\otimes B)\rho_v\bigr]=v\,\Tr\bigl[(A\otimes B)\Phi^+\bigr],
\end{equation}
because the noise adds $\tfrac14\Tr A\,\Tr B=0$. So in the correlations the identity parts are unchanged and the
vector parts are the Bell pair's, shortened by $v$.
\step{3} \emph{Alice replies optimally,} one input at a time: against an operator $\kappa I+k\cdot\vec\sigma$ built from
Bob's observables, her best reply gains $\max\{|\kappa|,\,v|k|\}$, the larger of the identity part and the shortened
vector part.
\step{4} \emph{If one of Bob's observables is $\pm I$,} a direct computation of the four terms gives at most $(1+p)/2$,
in both cases.
\step{5} \emph{Case 1, two sharp observables.} Write $m_0+m_1=2C\hat u$ and $m_0-m_1=2S\hat w$, with unit vectors $\hat u,\hat w$ and
$C^2+S^2=1$. Then $B_+=2C\,\hat u\cdot\vec\sigma$ and $B_-=2S\,\hat w\cdot\vec\sigma$ in \cref{eq:sk-J}, and Step 3 gives
\begin{equation}\label{eq:sk-mech}
\frac{\langle J\rangle}4\ \le\ \max\{c,\,vC\}+vS\ \le\ \max\{c+v,\ \sqrt2\,v\},
\end{equation}
using $S\le1$ and $C+S\le\sqrt2$. Since $c+v\le2p$, this gives \cref{eq:w1}.
\step{6} \emph{Case 2, two sharp observables.} Alice's best reply gains $v$ times the length of the vector sum in
\cref{eq:sk-xor}, with Bob's unit vectors $\hat b_y$ given by his measurement directions. So the sum in \cref{eq:sk-xor}
is multiplied by $v$, and it is at most $v\sqrt{s_p}$. This gives \cref{eq:w2}.
\step{7} \emph{Reached, and the thresholds.} Both bounds are reached as in \cref{thm:both1,thm:both2}. The pair helps
when its term is the larger. In case 1, $\tfrac12+\sqrt2\,v/4>(1+p)/2$ is $p<v/\sqrt2$. In case 2, $v\sqrt{s_p}
>p$ is, after squaring,
\begin{equation}\label{eq:sk-wsquare}
p^2(1-v^2)<v^2(1-p)^2,
\end{equation}
that is $p<v/(v+\sqrt{1-v^2})$.
\end{proof}

\noindent \Cref{prop:werner} tells us that in case~2 any white noise of this kind ends the gain before
$p=1$: the threshold is $0.7526$ for $v=0.95$, $0.6737$ for $v=0.9$ and $0.5714$ for $v=0.8$. For
$v\le1/\sqrt2$ both thresholds are at most $1/2$: in this game, with one copy per round in this noise model, the pair never helps (\cref{app:werner-horodecki} relates this to
the entanglement and nonlocality of $\rho_v$).

\paragraph{Any two-qubit state.} For any two-qubit state the matching accuracy follows from the CHSH value of the state,
known from Horodecki, Horodecki and Horodecki (\cref{prop:side-horodecki} in \cref{app:werner-horodecki}): the Bell pair
is the hardest two-qubit state to match, and a weakly entangled pure state is matched at an accuracy just above
$\tfrac12$.

\coremap{sec:c-noisy}
\begin{remark}[published experiments]\label{rem:hardware}
An experiment that reports the CHSH value $S$ with uniform inputs wins the CHSH game with probability $\tfrac12+S/8$,
and a forecast alone wins with probability $(1+p)/2$ (\cref{thm:v1,thm:v2}), so the forecast wins at least as often
exactly when $p\ge S/4$. This needs no model of the noise. If the experiment shares one copy of a two-qubit state
$\rho$ per round, then $S\le2\max\{1,\sqrt{M(\rho)}\}$, so the accuracy $p_c(\rho)$ at which a forecast matches $\rho$ measured
optimally satisfies $S/4\le p_c(\rho)\le1/\sqrt2$ (\cref{prop:side-horodecki}). Under white noise, the Werner pair with
the same CHSH value has $v=S/(2\sqrt2)$, and by \cref{eq:wthr} it adds to a forecast of the private bit only below
$p_{\mathrm{end}}=v/(v+\sqrt{1-v^2})$; it adds nothing to a forecast of the answer once $p\ge S/4$.
\Cref{tab:hardware} applies this to published values, each as its paper states it. The intervals carry one reported
standard error of $S$ through these increasing maps; the measured values are those of each experiment's own run,
including any postselection on heralding that experiment used.
\end{remark}

\begin{table}[!htbp]
\centering\footnotesize
\caption{Published CHSH values and what a forecast must reach. $S/4$: a forecast alone wins as often as the experiment
(\cref{rem:hardware}); $p_{\mathrm{end}}$: under white noise with the same $S$, the pair adds to a forecast of the private
bit only below it. Loophole-free: detection and locality loopholes closed together.}\label{tab:hardware}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}llllllll@{}}
\toprule
experiment & platform & apart & loophole-free & $S$ & $S/4$ & $v$ & $p_{\mathrm{end}}$\\
\midrule
Aspect et al.~\citep{S:aspect1982} & photons & $13$\,m & no & $2.697\pm0.015$ & $0.6743$ & $0.9535$ & $0.7599$\\
Weihs et al.~\citep{S:weihs1998} & photons & $400$\,m & no & $2.73\pm0.02$ & $0.6825$ & $0.9652$ & $0.7868$\\
Ansmann et al.~\citep{S:ansmann2009} & superconducting & $3.1$\,mm & no & $2.0732\pm0.0003$ & $0.5183$ & $0.7330$ & $0.5187$\\
Pironio et al.~\citep{S:pironio2010} & trapped ions & $1$\,m & no & $2.414\pm0.058$ & $0.6035$ & $0.8535$ & $0.6209$\\
Hensen et al.~\citep{S:hensen2015} & electron spins & $1.3$\,km & yes & $2.42\pm0.20$ & $0.6050$ & $0.8556$ & $0.6231$\\
Rosenfeld et al.~\citep{S:rosenfeld2017} & trapped atoms & $398$\,m & yes & $2.221\pm0.033$ & $0.5553$ & $0.7852$ & $0.5591$\\
Tan et al.~\citep{S:tan2017} & trapped ions & $\le0.34$\,mm & no & $2.80\pm0.02$ & $0.7000$ & $0.9899$ & $0.8750$\\
Nadlinger et al.~\citep{S:nadlinger2022} & trapped ions & $2$\,m & no & $2.677\pm0.006$ & $0.6693$ & $0.9465$ & $0.7457$\\
Storz et al.~\citep{S:storz2023} & superconducting & $30$\,m & yes & $2.0747\pm0.0033$ & $0.5187$ & $0.7335$ & $0.5191$\\
perfect pair & & & & $2\sqrt2$ & $0.7071$ & $1$ & $1$\\
\bottomrule
\end{tabular}
\end{table}

\noindent Rounded to three decimals, the loophole-free tests need $0.519$, $0.555$ and $0.605$ (Hensen et al.: $0.555$ to
$0.655$ within one standard error), and their white-noise end points are $0.519$, $0.559$ and $0.623$; the pairs of Tan
et al.\ need $0.700$ and end at $0.875$. Rates differ by orders of magnitude: Hensen et al.\ ran $245$
trials in $220$ hours~\citep{S:hensen2015}, Storz et al.\ $2^{20}$, about a million, in about $20$ minutes at
$12.5$\,kHz~\citep{S:storz2023}, and Nadlinger et al.\ $1.5$ million Bell pairs in eight hours~\citep{S:nadlinger2022}.
\Cref{fig:ext-noisy-values} draws \cref{eq:w1,eq:w2} for the three loophole-free tests and a perfect pair.

\coremap{sec:c-noisy}
\begin{remark}[a fixed, partially entangled state]\label{rem:side-partial}
\Cref{thm:both1} bounds the value over all states. On a fixed state that is not maximally entangled, the two resources
can complement each other in case~1 as well. Take $\cos\theta\,|00\rangle+\sin\theta\,|11\rangle$ with
$\theta=5\pi/32$ and $p=0.65$. The state alone wins with probability $0.825129$ (\cref{prop:side-horodecki}) and the AI
predictor alone with $0.825$. Let Bob measure $\cos\beta_y\,Z+\sin\beta_y\,X$ with $\beta_0=5.6138$ and
$\beta_1=3.8109$, Bloch vectors at cosine $-0.230$, between a right angle and opposite, and let Alice give her best
reply to each input and forecast. The team then wins with probability $0.831596\ldots$. The state also keeps adding
past the accuracy $p_c=0.650258$ at which the AI predictor alone matches it: at $p=0.66$, with $\beta_0=5.6172$ and
$\beta_1=3.8076$, the team wins with probability $0.832478\ldots>0.83$. Both are values of explicit strategies,
computed by the Born rule in $30$-digit arithmetic. So the conclusion of
\cref{thm:both1}, that the team gets only the larger of the two values, holds over all states and for every Werner
state (\cref{prop:werner}), but not on every fixed state.
\end{remark}

\noindent \emph{The values in closed form.} \Cref{eq:app-games-steer} in \cref{app:games-qb} holds for every state. In
CHSH, $w_{x0}=\tfrac14$, $w_{x1}=\tfrac14(-1)^x$, $m_0=\tfrac12$, $m_1=0$, and for $K_p$, $k_z=\tfrac12$ and
$d_z=\tfrac12(-1)^z(2p-1)$. So the team wins with $\tfrac12+\tfrac12\sum_{x,z}\langle A_{xz}\otimes N_{xz}\rangle$, where
$N_{xz}=\alpha_xZ+\gamma_xX+\delta_{xz}I$ with $\alpha_x=\tfrac18(\cos\beta_0+(-1)^x\cos\beta_1)$,
$\gamma_x=\tfrac18(\sin\beta_0+(-1)^x\sin\beta_1)$ and $\delta_{xz}=d_zm_x$. Alice's best $-I\le A_{xz}\le I$ gives the trace
norm of $M_{xz}=\Tr_B[(I\otimes N_{xz})\rho]$. For $\psi=\cos\theta\,|00\rangle+\sin\theta\,|11\rangle$ and real
symmetric $N$, $M=DND$ with $D=\mathrm{diag}(\cos\theta,\sin\theta)$, so $\Tr M=\delta+\alpha\cos2\theta$ and
$\det M=\tfrac14\sin^22\theta\,(\delta^2-\alpha^2-\gamma^2)$. The trace norm of a Hermitian $2\times2$ matrix is
$\max\{|\Tr M|,\sqrt{(\Tr M)^2-4\det M}\}$, which here is
\[
\|M_{xz}\|_1=\max\Bigl\{|\delta_{xz}+\alpha_x\cos2\theta|,\ \sqrt{(\alpha_x+\delta_{xz}\cos2\theta)^2+\gamma_x^2\sin^22\theta}\Bigr\}.
\]
At $\theta=5\pi/32$ ($\cos2\theta=0.5555702$, $\sin2\theta=0.8314696$), $p=0.65$ and the angles above, the four terms
$(x,z)=(0,0),(0,1),(1,0),(1,1)$ are $0.1355380$, $0.1355418$, $0.1960569$, $0.1960569$, so the team wins
$\tfrac12+\tfrac12\cdot0.6631935=0.8315968$; at $p=0.66$ they are $0.1359032$, $0.1359021$, $0.1965754$, $0.1965754$,
giving $0.8324780$. The margins over the better resource alone, $0.0065$ and $0.0025$, are four orders of magnitude
above the rounding. The terms are evaluated numerically from this formula, and agree with the Born-rule values above to every
stated digit.

\section{Equal accuracy, different information}
\label{sec:conf}

A digital twin of a partner is rarely equally reliable in every round, and it often knows when it is: in a calm market
it may be almost always right, just after a sudden change close to a coin flip. So far the AI predictor had one
accuracy $p$. Here it also tells Alice how reliable it is in the current round. Classically this changes
nothing for the value: only the average accuracy counts (\cref{thm:conf-alone}).
With Bell pairs it changes the answer: two AI predictors with the same average accuracy, and so the same value alone,
can combine with a Bell pair differently (\cref{thm:conf-order,cor:conf-erasure}). Accuracy alone does not determine the relationship between
prediction and entanglement; the information structure matters as well, here how the predictor's confidence is spread
over the rounds and whether Alice is told. A spread confidence can help, but need not (\cref{cor:conf-spread}).

\paragraph{What the regimes are.} In case~2, and in case~1 without a shared state, the regimes can be a twin's own
reliability: a twin whose estimate of Bob's private bit is right with probability $p_r$ in regime $r$ is, regime by
regime, the predictor of case~2, and, simulating Bob's plan, that of case~1 on every plan in which Bob reveals
(\cref{prop:mod-twin}). In case~1 with a shared state the forecast must read Bob's measured answer in the round
(\cref{ass:fixed}(iii), \cref{rem:mod-quantum}); there the regimes describe a channel that carries his answer to Alice
with a reliability that varies, and the case-1 results with Bell pairs below are about such channels. When the regime
is a condition that Bob observes as well, such as the state of the market, \cref{rem:conf-bob} applies; we treat the
case in which only the AI predictor knows its reliability.

\begin{definition}[an AI predictor that reports its reliability]\label{def:conf-regime}
Let $\cR$ be a finite set of \emph{regimes} with a law $\pi$. In each round a regime $R$ is drawn independently of
the private bits and of all coins, and uncorrelated with the shared system (the joint state is $\pi\otimes\rho$);
Alice sees $R$, Bob does not. Given $R=r$ the forecast is
drawn from $K_{p_r}(\cdot\mid t)$, with $\tfrac12\le p_r\le1$ and $t=b$ (case~1) or $t=y$ (case~2), and
\cref{ass:fixed} holds in every regime: neither $\pi$ nor $p_r$ depends on Bob's plan, and Alice receives the pair
$(z,R)$ and nothing else, so the reported regime is part of the forecast. We write $c_r=2p_r-1$ and
$\pbar=\Ex_Rp_R$ for the \emph{average accuracy}.
\end{definition}

\noindent With shared coins $\lambda$ and behavioral plans as in \cref{sec:game}, the classical joint law is
\begin{equation}\label{eq:conf-claw}
\begin{aligned}
P(x,y,\lambda,b,r,z,a)&=\tfrac14\,P(\lambda)\,P_B(b\mid y,\lambda)\,\pi(r)\,K_{p_r}(z\mid t)\,P_A(a\mid x,z,r,\lambda),\\
P(x,y,b,r,z,a)&=\tfrac14\,\pi(r)\,K_{p_r}(z\mid t)\,\Tr\bigl[\rho\,(E^a_{xzr}\otimes F^b_y)\bigr],
\end{aligned}
\end{equation}
and the second line is the quantum law, with a shared state $\rho$ and Alice's measurement $\{E^a_{xzr}\}$ chosen after
she sees $z$ and $r$ (in the commuting-operator model the trace is replaced by $\omega(E^a_{xzr}F^b_y)$).

\paragraph{Only the likelihoods matter.} Alice's information is the pair $(z,r)$, whose law given the target is
$\pi(r)K_{p_r}(z\mid t)$. Every value below depends on the AI predictor only through such a \emph{kernel} $K(z\mid t)$
on a finite set of signals $z$; if Alice can produce one kernel from another by processing the signal herself, the
first is worth at most the second%
, alone or with any shared state%
\ (\cref{prop:gen-likelihood}(b)). So we state the results for any kernel of a binary target and read off the regime
predictor as one case. For a kernel $K$ let
\begin{equation}\label{eq:conf-kd}
k_z=\tfrac12\bigl(K(z\mid0)+K(z\mid1)\bigr),\qquad d_z=\tfrac12\bigl(K(z\mid0)-K(z\mid1)\bigr),\qquad
\gamma_z=d_z/k_z\in[-1,1].
\end{equation}
If the target is a fair bit, the signal $z$ has probability $k_z$ and moves Alice's belief that $t=0$ to
$\tfrac12(1+\gamma_z)$; we call $|\gamma_z|$ the forecast's \emph{confidence}. The \emph{confidence profile} is the
random variable $\Gamma=|\gamma_Z|$ with $Z$ drawn from $k$. The accuracy of $K$ (the chance that its best guess of a
fair target is right) and its common mass are
\begin{equation}\label{eq:conf-acc}
\pbar=\tfrac12\sum_z\max_tK(z\mid t)=\frac{1+\Ex\Gamma}{2},\qquad
\delta(K)=\sum_z\min_tK(z\mid t)=1-\Ex\Gamma .
\end{equation}
For the regime predictor $\Gamma=c_R$, so its accuracy is the average accuracy $\Ex_Rp_R$, as the notation says. The
binary symmetric $K_p$ has constant confidence $\Gamma=2p-1$. For a kernel $K$ of a binary target we write $\VPQ{A}(K)$
and $\VPQ{I}(K)$ for the best winning probability with an AI predictor of Bob's answer (case~1) or of his private bit
(case~2) with kernel $K$, plus any shared state, in any dimension and in the commuting-operator model.
The \emph{flagged} AI predictor $K^{\mathrm{flag}}_\eta$ has two regimes:
with probability $\eta$ it is reliable ($p_r=1$), otherwise it reports that it knows nothing ($p_r=\tfrac12$). It has
$\Gamma\in\{0,1\}$ and accuracy $\pbar=\tfrac{1+\eta}2$; by \cref{prop:gen-likelihood}(b) it is worth exactly what an erasure
kernel is worth, which reveals $t$ with probability $\eta$ and otherwise says ``no information''.

\coremapx{sec:c-limits}{sec:ext-doubt}
\begin{restatable}[\ttlconfalone]{theorem}{thmconfalone}\label{thm:conf-alone}
With an AI predictor that reports its reliability and classical plans (with any coins), in either case the best
winning probability is
\begin{equation}\label{eq:conf-alone}
V(\pbar)=\frac{1+\pbar}{2},\qquad \pbar=\Ex_Rp_R ,
\end{equation}
the value of a predictor that always has accuracy $\pbar$. It is reached by the plans of \cref{thm:v1} (case~1) and
\cref{thm:v2} (case~2), used unchanged in every regime. More generally, for every kernel $K$ of a binary target, in
either case, the classical value is $1-\delta(K)/4=(1+\pbar)/2$, with $\pbar$ of \cref{eq:conf-acc}.
\end{restatable}

\begin{proof}[Proof sketch]
Fix the coins. In regime $r$ Alice's plan is a fixed plan, so the eight cells of \cref{lem:count}, with the error
drawn at accuracy $p_r$, give a winning probability of at most $(1+p_r)/2$ given $R=r$ (\cref{cor:bound}). Averaging
over $R$, which is independent of the private bits, gives $(1+\pbar)/2$. The plans of \cref{thm:v1,thm:v2} do not
depend on $p$, so they reach $(1+p_r)/2$ in every regime at once. The general kernel is in \cref{app:conf}; it is
also the CHSH case of the common-mass bound (\cref{ex:worth-chsh}).
\end{proof}

\noindent Seeing the regime does not help a classical team: \cref{eq:conf-alone} is linear in the accuracies, and one
plan is optimal in every regime. It would not help even if Bob saw it too.

\paragraph{Case 1 with Bell pairs.} Call an action kernel \emph{flip-symmetric} if relabeling the signals by an
involution $z\mapsto\bar z$ exchanges the two values of Bob's answer: $K(\bar z\mid t)=K(z\mid 1\oplus t)$. Regime
predictors are flip-symmetric: $\bar z$ flips the bit $z$ and keeps $r$.

\coremap{thm:c-conf}
\begin{restatable}[\ttlconfaction]{theorem}{thmconfaction}\label{thm:conf-action}
With an AI predictor of Bob's answer with a flip-symmetric kernel $K$ plus Bell pairs, or any shared state, in any
dimension, with shared coins and any measurements (ancillas, unsharp; Alice's may depend on the signal), in the
tensor-product and in the commuting-operator model, the best winning probability is
\begin{equation}\label{eq:conf-action}
\VPQ{A}(K)=\frac12+\frac14\max_{0\le C\le1}\Bigl[\Ex\max\{C,\Gamma\}+\sqrt{1-C^2}\Bigr];
\end{equation}
for the regime predictor,
\begin{equation}\label{eq:conf-action-reg}
\VPQ{A}=\frac12+\frac14\max_{0\le C\le1}\Bigl[\Ex_R\max\{C,c_R\}+\sqrt{1-C^2}\Bigr].
\end{equation}
\Cref{eq:conf-action} bounds every admissible strategy and is reached by one Bell pair: Bob measures
$\cos\frac\varphi2\,Z\pm\sin\frac\varphi2\,X$ with $C=\cos\frac\varphi2$ a maximizer; Alice measures $X$ when $x=1$,
and when $x=0$ she follows the forecast if its confidence exceeds $C$ and measures $Z$ otherwise. Equivalently,
\begin{equation}\label{eq:conf-gain}
\VPQ{A}(K)=\frac{1+\pbar}{2}+\frac14\max_{0\le C\le1}\Bigl[\Ex(C-\Gamma)^+-\bigl(1-\sqrt{1-C^2}\bigr)\Bigr],
\end{equation}
so a Bell pair adds to the AI predictor exactly when $\Ex(C-\Gamma)^+>1-\sqrt{1-C^2}$ for some $C$.
\end{restatable}

\begin{proof}[Proof sketch]
The steps of \cref{thm:both1}, with the forecast's terms kept signal by signal; full proof in \cref{app:conf}.
\step{1} With the notation of \cref{thm:both1} and $A_{xz}$ Alice's observable after signal $z$,
\begin{equation}\label{eq:conf-J}
\Pr[\text{win}]=\frac12+\frac{\langle J_K\rangle}{16},\qquad
J_K=\sum_zA_{0z}\bigl(2k_zB_++4d_zI\bigr)+\sum_z2k_z\,A_{1z}B_- .
\end{equation}
For $K_p$ this is \cref{eq:sk-J}. For the regime predictor $J_K=\sum_r\pi(r)J^{(r)}$, with $J^{(r)}$ the operator of
\cref{eq:sk-J} at $c=c_r$ and Alice's observables of regime $r$.
\step{2} Since $TK\le|K|$ for each term, $J_K\le\sum_z2k_z|B_++2\gamma_zI|+2|B_-|$.
\step{3} As before, $|B_-|\le\sqrt{4I-B_+^2}$.
\step{4} \emph{Average first, then maximize.} The bound is now a function of the one operator $B_+$, and it is the
same operator in every regime, because Bob does not see $R$. So the regimes are averaged inside one function,
\begin{equation}\label{eq:conf-f}
J_K\le f_K(B_+),\qquad f_K(s)=\sum_z2k_z|s+2\gamma_z|+2\sqrt{4-s^2}
=4\Bigl[\Ex\max\{\tfrac{|s|}2,\Gamma\}+\sqrt{1-\tfrac{s^2}4}\Bigr],
\end{equation}
the last step by flip symmetry, and only then maximized over the spectrum, $|s|=2C\le2$. Bounding regime by regime,
$\Ex_R\max_sf_{K_{p_R}}(s)$, would let Bob's measurements depend on $R$; that larger number is the value when Bob
sees $R$ too (\cref{rem:conf-bob}).
\step{5} On a Bell pair with the measurements above, a signal $z$ contributes $4k_z\max\{C,|\gamma_z|\}$ at $x=0$
and the $x=1$ terms contribute $4\sqrt{1-C^2}$, which gives \cref{eq:conf-action}. \Cref{eq:conf-gain} uses
\cref{eq:conf-acc} and
\begin{equation}\label{eq:conf-maxsplit}
\Ex\max\{C,\Gamma\}=\Ex\Gamma+\Ex(C-\Gamma)^+ .
\end{equation}
\end{proof}

\noindent The maximum in \cref{eq:conf-action} is a one-dimensional problem. With
constant confidence $c$ the largest gain in \cref{eq:conf-gain} is $\tfrac14\max\{0,\sqrt2-1-c\}$, at $C=1/\sqrt2$ or
$C=0$: this is \cref{thm:both1}. In words: Alice uses the Bell pair on the signals where the
forecast is unsure, and the forecast where it is sure. A constant confidence leaves her no unsure signals, so the
binary symmetric predictor and the Bell pair are substitutes. A spread confidence can let them work together, but it
need not: the Bell pair pays only if enough of the forecast's weight sits on signals unsure enough to repay Bob's
change of angle. \Cref{eq:conf-gain} is the exact test, and we regard it, rather than the spread itself, as the main
point of this section: in CHSH, a Bell pair adds to an action predictor exactly when $\Ex(C-\Gamma)^+>1-\sqrt{1-C^2}$ for some
$C\in(0,1]$.

\coremapx{sec:c-limits}{sec:ext-doubt}
\begin{restatable}[\ttlconfspread]{corollary}{corconfspread}\label{cor:conf-spread}
Let $K$ be a flip-symmetric action kernel with confidence profile $\Gamma$ and accuracy $\pbar$.
\begin{enumerate}[label=(\alph*),nosep,leftmargin=*]
\item If $\Gamma\ge\sqrt2-1$ almost surely, that is, every signal of positive probability has confidence at least
$\sqrt2-1$ (for the regime predictor: every regime of positive probability has accuracy at least $1/\sqrt2$), a Bell
pair adds nothing in case~1, however the confidence is spread: $\VPQ{A}(K)=(1+\pbar)/2$.
\item Two regimes of probability $\tfrac12$ each, with accuracies $0.9$ and $0.95$ ($\Gamma\in\{0.8,0.9\}$,
$\pbar=0.925$), give
\begin{equation}\label{eq:conf-spread-ex}
\VPQ{A}=\frac{1+\pbar}2=\frac{77}{80}=0.9625,
\end{equation}
while the flagged predictor of the same accuracy ($\eta=0.85$) gives
$\VPQ{A}(K^{\mathrm{flag}}_{0.85})=(57+\sqrt{409})/80=0.965297$.
\end{enumerate}
\end{restatable}

\begin{proof}
(a) By \cref{eq:conf-gain} it suffices that the bracket $\Ex(C-\Gamma)^+-\bigl(1-\sqrt{1-C^2}\bigr)$ is at most $0$
for every $C\in[0,1]$; it is $0$ at $C=0$. If $C\le\sqrt2-1$, then $(C-\Gamma)^+=0$ almost surely and the bracket is
$\sqrt{1-C^2}-1\le0$. If $C>\sqrt2-1$, then $(C-\Gamma)^+\le C-(\sqrt2-1)$ almost surely, and the bracket is at most
$C+\sqrt{1-C^2}-\sqrt2\le0$ by the Cauchy--Schwarz inequality $C+\sqrt{1-C^2}\le\sqrt2\,\sqrt{C^2+1-C^2}$.
(b) The regimes satisfy (a), so $\VPQ{A}=(1+\pbar)/2=(1+\tfrac{37}{40})/2=\tfrac{77}{80}$. Directly: on $[0,0.8]$ the
function $g(C)=\Ex\max\{C,\Gamma\}+\sqrt{1-C^2}$ of \cref{eq:conf-action} is $0.85+\sqrt{1-C^2}$, largest at $C=0$
with $g(0)=1.85$; on $[0.8,0.9]$ it is $\tfrac12(C+0.9)+\sqrt{1-C^2}$, decreasing (its derivative
$\tfrac12-C/\sqrt{1-C^2}$ is negative for $C>1/\sqrt5$), with $g(0.8)=1.45$; on $[0.9,1]$ it is $C+\sqrt{1-C^2}$,
decreasing, with $g(0.9)<1.34$. So the maximum is $g(0)=1.85$ and $\VPQ{A}=\tfrac12+\tfrac{1.85}4=0.9625$. For the
flagged predictor, \cref{eq:conf-flag} with $\eta=\tfrac{17}{20}$ gives
$\tfrac12+\tfrac14\bigl(\tfrac{17}{20}+\sqrt{1+\tfrac9{400}}\bigr)=\tfrac{57+\sqrt{409}}{80}$.
\end{proof}

\noindent Part (a) is sufficient, not necessary: the predictor with equally likely reliabilities $0.95$ and $0.65$
(\cref{fig:conf-test}a) has a regime of accuracy $0.65<1/\sqrt2$ and still no gain, while \cref{cor:conf-flag} gives a gain whenever some signals carry no information.
Here is why there is no gain. The confidences are $\Gamma=0.9$ and $\Gamma=0.3$, each with probability $\tfrac12$, and by
\cref{eq:conf-gain} it is enough that the bracket $B(C)=\Ex(C-\Gamma)^+-\bigl(1-\sqrt{1-C^2}\bigr)$ is at most $0$ on
$[0,1]$. On $[0,0.3]$, $B(C)=\sqrt{1-C^2}-1\le0$. On $(0.3,0.9]$, $B(C)=\tfrac12(C-0.3)-1+\sqrt{1-C^2}$ is concave, with
derivative $\tfrac12-C/\sqrt{1-C^2}$ vanishing at $C=1/\sqrt5$, so $B(C)\le B(1/\sqrt5)=\tfrac{\sqrt5}2-1.15<0$, since
$\tfrac54<1.15^2=1.3225$. On $(0.9,1]$, $B(C)=C-1.6+\sqrt{1-C^2}\le\sqrt2-1.6<0$ by the Cauchy--Schwarz step of (a). So
$\max_CB(C)=B(0)=0$ and $\VPQ{A}=(1+\pbar)/2$ with $\pbar=0.8$: the Bell pair adds nothing.
Both confidences in (b) exceed $\sqrt2-1$, so (b) is an instance of (a), not a borderline case; we also give the
direct computation. Both predictors in (b) have accuracy $0.925$ and value $0.9625$ alone; the flagged one gains
$0.0028$ from a Bell pair, the spread one nothing. (Exact values, the Bell-pair strategy and NPA, checked numerically; part (a) checked on $300$ and, separately,
on $2000$ random regime predictors.)

The value for kernels without flip symmetry is open;
\cref{prop:conf-anychannel} in \cref{app:conf-action} brackets it.

\paragraph{Case 2 with Bell pairs.} A forecast of Bob's private bit needs no symmetry.

\begin{restatable}[\ttlconfinput]{theorem}{thmconfinput}\label{thm:conf-input}
With an AI predictor of Bob's private bit with any kernel $K$ plus Bell pairs, or any shared state (same generality as
\cref{thm:conf-action}), the best winning probability is
\begin{equation}\label{eq:conf-input}
\VPQ{I}(K)=\frac12+\frac14\sum_z\sqrt{K(z\mid0)^2+K(z\mid1)^2}=\frac12+\frac12\,\Ex\sqrt{\frac{1+\Gamma^2}{2}},
\end{equation}
reached by one Bell pair on which Bob measures $Z$ and $X$, whatever $K$ is; for the regime predictor,
\begin{equation}\label{eq:conf-input-reg}
\VPQ{I}=\frac12+\frac12\,\Ex_R\sqrt{p_R^2+(1-p_R)^2}.
\end{equation}
A Bell pair adds to the AI predictor alone exactly when $\delta(K)>0$, that is, when some signal has positive
likelihood under both values of Bob's bit.
\end{restatable}

\begin{proof}[Proof sketch]
As in \cref{thm:both2}, the team plays an XOR game in which Alice's input is $(x,z)$. In Tsirelson's vector
form~\citep{S:tsirelson1980,S:cleve2004}, with Bob's vectors $\hat b_0,\hat b_1$, the signal $z$ contributes
$\tfrac14\bigl(|u+v|+|u-v|\bigr)$ to the bias $\varepsilon$, the winning probability being $\tfrac12+\tfrac12\varepsilon$, with $u=K(z\mid0)\hat b_0$, $v=K(z\mid1)\hat b_1$, and
$|u+v|+|u-v|\le2\sqrt{|u|^2+|v|^2}$, with equality when $u\perp v$. Bob's two vectors at a right angle give equality
for every signal at once; he does not need to see $z$. The classical value $\tfrac12+\tfrac14\sum_z\max_tK(z\mid t)$
(\cref{thm:conf-alone}) is below \cref{eq:conf-input} exactly when some signal has both likelihoods positive. Full
proof in \cref{app:conf}.
\end{proof}

\noindent Given one signal $z$, the game is a CHSH game with Bob's bit biased, whose quantum value is known from
Lawson, Linden and Popescu~\citep{S:lawson2010}; what \cref{thm:conf-input} adds is that one choice of Bob is optimal for
all signals together, so the values add.

\paragraph{Equal accuracy, different value.} Alone, accuracy fixes the value; with a Bell pair it only brackets it.

\coremapx{sec:c-limits}{sec:ext-doubt}
\begin{restatable}[\ttlconforder]{theorem}{thmconforder}\label{thm:conf-order}
Fix an accuracy $\tfrac12\le\pbar\le1$ and let $\eta=2\pbar-1$.
\begin{enumerate}[label=(\alph*),nosep,leftmargin=*]
\item Alone, every AI predictor of accuracy $\pbar$ (any kernel, either case) is worth $(1+\pbar)/2$.
\item Case 1: for every action kernel $K$ of accuracy $\pbar$,
\begin{equation}\label{eq:conf-order1}
\max\Bigl\{\frac{2+\sqrt2}4,\ \frac{1+\pbar}2\Bigr\}\ \le\ \VPQ{A}(K)\ \le\
\VPQ{A}(K^{\mathrm{flag}}_{2\pbar-1})=\frac12+\frac14\Bigl(\eta+\sqrt{1+(1-\eta)^2}\Bigr).
\end{equation}
\item Case 2: for every input kernel $K$ of accuracy $\pbar$,
\begin{equation}\label{eq:conf-order2}
\frac{1+\sqrt{\pbar^2+(1-\pbar)^2}}2\ \le\ \VPQ{I}(K)\ \le\
\VPQ{I}(K^{\mathrm{flag}}_{2\pbar-1})=\eta+(1-\eta)\,\frac{2+\sqrt2}4 .
\end{equation}
\item In both cases the left ends are reached by $K_{\pbar}$ and the right ends by $K^{\mathrm{flag}}_\eta$. More generally, if
$\Gamma$ is smaller than $\Gamma'$ in the increasing convex order~\citep{S:shaked2007} ($\Ex\phi(\Gamma)\le\Ex\phi(\Gamma')$
for every increasing convex $\phi$ on $[0,1]$; for kernels of equal accuracy this is the convex order), then
$\VPQ{I}(K)\le\VPQ{I}(K')$, and $\VPQ{A}(K)\le\VPQ{A}(K')$ when both kernels are flip-symmetric.
\end{enumerate}
\end{restatable}

\begin{proof}[Proof sketch]
(a) is \cref{thm:conf-alone}. Every kernel of accuracy $\pbar$ is a garbling of $K^{\mathrm{flag}}_\eta$: split each likelihood pair
$K(z\mid\cdot)$ into a common part $k_z(1-|\gamma_z|)$, produced from the flag, and the rest, produced from a revealed
target (\cref{app:conf}). So \cref{prop:gen-likelihood}(b) gives the right ends; their values are
\cref{cor:conf-erasure}. On the left, $\VPQ{A}(K)\ge \VQ$ and $\VPQ{A}(K)\ge(1+\pbar)/2$ hold by ignoring one resource, and in
case~2 Jensen's inequality for the convex function $\gamma\mapsto\sqrt{(1+\gamma^2)/2}$ gives the bound. Part (d)
uses that $\gamma\mapsto\max\{C,\gamma\}$ and $\gamma\mapsto\sqrt{(1+\gamma^2)/2}$ are increasing and convex on $[0,1]$.
\end{proof}

\noindent For a binary target, \cref{eq:conf-acc} gives $\delta(K)=1-\Ex\Gamma=2(1-\pbar)$: fixing the accuracy fixes
the common mass. The common mass is the Doeblin coefficient of the kernel, and for a binary target it is also one minus
its Dobrushin coefficient, since $\Ex\Gamma=\tfrac12\sum_z|K(z\mid0)-K(z\mid1)|$~\citep[Obs.~II.1]{S:HircheShaya2025}. Hirche and Shaya prove that among
binary-input symmetric-output channels with the same Doeblin coefficient, the erasure channel and the binary symmetric
channel are the two ends of the degradation order~\citep[Thm.~III.4]{S:HircheShaya2025}. For flip-symmetric kernels of
accuracy $\pbar$ these ends are $K^{\mathrm{flag}}_\eta$ (equivalently the erasure channel $E_\eta$,
\cref{lem:conf-dominate}) and $K_{\pbar}$; the erasure end holds for every kernel of a binary target
(\cref{lem:conf-dominate}). So the two ends of the information order behind \cref{thm:conf-order} are known; what the
theorem adds is the exact value of each end with any shared state, in both cases, the ordering of the values in
between, and the finding that the two ends, worth the same alone, combine differently with a Bell pair.

\coremapx{sec:c-limits}{sec:ext-doubt}
\begin{restatable}[\ttlconferasure]{corollary}{corconferasure}\label{cor:conf-erasure}
The flagged AI predictor $K^{\mathrm{flag}}_\eta$ of accuracy $\pbar=\tfrac{1+\eta}2$, with Bell pairs, is worth
\begin{equation}\label{eq:conf-flag}
\VPQ{A}(K^{\mathrm{flag}}_\eta)=\frac12+\frac14\Bigl(\eta+\sqrt{1+(1-\eta)^2}\Bigr),\qquad
\VPQ{I}(K^{\mathrm{flag}}_\eta)=\eta+(1-\eta)\,\frac{2+\sqrt2}4 .
\end{equation}
In case~1 Bob's optimal angle $\varphi$ satisfies
\begin{equation}\label{eq:conf-flag-angle}
\cos\frac\varphi2=\frac{1-\eta}{\sqrt{1+(1-\eta)^2}} .
\end{equation}
For every $\tfrac12<\pbar<1$,
\begin{equation}\label{eq:conf-flag-strict}
\VPQ{A}(K^{\mathrm{flag}}_\eta)\ >\ \max\Bigl\{\frac{2+\sqrt2}4,\ \frac{1+\pbar}2\Bigr\}=\VPQ{A}(K_{\pbar}):
\end{equation}
the two predictors have the same accuracy and the same value alone, but only the flagged one gains from a Bell pair at
high accuracy.
\end{restatable}

\noindent Proof in \cref{app:conf-order}. In case~2 the team wins surely when the predictor is reliable and plays Tsirelson's strategy when it is not;
in case~1 Bob cannot know which, and his one angle must serve both (\cref{rem:conf-bob}). In case~1 the flagged AI
predictor is, by \cref{lem:conf-dominate}, the erasure channel of Bob's answer: with probability $\eta$ his outcome
reaches Alice and she knows it, otherwise she learns nothing. \Cref{cor:conf-erasure} is thus the value of CHSH with
Bell pairs and heralded one-way communication of Bob's output with probability $\eta$, a Bell scenario with
communication of outputs~\citep{S:brask2017,S:chaves2015} (compare the communication costs in \cref{app:channel}). With
constant reliability the same accuracy comes as a binary symmetric channel, and the Bell pair no longer adds above
$p=1/\sqrt2$: the difference is that Alice knows which rounds carry information. \Cref{fig:conf-test} draws the
values.

\begin{figure}[!t]
\centering
\includegraphics[width=\linewidth]{figures/fig_v209_conftest.pdf}
\caption{Admitting doubt pays beside a Bell pair (case~1). (a) The criterion \eqref{eq:c-test} at $\pbar=0.8$: a Bell
pair adds where the gain $\Ex(C-\Gamma)^+$ rises above the cost $1-\sqrt{1-C^2}$ (shaded). Only the predictor that is
either sure or knows nothing clears it, not the constant one nor one with equally likely reliabilities $0.95$ and $0.65$. (b) The values against $\pbar$, alone and with a Bell pair (\cref{cor:conf-erasure,cor:conf-flag}).}\label{fig:conf-test}
\end{figure}

\coremapx{sec:c-limits}{sec:ext-doubt}
\begin{restatable}[\ttlconfflag]{corollary}{corconfflag}\label{cor:conf-flag}
If the AI predictor sometimes reports nothing, $P_0=\Pr[\Gamma=0]>0$, then for every action kernel a Bell pair
strictly adds in case~1, at every accuracy:
\begin{equation}\label{eq:conf-noinfo}
\VPQ{A}(K)\ \ge\ \frac{1+\pbar}2+\frac{P_0^2}{16}.
\end{equation}
\end{restatable}

\begin{proof}
The Bell-pair strategy of \cref{thm:conf-action} reaches
$\frac{1+\pbar}2+\frac14\bigl[\Ex(C-\Gamma)^+-1+\sqrt{1-C^2}\bigr]$, the bracket of \cref{eq:conf-gain}, for every
action kernel and every $C\in[0,1]$ (the left inequality of \cref{prop:conf-anychannel}); take $C=P_0/2$ and use $\Ex(C-\Gamma)^+\ge P_0C$ and $1-\sqrt{1-C^2}\le C^2$.
\end{proof}

\noindent In case~2 the gain is positive as soon as $\delta(K)>0$ (\cref{thm:conf-input}).

\begin{remark}[who sees the confidence]\label{rem:conf-bob}
If Bob also saw the regime, it would be shared randomness, independent of the private bits (though not of the
forecast's reliability), and \cref{thm:both1,thm:both2} would apply regime by regime:
the value would be
\begin{equation}\label{eq:conf-bob}
\Ex_R\max\Bigl\{\frac{2+\sqrt2}4,\ \frac{1+p_R}2\Bigr\}
\end{equation}
in case~1 and \cref{eq:conf-input-reg} in case~2 (proof in \cref{app:conf}). In case~2 nothing changes, since Bob's measurements at a right angle are optimal in every regime. In
case~1 it does: for $K^{\mathrm{flag}}_{0.6}$ the value rises from $0.9193$ to $0.9414$. Given that Alice sees the regime,
Bob's seeing it too adds $0.0222$ in case~1 and nothing in case~2: in case~1 Bob's measurements must change with the
confidence, and that helps only when Alice's do as well.
\end{remark}

\qcpart{Part II\quad Other games and the general case}

\noindent In CHSH we found how accurate an AI predictor must be to match a Bell pair, and what a Bell pair adds on top
of it. Questions follow. How accurate must the AI predictor be in other games? Is there one accuracy that works
in every game?
And what does a Bell pair add to an AI predictor beyond CHSH?
We first set up the game with an AI predictor in general (\cref{sec:gen}) and bound what any AI predictor is worth in
any game (\cref{sec:worth}). Game by game answers follow (\cref{S-sec:games}); then we ask for one accuracy for all games
(\cref{sec:univ}). We write $j=\mathrm A$ for case~1 and $j=\mathrm I$ for case~2; on CHSH with $K_p$ the values are written $\VP{A}(p)$ and $\VP{I}(p)$
(\cref{eq:gen-ident}).
Last, we look at an AI predictor together with Bell pairs (\cref{sec:qb}).

\section{The game with an AI predictor, in general}\label{sec:gen}

We keep everything from \cref{sec:game}, the timing, \cref{ass:fixed} and the two targets, and let the game and the
AI predictor be arbitrary.

\paragraph{Base game.} A finite common-payoff game $G=(X,Y,A,B,\mu,u)$ has finite sets of private inputs $X$ (Alice)
and $Y$ (Bob), finite answer sets $A$ and $B$, a prior $\mu$ on $X\times Y$, and a common payoff
$u:X\times Y\times A\times B\to[0,1]$. For a correlation $P(a,b\mid x,y)$ the expected payoff is
\begin{equation}\label{eq:gen-LG}
L_G(P)=\sum_{x,y,a,b}\mu(x,y)\,u(x,y,a,b)\,P(a,b\mid x,y).
\end{equation}
$\VC(G)$ is its maximum over classical correlations (deterministic pairs $a=f(x)$, $b=g(y)$ and their
mixtures). For a state $\rho$ on a finite-dimensional space $\mathcal H_A\otimes\mathcal H_B$, $\Qset(\rho)$ is the
convex hull of the correlations $\Tr[\rho(E^a_x\otimes F^b_y)]$ over local POVMs $\{E^a_x\}_a$ and $\{F^b_y\}_b$
(shared coins are allowed besides one copy of $\rho$ per round); $\VQ(G,\rho)$ is the maximum of
\cref{eq:gen-LG} over $\Qset(\rho)$, and $\VQ(G)$ its supremum over all states. CHSH is the game with
$X=Y=A=B=\{0,1\}$, $\mu$ uniform and $u=\ind{a\oplus b=xy}$. In Part~II, $\VQ(G)$ and $\VPQ{j}(G,K)$ are
suprema over finite-dimensional states with tensor-product measurements, except where a result states the
commuting-operator model as well (\cref{cor:qb-biased-input}). For the games where we compute a quantum value
without a predictor (XOR games, among them the binary-input XOR games, biased CHSH and the chained games, and the magic
square and the GHZ game, where it is $1$; the GHZ game, with three players, is treated in \cref{prop:games-ghz} as a
team of two on Bob's side), this is also the commuting-operator value: for XOR games the vector bound
holds for commuting operators by the GNS argument of \cref{app:both2}, and finite-dimensional strategies reach
it~\citep{S:tsirelson1980,S:cleve2004}. For a general game we fix one of the two models throughout, and the statements of
\cref{sec:univ} hold in whichever model is fixed: in the commuting-operator model, replace $\Qset(\rho)$ by the closure
of the set of commuting-operator correlations, since \cref{thm:univ-inclusion} holds for any set of correlations.

\paragraph{The AI predictor.} As in \cref{sec:game}, the AI predictor is a kernel $K(z\mid t)$ from a target $t$ to a
forecast $z$ in a finite set $Z$, seen by Alice only. The target is Bob's answer, $t=b\in B$, for an \emph{action
predictor} ($j=\mathrm A$), or Bob's private input, $t=y\in Y$, for an \emph{input predictor} ($j=\mathrm I$). Case~1
of Part~I is the CHSH game with an action predictor, and case~2 with an input predictor, in both cases with the
symmetric kernel of accuracy $p$; on an alphabet of $m\ge2$ letters it is
\begin{equation}\label{eq:gen-Kp}
\Kp(z\mid t)=\begin{cases}p,&z=t,\\ (1-p)/(m-1),&z\ne t,\end{cases}\qquad \tfrac1m\le p\le1 .
\end{equation}
The quantity that bounds what an AI predictor is worth in every game is its \emph{common mass}, the Doeblin coefficient of the
kernel~\citep{S:doeblin1940},
\begin{equation}\label{eq:gen-delta}
\delta(K)=\sum_{z\in Z}\min_{t}K(z\mid t)
\end{equation}
(the same quantity as in \cref{eq:conf-acc}). It is the largest probability, the same for every target, of a forecast that says nothing about the target. For the
symmetric kernel, $\delta(\Kp)=m(1-p)/(m-1)$, which is $2(1-p)$ for a bit.

\begin{definition}[the game with an AI predictor]\label{def:gen-game}
Let $G$ be a finite common-payoff game and $K$ an action or input kernel. In the game $G[K]$: (i) before play, a seed
$\lambda$ is drawn from a law $P(\lambda)$ of the team's choice, independent of the inputs, and given to both players;
(ii) the referee draws $(x,y)\sim\mu$ and gives $x$ to Alice and $y$ to Bob; (iii) Bob answers $b$; (iv) the AI
predictor gives Alice $z\sim K(\cdot\mid t)$, with $t=b$ or $t=y$; (v) Alice answers $a$, and both receive
$u(x,y,a,b)$. (For the input predictor the order of (iii) and (iv) is immaterial.) With behavioral strategies
$P_B(b\mid y,\lambda)$ and $P_A(a\mid x,z,\lambda)$ (private coins
included), the classical joint law is
\begin{equation}\label{eq:gen-claw}
P(x,y,\lambda,b,z,a)=\mu(x,y)\,P(\lambda)\,P_B(b\mid y,\lambda)\,K(z\mid t)\,P_A(a\mid x,z,\lambda).
\end{equation}
With a shared state $\rho$, Bob's POVM $\{F^b_y\}_b$ and Alice's POVM $\{E^a_{xz}\}_a$, chosen after she sees $z$, the
quantum joint law is
\begin{equation}\label{eq:gen-qlaw}
P(x,y,b,z,a)=\mu(x,y)\,K(z\mid t)\,\Tr\bigl[\rho\,(E^a_{xz}\otimes F^b_y)\bigr],
\end{equation}
and in the commuting-operator model the trace is replaced by $\omega(E^a_{xz}F^b_y)$, as in \cref{eq:mod-qlaw}.
For CHSH with $K=K_p$ these are \cref{eq:mod-claw,eq:mod-qlaw}.
$\VP{j}(G,K)$ is the largest expected payoff over classical strategies, $\VPQ{j}(G,K,\rho)$ over quantum strategies with
the state $\rho$ (and shared coins), and $\VPQ{j}(G,K)$ its supremum over all states.
$\VP{j}(G,\mathrm{id})$, with $\mathrm{id}$ the perfect kernel ($z=t$ surely), is the value when Alice observes the target exactly.
\end{definition}

\noindent In this notation the values of Part~I are
\begin{equation}\label{eq:gen-ident}
\VP{A}(p)=\VP{A}(\mathrm{CHSH},K_p),\qquad \VP{I}(p)=\VP{I}(\mathrm{CHSH},K_p).
\end{equation}

\noindent \Cref{ass:fixed} carries over word for word: the kernel $K$ is the same for every strategy of the players,
including unilateral deviations, Alice receives only $z$, and in the action case the target is the answer Bob actually
gives, including the outcome of any quantum measurement he makes. The two laws then say exactly what the AI predictor
supplies and what it does not (\cref{rem:mod-accuracy} shows why a joint law, and not an accuracy alone, is needed).

\noindent The next lemma extends \cref{lem:mod-law} from CHSH to any game.

\begin{restatable}[\ttlgenlaw]{lemma}{lemgenlaw}\label{lem:gen-law}
For either target, \cref{eq:gen-claw} and \cref{eq:gen-qlaw} are probability distributions. In both, the forecast is
exogenous noise: given $(x,y,\lambda,b)$ (classical) or $(x,y,b)$ (quantum, where this has positive probability) it
has law $K(\cdot\mid t)$; and Bob's answer has a law $P(b\mid x,y)$ that depends neither on $x$ nor on $K$.
\end{restatable}

\noindent Proof in \cref{app:gen-model}.

\paragraph{Plans.} A \emph{fixed plan} is a pair of maps $f:X\times Z\to A$ and $g:Y\to B$. Its expected payoff is
\begin{align}
U^{\mathrm A}_K(f,g)&=\sum_{x,y,z}\mu(x,y)\,K\bigl(z\mid g(y)\bigr)\,u\bigl(x,y,f(x,z),g(y)\bigr),\label{eq:gen-UA}\\
U^{\mathrm I}_K(f,g)&=\sum_{x,y,z}\mu(x,y)\,K(z\mid y)\,u\bigl(x,y,f(x,z),g(y)\bigr).\label{eq:gen-UI}
\end{align}

\begin{restatable}[\ttlgendet]{lemma}{lemgendet}\label{lem:gen-det}
For either target, $\VP{j}(G,K)=\max_{f,g}U^j_K(f,g)$: neither shared nor private coins raise the value.
\end{restatable}

\noindent Proof in \cref{app:gen-model}. This is \cref{lem:avg} for any game. Two consequences of the definitions organize what follows.

\begin{restatable}[\ttlgenpolicy]{lemma}{lemgenpolicy}\label{lem:gen-policy}
Let $G$ be a finite common-payoff game and $K$ a kernel on Bob's answers.
\begin{enumerate}[label=(\alph*)]
\item Under a fixed Bob plan $g$, an action predictor is an input predictor with the kernel
$(K\circ g)(z\mid y)=K(z\mid g(y))$:
\begin{equation}\label{eq:gen-policy}
U^{\mathrm A}_K(f,g)=U^{\mathrm I}_{K\circ g}(f,g).
\end{equation}
\item If $g$ is constant, $U^{\mathrm A}_K(f,g)\le \VC(G)$. Hence, if $\VP{A}(G,K)>\VC(G)$, no
optimal fixed plan has a constant Bob.
\item $\VP{A}(G,\mathrm{id})\le \VP{I}(G,\mathrm{id})$.
\end{enumerate}
\end{restatable}

\noindent Proof in \cref{app:gen-model}. So Bob's plan decides which input kernel Alice faces. An action predictor is worth something only if Bob's
answer carries information about his input. In CHSH every optimal Bob must reveal his bit, conditional on the seed
(\cref{thm:bob1}); in the magic square he need not (\cref{prop:games-magic}). \Cref{lem:gen-policy}(b) is the weak
form that holds in every game.

\begin{restatable}[\ttlgenlikelihood]{proposition}{propgenlikelihood}\label{prop:gen-likelihood}
Let $G$ be a finite common-payoff game and $K$ a kernel of either target.
\begin{enumerate}[label=(\alph*)]
\item Every value of $G[K]$ depends on the AI predictor only through its kernel $K$: a predictor that reports a
probability vector instead of a guess is the kernel from $t$ to its report.
\item If $K'=QK$, that is $K'(w\mid t)=\sum_zQ(w\mid z)K(z\mid t)$ for a kernel $Q$, then for either target
\begin{equation}\label{eq:gen-garbling}
\VP{j}(G,K')\le \VP{j}(G,K),\qquad \VPQ{j}(G,K',\rho)\le\VPQ{j}(G,K,\rho)\quad\text{for every state }\rho .
\end{equation}
\item Let Bob's answer be uniform on $m$ letters under a plan $g$, and $p\ne\tfrac1m$. A forecast that names a guess
$\hat b$ and reports the posterior $p$ on $\hat b$ and $(1-p)/(m-1)$ on each other letter is calibrated under $g$ if
and only if its kernel from $b$ to $\hat b$ is $\Kp$ of \cref{eq:gen-Kp}; the guess is then a sufficient statistic.
\end{enumerate}
\end{restatable}

\noindent Proof in \cref{app:gen-model}. Part (b) is the easy direction of Blackwell's comparison of
experiments~\citep{S:blackwell1953}: Alice can simulate a garbled forecast from the original, and since the payoff is
common, more information for Alice never lowers the team's value. Part (c) is what ``accuracy $p$'' means for a forecast that outputs probabilities. It holds under one
plan of Bob: if he deviates, the reported probabilities are no longer posteriors, while by \cref{ass:fixed} the kernel
stays fixed. That is why every result is stated for the kernel.

\noindent A real AI predictor is at best close to a given kernel; closeness in total variation, uniform over plans,
is enough (\cref{prop:gen-tv} in \cref{app:mod-tv}).

\section{What an AI predictor is worth in any game}\label{sec:worth}

In CHSH the count of \cref{lem:count} says that the forecast cannot remove the classical loss; it can only move it into
the rounds where the forecast is wrong (\cref{cor:bound}). Here is the same statement for any game and any kernel.
Split the kernel into a part that is the same for every target, of total mass $\delta(K)$, and the rest. The first part
is a coin that tells Alice nothing; the second is a garbled copy of the target.

For a Bob plan $g$ let Alice's best replies without a forecast, and with a perfect view of the target, be
\begin{equation}\label{eq:gen-gammas}
\begin{aligned}
\beta_{\mathrm C}(g)&=\sum_x\max_a\sum_y\mu(x,y)\,u\bigl(x,y,a,g(y)\bigr),\qquad
\beta^{\mathrm I}_{\mathrm F}(g)=\sum_{x,y}\mu(x,y)\max_a u\bigl(x,y,a,g(y)\bigr),\\
\beta^{\mathrm A}_{\mathrm F}(g)&=\sum_x\sum_b\max_a\sum_{y:\,g(y)=b}\mu(x,y)\,u(x,y,a,b),
\end{aligned}
\end{equation}
so that $\VC(G)=\max_g\beta_{\mathrm C}(g)$ and $\VP{j}(G,\mathrm{id})=\max_g\beta^j_{\mathrm F}(g)$.

\coremap{thm:c-resource}
\begin{restatable}[\ttlworthmass]{theorem}{thmworthmass}\label{thm:worth-mass}
Let $K$ be an action or input kernel and $\delta=\delta(K)$.
\begin{enumerate}[label=(\alph*)]
\item For every Bob plan $g$, Alice's best reply satisfies
\begin{equation}\label{eq:worth-plan}
\max_fU^j_K(f,g)\ \le\ \delta\,\beta_{\mathrm C}(g)+(1-\delta)\,\beta^j_{\mathrm F}(g).
\end{equation}
\item Hence
\begin{equation}\label{eq:worth-mass}
\VP{j}(G,K)\ \le\ \delta\,\VC(G)+(1-\delta)\,\VP{j}(G,\mathrm{id}).
\end{equation}
\item If $\VP{j}(G,\mathrm{id})>\VC(G)$, a state $\rho$ keeps an advantage over the AI predictor,
$\VP{j}(G,K)<\VQ(G,\rho)$, whenever
\begin{equation}\label{eq:worth-RQ}
1-\delta(K)\ <\ R^j_{\mathrm Q}(G,\rho)=\frac{\VQ(G,\rho)-\VC(G)}{\VP{j}(G,\mathrm{id})-\VC(G)} .
\end{equation}
\item If the kernel depends on the seed, $K=K_\lambda$, the team's payoff is at most
$\bar\delta\,\VC(G)+(1-\bar\delta)\VP{j}(G,\mathrm{id})$ with $\bar\delta=\Ex_\Lambda\,\delta(K_\Lambda)$, and
$\bar\delta\le\delta(\Ex_\Lambda K_\Lambda)$. The common mass of the averaged kernel does not bound the value:
with a shared fair bit $\lambda$ and $z=b\oplus\lambda$, each $K_\lambda$ is perfect, while $\Ex_\Lambda K_\Lambda$ has
identical rows (\cref{rem:mod-accuracy}).
\end{enumerate}
\end{restatable}

\begin{proof}[Proof sketch]
Write $\nu(z)=\min_tK(z\mid t)$ and $K=\nu+(K-\nu)$. For a fixed plan the payoff is linear in the kernel. On the part
$\nu$, the forecast does not depend on the target, so Alice's answer is a function of $x$ and an independent coin, and
the payoff is at most $\delta\,\beta_{\mathrm C}(g)$. On the part $K-\nu$, of mass $1-\delta$ in every row, Alice could
draw the forecast herself if she saw the target, so the payoff is at most $(1-\delta)\beta^j_{\mathrm F}(g)$. Full
proof in \cref{app:gen}.
\end{proof}

\noindent In CHSH the split is the hidden bit of \cref{fig:ext-count}: $\Kp$ is a coin with probability $2(1-p)$ and a copy
of the target otherwise, and \cref{eq:worth-mass} with $\VC=\tfrac34$ and $\VP{j}(\mathrm{id})=1$ is \cref{cor:bound}. The
bound is attained there for every kernel, not only for $\Kp$. For an input predictor the bound also follows from
the Blackwell comparison (\cref{app:gen-mass}). The split $K=\nu+(K-\nu)$ is Doeblin's minorization~\citep{S:doeblin1940}, and in
channel terms it is an established technique: every kernel is a garbling of the erasure channel that erases with
probability $\delta(K)$, and $\delta(K)$ is the largest such probability. This is the optimal factorization of a
noisy-leakage channel through a random-probing channel by B\'eguinot, Cheng, Guilley and
Rioul~\citep{S:Beguinot2024Doeblin}, and the erasure characterization of the Doeblin coefficient used by Hirche and
Shaya~\citep[Eq.~(II.9)]{S:HircheShaya2025}; Makur and Singh study the coefficient's properties~\citep{S:MakurSingh2024}.
We use it as known. What the bound adds is its reading as a limit on what an AI predictor is worth in a game, and the
fact that it is attained in most of the games below, so that it gives their matching accuracies
(\cref{cor:worth-necessary}).

\begin{example}[CHSH, every kernel]\label{ex:worth-chsh}
In CHSH, for every kernel $K$ on Bob's bit, in either case, the last sentence of \cref{thm:conf-alone} reads
\begin{equation}\label{eq:worth-chsh}
\VP{A}(K)=\VP{I}(K)=1-\frac{\delta(K)}{4}.
\end{equation}
Here is the short route through the common mass. \Cref{thm:worth-mass} gives $\le$. For $\ge$, let Bob answer $b=y$. At $x=1$ Alice's target $b\oplus y=0$ is constant;
at $x=0$ it is Bob's bit, which she guesses from $z$ with success
$\tfrac12\sum_z\max_tK(z\mid t)=1-\tfrac12\delta(K)$, since $\max+\min$ of the two rows is their sum. So the team wins
with probability $\tfrac12+\tfrac12\bigl(1-\tfrac12\delta(K)\bigr)$. For the confidence-aware AI predictor of
\cref{def:conf-regime}, $\delta=2(1-\pbar)$ and the value is $(1+\pbar)/2$, as in \cref{thm:conf-alone}. In CHSH the
common mass is the whole price of a classical AI predictor (checked exactly on $300$ random kernels, \cref{app:numerics}).
\end{example}

\coremapx{sec:c-test}{sec:ext-general}
\begin{restatable}[\ttlworthnecessary]{corollary}{corworthnecessary}\label{cor:worth-necessary}
For the symmetric kernel $\Kp$ on $m$ letters, if $\VP{j}(G,\mathrm{id})>\VC(G)$, matching the value of a state $\rho$,
$\VP{j}(G,\Kp)\ge \VQ(G,\rho)$, requires
\begin{equation}\label{eq:worth-necessary}
p\ \ge\ \frac{1+(m-1)\,R^j_{\mathrm Q}(G,\rho)}{m}.
\end{equation}
\end{restatable}

\noindent Proof in \cref{app:gen-mass}. In CHSH, $R^j_{\mathrm Q}=\sqrt2-1$ for the Bell pair in both cases, and \cref{eq:worth-necessary} gives
$1/\sqrt2$: the necessary accuracy is the exact threshold (\cref{thm:v1,thm:v2}). The same happens in the chained games,
the magic square and the GHZ game (\cref{thm:games-chained,prop:games-magic,prop:games-ghz}). In general
\cref{eq:worth-necessary} is necessary and not sufficient: the bound \eqref{eq:worth-mass} can be strict,
as in biased CHSH (\cref{thm:games-biased}).

\begin{restatable}[\ttlworthtelepathy]{corollary}{corworthtelepathy}\label{cor:worth-telepathy}
If $\VC(G)<1$, in particular in a pseudo-telepathy game ($\VQ(G)=1>\VC(G)$,
\citep{S:BrassardBroadbentTapp2005}), every kernel with $\delta(K)>0$ has $\VP{j}(G,K)<1$, for either target.
\end{restatable}

\noindent Proof in \cref{app:gen-mass}. So for a symmetric forecast only $p=1$ can match a quantum sure win. Positive common mass is what fails; a
coarse kernel with $\delta(K)=0$ and $p<1$ can still win surely, as in the magic square, where telling Alice one
column that Bob does not hold is enough (\cref{prop:games-magic}).

\section{How accurate, game by game}\label{S-sec:games}

We now compute what an AI predictor is worth in five families of games, and the accuracy at which it matches the best
quantum strategy. Throughout, $\VP{A}(G,K)$ and $\VP{I}(G,K)$ are the classical values with an action and an input predictor
(\cref{def:gen-game}), $K_p$ is the symmetric kernel of accuracy $p$ on the target's alphabet (\cref{eq:gen-Kp}), and
for each game we write
\begin{equation}\label{eq:games-pc}
p^j_c(G)=\inf\bigl\{p\in[\tfrac1m,1]:\ \VP{j}(G,K_p)\ \ge\ \VQ(G)\bigr\},\qquad j\in\{\mathrm A,\mathrm I\},
\end{equation}
for the \emph{matching accuracy}, with $\VQ(G)$ the value over all shared states and $m$ the size of the
target's alphabet; $p^j_c(G,\rho)$ is the same with $\VQ(G,\rho)$ for a given state $\rho$
(in both, $\inf\emptyset=+\infty$). The answers are collected in
\cref{tab:ext-games}. Two patterns run through them. First, the common-mass bound (\cref{thm:worth-mass}) is
attained for every kernel in CHSH and the GHZ game, for every action kernel and the symmetric input kernel in the
chained games, and for every input kernel and the symmetric action kernel in the magic square
(\cref{thm:games-chained,prop:games-magic,prop:games-ghz}; not in biased CHSH), so there the matching accuracy is the one at which the AI predictor's common mass
$\delta(K_p)$ falls, along $K_p$, to $1-R^j_{\mathrm Q}$ (\cref{cor:worth-necessary}). Second, Bob need not let his answer carry his
input in every game: he must in CHSH and in the binary-input XOR games where separating pays, and need not in the
magic square.

\paragraph{Binary-input XOR games.} Let Bob have two inputs and binary answers, Alice any finite set $X$ of inputs and
binary answers, $\mu$ any law on $X\times\{0,1\}$, and let the team win when $a\oplus b=\tau(x,y)$. Write
$\mu_{xy}=\mu(x,y)$, call Alice's input $x$ \emph{sensitive} when $D_x=\ind{\tau(x,0)\ne\tau(x,1)}=1$, and let
\begin{equation}\label{eq:games-Ex}
E_x(p)=\min\bigl\{p\,\mu_{x0},(1-p)\,\mu_{x1}\bigr\}+\min\bigl\{(1-p)\,\mu_{x0},p\,\mu_{x1}\bigr\}
\end{equation}
be the probability of guessing Bob's bit wrong from a forecast of accuracy $p$ when Alice's input is $x$ (unnormalized,
it includes the weight of $x$).

\begin{restatable}[\ttlgamesxor]{theorem}{thmgamesxor}\label{thm:games-xor}
In a binary-input XOR game, with
\begin{equation}\label{eq:games-const-sep}
V_{\mathrm{const}}=1-\sum_{x:\,D_x=1}\min\{\mu_{x0},\mu_{x1}\},\qquad V_{\mathrm{sep}}(p)=1-\sum_{x:\,D_x=0}E_x(p),
\end{equation}
the values with the symmetric AI predictor of accuracy $p\in[\tfrac12,1]$ are
\begin{equation}\label{eq:games-xor}
\VP{A}(G,K_p)=\max\bigl\{V_{\mathrm{const}},\ V_{\mathrm{sep}}(p)\bigr\},\qquad
\VP{I}(G,K_p)=\max\Bigl\{1-\sum_{x:\,D_x=1}E_x(p),\ V_{\mathrm{sep}}(p)\Bigr\}.
\end{equation}
If $V_{\mathrm{sep}}(p)>V_{\mathrm{const}}$, then with an action predictor every optimal fixed plan has Bob answer $y$ or $1\oplus y$,
and such a plan with Alice's best reply is optimal, hence an equilibrium (the payoff is common).
\end{restatable}

\begin{proof}[Proof sketch]
Bob has four fixed plans: two constant, two that \emph{separate} ($b=y\oplus k$). Alice's target is $a=\tau(x,y)\oplus
b$. Against a constant Bob it is constant at the insensitive inputs and equals $y$ up to a known flip at the sensitive
ones; against a separating Bob it is the other way round. An action forecast of a constant answer tells Alice nothing,
so she guesses $y$ from the prior and loses $\min\{\mu_{x0},\mu_{x1}\}$ at each sensitive $x$; against a separating
Bob the forecast of $b$ is a forecast of $y$, and she loses $E_x(p)$ at each insensitive $x$. An input forecast reveals
$y$ whatever Bob does. Full proof in \cref{app:games-xor}.
\end{proof}

\noindent So Bob should reveal exactly when revealing pays: when the inputs on which Alice must learn $y$ under a
separating Bob (the insensitive ones) cost less, after the forecast, than the sensitive ones cost without it. For a fair
$Y$ independent of $X$ let $\sigma=\Pr[D_X=1]$. Then
\begin{equation}\label{eq:games-fair}
V_{\mathrm{const}}=1-\frac \sigma2,\qquad V_{\mathrm{sep}}(p)=1-(1-\sigma)(1-p),
\end{equation}
so separating is strictly optimal exactly when
\begin{equation}\label{eq:games-crossover}
p\ >\ 1-\frac{\sigma}{2(1-\sigma)}\qquad(0<\sigma<1)
\end{equation}
that is, for every $p>\tfrac12$ when $\sigma\ge\tfrac12$ (CHSH has $\sigma=\tfrac12$), but only for
$p>17/18\approx0.944$ when $\sigma=0.1$, and never when $\sigma=0$, where a constant Bob wins surely. CHSH is the case $X=\{0,1\}$,
$\sigma=\tfrac12$, and \cref{eq:games-xor} gives $(1+p)/2$ in both cases (\cref{thm:v1,thm:v2}). The quantum value of a
binary-input XOR game is a one-variable concave maximum (\cref{lem:games-xor-vq}), so its matching accuracy is the root
of \cref{eq:games-xor} at that value; it has no closed form in general.

\paragraph{Biased CHSH.} In the one-sided biased CHSH game $G_q$ the referee draws Alice's bit fair and Bob's bit $1$ with probability
$q\in(0,1)$, independently; the winning rule is that of CHSH. Relabeling Bob's bit, $y\mapsto1\oplus y$, together with
Alice's answer, $a\mapsto a\oplus x$ (and a forecast of $y$ with it; a forecast of $b$ is unchanged), maps $G_q$ to $G_{1-q}$ and preserves every value
below, so we state results for $q\le\tfrac12$; they hold for every $q\in(0,1)$ with $q$ replaced by $\min\{q,1-q\}$. Write
\begin{equation}\label{eq:games-sq}
s_q(K)=\sum_z\max\bigl\{(1-q)\,K(z\mid0),\ q\,K(z\mid1)\bigr\}
\end{equation}
for the probability of guessing Bob's bit right from a forecast with kernel $K$, under its prior.

\coremapx{sec:games}{sec:ext-games}
\begin{restatable}[\ttlgamesbiased]{theorem}{thmgamesbiased}\label{thm:games-biased}
In biased CHSH $G_q$, $0<q\le\tfrac12$, for $p\in[\tfrac12,1]$,
\begin{equation}\label{eq:games-biased}
\VP{A}(G_q,K_p)=\VP{I}(G_q,K_p)=\frac{1+\max\{1-q,\,p\}}{2},\qquad
\VQ(G_q)=\frac{1+\sqrt{q^2+(1-q)^2}}{2},
\end{equation}
the second over all shared states, attained by one Bell pair. Hence
\begin{equation}\label{eq:games-biased-thr}
p^{\mathrm A}_c(G_q)=p^{\mathrm I}_c(G_q)=\sqrt{q^2+(1-q)^2},
\end{equation}
which tends to $1$ as $q\to0$. For every input kernel $K$, $\VP{I}(G_q,K)=\tfrac12\bigl(1+s_q(K)\bigr)$.
\end{restatable}

\begin{proof}[Proof sketch]
At one of Alice's inputs her target is constant and at the other it is Bob's bit, up to a known flip, so she wins with
$\tfrac12(1+s_q)$; for $K_p$, $s_q(K_p)=\max\{1-q,p\}$: the forecast is useless until it beats the prior. The quantum
value reduces by Tsirelson's theorem to two unit vectors for Bob; the bias is concave and even in the cosine of their
angle, hence largest at a right angle. Full proof in \cref{app:games-biased}.
\end{proof}

\noindent The matching accuracy is $0.9055$ at $q=0.1$ and $0.7906$ at $q=\tfrac14$, and $1/\sqrt2$ at $q=\tfrac12$
(\cref{app:numerics}). Here the common-mass bound is not attained: the AI predictor is worth nothing for
$p\le1-q$, while the necessary condition of \cref{cor:worth-necessary} asks only $p\ge0.5277$ at $q=0.1$. The biased games are the
witnesses that no symmetric forecast short of accuracy $1$ matches the Bell pair in every game on CHSH alphabets
(\cref{cor:univ-pstar}).

\paragraph{Chained Bell games.} In the chained game $C_n$~\citep{S:pearle1970,S:braunstein1990}, $n\ge2$, Alice's and
Bob's inputs lie in $\{0,\dots,n-1\}$, the referee draws $x$ uniformly and $y\in\{x,x-1\}$ (mod $n$) with equal
probability, and the team wins when $a\oplus b=\ind{(x,y)=(0,n-1)}$; $C_2$ is CHSH. For a kernel $K$ on Bob's input
let
\begin{equation}\label{eq:games-deltax}
\delta_x(K)=\sum_z\min\bigl\{K(z\mid x),\,K(z\mid x-1)\bigr\}\ \ge\ \delta(K),
\end{equation}
the common mass of the two inputs Bob may hold when Alice holds $x$.

\coremapx{sec:games}{sec:ext-games}
\begin{restatable}[\ttlgameschained]{theorem}{thmgameschained}\label{thm:games-chained}
For every $n\ge2$, every kernel $K'$ on Bob's answer and every kernel $K$ on Bob's input,
\begin{equation}\label{eq:games-chained-any}
\VP{A}(C_n,K')=1-\frac{\delta(K')}{2n},\qquad \VP{I}(C_n,K)=1-\frac{\min_x\delta_x(K)}{2n}.
\end{equation}
For the binary symmetric action kernel and the $n$-ary symmetric input kernel,
\begin{equation}\label{eq:games-chained-sym}
\VP{A}(C_n,K_p)=1-\frac{1-p}{n},\qquad \VP{I}(C_n,K_p)=1-\frac{1-p}{2(n-1)}.
\end{equation}
With $\VQ(C_n)=\cos^2\frac{\pi}{4n}$, the value over all states, attained by one Bell
pair~\citep{S:wehner2006}, the matching accuracies are
\begin{equation}\label{eq:games-chained-thr}
p^{\mathrm A}_c(C_n)=1-n\sin^2\frac{\pi}{4n},\qquad p^{\mathrm I}_c(C_n)=1-2(n-1)\sin^2\frac{\pi}{4n},
\end{equation}
where both kernels $K_p$ have the same common mass $2n\sin^2\frac\pi{4n}=1-R_{\mathrm Q}$: the common-mass bound is attained.
\end{restatable}

\begin{proof}[Proof sketch]
Around the cycle of $2n$ input pairs, the parities of Alice's targets at her two possible questions add up to $1$, so
for every plan of Bob's at least one input of Alice's is \emph{inconsistent}: there her target differs between Bob's two
possible inputs, and she must tell them apart from the forecast. Bob can make any one input the only inconsistent one.
Full proof in \cref{app:games-chained}.
\end{proof}

\noindent The matching accuracies are $0.7990$ (case~1) and $0.7321$ (case~2) for $C_3$, $0.8478$ and $0.7716$ for
$C_4$, and they tend to $1$ (\cref{app:numerics}). The input predictor needs less
accuracy, but it is a forecast on $n$ letters, so the two accuracies are not comparable: at their matching accuracies
both kernels have the same common mass. The best input kernel need only tell apart one pair of neighboring inputs of
Bob's.

\paragraph{The magic square.} In the magic square game~\citep{S:mermin1990,S:peres1990,S:aravind2002} the referee gives
Alice a row $r$ and Bob a column $c$ of a $3\times3$ grid, uniformly over the nine pairs; Alice answers three bits of
even parity, Bob three bits of odd parity, and they win when they agree on the shared cell. The classical value is
$8/9$, and two Bell pairs win surely~\citep{S:mermin1990,S:peres1990,S:aravind2002,S:cleve2004,S:BrassardBroadbentTapp2005}.
Google Quantum AI and collaborators played the game on four co-located superconducting qubits prepared as two Bell
pairs, a hardware benchmark rather than a test with separated players, each of the nine row--column pairs
$100{,}000$ times, and report the mean winning probability $0.9830\pm0.0001$~\citep{S:science2026}.

\coremapx{sec:games}{sec:ext-games}
\begin{restatable}[\ttlgamesmagic]{proposition}{propgamesmagic}\label{prop:games-magic}
In the magic square, with a symmetric forecast of Bob's answer string (four strings: an action predictor) or of his column (three
columns: an input predictor),
\begin{equation}\label{eq:games-magic}
\VP{A}(K_p)=1-\frac{4(1-p)}{27},\qquad \VP{I}(K_p)=1-\frac{1-p}{6},
\end{equation}
and for every kernel $K$ on Bob's column $\VP{I}(K)=1-\delta(K)/9$; all these equal the common-mass bound. Both predictors
match the quantum sure win only at $p=1$. With the action predictor, for $\tfrac14<p<1$, the
optimal plans of Bob's are exactly his $45$ non-constant tables with one row of odd parity; $18$ of his $24$ tables
that give the three columns distinct strings are among them, so Bob need not reveal his column.
\end{restatable}

\begin{proof}[Proof sketch]
Every table of Bob's has an odd number of rows of odd parity, which Alice cannot copy; with one such row she loses one
cell in nine. Without a forecast that is the classical $8/9$. A forecast lets her choose which cell to give up: the one
in a column she believes Bob does not hold. Full proof in \cref{app:games-magic}.
\end{proof}

\noindent Against the measured win rate $0.9830$~\citep{S:science2026},
\cref{eq:games-magic} gives the matching accuracies
\begin{equation}\label{eq:games-magic-match}
p_{\mathrm A}=0.88525,\qquad p_{\mathrm I}=0.898
\end{equation}
(both exact for the target $0.9830$), where both kernels have common mass $0.153$. The reported $\pm0.0001$ moves $p_{\mathrm A}$ by $\pm0.0007$ and $p_{\mathrm I}$ by $\pm0.0006$. Coarse
information can suffice where accuracy cannot: telling Alice one column Bob does \emph{not} hold, a forecast with
$\delta(K)=0$, wins surely (\cref{prop:games-magic}: here every signal $z$ names a column, $K(z\mid z)=0$, so
$\min_cK(z\mid c)=0$ at every signal, $\delta(K)=0$, and $\VP{I}(K)=1-\delta(K)/9=1$, reached by a table of Bob's with
one conflicting row); Broadbent and M\'ethot show that one bit of communication
also suffices~\citep[Thm.~1]{S:BroadbentMethot2006}.

\paragraph{The GHZ game.} In Mermin's form of the GHZ argument~\citep{S:mermin1990ajp,S:ghsz1990}, three players
Alice, Bob and Charlie receive bits $x,y,w$, uniformly over the four triples with $x\oplus y\oplus w=0$, and win when
$a\oplus b\oplus c=x\vee y\vee w$. The classical value is $\tfrac34$, and a shared GHZ state wins
surely~\citep{S:mermin1990ajp,S:BrassardBroadbentTapp2005}. Let Alice hold an AI predictor of one partner, say Bob: a
forecast of his answer $b$ (case~1) or of his input $y$ (case~2), with any kernel $K$ on a bit.

\coremapx{sec:games}{sec:ext-games}
\begin{restatable}[\ttlgamesghz]{proposition}{propgamesghz}\label{prop:games-ghz}
In the GHZ game, for every kernel $K$ on Bob's bit, $\VP{A}(K)=\VP{I}(K)=1-\delta(K)/4$; for $K_p$, both equal $(1+p)/2$. The
AI predictor wins surely only if $\delta(K)=0$, and within $K_p$ only at $p=1$.
\end{restatable}

\begin{proof}[Proof sketch]
Split the kernel into a common part of mass $\delta(K)$, worth at most the classical $\tfrac34$, and the rest, worth at
most $1$. Equality: with Bob and Charlie answering $0$, Alice answers $1$ when $x=1$ and her best guess of $y$ when
$x=0$; with Bob answering $y$ and Charlie $0$, Alice answers $0$ when $x=0$ and the complement of her guess of $b$ when
$x=1$. Full proof in \cref{app:games-ghz}.
\end{proof}

\noindent As in CHSH, an AI predictor of one partner moves the classical loss into the rounds where the forecast is
wrong, and only a perfect forecast matches the GHZ state, which loses no round. A perfect forecast of Bob's input is
the one bit of communication with which Broadbent and M\'ethot win the GHZ game surely~\citep[Thm.~5]{S:BroadbentMethot2006}.

\section{Is there one accuracy for every game?}\label{sec:univ}

The matching accuracy depends on the game (\cref{S-sec:games}). We now ask for one accuracy that works in every game on
given alphabets. On fixed finite alphabets, the correlations an AI predictor can produce form the
\emph{predictive polytope} $\cA^j(K)$, the convex hull of
\begin{equation}\label{eq:univ-Aj}
P(a,b\mid x,y)=\sum_zK(z\mid t)\,\ind{a=f(x,z)}\,\ind{b=g(y)},\qquad t=g(y)\ (j=\mathrm A),\quad t=y\ (j=\mathrm I),
\end{equation}
over fixed plans $(f,g)$. It contains the classical correlations and, for an informative forecast, also signaling
ones.

\begin{restatable}[\ttlunivinclusion]{theorem}{thmunivinclusion}\label{thm:univ-inclusion}
Fix finite alphabets, a kernel $K$ and a state $\rho$. The AI predictor matches or beats $\rho$ in every common-payoff
game on these alphabets, $\VP{j}(G,K)\ge \VQ(G,\rho)$ for all $G$, if and only if
$\Qset(\rho)\subseteq\cA^j(K)$. The same holds with $\Qset(\rho)$ replaced by any set of correlations.
\end{restatable}

\noindent Proof in \cref{app:univ-incl}. This is the separating-hyperplane theorem in game form: every linear
functional on normalized correlations is a positive multiple of some $L_G$ with $u\in[0,1]$, plus a constant. It is the
usual statement that a point lies in a polytope if and only if it satisfies every valid inequality, read as games (see,
e.g., the review of Brunner et al.~\citep{S:brunner2014}); we state it because the rest of this section uses it.

\noindent On CHSH alphabets with a binary symmetric input kernel, $\cA^{\mathrm I}(\Kp)$ is, with the parties' roles
exchanged, the local polytope whose vertices and facets Sengupta and Wooltorton describe~\citep{S:SenguptaWooltorton2026}; we
use it only through \cref{thm:univ-inclusion}. For the symmetric family, with the matching accuracy $p^j_c(G,\rho)$ of
a game as in \cref{eq:games-pc}, the accuracy that works in every game is
\begin{equation}\label{eq:univ-thresholds}
p^j_*(\rho)=\inf\bigl\{p\in[\tfrac1m,1]:\ \Qset(\rho)\subseteq\cA^j(\Kp)\bigr\},\qquad\inf\emptyset=+\infty .
\end{equation}

\begin{restatable}[\ttlunivthreshold]{corollary}{corunivthreshold}\label{cor:univ-threshold}
On fixed alphabets, $p^j_*(\rho)=\sup_Gp^j_c(G,\rho)$, the supremum over all common-payoff games on these alphabets.
\end{restatable}

\noindent Proof in \cref{app:univ-thr}; it uses that $p\mapsto \VP{j}(G,\Kp)$ is nondecreasing, and that the
polytopes $\cA^j(\Kp)$ grow with $p$, since $\Kp$ is a garbling of $K_{p'}$ for $p\le p'$
(\cref{prop:gen-likelihood}(b)).

\noindent Matching the Bell pair's winning probability is easier than reproducing its correlation. Let $c=\cos^2\frac\pi8$
and let $P_2$ be the correlation of a Bell pair with Tsirelson's measurements,
\begin{equation}\label{eq:univ-P2}
P_2(a,b\mid x,y)=\begin{cases}c/2,& a\oplus b=xy,\\ (1-c)/2,& \text{otherwise.}\end{cases}
\end{equation}

\begin{restatable}[\ttlunivcorr]{proposition}{propunivcorr}\label{prop:univ-corr}
On CHSH alphabets, with the binary symmetric kernel,
\begin{equation}\label{eq:univ-corr}
P_2\in\cA^{\mathrm A}(\Kp)\iff p\ge\frac{3-\sqrt2}2\approx0.7929,\qquad
P_2\in\cA^{\mathrm I}(\Kp)\iff p\ge\frac1{\sqrt2}.
\end{equation}
For every $\tfrac12\le p_1<(3-\sqrt2)/2$, the CHSH game in which Alice's bit is $1$ with probability $2(1-p_1)/(3-2p_1)$ (Bob's bit
fair) has the action-predictor value $(2-p_1)/(3-2p_1)<c$ at every $p\le p_1$, equal to its classical value: there one
Bell pair beats the action predictor, which adds nothing.
\end{restatable}

\noindent Proof in \cref{app:univ-more}. For the action predictor the proof rests on one inequality valid on all of
$\cA^{\mathrm A}(\Kp)$, a CHSH game with Alice's input biased. So in case~1 an AI predictor that matches the Bell pair's
winning probability at $p=1/\sqrt2$ reproduces its correlation only from $p=(3-\sqrt2)/2$ on, while in case~2 the two
thresholds coincide.

\noindent In CHSH, $p^j_c=1/\sqrt2$ for the Bell pair $\Phi^+$. The next result shows that no accuracy below $1$ of the symmetric kernel
works in every game, already on CHSH alphabets. The witnesses are CHSH games with a lopsided referee: in the biased CHSH
game $G_q$ Bob's bit is $1$ with probability $q$, and the matching accuracy is $\sqrt{q^2+(1-q)^2}$, which tends to
$1$ as $q\to0$ (\cref{thm:games-biased}).

\begin{restatable}[\ttlunivpstar]{corollary}{corunivpstar}\label{cor:univ-pstar}
On two inputs and two answers per player, $p^{\mathrm A}_*(\Phi^+)=p^{\mathrm I}_*(\Phi^+)=1$. More precisely: for every
$\tfrac12\le p<1$ the biased CHSH game with $q=1-p$ has
\begin{equation}\label{eq:univ-witness}
\VP{A}(G_{1-p},\Kp)=\VP{I}(G_{1-p},\Kp)=\frac{1+p}2\ <\ \frac{1+\sqrt{p^2+(1-p)^2}}2=\VQ(G_{1-p},\Phi^+),
\end{equation}
while a perfect AI predictor of either target reproduces every correlation of $\Phi^+$.
\end{restatable}

\noindent Proof in \cref{app:univ-thr}. The input half is close to a result of Sengupta and
Wooltorton~\citep{S:SenguptaWooltorton2026}. With the parties' roles exchanged, they let a binary symmetric channel carry
a noisy copy of one party's input to the other, and show that quantum correlations leave the resulting local set at
every accuracy below $1$: for each such channel they give a tilted CHSH facet of that set that a partially entangled
two-qubit state violates~\citep[Prop.~1 and the discussion after it]{S:SenguptaWooltorton2026}. That local set is $\cA^{\mathrm I}(\Kp)$, so by
\cref{thm:univ-inclusion} their result already gives, for every $p<1$, a state and a common-payoff game on CHSH
alphabets in which the input predictor falls short. They also relate such a channel to measurement-dependent models,
in which an arbitrarily small amount of measurement independence suffices to show nonlocality~\citep{S:putz2014}:
nonlocality persists under incomplete information about the inputs. What \cref{cor:univ-pstar} adds is explicit
common-payoff witnesses, the biased CHSH games $G_{1-p}$, won better by one maximally entangled pair; the exact
matching accuracy in each of them (\cref{thm:games-biased}); and the same statement for a forecast of the answer. That
a perfect forecast of either target reproduces every correlation on these alphabets is known: for a forecast of the
input it is communication of the input, which reproduces every no-signaling correlation~\citep[Sec.~II]{S:brask2017},
and for a forecast of the answer it is the observation of Brask and Chaves for communication of
outputs~\citep[Sec.~IV]{S:brask2017}, also noted by Vieira et al.~\citep{S:Vieira2025outcome}.
The action half at $p=1$ rests on the vertex description of the no-signaling polytope by Barrett, Linden,
Massar, Pironio, Popescu and Roberts~\citep{S:barrett2005}: a PR box is reproduced when Bob answers $b=y\oplus\lambda$ with
a shared fair bit $\lambda$, and Alice, reading $b$, recovers $y$. Why does a symmetric forecast fail in $G_q$? It is
useless until it beats the prior, $p>1-q$, while the Bell pair keeps a small advantage for every $q>0$. What the biased
games price is not accuracy but the chance that a forecast rules Bob's input out.

\begin{restatable}[\ttlunivexclude]{lemma}{lemunivexclude}\label{lem:univ-exclude}
Let $K$ be an input kernel on Bob's bit, and $0<q\le\tfrac12$.
\begin{enumerate}[label=(\alph*)]
\item If no forecast rules out $y=0$ (that is, $K(z\mid1)>0$ implies $K(z\mid0)>0$), let
$\mathrm{LR}(K)=\max_{z:\,K(z\mid0)>0}K(z\mid1)/K(z\mid0)$. Then $\VP{I}(G_q,K)=\VC(G_q)<\VQ(G_q)$
for every $q\le1/(1+\mathrm{LR}(K))$.
\item Let $e_1$ be the probability, given $y=1$, of a forecast that rules out $y=0$, and $e_0$ the mirror quantity.
Then $\VP{I}(G_q,K)\ge\tfrac12\bigl(2-q+q\,e_1\bigr)$, and if $\min\{e_0,e_1\}\ge\sqrt2-1$, the AI predictor
matches the Bell pair in every one-sided biased CHSH game, $q\in(0,1)$.
\end{enumerate}
\end{restatable}

\noindent Proof in \cref{app:univ-exclude}. The symmetric kernel with $p<1$ never rules an input out, and $\mathrm{LR}(\Kp)=p/(1-p)$; that is
\cref{cor:univ-pstar} again. A forecast that sometimes rules an input out does
better.

\begin{restatable}[\ttlunivbiased]{proposition}{propunivbiased}\label{prop:univ-erasure-biased}
Let $E_\eta$ reveal Bob's bit with probability $\eta$ and otherwise show a flag. In $G_q$, $0<q\le\tfrac12$, for either target,
\begin{equation}\label{eq:univ-erasure-biased}
\VP{j}(G_q,E_\eta)=\frac{1+\eta+(1-q)(1-\eta)}2 ,
\end{equation}
which matches the Bell pair if and only if
\begin{equation}\label{eq:univ-etaq}
\eta\ \ge\ \eta_q=\frac{\sqrt{q^2+(1-q)^2}-(1-q)}{q}.
\end{equation}
$\eta_q$ increases from $0$ to $\sqrt2-1$ at $q=\tfrac12$. So the erasure $E_{\sqrt2-1}$, with common mass $2-\sqrt2$, matches the Bell pair in every one-sided biased CHSH game, $0<q<1$, for
either target.
\end{restatable}

\noindent Proof in \cref{app:univ-exclude}. So, on CHSH alphabets and in the biased family, no accuracy short of $1$ suffices for a symmetric forecast,
but a forecast that speaks only a fraction $\sqrt2-1\approx0.414$ of the time and is then always right does.

\section{AI predictor plus Bell pairs beyond CHSH}\label{sec:qb}

In CHSH a Bell pair adds nothing to an action predictor of accuracy $p\ge1/\sqrt2$ (\cref{thm:both1}) and adds at every
$p<1$ to an input predictor (\cref{thm:both2}); with a confidence-aware predictor it can add even in case~1
(\cref{sec:conf}). We first state what holds in every game, then turn to particular games.

\begin{restatable}[\ttlqbreduction]{proposition}{propqbreduction}\label{prop:qb-reduction}
Write $\tilde P(a,b\mid (x,z),y)=\Tr[\rho(E^a_{xz}\otimes F^b_y)]$, a correlation of $\rho$ in the Bell scenario where
Alice's input is the pair $(x,z)$.
\begin{enumerate}[label=(\alph*)]
\item With an input predictor, $\VPQ{I}(G,K,\rho)=\VQ(G',\rho)$ for the ordinary game $G'$ with Alice's
input $(x,z)$, prior $\mu'((x,z),y)=\mu(x,y)K(z\mid y)$ and payoff $u$. If $G$ is an XOR game, so is $G'$, and
$\VPQ{I}(G,K)$ is the value of a Tsirelson vector program~\citep{S:tsirelson1980,S:cleve2004}.
\item With an action predictor, $\VPQ{A}(G,K,\rho)$ is the maximum over $\tilde P\in\Qset(\rho)$, in the same
scenario, of the linear functional
\begin{equation}\label{eq:qb-action}
\sum_{x,y,z,a,b}\mu(x,y)\,K(z\mid b)\,u(x,y,a,b)\,\tilde P\bigl(a,b\mid (x,z),y\bigr),
\end{equation}
whose weights depend on Bob's answer $b$. It equals $|Z|\,\VQ(G'',\rho)$ for the ordinary game $G''$
with Alice's input $(x,z)$, uniform $z$, prior $\mu(x,y)/|Z|$ and payoff $K(z\mid b)\,u(x,y,a,b)\in[0,1]$: the forecast
enters through the payoff, not the prior. If $G$ is an XOR game, $G''$ is in general not one, so Tsirelson's vector
program does not apply directly.
\end{enumerate}
\end{restatable}

\noindent Proof in \cref{app:qb}. Part (b) is close to the instrumental scenario, where one party's outcome selects the other's
measurement~\citep{S:VanHimbeeck2019}, and to Bell scenarios with communication of outputs~\citep{S:brask2017,S:chaves2015};
here the outcome reaches Alice only through the fixed kernel $K$. Upper bounds on \cref{eq:qb-action} come from the
NPA hierarchy~\citep{S:npa2007,S:npa2008}; we call its outputs numerical upper bounds.

\begin{restatable}[\ttlqbconvex]{proposition}{propqbconvex}\label{prop:qb-convex}
Let $j\in\{\mathrm A,\mathrm I\}$.
\begin{enumerate}[label=(\alph*)]
\item $\VPQ{j}(G,K,\rho)$ and $\VPQ{j}(G,K)$ are convex in $K$, and decrease under garbling (\cref{eq:gen-garbling}).
\item With $\delta=\delta(K)$ and $\mathrm{id}$ the perfect kernel,
\begin{equation}\label{eq:qb-mass}
\VPQ{j}(G,K,\rho)\ \le\ \delta\,\VQ(G,\rho)+(1-\delta)\,\VPQ{j}(G,\mathrm{id},\rho)\ \le\
\delta\,\VQ(G,\rho)+1-\delta ,
\end{equation}
and $\VPQ{I}(G,\mathrm{id},\rho)=\VP{I}(G,\mathrm{id})$: with a perfect input
predictor a state adds nothing.
\item Let $p\mapsto K_p$ be affine on $[p_0,1]$, with $\VP{j}(G,K_p)$ affine on $[p_0,1]$ and
$\VPQ{j}(G,K_1)=\VP{j}(G,K_1)$ (for an input predictor this holds whenever $K_1$ reveals Bob's input, as $\Kp$ at $p=1$
does, by (b)). Then the accuracies at
which some state adds value, $\{p:\VPQ{j}(G,K_p)>\VP{j}(G,K_p)\}$, form an initial segment of $[p_0,1]$ that does not
contain $1$.
\item Let $p\mapsto K_p$ be affine on $[p_0,1]$ with $K_{p_0}$ having identical rows, and let $p_c\in(p_0,1)$ satisfy
$\VP{j}(G,K_{p_c})=\VQ(G)$, with $\VP{j}(G,K_p)$ affine on $[p_c,1]$ (it need not be affine on $[p_0,p_c]$) and
$\VPQ{j}(G,K_1)=\VP{j}(G,K_1)$. Then the \emph{max law}
\begin{equation}\label{eq:qb-maxlaw}
\VPQ{j}(G,K_p)=\max\bigl\{\VQ(G),\,\VP{j}(G,K_p)\bigr\}\qquad\text{for all }p\in[p_0,1]
\end{equation}
holds if and only if it holds at the single point $p_c$, that is, $\VPQ{j}(G,K_{p_c})=\VQ(G)$.
\end{enumerate}
\end{restatable}

\noindent Proof in \cref{app:qb}. The bound \eqref{eq:qb-mass} is far from tight for the symmetric kernel: in CHSH at $p=0.8$ it gives
$0.9414$, while the exact values are $0.9$ in case~1 and $0.9123$ in case~2 (\cref{thm:both1,thm:both2};
\cref{app:numerics}). It is attained, in case~2, by the flagged predictor of the same common mass, whose value is
$\eta+(1-\eta)\VQ$ (\cref{cor:conf-erasure}; checked in the same function). Part (c) is the
shape of both CHSH cases: in case~1 a Bell pair adds exactly on $[\tfrac12,1/\sqrt2)$, in case~2 on $[\tfrac12,1)$. In
CHSH case~1 the max law is \cref{thm:both1}; by (d) it already follows from the value at $p=1/\sqrt2$. In one-sided biased CHSH (Alice's bit fair) the max law holds for every $q\in(0,1)$ and
every $p\in[\tfrac12,1]$ (\cref{prop:qb-biased-action}). For the chained games, (d) reduces it for the action predictor
to one accuracy; we have not proved it there.

\begin{remark}[numerical observations]\label{rem:qb-computed}
NPA upper bounds (level $1+AB$; numerical, without dual certificates) and explicit strategies
(\cref{app:numerics}) indicate the following. (i) For the binary symmetric
action predictor the max law \eqref{eq:qb-maxlaw} holds to solver tolerance in $C_3$, $C_4$, $C_5$ and in $80$ random
XOR games with binary answers (in $G_q$ it is proved in \cref{prop:qb-biased-action}; the NPA bounds at $q=0.1,0.25,0.4$
agree); a search over $40{,}000$ such games found the exception of
\cref{prop:games-xor-synergy}, which we prove below. (ii) For an input predictor the game stays an XOR game
(\cref{prop:qb-reduction}(a)), so its value with any state is Tsirelson's vector program; in $C_3$ at $p=0.7$ with the
ternary symmetric forecast, Bob's three unit vectors in $\mathbb R^3$, realized on one Bell pair with Alice's best
reply, give $0.957858$ (the NPA bound agrees), against $0.933013$ for the Bell pair and $0.925$ for the AI predictor;
in $G_q$ the gain is proved for every $\tfrac12<p<1$ (\cref{cor:qb-biased-input}).
\end{remark}

\paragraph{With Bell pairs as well: game by game.}
In the magic square (with two Bell pairs) and the GHZ game (with a GHZ state) a perfect quantum strategy exists, so an
AI predictor added to it changes nothing: the value is $1$; what a single Bell pair adds in the magic square is open
(\cref{sec:scope}). In biased CHSH both predictors behave as in CHSH.

\coremapx{sec:games}{sec:ext-games}
\begin{restatable}[\ttlqbbiasedinput]{corollary}{corqbbiasedinput}\label{cor:qb-biased-input}
In $G_q$, $0<q<1$, with an AI predictor of Bob's bit with any kernel $K$ plus any shared state (any dimension, in the tensor-product and in the commuting-operator model), the best
winning probability is
\begin{equation}\label{eq:qb-biased-input}
\VPQ{I}(G_q,K)=\frac12+\frac12\sum_z\sqrt{(1-q)^2K(z\mid0)^2+q^2K(z\mid1)^2},
\end{equation}
reached with one Bell pair on which Bob measures $Z$ and $X$. It exceeds $\VP{I}(G_q,K)$ exactly when some signal has
positive likelihood under both of Bob's bits; for $K_p$ with $\tfrac12<p<1$ it exceeds both $\VQ(G_q)$ and
$\VP{I}(G_q,K_p)$.
\end{restatable}

\noindent Proof in \cref{app:games-qb}: for $q=\tfrac12$ this is \cref{thm:conf-input}, and the proof is the same with
Bob's bit weighted by its prior. For the action predictor the operator proof of \cref{thm:both1} does not carry over to
$G_q$ as it stands, but the same steps, with Bob's two observables weighted by their prior and one term more, prove the
max law there at every bias and every accuracy, with the threshold of \cref{thm:games-biased}.

\coremapx{sec:games}{sec:ext-games}
\begin{restatable}[\ttlqbbiasedaction]{proposition}{propqbbiasedaction}\label{prop:qb-biased-action}
In $G_q$, $0<q<1$, with the binary symmetric AI predictor of Bob's answer of accuracy $p\in[\tfrac12,1]$ and any shared
state (any dimension, any measurements, shared coins, in the tensor-product and in the commuting-operator model), the
best winning probability is
\begin{equation}\label{eq:qb-biased-action}
\VPQ{A}(G_q,K_p)=\frac{1+\max\{p,\,\sigma_q\}}{2}=\max\bigl\{\VQ(G_q),\ \VP{A}(G_q,K_p)\bigr\},\qquad
\sigma_q=\sqrt{q^2+(1-q)^2}.
\end{equation}
The first term is reached by one Bell pair with Alice ignoring the forecast, the second by the classical plan of
\cref{thm:games-biased}. A shared state adds to the AI predictor exactly when $p<\sigma_q$, the matching accuracy of
\cref{thm:games-biased}.
\end{restatable}

\noindent Proof in \cref{app:games-qb}. The proof follows \cref{thm:both1} with Bob's two observables weighted by
their prior, $U=(1-q)B_0+qB_1$ and $V=(1-q)B_0-qB_1$. One step is
not in CHSH: when $q\ne\tfrac12$ Alice's own marginal at $x=1$ enters the winning probability, through a term
$c(1-2q)$ with $c=2p-1$, and it is absorbed because $|V|\ge|1-2q|$ once Bob's measurements are made sharp by a Naimark
dilation. In the reduction of \cref{prop:qb-convex}(d) the max law needed only the value at $p=\sigma_q$;
\cref{prop:qb-biased-action} proves it directly at every $p$. (Born-rule tests on random states and measurements in
local dimensions $2$ to $4$ on both sides of $p=\sigma_q$, and NPA upper bounds at six $(q,p)$.)
In the chained games $C_n$ the max law is open
(\cref{prop:qb-convex}); NPA upper bounds agree with it at the accuracies we tested (\cref{rem:qb-computed}). The max
law is not a general law, already among binary-input XOR games.

\coremap{sec:c-collide}
\begin{restatable}[\ttlgamessynergy]{proposition}{propgamessynergy}\label{prop:games-xor-synergy}
Let $G^\ast$ be the XOR game with four inputs for Alice and two for Bob whose weights $w_{xy}=\mu(x,y)(-1)^{\tau(x,y)}$
are, in units of $10^{-6}$,
\begin{equation}\label{eq:games-wstar}
(w_{x0},w_{x1})_{x=0}^{3}=(-260459,-51662),\ (200379,37137),\ (239919,-142369),\ (-35906,-32169),
\end{equation}
and let $p=0.840556$. With an AI predictor of Bob's answer and one Bell pair the team wins with probability at least
$0.9023896$ (\cref{eq:games-synergy-sk} with Bob's Bloch vectors $(1,0)$ and $(-\tfrac35,\tfrac45)$), while
\begin{equation}\label{eq:games-synergy}
\VP{A}(G^\ast,K_p)=0.902243029\ (\text{an exact rational, rounded to $9$ digits}),\qquad \VQ(G^\ast)\le0.898655 .
\end{equation}
So the Bell pair and the AI predictor together beat both alone, by at least $1.46\times10^{-4}$: the max law \cref{eq:qb-maxlaw}, which holds in CHSH and in every one-sided biased CHSH game
(\cref{thm:both1,prop:qb-biased-action}), fails in this game.
\end{restatable}

\begin{proof}[Proof sketch]
With a Bell pair and Bob's two measurements at Bloch vectors $r_0,r_1$, Alice's best reply gives the winning probability
\begin{equation}\label{eq:games-synergy-sk}
\frac12+\frac12\sum_x\max\bigl\{|w_{x0}r_0+w_{x1}r_1|,\ (2p-1)\,|w_{x0}+w_{x1}|\bigr\}:
\end{equation}
at each of her inputs she uses either the qubits or the forecast. In CHSH on a Bell pair a right angle or a straight
one is optimal (\cref{thm:both1}); here an angle in between, with cosine $-\tfrac35$, beats both. The other two numbers
are exact: \cref{thm:games-xor} and a
tangent-line bound on the concave function of \cref{lem:games-xor-vq}. Full proof in \cref{app:games-qb}.
\end{proof}

\noindent The gain is small, and it is exact: the classical value is a rational number, the quantum value is
bounded above in closed form, and the strategy is explicit (\cref{app:numerics}; the NPA upper bound for the
combination, $0.902394$, is numerical). In this strategy Alice reads the forecast at her last input, where Bob's two weights are
nearly equal, and uses the qubits at the other three; one choice of Bob's measurements serves both. With Bob's two
measurements opposite, the same formula gives exactly $\VP{A}(G^\ast,K_p)$.

\paragraph{A forecast of the answer that is worth nothing.} With a perfect forecast of the answer the CHSH team wins
surely. One relabeling of Bob's outcome, of the kind Vieira et al.\ use to compare outcome communication with
nonlocality~\citep{S:Vieira2025outcome}, takes all of that away while keeping the quantum value.

\coremap{prop:c-relabel}
\begin{restatable}[\ttlqbrelabel]{proposition}{propqbrelabel}\label{prop:qb-relabel}
Let $G_h$ be the XOR game in which Alice gets a fair bit $x$, Bob gets two fair bits $(y,h)$, all independent, and the
team wins when $a\oplus b=xy\oplus h$.
\begin{enumerate}[label=(\alph*),nosep,leftmargin=*]
\item $\VC(G_h)=\tfrac34$ and $\VQ(G_h)=\tfrac{2+\sqrt2}4$, reached by one Bell pair on which Bob
uses Tsirelson's CHSH measurement for $y$ and flips his answer when $h=1$.
\item For every action kernel $K$, the perfect one ($z=b$) included,
\begin{equation}\label{eq:qb-relabel}
\VP{A}(G_h,K)=\tfrac34=\VC(G_h),\qquad \VPQ{A}(G_h,K)=\tfrac{2+\sqrt2}4=\VQ(G_h),
\end{equation}
the second with any shared state, in the tensor-product and in the commuting-operator model: a forecast of Bob's
answer, however accurate, adds nothing alone and nothing to a shared state.
\item A perfect input predictor wins surely: $\VP{I}(G_h,\mathrm{id})=1$.
\end{enumerate}
\end{restatable}

\noindent Proof in \cref{app:games-qb}. Bob's answer reaches Alice, but the payoff asks her to match $b\oplus h$, and
$h$ masks it as a one-time pad: the winning probability depends on Alice's two observables at each $x$ only through
their average, as if she had no forecast. So accuracy alone does not decide what a forecast of the answer is worth: at
accuracy $1$ it wins CHSH surely and is worth nothing in $G_h$; what it reveals, given the structure of the game,
decides. (Exhaustive enumeration of the $256$ deterministic pairs, $300$ random kernels and NPA, and a
separate check on $100$ random kernels.)

\section{Extended related work}\label{S-sec:related}

\paragraph{Sequential and instrumental structures.} In case~1, realized in sequence, Bob measures first, the predictor
reads his outcome through a noisy channel, and Alice chooses her measurement from her own bit and the forecast. A
second party whose setting is fixed by the first party's outcome is the instrumental scenario, whose quantum violations
Van Himbeeck, Brask, Pironio, Ramanathan, Sainz and Wolfe relate to Bell scenarios such as CHSH~\citep{S:VanHimbeeck2019};
our case~1 adds noise on the outcome and keeps an independent input for the receiving party. Moreno, Nery, Palhares and
Chaves~\citep{S:moreno2020} link multistage games of incomplete information to Bell scenarios in which measurement outcomes
are communicated, perfectly, to later players, and study the equilibria that quantum correlations reach. Our case~1 is
such a scenario with the outcome passed through a noisy channel of fixed accuracy, and we ask for its value and compare
it with a forecast of the input.

\paragraph{Communication, signaling and measurement dependence.} Read as a channel, the forecast places our games among
Bell scenarios with communication. Toner and Bacon, Bacon and Toner, Pironio, Maxwell and Chitambar, and Zambrini
Cruzeiro and Gisin ask how much classical communication reproduces quantum or no-signaling correlations, or which Bell
inequalities hold with it~\citep{S:toner2003,S:bacon2003,S:pironio2003,S:maxwell2014,S:zambrini2019}. Paw{\l}owski et al.\ show
that a CHSH violation needs, in one lab, information about both the distant setting and its
outcome~\citep{S:pawlowski2010setting}; Chaves, Kueng, Brask and Gross measure the least causal influence a given CHSH
violation needs~\citep{S:chaves2015}; Brask and Chaves treat communication of inputs and of outputs~\citep{S:brask2017}.
A perfect forecast of Bob's answer is outcome communication: Bob's outcome reaches Alice before she answers. Brask and
Chaves show that communication of outputs simulates every no-signaling correlation with uniform marginals whenever the
sender has at least as many outputs as inputs~\citep[Sec.~IV]{S:brask2017}; with the vertices of Barrett et
al.~\citep{S:barrett2005} it simulates every no-signaling correlation on two inputs and two answers; this is the perfect-predictor end of \cref{cor:univ-pstar}. Vieira, de Gois,
Lauand, Porto, Designolle and Quintino ask whether outcome communication can explain Bell
nonlocality~\citep{S:Vieira2025outcome}. For a no-signaling behavior in which the sender's outcomes are binary and one of
the sender's measurements is deterministic, a local model with outcome communication gives one without
communication~\citep[Thm.~1]{S:Vieira2025outcome}; so for qubit--qudit states and projective measurements, outcome
communication explains the correlations only when a local model already exists, while on restricted sets of
measurements it can do more. They ask whether the same holds whenever every measurement of the sender comes with an
antipodal partner, its outcome relabeled~\citep[Open Question~1]{S:Vieira2025outcome}, and support it with a proof for
two-qubit states with maximally mixed marginals and rank-one projective measurements~\citep[App.~B]{S:Vieira2025outcome}
and with numerical checks. With the parties' roles exchanged, \cref{prop:qb-relabel} is a game of this kind: the
payoff pairs Bob's inputs, each with a partner whose winning condition is the same with his answer flipped, so that
his optimal measurements come in antipodal pairs (Bob is free to choose any), and even a perfect action predictor is
worth only the classical value. This concerns the value of one game, not local models of behaviors, so it does not
settle their question. Our questions are about values rather than models: how accurate a noisy
forecast of the outcome must be to match a given state in a given game, and what a shared state adds to it.
Sengupta and Wooltorton characterize the local polytope of the CHSH scenario when a binary channel delivers a noisy copy
of one party's input to the other, and show that quantum correlations without the channel violate a facet of it for
every channel short of a perfect one, so that nonlocality, and device-independent randomness, persist under incomplete
information about the inputs~\citep{S:SenguptaWooltorton2026}. With the parties' roles exchanged, their one-way symmetric local set is the set
of classical correlations of our case~2; we ask instead for winning values, compare with a forecast of the answer, and
combine the forecast with a shared state. A forecast of the input also relaxes measurement independence: Hall, Barrett
and Gisin, and P\"utz and co-authors quantify how much relaxation reproduces quantum correlations or still allows
nonlocality to be shown~\citep{S:hall2010local,S:hall2011relaxed,S:barrett2011,S:putz2014,S:PutzGisin2016}, and Kofler, Paterek
and Brukner bound the CHSH value when the settings are not free in a fraction of the runs~\citep{S:kofler2006freedom}.
There the relaxation is measured as a fraction of runs, a distance or a number of bits; here it is a channel of fixed
accuracy, and we ask how it combines with a Bell pair.

\paragraph{Entanglement beside a noisy classical channel.} In one use of a noisy classical channel, shared entanglement
can raise the probability of sending one bit correctly, as Prevedel, Lu, Matthews, Kaltenbaek and Resch
demonstrated~\citep{S:prevedel2011}; Hemenway, Miller, Shi and Wootters characterize the optimal entanglement-assisted
protocols and bound the gain~\citep{S:Hemenway2013}; Frenkel and Weiner show that entanglement raises the
success probability of a one-way task done with one use of a noiseless classical channel~\citep{S:FrenkelWeiner2022}. So
the absence of a gain past $p=1/\sqrt2$ in \cref{thm:both1} is a
property of this game and this information structure, not a general fact about noisy information and entanglement; the
input predictor in the same game (\cref{thm:both2}) is an example. Cubitt, Leung, Matthews and Winter show that
entanglement can increase the number of messages a classical channel sends with zero error in one
use~\citep{S:cubitt2010}, and Matthews gives a linear program for the finite-block-length converse with no-signaling
assistance~\citep{S:matthews2012}; Buhrman, Cleve, Massar and de Wolf survey how entanglement and communication trade
off~\citep{S:buhrman2010}. On entanglement with weak cross-talk see Silman, Pironio and Massar~\citep{S:silman2013}.

\paragraph{Noisy entanglement.} Kundu and Lalonde bound the CHSH value when the players share arbitrarily many copies of
a noisy EPR pair, under depolarizing, unital, biased reset and erasure noise, with no assumption on the
measurements~\citep{S:KunduLalonde2026}. Fu, Qin,
Xu and Yao study CHSH and the magic square with many copies of a noisy state~\citep{S:Fu2025Noise}. \Cref{prop:werner} is
about a different situation: one copy of a Werner state per round, local measurements and ancillas, together with a
predictor. We do not address the many-copy question.

\paragraph{Modeling the partner, and information structures.} The predictor stands for a model of the partner of the
kind studied in multi-agent learning and opponent
modeling~\citep{S:AlbrechtStone2018,S:NashedZilberstein2022,S:He2016Opponent,S:Rabinowitz2018ToM,S:Foerster2018LOLA}; we require no
particular learning method or architecture. Comparing predictors by their likelihoods is Blackwell's comparison of
experiments~\citep{S:blackwell1953}, and Bergemann and Morris compare information structures in games through Bayes
correlated equilibrium~\citep{S:BergemannMorris2016}; we use these ideas as background (\cref{prop:gen-likelihood}), not as
sources of our results. The action predictor is a nonclassical information structure in the sense of team decision
theory~\citep{S:marschak1972,S:witsenhausen1968,S:radner1962}. Under \cref{ass:fixed}, case~1 is a game in which the
second mover observes the first mover's payoff-relevant action through a noisy channel, as in the literature on
imperfectly observable commitment~\citep{S:Bagwell1995,S:vanDammeHurkens1997}, here with a common payoff. Bagwell shows
that, without private information, any noise in the observation makes it worthless in pure strategies; here Bob's
answer carries his private bit, so a pure plan of Bob's is informative on the path, and the revealing plan of
\cref{thm:bob1} is a pure equilibrium worth $(1+p)/2>\tfrac34$. Case~1 is therefore a common-interest signaling game
through a noisy channel rather than a commitment game; Blume, Board and Kawamura study such noise in sender--receiver
games with conflicting interests~\citep{S:BlumeBoardKawamura2007}. The action predictor is a noisy private observation of Bob's action, in the sense of the
monitoring structures of repeated games. \Cref{thm:bob1}
is the signaling incentive of a nonclassical team information structure~\citep{S:HoChu1972}. On Bell nonlocality and Bayesian games, the setting of our
equilibria, see Brunner and Linden~\citep{S:brunner2013bayesian}; on games with conflicting interests, Pappa et
al.~\citep{S:pappa2015conflicting} and Abbott, Mhalla and Pocreau~\citep{S:AbbottMhallaPocreau2024}. A comparison with learned
entangled strategies would not be fair: they learn a strategy for a fixed resource, while we compare two resources in
one game.

\paragraph{Other games.} Part~II uses the chained Bell inequalities of Pearle and of Braunstein and
Caves~\citep{S:pearle1970,S:braunstein1990}, with the quantum values of Wehner~\citep{S:wehner2006}; biased CHSH from Lawson,
Linden and Popescu~\citep{S:lawson2010}; the magic square of Mermin and Peres~\citep{S:mermin1990,S:peres1990} in the game form
of Aravind~\citep{S:aravind2002,S:aravind2004} and Brassard, Broadbent and Tapp~\citep{S:BrassardBroadbentTapp2005}, with the
measured win rate~\citep{S:science2026}; and the GHZ
argument~\citep{S:ghsz1990,S:mermin1990ghz} in its game form~\citep{S:mermin1990ajp,S:BrassardBroadbentTapp2005}. One bit of communication wins
the magic square and the GHZ game surely, as Broadbent and M\'ethot show~\citep[Thms.~1 and~5]{S:BroadbentMethot2006}; in our terms
these are end points of the predictors in those games: in the GHZ game a perfect forecast of one partner's input, and in
the magic square a coarse forecast that only says whether the partner's input is a given one. The common mass of a kernel is Doeblin's
coefficient~\citep{S:doeblin1940,S:MakurSingh2024}, and the factorization behind \cref{thm:worth-mass} is that of B\'eguinot
et al.~\citep{S:Beguinot2024Doeblin}; the no-signaling vertices are those of Barrett et al.~\citep{S:barrett2005}; the local part
of a Werner state is in the sense of Elitzur, Popescu and Rohrlich~\citep{S:elitzur1992}; and local models of Werner states
are from Hirsch et al.\ and Designolle et al.~\citep{S:hirsch2017,S:designolle2023}.

\section{Scope and open problems}\label{sec:scope}

\paragraph{Scope.} The results hold for the stated model: the predictor is a kernel from its target to the forecast,
fixed whatever plan Bob uses, and Alice receives only the forecast (\cref{ass:fixed}). The equilibrium
statement of \cref{thm:bob1}(b) is for a predictor held fixed under deviations; a twin that adapts to a deviation
changes the deviation payoffs. The predictor's accuracy on a quantum answer is granted, not
derived (\cref{rem:mod-quantum}). The noisy results are for one copy of a Werner state per round. We compare winning
probabilities only, not the cost of training a predictor or of making and distributing Bell pairs.

\paragraph{Open problems.}
\begin{enumerate}[label=(\roman*),nosep,leftmargin=*]
\item The value of a forecast of the answer plus a shared state in CHSH when the predictor's kernel is not
flip-symmetric: \cref{prop:conf-anychannel} gives an upper bound, and the NPA hierarchy indicates that for the
Z-channel no state reaches it; the value with a fixed,
partially entangled state, for which we have explicit strategies only (\cref{rem:side-partial}); and the optimal
quantum strategies of \cref{thm:both1} up to local isometries.
\item The same value beyond CHSH: whether a forecast of the answer plus a Bell pair gives only the larger of the two
values in the chained games, as computed (in biased CHSH this is proved in \cref{prop:qb-biased-action}), and what one
Bell pair adds in the magic square.
\item When the common-mass bound is attained, and the least accuracy $p^j_*(\rho_v)$ of \cref{eq:univ-thresholds}
that matches a Werner state in every game on the CHSH alphabets.
\item Matching the full correlation of other quantum points rather than their winning probability, beyond the Bell
pair's CHSH correlation (\cref{prop:univ-corr}).
\item Equilibria and learning with a twin that adapts to the partner's plan (a frozen or a policy-aware twin); whether
the worst equilibrium (with the predictor held fixed) is monotone in the Blackwell order of the input
predictor in every common-payoff game, and the analogous question for the action predictor; and games without a common
payoff.
\item Larger gaps between the value of a predictor with a Bell pair and the better of the two alone than the margin
of \cref{prop:games-xor-synergy}, and the value with many copies of a noisy Bell pair per round together with a
predictor.
\item The costs: the samples, computation and latency a predictor of accuracy $p$ needs, against the cost of preparing,
distributing and measuring Bell pairs. Matching winning probabilities implies nothing about this by itself.
\end{enumerate}

\qcpart{Part III\quad Proofs, model details and checks}

\section{The model: the joint laws}\label{app:mod}

\renewcommand{\ttlmodlaw}{the two joint laws are probability laws; restated}\restateshared{lem:mod-law}{\lemmodlaw*}

\begin{proof}
\step{1} \emph{Nonnegativity.} In \cref{eq:mod-claw} every factor is a probability. In \cref{eq:mod-qlaw},
$K_p(z\mid t)\ge0$, and $\Tr[\rho(E\otimes F)]\ge0$ for positive $E$ and $F$, since $E\otimes F\ge0$. In the
commuting-operator model, if $E,F\ge0$ commute, then $EF=E^{1/2}FE^{1/2}\ge0$ ($E^{1/2}$ commutes with $F$), and a
state is positive on positive operators.
\step{2} \emph{Normalization.} Fix $(x,y)$. In \cref{eq:mod-qlaw}, sum first over $a$: $\sum_aE^a_{xz}=I$ gives
$\tfrac14K_p(z\mid t)\,\omega(F^b_y)$, writing $\omega$ also for $\Tr[\rho\,\cdot\,]$. Then over $z$: $\sum_zK_p(z\mid
t)=1$ for every $t$, also in case 1, where $t=b$ is held fixed inside the sum over $z$. This leaves
$\tfrac14\omega(F^b_y)$, and $\sum_b\omega(F^b_y)=\omega(I)=1$. So the entries with this $(x,y)$ sum to $\tfrac14$, and
all entries sum to $1$. \Cref{eq:mod-claw} is the same computation, summing over $a$, $z$, $b$ and then $\lambda$.
\step{3} \emph{The sequence in case 1.} Let Bob's measurement be realized by any instrument $\{\mathcal I_b\}$ on his
system: completely positive maps whose sum is trace preserving, with $\mathcal I_b^*(I)=F^b_y$. After Bob's outcome
$b$, the AI predictor draws $z$ from $K_p(\cdot\mid b)$ and Alice measures $\{E^a_{xz}\}$ on the state
$(\mathrm{id}\otimes\mathcal I_b)(\rho)$, unnormalized. The probability of $(b,z,a)$ given $(x,y)$ is
\begin{equation}\label{eq:mod-seq}
K_p(z\mid b)\,\Tr\bigl[(E^a_{xz}\otimes I)\,(\mathrm{id}\otimes\mathcal I_b)(\rho)\bigr]
=K_p(z\mid b)\,\Tr\bigl[\rho\,(E^a_{xz}\otimes\mathcal I_b^*(I))\bigr]=K_p(z\mid b)\,\Tr\bigl[\rho\,(E^a_{xz}\otimes F^b_y)\bigr],
\end{equation}
which is $4$ times \cref{eq:mod-qlaw}. In the commuting-operator model let Bob's instrument have Kraus operators
$\{M_{b,i}\}$ in the commutant of Alice's algebra with $\sum_iM_{b,i}^*M_{b,i}=F^b_y$; then the probability is
$\sum_i\omega(M_{b,i}^*E^a_{xz}M_{b,i})=\omega\bigl(E^a_{xz}\sum_iM_{b,i}^*M_{b,i}\bigr)=\omega(E^a_{xz}F^b_y)$, since
each $M_{b,i}$ commutes with $E^a_{xz}$; the L\"uders form is the case $M_b=(F^b_y)^{1/2}$.
\end{proof}

\subsection{The digital twin}\label{app:mod-twin}

\setcounter{savethm}{\value{theorem}}\renewcommand{\ttlmodtwin}{a classical digital twin that is the AI predictor of case~1; restated}%
{\renewcommand{\thetheorem}{\getrefnumber{prop:mod-twin}}\propmodtwin*}\setcounter{theorem}{\value{savethm}}

\begin{proof}
\step{1} \emph{The four plans.} With $d$ and $k$ as in \cref{eq:mod-affine}, $d\cdot0\oplus k=g_\lambda(0)$ and
$d\cdot1\oplus k=g_\lambda(0)\oplus g_\lambda(1)\oplus g_\lambda(0)=g_\lambda(1)$, so \cref{eq:mod-affine} holds for each of the four
maps $\{0,1\}\to\{0,1\}$.

\step{2} \emph{(a)} Since $\wedge$ distributes over $\oplus$,
\begin{equation}\label{eq:mod-twin-pf1}
z\oplus b=\bigl(d\,(y\oplus e)\oplus k\bigr)\oplus\bigl(d\,y\oplus k\bigr)=d\,e .
\end{equation}
Fix $x$, $y$, $\lambda$; then $b=g_\lambda(y)$ and $d$ are fixed. If $d=1$, $z=b\oplus e$, and $e$ is independent of
$(x,y,\lambda)$ with $\Pr[e=1]=1-p$, so $\Pr[z\mid x,y,\lambda,b]=K_p(z\mid b)$. If $d=0$, $z=b=k$, a function of
$\lambda$.

\step{3} \emph{(b)} Now $z\oplus b=d\,e\oplus(1\oplus d)\,e'=:\varepsilon$. Given $(x,y,\lambda)$, $\varepsilon=e$ if
$d=1$ and $\varepsilon=e'$ if $d=0$; in both cases it is $1$ with probability $1-p$ and independent of $(x,y,\lambda)$
and of Alice's coins. Hence $\Pr[z\mid x,y,\lambda,b]=\Pr[\varepsilon=z\oplus b]=K_p(z\mid b)$, which is
\cref{eq:mod-twin-law}. Alice's answer depends only on $x$, $z$, $\lambda$ and her coins, which are independent of
$e,e'$ given these, so
\begin{equation}\label{eq:mod-twin-pf2}
P(x,y,\lambda,b,z,a)=\tfrac14\,P(\lambda)\,[b=g_\lambda(y)]\,K_p(z\mid b)\,P_A(a\mid x,z,\lambda),
\end{equation}
the law~\eqref{eq:mod-claw} of case~1 with $P_B(b\mid y,\lambda)=[b=g_\lambda(y)]$.

\step{4} \emph{(c), constant plans.} Let $d=0$, so $b=k$ for both $y$. With either twin the law of $z$ given
$(x,y,\lambda)$ does not depend on $y$ (it is $z=k$, or $z=k\oplus e'$). So, given $x$ and $\lambda$, Alice's answer
has the same law for $y=0$ and $y=1$. At $x=1$ the team wins when $a=k$ if $y=0$ and when $a=1\oplus k$ if $y=1$, so
it wins with probability $\tfrac12$ on average over $y$; at $x=0$ it wins with probability at most $1$. Hence at most
$\tfrac12(1+\tfrac12)=\tfrac34$, reached by $a=k$. The AI predictor of case~1 gives the same: by (b) its law is that of
the twin with the extra coin.

\step{5} \emph{(c), revealing plans.} Let $d=1$. By (a) and (b) both twins have the law~\eqref{eq:mod-twin-pf2}, so
Alice's best is that of case~1 against this plan: at most $(1+p)/2$ by \cref{thm:v1}, and $(1+p)/2$ is reached by
the plan of \cref{eq:v1} if $b=y$ and by copying the forecast at $x=0$ and answering $1$ at $x=1$ if $b=1\oplus y$
(a direct count: the team wins surely at $x=1$ and with probability $p$ at $x=0$). Since $(1+p)/2\ge\tfrac34$, and
every plan with a seed and coins is an average of fixed plans with the same twin (the twin's coins $e,e'$ are
independent of the seed and of the players' coins), the value with either twin is $(1+p)/2=\VP{A}(p)$, reached by the
plans of \cref{thm:v1}.

\step{6} \emph{(d)} $\Pr[\hat y\mid y]=\Pr[e=\hat y\oplus y]=K_p(\hat y\mid y)$, which involves no plan of Bob.
Shown to Alice, $\hat y$ is a forecast of Bob's private bit with the kernel of case~2, and by \cref{thm:v2} each of
Bob's four plans with Alice's best reply (Step~3 of the proof of \cref{thm:v2}) wins with probability $(1+p)/2$.

\step{7} \emph{(e)} Let Bob play any plan, $\Pr[b=1\mid y,\lambda]$ given by his coins, and let the twin output $z$
with probability $M_\lambda(z\mid\hat y)$, a kernel that may depend on $\lambda$, on Bob's plan and on the twin's coins
(which are independent of everything else). Bob's coins and the twin's are independent given $(y,\lambda)$, so Alice,
who answers 1 with probability $r_\lambda(x,z)$, answers 1 given $(x,\hat y,\lambda)$ with probability
\begin{equation}\label{eq:mod-twin-pf3}
r'_\lambda(x,\hat y)=\sum_zM_\lambda(z\mid\hat y)\,r_\lambda(x,z)\in[0,1].
\end{equation}
So the round has the law of case~2 with Alice's plan $r'$ and forecast $\hat y$, whose kernel is $K_p(\hat y\mid y)$ by
(d). By \cref{thm:v2} (with coins, \cref{lem:avg}) it wins with probability at most $(1+p)/2$.
\end{proof}

\paragraph{What \cref{prop:mod-twin} shows, and what it does not.} It shows that the AI predictor of case~1 is not
an exotic object. Against every plan that \cref{thm:bob1} calls optimal (Bob reveals, given the seed), a twin that
estimates Bob's private bit with accuracy $p$ and simulates his plan \emph{is} that AI predictor, with no extra
assumption; the extra coin of (b) is needed only on the constant plans, where it changes no value (c). Four things
are not shown.
\begin{enumerate}[label=(\roman*),nosep,leftmargin=*]
\item \emph{Bob's own coins.} A twin cannot simulate a coin it does not see. If Bob answers a fair private coin, a twin
that draws the coin afresh is right with probability $\tfrac12$, not $p$. \Cref{ass:fixed} grants accuracy $p$ on the
answer Bob actually gives, whatever his plan; the proposition derives it only for plans without coins. This does not
affect the value (by (e), no twin beats $(1+p)/2$, even against a Bob who mixes), but it does affect the equilibria in which Bob mixes.
\item \emph{Quantum answers} (\cref{rem:mod-quantum}).
\item \emph{Deviations.} The twin knows Bob's plan. If Bob changes his plan, a twin trained on the old one keeps
simulating it, which changes the payoffs of a deviation.
\item \emph{The interface.} Case~1 needs Alice to receive the forecast of Bob's answer and nothing else: by (d), a twin
that also exposes its estimate $\hat y$ gives her the AI predictor of case~2, and then Bob need not reveal.
\end{enumerate}

\subsection{Robustness in total variation}\label{app:mod-tv}

\paragraph{An AI predictor that is only close to the model.} A real AI predictor is at best close to a given kernel.
Closeness in total variation is enough, provided it holds for every plan the players might use: the values move by at
most the distance, and the gain of a shared state by at most twice the distance (\cref{prop:gen-tv}). For binary symmetric kernels $\dTV(K_p,K_{p'})=|p-p'|$, so every value is $1$-Lipschitz in the
accuracy; in CHSH, $\VP{A}=\VP{I}=(1+p)/2$ moves by only $|p-p'|/2$, so the constant is not sharp there.

\paragraph{What a test set does not give.} An AI predictor is evaluated on rounds played with the plan
Bob uses now. Its test accuracy does not meet the hypothesis of \cref{prop:gen-tv}, for two reasons. First, accuracy
does not fix the kernel (\cref{rem:mod-accuracy}). Second, the hypothesis is uniform over strategies, and a value is a
supremum over plans that were never played. A learned twin that keeps simulating the plan it was trained on, $b=y$,
outputs $z=y\oplus e$: on its training plan it is exactly the AI predictor of case~1, but against Bob's plan
$b=1\oplus y$ its forecast agrees with his answer with probability $1-p$, at total variation
\begin{equation}\label{eq:gen-tv-twin}
\dTV\bigl(K_p(\cdot\mid y),K_p(\cdot\mid 1\oplus y)\bigr)=2p-1
\end{equation}
from $K_p(\cdot\mid b)$ for each $y$, with zero error on the test plan. For the value alone, the hypothesis of (a) is
needed only at nearly optimal strategies of the two models (see the proof), but the optimal strategy under the true
AI predictor is what one does not know in advance.

For laws $P$, $Q$ on a finite set we write $\dTV(P,Q)=\tfrac12\sum_\omega|P(\omega)-Q(\omega)|$. Fix a game $G$ and a
target (Bob's answer or his private input). A \emph{strategy} $s$ is a classical plan (seed and behavioral plans) or a
quantum one (a shared state and measurements, in any dimension, tensor or commuting); it does not involve the kernel.
Let $P^K_s$ be the law of $(x,y,b,z,a)$ when the forecast is drawn from the kernel $K$
(\cref{eq:gen-claw,eq:gen-qlaw}; in CHSH \cref{eq:mod-claw,eq:mod-qlaw}, with $\mu=\tfrac14$; the seed summed out), and
$W_K(s)$ its winning probability.

\coremapx{sec:c-test}{sec:ext-general}
\begin{proposition}[\ttlgentv]\label{prop:gen-tv}
\begin{enumerate}[label=(\alph*),nosep,leftmargin=*]
\item Let $\mathcal S$ be a set of strategies and, for each $s\in\mathcal S$, let $P_s$ and $\tilde P_s$ be two laws of
the round, with winning probabilities $W(s)$ and $\tilde W(s)$, such that $\dTV(P_s,\tilde P_s)\le\varepsilon$. Then $|W(s)-\tilde W(s)|\le\varepsilon$ for every $s$, and the
values $V=\sup_{s\in\mathcal S}W(s)$ and $\tilde V=\sup_{s\in\mathcal S}\tilde W(s)$ satisfy $|V-\tilde V|\le\varepsilon$.
If this holds for the classical strategies (values $\VP{}$, $\tilde V_{\mathrm P}$) and for the quantum ones (values $\VPQ{}$, $\tilde V_{\mathrm{PQ}}$), the gain of a shared state moves by at most $2\varepsilon$:
\begin{equation}\label{eq:gen-tv-gain}
\bigl|(\VPQ{}-\VP{})-(\tilde V_{\mathrm{PQ}}-\tilde V_{\mathrm P})\bigr|\le2\varepsilon .
\end{equation}
\item For two kernels $K$, $\tilde K$ from the target to the same finite set of signals, and every strategy $s$,
classical or quantum,
\begin{equation}\label{eq:gen-tv-kernel}
\dTV\bigl(P^K_s,P^{\tilde K}_s\bigr)=\Ex_s\Bigl[\dTV\bigl(K(\cdot\mid T),\tilde K(\cdot\mid T)\bigr)\Bigr]
\le\max_t\dTV\bigl(K(\cdot\mid t),\tilde K(\cdot\mid t)\bigr),
\end{equation}
where $T$ is the target under $s$. So (a) applies with $\varepsilon$ the right side: the values $\VP{j}(G,K)$ and
$\VPQ{j}(G,K)$ and the gain $\VPQ{j}(G,K)-\VP{j}(G,K)$ move by at most $\varepsilon$, $\varepsilon$ and $2\varepsilon$.
\end{enumerate}
\end{proposition}

\begin{proof}
\step{1} \emph{One strategy.} Let $u(\omega)\in[0,1]$ be the payoff of an outcome $\omega=(x,y,b,z,a)$, so
$W(s)=\sum_\omega P_s(\omega)u(\omega)$. Both laws have total mass $1$, so subtracting $\tfrac12\sum_\omega(P_s-\tilde
P_s)=0$,
\begin{equation}\label{eq:tv-pf1}
\bigl|W(s)-\tilde W(s)\bigr|=\Bigl|\sum_\omega\bigl(P_s(\omega)-\tilde P_s(\omega)\bigr)\bigl(u(\omega)-\tfrac12\bigr)\Bigr|
\le\frac12\sum_\omega\bigl|P_s(\omega)-\tilde P_s(\omega)\bigr|=\dTV(P_s,\tilde P_s),
\end{equation}
since $|u-\tfrac12|\le\tfrac12$.

\step{2} \emph{Values.} For every $s$, $W(s)\le\tilde W(s)+\varepsilon\le\tilde V+\varepsilon$, so $V\le\tilde
V+\varepsilon$; symmetrically $\tilde V\le V+\varepsilon$. (Only nearly optimal strategies are used: $V-\tilde V\le
W(s)-\tilde W(s)+\eta$ for any $s$ with $W(s)\ge V-\eta$.) Applying this to the classical and to the quantum
strategies and using the triangle inequality gives \cref{eq:gen-tv-gain}.

\step{3} \emph{Kernels.} Write $\omega_0=(x,y,b)$, so the target $t=t(\omega_0)$ is $b$ or $y$. In both models the law
factors as
\begin{equation}\label{eq:tv-pf2}
P^K_s(\omega_0,z,a)=K\bigl(z\mid t(\omega_0)\bigr)\,M_s(\omega_0,z,a),\qquad M_s\ge0,\qquad
\sum_aM_s(\omega_0,z,a)=q_s(\omega_0)\ \text{for every }z ,
\end{equation}
with $M_s$ not depending on $K$. Classically,
$M_s=\mu(x,y)\sum_\lambda P(\lambda)P_B(b\mid y,\lambda)P_A(a\mid x,z,\lambda)$ (an integral for a general seed), and
summing over $a$ gives $q_s=\mu(x,y)\sum_\lambda P(\lambda)P_B(b\mid y,\lambda)$. In the quantum model
$M_s=\mu(x,y)\Tr[\rho(E^a_{xz}\otimes F^b_y)]$ (or $\mu(x,y)\,\omega(E^a_{xz}F^b_y)$), nonnegative by \cref{lem:mod-law,lem:gen-law},
and $\sum_aE^a_{xz}=I$ gives $q_s=\mu(x,y)\Tr[\rho(I\otimes F^b_y)]$, which does not depend on $z$. In both cases $q_s$
is the law of $(x,y,b)$ under $s$. Hence
\begin{equation}\label{eq:tv-pf3}
\begin{aligned}
\dTV\bigl(P^K_s,P^{\tilde K}_s\bigr)&=\frac12\sum_{\omega_0,z}\bigl|K(z\mid t)-\tilde K(z\mid t)\bigr|\sum_aM_s(\omega_0,z,a)\\
&=\sum_{\omega_0}q_s(\omega_0)\,\dTV\bigl(K(\cdot\mid t(\omega_0)),\tilde K(\cdot\mid t(\omega_0))\bigr),
\end{aligned}
\end{equation}
which is the equality in \cref{eq:gen-tv-kernel}; the inequality follows because $q_s$ is a law. With
$\varepsilon=\max_t\dTV(K(\cdot\mid t),\tilde K(\cdot\mid t))$, (a) applies to the classical and to the quantum
strategies.

\step{4} \emph{The fixed learned twin.} For each $y$, $K_p(\cdot\mid y)$ and $K_p(\cdot\mid1\oplus y)$ put $p$ and
$1-p$ on the two signals in opposite order, so their distance is $\tfrac12(|p-(1-p)|+|(1-p)-p|)=2p-1$, which is
\cref{eq:gen-tv-twin}.
\end{proof}

\noindent So under misspecification an exact substitution may become approximate: where the model kernel gains
nothing from a shared state (as the binary symmetric kernel past the threshold of \cref{thm:both1}), for a kernel within
$\varepsilon$ of it, the bound guarantees a gain of at most $2\varepsilon$, not a gain of zero.

\section{The forecast as a channel}\label{app:channel}

\begin{remark}[the same bound, read as a channel]\label{rem:channel}
Let $c=2p-1$: the forecast is a perfect copy of $t$ with probability $c$ and a fair coin otherwise (the standard split
of a binary symmetric channel). So a plan's
winning probability is $c$ times what it wins with a perfect copy, at most $1$, plus $1-c$ times what it wins with a
fair coin, at most $\tfrac34$:
\begin{equation}\label{eq:bsc}
\Pr[\text{win}]\le c\cdot1+(1-c)\cdot\tfrac34=\frac{1+p}{2}.
\end{equation}
\end{remark}

\noindent At the threshold of \cref{cor:match1} the forecast is a perfect copy a fraction $c=\sqrt2-1\approx0.414$ of
the time. The same number is the average communication, in bits, that Pironio~\citep{S:pironio2003} showed necessary and
sufficient to reproduce the quantum correlations that violate the CHSH inequality maximally (those of $\Phi^+$ with the
CHSH-optimal measurements, which reach the Tsirelson bound). The two numbers agree
because both come from the same interpolation: a resource that wins with certainty a fraction $c$ of the time and with
probability $\tfrac34$ otherwise reaches $(2+\sqrt2)/4$ exactly at $c=\sqrt2-1$, and Pironio's lower bound is this
argument applied to communication. The resources differ. Pironio's communication reproduces all the
correlations; here the channel carries Bob's answer, Alice cannot tell a copy from a coin, and only the score is
matched.

Three different numbers should not be confused here. The parameter $c=2p-1=\sqrt2-1\approx0.414$ is a reliability:
the probability that the forecast is a perfect copy. Read as a binary symmetric channel, the forecast at the
threshold carries at most its capacity,
\begin{equation}\label{eq:capacity}
1-h_2\bigl(1/\sqrt2\bigr)\approx0.12757\ \text{bits per round},\qquad h_2(q)=-q\log_2q-(1-q)\log_2(1-q),
\end{equation}
far below $0.414$. Pironio's quantity is a third one, the average communication cost of simulating the correlations.

\section{Proofs for case 1}\label{app:case1}

\subsection{Proof of \texorpdfstring{\cref{thm:bob1}}{the theorem that Bob should reveal}}\label{app:bob1}

\renewcommand{\ttlbob}{Bob should reveal, given the shared coins; restated}\thmbobone*

\begin{proof}
\textbf{(a)}
\step{1} Take an optimal pair of plans, possibly with coins, and let $p>1/2$. By \cref{lem:avg}, every pair of fixed
plans it uses with positive probability is optimal, so by \cref{cor:bound} it has $N_0=4$: it wins all four columns
when the forecast is right, that is when $z=b$.
\step{2} \emph{Bob's fixed plan is not constant.} If $b=k$ for both $y$, then in the row where the forecast is right
Alice sees $z=k$ whatever $y$ is, and at $x=1$ her one answer $a(1,k)$ would have to equal her target $k\oplus y$ for
both $y$. So $b=y\oplus k$ for some bit $k$.
\step{3} \emph{Alice knows $k$.} At $x=1$ Alice's target is $b\oplus y=k$. In the row where the forecast is right,
$z=y\oplus k$ takes both values as $y$ varies, and both columns are won, so
\begin{equation}\label{eq:aliceknows}
a(1,0)=a(1,1)=k .
\end{equation}
\step{4} \emph{The shared coins decide.} Given the shared coins, Alice's fixed plan depends only on her own coins and
Bob's bit $k$ only on his, so the two are independent. By \cref{eq:aliceknows} Alice's answer at $x=1$ equals $k$ with
probability one. Two independent bits that are always equal are both constant, so $k$ is fixed by the shared coins.
\step{5} \emph{Any seed.} Steps 1--4 take finitely many coin values, as \cref{lem:avg} does. For a seed $\lambda$ with
any law, condition on $\lambda$. Given $\lambda$, Bob's strategy is the pair $\Pr[b=1\mid y,\lambda]$, $y=0,1$, and
Alice's the four numbers $\Pr[a=1\mid x,z,\lambda]$; each is the average of fixed plans with product weights (for Bob,
$b(0)$ and $b(1)$ drawn independently with these probabilities, and likewise for Alice), and the two players' draws
are independent given $\lambda$. So given $\lambda$ the pair wins with probability $W(\lambda)\le(1+p)/2$, by
\cref{lem:avg}, and the plan wins $\int W(\lambda)\,dP(\lambda)$. If the plan is optimal, $W(\lambda)=(1+p)/2$ for
$P$-almost every $\lambda$, and Steps 1--4 apply to each such $\lambda$ with only the finitely many fixed plans it
mixes: $b=y\oplus k(\lambda)$ with probability one given $\lambda$. This is \cref{eq:condreveal}. ($k$ is measurable:
$k(\lambda)=1$ exactly when $\Pr[b=1\mid y=0,\lambda]=1$.)

\textbf{(b)}
\step{1} Alice plays \cref{eq:v1}. Fix Bob's private bit $y$ and his answer $b$.
\step{2} When $x=0$, Alice answers $z$ and her target is $b$; this wins when the forecast is right, with probability
$p$.
\step{3} When $x=1$, Alice answers $0$ and her target is $b\oplus y$; this wins exactly when $b=y$.
\step{4} Averaging over $x$, answering $b$ on private bit $y$ wins with probability
\begin{equation}\label{eq:bobpay1}
\tfrac12\bigl(p+\ind{b=y}\bigr).
\end{equation}
It is larger by one half for $b=y$ than for $b\ne y$, so
answering $y$ is Bob's strict best reply. An answer with coins averages the two fixed answers, so it does no better.
\step{5} Alice cannot gain either: against $b=y$ her plan reaches the largest value of all, \cref{eq:v1}.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:both1}}{the theorem on case 1 with Bell pairs}}\label{app:both1}

\renewcommand{\ttlbothone}{forecast of Bob's answer plus Bell pairs; restated}\thmbothone*

The proof follows the steps of the sketch after \cref{thm:both1}. It needs neither finite dimension, nor a pure state, nor projective measurements. For qubit two-outcome measurements on
one fixed Bell state the same numbers are due to Baruah, Teli and Kulkarni~\citep{S:BaruahTeliKulkarni2026};
the bound below holds for every state and measurement.

\paragraph{The setting.} A strategy with shared coins is an average of strategies without, so it wins at most as
often as the best of them; we take none. The shared state is a density operator $\rho$ on $H_A\otimes H_B$, for any
Hilbert spaces, and $\langle T\rangle=\Tr[\rho T]$ for a bounded operator $T$; then $\langle I\rangle=1$, and $T\le T'$
gives $\langle T\rangle\le\langle T'\rangle$. Each answer is one bit, so each measurement, together with whatever
turns its outcome into the answer, has two elements: $\{E^0_{xz},E^1_{xz}\}$ for Alice on input $x$ and forecast $z$,
and $\{F^0_y,F^1_y\}$ for Bob on private bit $y$, positive and summing to $I$. A measurement that Alice splits into a
step before the forecast and a step after it, the second chosen from the first outcome and $z$, is one such POVM for
each $(x,z)$: compose the two instruments and sum over the first outcome. Their observables are
\begin{equation}\label{eq:obs1}
A_{xz}=\bigl(E^0_{xz}-E^1_{xz}\bigr)\otimes I,\qquad B_y=I\otimes\bigl(F^0_y-F^1_y\bigr).
\end{equation}
They are Hermitian, $-I\le A_{xz},B_y\le I$, each $A_{xz}$ commutes with each $B_y$, and the elements are
$P^a_{xz}=\tfrac12\bigl(I+(-1)^aA_{xz}\bigr)$ and $Q^b_y=\tfrac12\bigl(I+(-1)^bB_y\bigr)$ (with the identity on the other
factor). The proof uses only these facts, so it holds as well when Alice's operators merely commute with Bob's (the
commuting-operator model). The joint law is \cref{eq:mod-qlaw}, a probability law by \cref{lem:mod-law}. As before,
$c=2p-1$, which runs from $0$ to $1$, and $B_\pm=B_0\pm B_1$.

\step{1} \emph{The winning probability.} Each $(x,y)$ has probability $\tfrac14$; Bob answers $b$, the forecast $z$
follows \cref{eq:channel}, and the team wins when $a=b\oplus xy$. By \cref{eq:mod-qlaw}, with the operators commuting,
\begin{align}
\Pr[\text{win}]&=\sum_{x,y,b,z}\tfrac14\Pr[z\mid b]\,\bigl\langle P^{\,b\oplus xy}_{xz}\,Q^b_y\bigr\rangle,\label{eq:pwin1}\\
\bigl\langle P^a_{xz}Q^b_y\bigr\rangle&=\tfrac14\Bigl(1+(-1)^a\langle A_{xz}\rangle+(-1)^b\langle B_y\rangle
+(-1)^{a\oplus b}\langle A_{xz}B_y\rangle\Bigr).\label{eq:PaQb}
\end{align}
Put $a=b\oplus xy$, so that $(-1)^{a\oplus b}=(-1)^{xy}$, and $\Pr[z\mid b]=\tfrac12\bigl(1+c(-1)^{z\oplus b}\bigr)$. In the
sum over $b$ the terms with a single factor $(-1)^b$ cancel:
\begin{equation}\label{eq:sumb}
\sum_b\Pr[z\mid b]\,\bigl\langle P^{\,b\oplus xy}_{xz}Q^b_y\bigr\rangle
=\tfrac14\Bigl(1+c(-1)^{z\oplus xy}\langle A_{xz}\rangle+c(-1)^z\langle B_y\rangle+(-1)^{xy}\langle A_{xz}B_y\rangle\Bigr).
\end{equation}
Now multiply by $\tfrac14$ and add over $x,y,z$. The constant gives $\tfrac12$. Bob's term cancels in the sum over $z$.
Alice's term cancels in the sum over $y$ when $x=1$, and gives $\tfrac1{16}\,2c(-1)^z\langle A_{0z}\rangle$ when $x=0$.
Since $\sum_y(-1)^{xy}B_y$ is $B_+$ for $x=0$ and $B_-$ for $x=1$, the last term gives
$\tfrac1{16}\sum_{z}\bigl(\langle A_{0z}B_+\rangle+\langle A_{1z}B_-\rangle\bigr)$. Together this is \cref{eq:sk-J}.

\step{2} \emph{A bound on Alice's reply.} Let $-I\le T\le I$ commute with a Hermitian $K$. Write $K=K_+-K_-$ with
$K_\pm\ge0$ its positive and negative parts, so that $|K|=K_++K_-$. They are continuous functions of $K$, so $T$
commutes with them, and
\begin{equation}\label{eq:reply}
|K|-TK=(I-T)\,K_++(I+T)\,K_- .
\end{equation}
A product $PQ$ of commuting positive operators is positive, since $PQ=P^{1/2}QP^{1/2}$ ($P^{1/2}$ commutes with $Q$).
As $I\mp T\ge0$, the right side of \cref{eq:reply} is positive: $TK\le|K|$. Each $A_{0z}$ commutes with $B_0$ and
$B_1$, hence with $B_+\pm2c$, and each $A_{1z}$ with $B_-$. Applying $TK\le|K|$ to the four terms of $J$ gives
\cref{eq:sk-reply}.

\step{3} \emph{Bob alone.} Each $I-B_y^2=(I-B_y)(I+B_y)$ is a product of commuting positive operators, so
$B_y^2\le I$ and
\begin{equation}\label{eq:bob4}
B_+^2+B_-^2=2B_0^2+2B_1^2\le4I,\qquad\text{so}\qquad 0\le B_-^2\le4I-B_+^2 .
\end{equation}
The square root is monotone for operators (the simplest case of the L\"owner--Heinz inequality~\citep{S:loewner1934,S:heinz1951}): if $0\le P\le Q$, then
$\sqrt P\le\sqrt Q$. For completeness, a short proof: let $a=\sqrt P$, $b=\sqrt Q$, and suppose that
$\mu=\inf_{\|v\|=1}\langle v,(b-a)v\rangle<0$. Take unit vectors $v_n$ with $\langle v_n,(b-a)v_n\rangle\to\mu$. Since
$X=b-a-\mu I\ge0$, $\|Xv_n\|^2\le\|X\|\,\langle v_n,Xv_n\rangle\to0$. With $Q-P=b(b-a)+(b-a)a$,
\begin{equation}\label{eq:sqrtmono}
0\ \le\ \langle v_n,(Q-P)v_n\rangle=\langle bv_n,(b-a)v_n\rangle+\langle(b-a)v_n,av_n\rangle
=\mu\,\langle v_n,(a+b)v_n\rangle+\varepsilon_n,
\end{equation}
where $\varepsilon_n=\langle bv_n,Xv_n\rangle+\langle Xv_n,av_n\rangle\to0$. As $\mu<0$, $\langle v_n,(a+b)v_n\rangle\to0$;
as $a,b\ge0$, both $\langle v_n,av_n\rangle$ and $\langle v_n,bv_n\rangle$ tend to $0$, and so does
$\langle v_n,(b-a)v_n\rangle$, which tends to $\mu<0$: a contradiction. Applied to \cref{eq:bob4}, with
$|B_-|=\sqrt{B_-^2}$, this gives \cref{eq:sk-bob}. With \cref{eq:sk-reply},
\begin{equation}\label{eq:Jf}
J\ \le\ f(B_+),\qquad f(s)=|s+2c|+|s-2c|+2\sqrt{4-s^2},
\end{equation}
where $f(B_+)$ is defined by the functional calculus: $-2I\le B_+\le2I$, so the spectrum of $B_+$ lies in $[-2,2]$,
where $f$ is continuous.

\step{4} \emph{One number.} On $[-2,2]$, $|s+2c|+|s-2c|=2\max\{|s|,2c\}$. If $|s|\le2c$, then
$f(s)=4c+2\sqrt{4-s^2}\le4c+4$. Otherwise, by the Cauchy--Schwarz inequality for the vectors $(1,1)$ and
$\bigl(|s|,\sqrt{4-s^2}\bigr)$,
\begin{equation}\label{eq:scalarcs}
f(s)=2\Bigl(|s|+\sqrt{4-s^2}\Bigr)\le2\sqrt2\,\sqrt{s^2+4-s^2}=4\sqrt2 .
\end{equation}
This is \cref{eq:sk-scalar}. A function bounded by $m$ on the spectrum gives an operator bounded by $mI$, so
$\langle J\rangle\le\langle f(B_+)\rangle\le4\max\{\sqrt2,\,1+c\}$.

\step{5} \emph{Collecting.} By \cref{eq:sk-J} and $1+c=2p$,
\begin{equation}
\Pr[\text{win}]\le\frac12+\frac14\max\{\sqrt2,\ 2p\}=\max\Bigl\{\frac{2+\sqrt2}{4},\ \frac{1+p}{2}\Bigr\}.
\end{equation}

\step{6} \emph{Both terms are attained.} A Bell pair with Tsirelson's measurements~\citep{S:chsh1969,S:tsirelson1980},
Alice ignoring the forecast, attains $(2+\sqrt2)/4$, Tsirelson's bound for CHSH; there Bob's observables are at a right
angle and $B_+$ has eigenvalues $\pm\sqrt2$. The plan of \cref{thm:v1}, ignoring the state, attains $(1+p)/2$; there
$B_1=-B_0$ and $B_+=0$. These are the two cases of equality in Step 4.

\step{7} \emph{A separable state attains at most $(1+p)/2$.} Let $\rho=\sum_iq_i\,\rho^A_i\otimes\rho^B_i$ be separable
(a finite mixture of product states; a continuous one is the same with an integral, and in infinite dimensions the
bound passes to trace-norm limits of such mixtures, since the winning probability is continuous in $\rho$), with local
ancillas reduced as
in \cref{app:werner}, Step 1. Then \cref{eq:mod-qlaw} is \cref{eq:mod-claw} with seed $i$, law $q_i$,
$P_B(b\mid y,i)=\Tr[\rho^B_iF^b_y]$ and $P_A(a\mid x,z,i)=\Tr[\rho^A_iE^a_{xz}]$. So by \cref{cor:bound,lem:avg} it
wins with probability at most $(1+p)/2$, which is below the first term of \cref{eq:both1} when $p<1/\sqrt2$.

\section{Proofs for case 2}\label{app:case2}

\subsection{Proof of \texorpdfstring{\cref{thm:v2}}{the theorem on case 2 alone}}\label{app:v2}

\renewcommand{\ttlvtwo}{restated; the value is known~\citep{S:putz2014,S:lawson2010}}\thmvtwo*

\begin{proof}
\step{1} By \cref{cor:bound} no plan wins with probability more than $(1+p)/2$.
\step{2} Write Bob's four fixed plans as $b=d\cdot y\oplus k$ with bits $d$ and $k$. By \cref{eq:target} Alice's
targets are
\begin{equation}\label{eq:targets2}
x=0:\ \ d\cdot y\oplus k,\qquad\qquad x=1:\ \ (1\oplus d)\cdot y\oplus k .
\end{equation}
\step{3} One of the two is the constant $k$, which Alice answers and always wins. The other is $y\oplus k$; there she
answers $z\oplus k$ and wins exactly when the forecast is right. So in each of the four plans the row where the
forecast is right is won entirely and the other row is won at one value of $x$:
\begin{equation}\label{eq:four42}
N_0=4,\qquad N_1=2,\qquad \Pr[\text{win}]=\frac{1+p}{2}
\end{equation}
by \cref{eq:N}. So every one of Bob's four fixed plans reaches the bound of Step 1. The plan of \cref{eq:v2} is
$d=k=0$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:both2}}{the theorem on case 2 with Bell pairs}}\label{app:both2}

\renewcommand{\ttlbothtwo}{restated; the value is known~\citep{S:lawson2010}}\thmbothtwo*

The proof follows the steps of the sketch after \cref{thm:both2}.

\paragraph{The reduction.} By \cref{eq:mod-qlaw} with $t=y$, the forecast enters the joint law only through the factor
$K_p(z\mid y)$, which depends on neither the state nor the measurements. So the team plays a game in which Alice's
input is the pair $s=(x,z)$, Bob's input is $y$, the inputs
have probability
\begin{equation}\label{eq:pi}
\pi(x,z,y)=\tfrac14\Pr[z\mid y],
\end{equation}
and the team wins when $a\oplus b=x\cdot y$. Given $z$, Alice's private bit $x$ is fair and Bob's equals $z$ with
probability $p$: this is the CHSH game with one fair and one biased input.

\paragraph{The vector form.} We prove the value in vectors, a form that the proof of \cref{prop:werner} uses again. The winning condition
on $a\oplus b$ depends only on the inputs, so the game is an XOR game, and for a pure state $\psi$ and observables
$-I\le A_s,B_y\le I$,
\begin{equation}\label{eq:bias}
\Pr[\text{win}]=\frac12+\frac12\sum_{s,y}\pi(s,y)(-1)^{xy}\bra\psi A_s\otimes B_y\ket\psi .
\end{equation}
By Tsirelson's theorem~\citep{S:tsirelson1980,S:cleve2004} the best winning probability is
$\tfrac12+\tfrac12\varepsilon^*$ with
\begin{equation}\label{eq:bstar}
\varepsilon^*=\max\sum_{x,z,y}\pi(x,z,y)(-1)^{xy}\langle \hat a_{xz},\hat b_y\rangle
\end{equation}
over real unit vectors, and vectors in one real plane are realized by measurements on a Bell pair at the same angles.
The bound holds for mixed states by purification, and for shared coins because a strategy with shared coins is an
average of strategies without. It holds for unsharp measurements too: for $-I\le A_s,B_y\le I$ the vectors
$(A_s\otimes I)\psi$ and $(I\otimes B_y)\psi$ have length at most one and real inner products, so they are real
vectors of length at most one (read the Hilbert space as a real one, with inner product
$\mathrm{Re}\langle\cdot,\cdot\rangle$); the sum in \cref{eq:bstar} is linear in each
vector, so its maximum over such vectors is reached at unit vectors. In the commuting-operator model the same holds
by the GNS construction: $\omega(T)=\langle\psi,\pi(T)\psi\rangle$ for a representation $\pi$ and a unit vector $\psi$,
and the vectors $\pi(A_s)\psi$ and $\pi(B_y)\psi$ have the real inner product $\langle\psi,\pi(A_sB_y)\psi\rangle$, since
$A_sB_y$ is Hermitian.
For fixed $\hat b_0,\hat b_1$ the sum is $\sum_{x,z}\langle \hat a_{xz},\omega_{xz}\rangle$ with
\begin{equation}\label{eq:omega}
\omega_{xz}=\tfrac14\sum_y\Pr[z\mid y](-1)^{xy}\hat b_y ,
\end{equation}
largest for $\hat a_{xz}=\omega_{xz}/|\omega_{xz}|$ when $\omega_{xz}\ne0$, and for any unit vector $\hat a_{xz}$ when
$\omega_{xz}=0$ (this happens: at $p=\tfrac12$ with $\hat b_1=-\hat b_0$, $\omega_{00}=\omega_{01}=0$). In either case
the sum equals $\sum_{x,z}|\omega_{xz}|$.

\begin{lemma}[Bob's two vectors]\label{lem:vectors}
Let $\hat b_0,\hat b_1$ be unit vectors with $\langle \hat b_0,\hat b_1\rangle=\kappa$, and
\begin{equation}\label{eq:ab2}
s_p=p^2+(1-p)^2,\qquad d_p=p(1-p).
\end{equation}
Then
\begin{equation}\label{eq:xor}
\sum_{x,z}|\omega_{xz}|=\frac12\Bigl(\sqrt{s_p+2d_p\kappa}+\sqrt{s_p-2d_p\kappa}\Bigr)\ \le\ \sqrt{s_p},
\end{equation}
with equality at $\kappa=0$. At $p=1$, where $d_p=0$, equality holds for every $\kappa$: orthogonal vectors suffice
but are not then necessary.
\end{lemma}

\begin{proof}
\step{1} By \cref{eq:omega} and \cref{eq:channel}, the four vectors are
\begin{align}
\omega_{00}&=\tfrac14\bigl(p\,\hat b_0+(1-p)\,\hat b_1\bigr), & \omega_{10}&=\tfrac14\bigl(p\,\hat b_0-(1-p)\,\hat b_1\bigr),\\
\omega_{01}&=\tfrac14\bigl((1-p)\,\hat b_0+p\,\hat b_1\bigr), & \omega_{11}&=\tfrac14\bigl((1-p)\,\hat b_0-p\,\hat b_1\bigr),
\end{align}
with lengths
\begin{equation}
|\omega_{0z}|=\tfrac14\sqrt{s_p+2d_p\kappa},\qquad |\omega_{1z}|=\tfrac14\sqrt{s_p-2d_p\kappa}\qquad(z=0,1).
\end{equation}
Adding the four lengths gives the equality in \cref{eq:xor}.
\step{2} The square root is concave, so the average of the two roots is at most the root of the average, $\sqrt{s_p}$,
with equality when the two roots are equal, that is when $d_p\kappa=0$: at $\kappa=0$, and at every $\kappa$ when $p=1$.
\end{proof}

\begin{proof}[Proof of \cref{thm:both2}]
\step{1} \emph{The value.} By \cref{eq:bstar,eq:omega} and \cref{lem:vectors}, $\varepsilon^*=\sqrt{s_p}$, reached with Bob's two vectors at
a right angle and Alice's along $\omega_{xz}$, all in one real plane, hence with a Bell pair. So the best winning probability is
\begin{equation}
\frac12+\frac{\sqrt{s_p}}2=\frac{1+\sqrt{p^2+(1-p)^2}}{2},
\end{equation}
which is \cref{eq:both2}.
\step{2} \emph{One Bob for both forecasts.} Step 1 shows that Bob's two vectors at a right angle are optimal whichever
way the bias points, with Alice fitting hers to $z$. Bob does not see $z$ and does not need to: one Bob reaches
\cref{eq:both2} for both values.
\step{3} \emph{Agreement with the known value.} The value is known: the quantum value of a biased CHSH game is given by
Lawson, Linden and Popescu~\citep[Eqs.~(14)--(16)]{S:lawson2010} (their region~2, Alice's input being fair). With one fair input, written as a winning probability, it
gives \cref{eq:both2} for either direction of the bias. Our proof above is independent of it.
\step{4} \emph{Comparison.} For $1/2<p<1$,
\begin{equation}
s_p-p^2=(1-p)^2>0,\qquad s_p-\tfrac12=\tfrac12(2p-1)^2>0,
\end{equation}
so $\sqrt{s_p}>p$ and $\sqrt{s_p}>1/\sqrt2$, which give the two strict inequalities of \cref{thm:both2}.
\end{proof}

\section{Proof of \texorpdfstring{\cref{prop:werner}}{the proposition on a noisy Bell pair}}\label{app:werner}

The proof follows the steps of the sketch after \cref{prop:werner}. The state \cref{eq:werner} is written with $\Phi^+$; up to a local rotation it is the two-qubit Werner
state~\citep{S:werner1989}. Its correlations of traceless observables are the Bell pair's scaled by
$v$~\citep{S:werner1989,S:horodecki1995}: if $A$ or $B$ is traceless,
\begin{equation}\label{eq:wscale}
\Tr\bigl[(A\otimes B)\rho_v\bigr]=v\,\Tr\bigl[(A\otimes B)\Phi^+\bigr],
\end{equation}
because the noise term contributes $\tfrac14\Tr A\,\Tr B=0$.

\setcounter{savethm}{\value{theorem}}\renewcommand{\ttlwerner}{AI predictor plus a noisy Bell pair; restated}%
{\renewcommand{\thetheorem}{\getrefnumber{prop:werner}}\propwerner*}\setcounter{theorem}{\value{savethm}}

\begin{proof}
\step{1} \emph{Bob's measurements may be taken extreme.} A strategy with shared coins is an average of strategies
without, so it wins at most as often as the best of them; we take none. Each player measures their qubit. A
measurement with more outcomes, turned into the answer bit with private coins, is again a two-outcome measurement on
the qubit. So is one that also uses a local ancilla. Let Bob's ancilla, on a Hilbert space $K$, be in the state
$\sigma$, independent of $\rho_v$, and let him measure effects $M_b$ on his qubit and the ancilla. Then for every
operator $X$ of Alice's,
\begin{equation}\label{eq:ancilla}
\Tr\bigl[(\rho_v\otimes\sigma)(X\otimes M_b)\bigr]=\Tr\bigl[\rho_v\,(X\otimes F_b)\bigr],\qquad
F_b=\Tr_K\bigl[(I\otimes\sigma^{1/2})\,M_b\,(I\otimes\sigma^{1/2})\bigr],
\end{equation}
by the cyclicity of the trace: $\rho_v\otimes\sigma=W(\rho_v\otimes I)W$ with $W=I\otimes\sigma^{1/2}$, and $W$ commutes
with $X\otimes I$. Each $F_b$ is positive, as a partial trace of a positive operator, and
$\sum_bF_b=\Tr_K[I\otimes\sigma]=I$. So $\{F_b\}$ is a two-outcome measurement on the qubit with the same joint
statistics, and Alice's ancilla is reduced in the same way. (Tracing out the ancilla without the weights
$\sigma^{1/2}$ does not give the right effect in general.) So each measurement is described by its observable
\begin{equation}\label{eq:bloch}
A=s\,I+u\cdot\vec\sigma,\qquad -I\le A\le I\iff|s|+|u|\le1,
\end{equation}
since the eigenvalues of $A$ are $s\pm|u|$. Write Alice's observable on $(x,z)$ as $A_{xz}=s_{xz}I+u_{xz}\cdot\vec\sigma$ and
Bob's on $y$ as $B_y=t_yI+w_y\cdot\vec\sigma$. For fixed Alice the winning probability is affine in each $B_y$: in case 1
by \cref{eq:sk-J}, whose derivation in \cref{app:both1} holds for any state and any $-I\le A_{xz},B_y\le I$, and in case 2
by \cref{eq:bias}, which holds for them and for mixed states too (it is linear in the state, and the terms with
Alice's or Bob's observable alone cancel in an XOR game). The
set of observables in \cref{eq:bloch} is a double cone; its extreme points are its two tips $\pm I$ and its rim, the sharp observables
$m\cdot\vec\sigma$ with $|m|=1$. An affine function on it is largest at an extreme point, so we may replace $B_0$ and then
$B_1$ by $\pm I$ or a sharp observable without lowering the winning probability.

\step{2} \emph{The correlations of $\rho_v$.} By \cref{eq:wscale} for the traceless parts, and $\Tr[(A\otimes
I)\rho_v]=s$, $\Tr[(I\otimes B)\rho_v]=t$,
\begin{equation}\label{eq:wcorr}
\Tr\bigl[(A\otimes B)\rho_v\bigr]=s\,t+v\,\langle Ru,\,w\rangle,\qquad R=\mathrm{diag}(1,-1,1),
\end{equation}
where $R$ comes from the Bell pair's correlations, $\Tr[(\sigma_i\otimes\sigma_j)\Phi^+]=R_{ij}$.

\step{3} \emph{Alice's best reply.} By \cref{eq:sk-J} in case 1 and \cref{eq:bias} in case 2, the winning probability is
$\tfrac12+\sum_{x,z}\Tr\bigl[(A_{xz}\otimes K_{xz})\rho_v\bigr]$, where
\begin{equation}\label{eq:Kxz}
\text{case 1:}\quad K_{0z}=\tfrac1{16}\bigl(B_++2c(-1)^z\,I\bigr),\quad K_{1z}=\tfrac1{16}B_-;\qquad
\text{case 2:}\quad K_{xz}=\tfrac12\sum_y\pi(x,z,y)(-1)^{xy}B_y .
\end{equation}
Each $K_{xz}=\kappa I+k\cdot\vec\sigma$ has real $\kappa$ and $k$. By \cref{eq:wcorr,eq:bloch},
\begin{equation}\label{eq:cellmax}
\Tr\bigl[(A\otimes K)\rho_v\bigr]=s\kappa+v\langle Ru,k\rangle\le|s|\,|\kappa|+|u|\,v|k|\le\max\{|\kappa|,\,v|k|\},
\end{equation}
with equality for $A=\pm I$ or $A=(Rk/|k|)\cdot\vec\sigma$. So each of Alice's four inputs gains the larger of the
identity part and the shortened vector part of $K_{xz}$.

\step{4} \emph{If one of Bob's observables is $\pm I$.} Say $B_0=\varepsilon I$ with $\varepsilon=\pm1$ (the case $B_1=\pm I$
is the same with $y$ renamed), and $B_1$ is $\pm I$ or a sharp observable; then $|t_1|+|w_1|=1$. In case 1, $B_\pm=(\varepsilon\pm
t_1)I\pm w_1\cdot\vec\sigma$. The two terms with $x=0$ have identity parts $\varepsilon+t_1\pm2c$, the two with $x=1$ have
$\varepsilon-t_1$, and all four have vector parts of length $|w_1|$. If $B_1=t_1I$, \cref{eq:cellmax} gives $\langle
J\rangle\le|\varepsilon+t_1+2c|+|\varepsilon+t_1-2c|+2|\varepsilon-t_1|$, which is $4$ for $t_1=\varepsilon$ and
$4+4c$ for $t_1=-\varepsilon$. If $B_1$ is a sharp observable, $t_1=0$, the two identity parts $|\varepsilon\pm2c|$ are $1+2c$ and $|1-2c|$, and since
$v\le1\le1+2c$ and $|1-2c|\le1$,
\begin{equation}
\langle J\rangle\ \le\ \max\{1+2c,\,v\}+\max\{|1-2c|,\,v\}+2\max\{1,\,v\}\ \le\ 4+2c .
\end{equation}
Either way $\langle J\rangle\le4(1+c)$, and $\Pr[\text{win}]\le\tfrac12+\tfrac14(1+c)=(1+p)/2$. In case 2, with
$\pi(x,z,y)=\tfrac14\Pr[z\mid y]$, $K_{xz}=\tfrac18\bigl(\Pr[z\mid0]\,\varepsilon I+(-1)^x\Pr[z\mid1]\,B_1\bigr)$, and by
\cref{eq:cellmax} the two terms with forecast $z$ add up to at most
\begin{equation}
\tfrac14\max\bigl\{\Pr[z\mid0],\,\Pr[z\mid1]\bigr\}=\tfrac p4 ,
\end{equation}
using, for reals $g,h$, $\sum_x\bigl|g+(-1)^xh\bigr|=2\max\{|g|,|h|\}$ if $B_1=\pm I$, and $\max\{g,vh\}\le
\max\{g,h\}$ for $g,h\ge0$ if $B_1$ is a sharp observable, with $g=\Pr[z\mid0]$ and $h=\Pr[z\mid1]$. So the sum is at most $p/2$, and $\Pr[\text{win}]\le(1+p)/2$.

\step{5} \emph{Case 1, two sharp observables.} Let $B_y=m_y\cdot\vec\sigma$, $|m_y|=1$, and write
\begin{equation}\label{eq:CS}
m_0+m_1=2C\,\hat u,\qquad m_0-m_1=2S\,\hat w,
\end{equation}
with unit vectors $\hat u,\hat w$ and $C,S\ge0$; since $|m_0|=|m_1|=1$, the two vectors are orthogonal and $C^2+S^2=1$.
In \cref{eq:Kxz}, $16K_{0z}=2c(-1)^zI+2C\,\hat u\cdot\vec\sigma$ and $16K_{1z}=2S\,\hat w\cdot\vec\sigma$, so by
\cref{eq:cellmax}
\begin{equation}\label{eq:mech}
\frac{\langle J\rangle}4\ \le\ \max\{c,\,vC\}+vS\ \le\ \max\{c+vS,\ v(C+S)\}\ \le\ \max\{c+v,\ \sqrt2\,v\},
\end{equation}
using $S\le1$ and $C+S\le\sqrt2$ (from $C^2+S^2=1$). Since $c+v\le c+1=2p$, \cref{eq:sk-J} gives
\begin{equation}
\Pr[\text{win}]\le\frac12+\frac14\max\{2p,\ \sqrt2\,v\}=\max\Bigl\{\frac{1+p}{2},\ \frac12+\frac{\sqrt2\,v}4\Bigr\}.
\end{equation}

\step{6} \emph{Case 2, two sharp observables.} In \cref{eq:Kxz}, $K_{xz}=\tfrac12\,\omega_{xz}\cdot\vec\sigma$, with $\omega_{xz}$
of \cref{eq:omega} for the unit vectors $\hat b_y=m_y$. By \cref{eq:cellmax} and \cref{lem:vectors},
\begin{equation}
\Pr[\text{win}]\le\frac12+\frac v2\sum_{x,z}|\omega_{xz}|\le\frac{1+v\sqrt{p^2+(1-p)^2}}{2}.
\end{equation}

\step{7} \emph{Reaching the bounds.} The AI predictor alone gives $(1+p)/2$. In case 1, Tsirelson's measurements
($C=S=1/\sqrt2$) with Alice ignoring the forecast give $\tfrac12+\sqrt2v/4$. In case 2, Bob's measurements at a right
angle ($\kappa=0$ in \cref{lem:vectors}), with Alice's along $\omega_{xz}$, give $\tfrac12+\tfrac12v\sqrt{s_p}$.
\end{proof}

\subsection{Any two-qubit state}\label{app:werner-horodecki}

For $v\le1/\sqrt2$ the noisy pair never helps in \cref{prop:werner}, although $\rho_v$ is entangled for every $v>1/3$~\citep{S:werner1989,S:peres1996}, and some visibilities below $1/\sqrt2$ are still
Bell nonlocal in other scenarios~\citep{S:vertesi2008,S:brierley2016,S:designolle2023}: the uselessness is a property of this
game with one copy per round. The value $1/\sqrt2$ is the visibility at which $\rho_v$ stops violating the CHSH
inequality~\citep{S:horodecki1995}. ``One copy, no postselection'' also excludes local filtering and the use of many
copies, so these results say nothing about hidden nonlocality.

The Werner state is one noisy pair. For any two-qubit state $\rho$ let $T_{ij}=\Tr[\rho\,(\sigma_i\otimes\sigma_j)]$,
$i,j\in\{1,2,3\}$, be its correlation matrix and $M(\rho)$ the sum of the two largest eigenvalues of $T^{\mathsf T}T$.

\begin{proposition}[\ttlsidehorodecki]\label{prop:side-horodecki}
With one copy of a two-qubit state $\rho$ per round, any local measurements on it with local ancillas, and shared
coins, the best CHSH winning probability is
\begin{equation}\label{eq:side-horodecki}
\VQ(\rho)=\frac12+\frac14\max\bigl\{1,\sqrt{M(\rho)}\bigr\}.
\end{equation}
So an AI predictor alone, of Bob's answer or of his private bit, matches the state exactly when $p\ge p_c(\rho)$, where
\begin{equation}\label{eq:side-horodecki-pc}
p_c(\rho)=\tfrac12\max\bigl\{1,\sqrt{M(\rho)}\bigr\},\qquad p_c(\rho)\le\tfrac1{\sqrt2}.
\end{equation}
For $\cos\theta\,|00\rangle+\sin\theta\,|11\rangle$, $p_c=\tfrac12\sqrt{1+\sin^22\theta}$; for the Werner state $\rho_v$,
$p_c=\tfrac12\max\{1,\sqrt2\,v\}$.
\end{proposition}

\noindent The bound \cref{eq:side-horodecki} for sharp measurements is due to Horodecki,
Horodecki and Horodecki~\citep{S:horodecki1995}; Step~3 below extends it to measurements with a trivial observable, and Step~1 to
ancillas and unsharp measurements. The Bell pair is the hardest two-qubit state to match: $M\le2$, with equality for
$\Phi^+$ (\cref{cor:match1}).

\begin{proof}
\step{1} \emph{Qubit observables.} By the weighted reduction \cref{eq:ancilla}, a measurement with a local ancilla, or
with more outcomes turned into a bit by private coins, acts on the qubit as a two-outcome measurement, with observable
$A=a_0I+\vec a\cdot\vec\sigma$, $|a_0|+|\vec a|\le1$; shared coins average such strategies. The team wins with
probability $\tfrac12+\tfrac18\langle\mathcal C\rangle$, where
\begin{equation}\label{eq:app-horo-C}
\mathcal C=A_0\otimes(B_0+B_1)+A_1\otimes(B_0-B_1).
\end{equation}
$\langle\mathcal C\rangle$ is affine in each of the four observables, and the set of qubit observables is convex and
compact with extreme points $\pm I$ and the sharp $\vec a\cdot\vec\sigma$, $|\vec a|=1$. So the maximum is reached with
every observable extreme, and each extreme observable squares to $I$.
\step{2} \emph{All four sharp.} Then the maximum of $\langle\mathcal C\rangle$ is $2\sqrt{M(\rho)}$, by the theorem of
Horodecki, Horodecki and Horodecki~\citep{S:horodecki1995}.
\step{3} \emph{One of them trivial.} Relabeling inputs, answers and players maps any of the four observables to
$A_0$, so let $A_0=\pm I$. With $B_\pm=B_0\pm B_1$ and every observable squaring to $I$,
$B_+^2+B_-^2=2(B_0^2+B_1^2)=4I$ and $B_+B_-+B_-B_+=2(B_0^2-B_1^2)=0$, so
\begin{equation}\label{eq:app-horo-triv}
\bigl(\pm I\otimes B_++A_1\otimes B_-\bigr)^2=I\otimes B_+^2+A_1^2\otimes B_-^2\pm A_1\otimes(B_+B_-+B_-B_+)=4I,
\end{equation}
and $\langle\mathcal C\rangle\le2$, which the constant answers reach.
\step{4} \emph{The value.} By Steps 1--3 the maximum is $\max\{2,2\sqrt M\}$, which gives \cref{eq:side-horodecki}. The
AI predictor alone is worth $\tfrac{1+p}2$ in either case (\cref{thm:v1,thm:v2}), and $\tfrac{1+p}2\ge \VQ(\rho)$
is \cref{eq:side-horodecki-pc}. Each eigenvalue of $T^{\mathsf T}T$ is at most $1$: for unit vectors $\vec a,\vec b$,
$|\vec a^{\mathsf T}T\vec b|=|\Tr[\rho\,(\vec a\cdot\vec\sigma\otimes\vec b\cdot\vec\sigma)]|\le1$, since the observable has
norm $1$, so the operator norm of $T$ is at most $1$. Hence $M\le2$ and $p_c\le1/\sqrt2$.
\step{5} \emph{Examples.} For $\cos\theta\,|00\rangle+\sin\theta\,|11\rangle$, $T=\mathrm{diag}(\sin2\theta,-\sin2\theta,1)$,
so $M=1+\sin^22\theta$. For $\rho_v$, $T=v\,\mathrm{diag}(1,-1,1)$, so $M=2v^2$.
\end{proof}

\noindent We checked \cref{eq:side-horodecki} numerically by a seesaw over sharp
observables on $40$ random states, sampled unsharp and biased observables against it, and evaluated the examples.

\section{Proofs for the confidence-aware AI predictor}\label{app:conf}

Throughout, $K(z\mid t)$ is a kernel of a binary target $t$ on a finite set of signals, with $k_z,d_z,\gamma_z$ as in
\cref{eq:conf-kd}; signals with $k_z=0$ never occur and are dropped. Two facts are used often:
\begin{equation}\label{eq:conf-sums}
\sum_zk_z=1,\qquad\sum_zd_z=0,\qquad\sum_z|d_z|=\sum_zk_z|\gamma_z|=\Ex\Gamma ,
\end{equation}
the first two because $K(\cdot\mid0)$ and $K(\cdot\mid1)$ are probability laws. The regime predictor of
\cref{def:conf-regime} is the kernel on signals $(z,r)$ with $K((z,r)\mid t)=\pi(r)K_{p_r}(z\mid t)$; each of its signals
has $k=\pi(r)/2$ and $|\gamma|=c_r$, so $\Gamma$ has the law of $c_R$ and $\Ex\Gamma=2\pbar-1$.

\subsection{Garbling}\label{app:conf-garble}

If $K'=GK$ is a garbling of $K$, that is $K'(z'\mid t)=\sum_zG(z'\mid z)K(z\mid t)$ for a stochastic matrix $G$ that
does not depend on $t$, then $K'$ is worth at most $K$ in either case, classically and with any shared state
(\cref{prop:gen-likelihood}(b), proved for every game in \cref{app:gen}). In the quantum half of that proof Alice's
measurement after signal $z$ is $E^a_{xz}=\sum_{z'}G(z'\mid z)E'^a_{xz'}$, which commutes with Bob's operators, so it
holds in the commuting-operator model too. In particular two kernels that are garblings of each other have the same
values.

\begin{lemma}[the flagged predictor is the most informative of its accuracy]\label{lem:conf-dominate}
Let $K$ have accuracy $\pbar$ (\cref{eq:conf-acc}) and $\eta=2\pbar-1=\Ex\Gamma$. Then $K$ is a garbling of the erasure
channel $E_\eta$ (signals $0,1,\bot$; $E_\eta(t\mid t)=\eta$, $E_\eta(\bot\mid t)=1-\eta$), and $E_\eta$ and $K^{\mathrm{flag}}_\eta$
are garblings of each other.
\end{lemma}

\begin{proof}
Write $K(z\mid t)=k_z(1-|\gamma_z|)+\bigl(|d_z|+(-1)^td_z\bigr)$: a common part, the same for both $t$, and a part
that is nonzero for at most one $t$. By \cref{eq:conf-sums} the common parts sum to $1-\eta$ and, for each $t$, the
other parts sum to $\eta$. For $0<\eta<1$ let
\begin{equation}\label{eq:conf-G}
G(z\mid\bot)=\frac{k_z(1-|\gamma_z|)}{1-\eta},\qquad G(z\mid t)=\frac{|d_z|+(-1)^td_z}{\eta}\quad(t=0,1);
\end{equation}
each row is a probability law, and $\sum_wG(z\mid w)E_\eta(w\mid t)=K(z\mid t)$. If $\eta=0$ then $d_z=0$ for all $z$,
$K$ does not depend on $t$, and $G(\cdot\mid w)=K(\cdot\mid0)$ for every $w$ works; if $\eta=1$ only the second
formula is needed. For the last claim, $K^{\mathrm{flag}}_\eta$ produces $E_\eta$ by mapping $(z,\text{reliable})\mapsto z$ and
$(z,\text{flag})\mapsto\bot$, and $E_\eta$ produces $K^{\mathrm{flag}}_\eta$ by mapping $t\mapsto(t,\text{reliable})$ and
$\bot\mapsto(u,\text{flag})$ with $u$ a fair coin.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:conf-alone}}{the theorem on the AI predictor alone}}\label{app:conf-alone}

\renewcommand{\ttlconfalone}{AI predictor alone, with regimes; restated}\thmconfalone*

\begin{proof}
We first prove the last sentence: for every kernel $K$ of a binary target, in either case, the classical value (with
any coins) is $\tfrac12+\tfrac14\sum_z\max_tK(z\mid t)=\tfrac{1+\pbar}2=1-\tfrac{\delta(K)}4$, reached when Bob
answers $b=y$ (case~1) or any fixed $b=d\,y\oplus k$ (case~2) and Alice gives her best reply.
\step{1} \emph{Fixed plans suffice.} The forecast's randomness is independent of every coin, so, as in \cref{lem:avg},
a plan with coins wins with the average of the winning probabilities of the fixed plans it uses; private coins are
part of the seed, read by one player only. Fix Bob's rule $b=g(y)$ and Alice's rule $a=f(x,z)$.
\step{2} \emph{Targets.} Alice wins when $a=g(y)\oplus xy$. Write $g(y)=d\,y\oplus k$. Her two targets are
$\tau_0(y)=d\,y\oplus k$ and $\tau_1(y)=(1\oplus d)\,y\oplus k$: one is constant and the other is $y\oplus k$, a
bijection of $y$ (\cref{eq:targets2}).
\step{3} \emph{Case 2.} Here $z$ depends on $y$ through $K(z\mid y)$. At the $x$ with constant target Alice answers it
and wins $\tfrac14\sum_y\sum_zK(z\mid y)=\tfrac12$. At the other $x$ her best reply to $z$ wins
$\tfrac14\sum_z\max_yK(z\mid y)=\tfrac{\pbar}2$. So every $g$ gives $\tfrac12+\tfrac{\pbar}2$ with Alice's best reply.
\step{4} \emph{Case 1.} Here $z$ depends on $b=g(y)$. If $g$ is constant, $z$ is independent of $(x,y)$ and Alice's
rule is a classical plan with a private coin: at most $\tfrac34$ by \cref{eq:classical}. Otherwise $b=y\oplus k$, so $z$
has law $K(z\mid y\oplus k)$ given $y$, and Step 3 with this relabeled kernel gives $\tfrac{1+\pbar}2\ge\tfrac34$.
\step{5} Finally $\tfrac12\sum_z\max_tK(z\mid t)=\pbar$ by \cref{eq:conf-acc}, and $\pbar=1-\delta(K)/2$ since
$\max_t+\min_t=\sum_t$ and $\sum_z\sum_tK(z\mid t)=2$.

\noindent Now the regime predictor.
\step{6} \emph{Regime by regime.} By Step 1 fix Bob's rule $g$ and Alice's rule
$f(x,z,r)$. Given $R=r$, the private bits are fair and independent, and the forecast's error $e=z\oplus t$ is
independent of them with $\Pr[e=0]=p_r$, since $R$ is independent of the private bits and of the coins. So the eight
cells $(x,y,e)$ of \cref{lem:count}, for the fixed plan $(g,f(\cdot,\cdot,r))$, give
$\Pr[\text{win}\mid R=r]\le\tfrac{1+p_r}2$ by \cref{cor:bound}.
\step{7} \emph{Average.} $\Pr[\text{win}]=\sum_r\pi(r)\Pr[\text{win}\mid R=r]\le\tfrac{1+\pbar}2$.
\step{8} \emph{Reached.} The plans of \cref{thm:v1,thm:v2} do not depend on $p$; used in every regime, they win with
probability $\tfrac{1+p_r}2$ given $R=r$ (\cref{eq:v1,eq:v2}), hence $\tfrac{1+\pbar}2$ in all. (This also follows from
Steps 1--5 applied to the regime kernel, whose $\pbar$ is $\Ex_Rp_R$.) If Bob also sees $R$, Step 6 holds with $g$
depending on $r$, and the bound is the same.
\end{proof}

\subsection{Proofs for case 1}\label{app:conf-action}

\renewcommand{\ttlconfaction}{case 1 with Bell pairs, any flip-symmetric AI predictor; restated}\thmconfaction*
Without flip symmetry the same steps give a bound that the Bell pair need not reach:

\begin{restatable}[\ttlconfanychannel]{proposition}{propconfanychannel}\label{prop:conf-anychannel}
For every action kernel $K$ in CHSH,
\begin{equation}\label{eq:conf-anychannel}
\frac12+\frac14\max_{0\le C\le1}\Bigl[\Ex\max\{C,\Gamma\}+\sqrt{1-C^2}\Bigr]\ \le\ \VPQ{A}(K)\ \le\
\frac12+\frac1{16}\max_{|s|\le2}\Bigl[\sum_z|2k_zs+4d_z|+2\sqrt{4-s^2}\Bigr].
\end{equation}
The left side is reached by the Bell-pair strategy of \cref{thm:conf-action}; for flip-symmetric kernels the two sides
are equal.
\end{restatable}

\paragraph{The setting.} As in \cref{app:both1}: a density operator $\rho$ on $H_A\otimes H_B$ (any Hilbert spaces), or
a state $\omega$ on a unital C$^*$-algebra in the commuting-operator model; $\langle T\rangle$ its value on $T$. Shared
coins give averages of strategies without, so we take none. Alice's measurement after signal $z$ (for the regime
predictor, $z$ is the pair of forecast and regime) on input $x$ is $\{E^0_{xz},E^1_{xz}\}$, Bob's on $y$ is
$\{F^0_y,F^1_y\}$, with observables $A_{xz}$, $B_y$, $-I\le A_{xz},B_y\le I$, each $A_{xz}$ commuting with each $B_y$,
effects $P^a_{xz}=\tfrac12(I+(-1)^aA_{xz})$, $Q^b_y=\tfrac12(I+(-1)^bB_y)$, and $B_\pm=B_0\pm B_1$.

\step{1} \emph{The winning probability} (\cref{eq:conf-J}). By Born's rule
$\Pr[\text{win}]=\sum_{x,y,b,z}\tfrac14K(z\mid b)\langle P^{b\oplus xy}_{xz}Q^b_y\rangle$. Expand the bracket as in
\cref{eq:PaQb} and write $K(z\mid b)=k_z+(-1)^bd_z$. Summing over $b$, the terms with one sign factor $(-1)^b$ cancel:
\begin{equation}\label{eq:conf-sumb}
\sum_bK(z\mid b)\bigl\langle P^{b\oplus xy}_{xz}Q^b_y\bigr\rangle
=\tfrac12k_z\bigl(1+(-1)^{xy}\langle A_{xz}B_y\rangle\bigr)+\tfrac12d_z\bigl((-1)^{xy}\langle A_{xz}\rangle+\langle B_y\rangle\bigr).
\end{equation}
Multiply by $\tfrac14$ and add over $x,y,z$. By \cref{eq:conf-sums} the constant gives $\tfrac12$ and Bob's term
vanishes. Alice's term vanishes in the sum over $y$ when $x=1$ and gives $\tfrac18\sum_z2d_z\langle A_{0z}\rangle$ when
$x=0$. The correlation term gives $\tfrac18\sum_zk_z\bigl(\langle A_{0z}B_+\rangle+\langle A_{1z}B_-\rangle\bigr)$. Together,
$\Pr[\text{win}]=\tfrac12+\tfrac1{16}\langle J_K\rangle$ with $J_K$ of \cref{eq:conf-J}. For the regime predictor,
grouping the signals by regime, $J_K=\sum_r\pi(r)J^{(r)}$, where $J^{(r)}$ is \cref{eq:sk-J} at $c=c_r$ with Alice's
observables $A_{x(z,r)}$.

\step{2} \emph{Alice's reply.} $A_{0z}$ commutes with the Hermitian $2k_zB_++4d_zI=2k_z(B_++2\gamma_zI)$ and $A_{1z}$
with $2k_zB_-$, so by \cref{eq:reply} ($TK\le|K|$)
\begin{equation}\label{eq:conf-reply}
J_K\ \le\ \sum_z2k_z\bigl|B_++2\gamma_zI\bigr|+2\,|B_-| .
\end{equation}

\step{3} \emph{Bob.} By \cref{eq:bob4} and the operator monotonicity of the square root, $|B_-|\le\sqrt{4I-B_+^2}$, so
$J_K\le f_K(B_+)$ with $f_K$ of \cref{eq:conf-f}, defined by the functional calculus on the spectrum of $B_+$, which lies
in $[-2,2]$ where $f_K$ is continuous.

\step{4} \emph{One function of $B_+$.} A function bounded by $m$ on the spectrum gives an operator bounded by $mI$, so
\begin{equation}\label{eq:conf-upper}
\Pr[\text{win}]\ \le\ \frac12+\frac1{16}\max_{|s|\le2}f_K(s),\qquad f_K(s)=\sum_z|2k_zs+4d_z|+2\sqrt{4-s^2}.
\end{equation}
This is the right side of \cref{eq:conf-anychannel}. The operator $B_+$ is Bob's and does not depend on the signal, so
the sum over all signals, and for the regime predictor over all regimes, is taken \emph{inside} $f_K$ before the
maximum over $s$. (Regime by regime the bound would be $\sum_r\pi(r)\max_sf_{K_{p_r}}(s)\ge\max_s\sum_r\pi(r)f_{K_{p_r}}(s)$;
it is valid but weaker, and it is the value when Bob sees the regime, \cref{rem:conf-bob}.)

\step{5} \emph{Flip symmetry.} If $K(\bar z\mid t)=K(z\mid1\oplus t)$ for an involution $z\mapsto\bar z$, then
$k_{\bar z}=k_z$ and $\gamma_{\bar z}=-\gamma_z$, so reindexing by $z\mapsto\bar z$ gives
$\sum_zk_z|s+2\gamma_z|=\sum_zk_z|s-2\gamma_z|$, and with $|a+b|+|a-b|=2\max\{|a|,|b|\}$,
\begin{equation}\label{eq:conf-sym}
\sum_z2k_z|s+2\gamma_z|=\sum_zk_z\bigl(|s+2\gamma_z|+|s-2\gamma_z|\bigr)=\sum_z4k_z\max\bigl\{\tfrac{|s|}2,|\gamma_z|\bigr\}
=4\,\Ex\max\bigl\{\tfrac{|s|}2,\Gamma\bigr\}.
\end{equation}
So $f_K$ is even and, with $|s|=2C$, \cref{eq:conf-upper} becomes the upper bound in \cref{eq:conf-action}.

\step{6} \emph{A Bell pair reaches the left side of \cref{eq:conf-anychannel}, for every kernel.} Fix $C\in[0,1]$,
$S=\sqrt{1-C^2}$. On the Bell pair $\Phi^+$, for real combinations of $Z$ and $X$,
\begin{equation}\label{eq:conf-bellcorr}
\langle(aZ+bX)\otimes(c'Z+d'X)\rangle=ac'+bd',\qquad\langle(aZ+bX)\otimes I\rangle=\langle I\otimes(c'Z+d'X)\rangle=0 .
\end{equation}
Let Bob measure $B_0=CZ+SX$, $B_1=CZ-SX$ on his qubit, so $B_+=2C\,Z$ and $B_-=2S\,X$; let Alice measure $A_{1z}=X$,
and $A_{0z}=\operatorname{sgn}(d_z)\,I$ (answer the more likely value of $b$) if $|\gamma_z|>C$, $A_{0z}=Z$ otherwise. By
\cref{eq:conf-bellcorr} a signal with $A_{0z}=Z$ gives $\langle A_{0z}(2k_zB_++4d_z)\rangle=4k_zC$, one with
$A_{0z}=\operatorname{sgn}(d_z)I$ gives $4|d_z|=4k_z|\gamma_z|$, and $\sum_z2k_z\langle A_{1z}B_-\rangle=4S$. So
\begin{equation}\label{eq:conf-bellvalue}
\Pr[\text{win}]=\frac12+\frac14\Bigl[\sum_zk_z\max\{C,|\gamma_z|\}+\sqrt{1-C^2}\Bigr]
=\frac12+\frac14\Bigl[\Ex\max\{C,\Gamma\}+\sqrt{1-C^2}\Bigr].
\end{equation}
The bracket is continuous in $C$ on $[0,1]$, so a maximizer exists; this proves the left inequality of
\cref{eq:conf-anychannel} and, with Step 5, \cref{thm:conf-action} and the last claim of \cref{prop:conf-anychannel}.

\step{7} \emph{The other forms.} For the regime predictor $\Ex\max\{C,\Gamma\}=\Ex_R\max\{C,c_R\}$, which is
\cref{eq:conf-action-reg}. For \cref{eq:conf-gain}, $\max\{C,\gamma\}=\gamma+(C-\gamma)^+$, so
\begin{equation}\label{eq:conf-gainproof}
\frac12+\frac14\Bigl[\Ex\max\{C,\Gamma\}+\sqrt{1-C^2}\Bigr]
=\frac12+\frac14\bigl(1+\Ex\Gamma\bigr)+\frac14\Bigl[\Ex(C-\Gamma)^+-\bigl(1-\sqrt{1-C^2}\bigr)\Bigr],
\end{equation}
and $\tfrac12+\tfrac14(1+\Ex\Gamma)=\tfrac{1+\pbar}2$ by \cref{eq:conf-acc}. At $C=0$ the bracket is $0$, so the
maximum is positive exactly when some $C\in(0,1]$ makes the bracket positive.
\qed

\noindent For constant confidence $c$ the candidates are $0$, $c$, $1$ and $1/\sqrt2$ (if $1/\sqrt2>c$), and the
maximum of the bracket in \cref{eq:conf-gain} is $\max\{0,\sqrt2-1-c\}$: for $C\le c$ it is $\sqrt{1-C^2}-1\le0$; for
$C>c$ it is $C-c-1+\sqrt{1-C^2}$, whose maximum over $C\in(c,1]$ is $\sqrt2-1-c$ at $C=1/\sqrt2$ when $c<1/\sqrt2$ and is
negative when $c\ge1/\sqrt2$ (the function decreases on $(c,1]$ and is $\sqrt{1-c^2}-1\le0$ at $c$). This recovers
\cref{thm:both1}.

\noindent The two sides can differ. For the Z-channel in which $b=0$ always gives $z=0$ and $b=1$ gives $z=0$ or $1$
with probability $\tfrac12$ each, the left side is $0.875$ (the classical value) and the right side $0.904508$;
numerically, the NPA hierarchy at level $1+AB$~\citep{S:npa2007,S:npa2008} gives the upper bound $0.878420$.

\noindent The value for kernels without flip symmetry is open.

\subsection{Proof of \texorpdfstring{\cref{thm:conf-input}}{the theorem on case 2}}\label{app:conf-input}

\renewcommand{\ttlconfinput}{case 2 with Bell pairs, any AI predictor of Bob's private bit; restated}\thmconfinput*

\begin{proof}
\step{1} \emph{An XOR game.} The forecast depends only on $y$, so Alice's input is $s=(x,z)$, Bob's is $y$, the inputs
have probability $\pi(x,z,y)=\tfrac14K(z\mid y)$, and the team wins when $a\oplus b=xy$. For observables $A_s,B_y$,
\begin{equation}\label{eq:conf-xor}
\Pr[\text{win}]=\frac12+\frac12\,\varepsilon,\qquad \varepsilon=\sum_{x,z,y}\tfrac14K(z\mid y)(-1)^{xy}\langle A_{xz}B_y\rangle .
\end{equation}
\step{2} \emph{Vectors.} Purify $\rho$ to a unit vector $\xi$ (Alice's and Bob's operators act on their factors; the
purifying system is idle), or, in the commuting-operator model, take $\xi$ the cyclic vector of the GNS representation
of $\omega$. Put $\alpha_s=A_s\xi$ and $\beta_y=B_y\xi$, real vectors for the inner product
$\mathrm{Re}\langle\cdot,\cdot\rangle$. Then $\langle A_sB_y\rangle=\langle\xi,A_sB_y\xi\rangle=\langle\alpha_s,\beta_y\rangle$,
which is real since $A_sB_y$ is Hermitian ($A_s$, $B_y$ commute), and $|\alpha_s|^2=\langle A_s^2\rangle\le1$,
$|\beta_y|\le1$. So
\begin{equation}\label{eq:conf-eps}
\varepsilon=\sum_{x,z}\langle\alpha_{xz},\omega_{xz}\rangle\le\sum_{x,z}|\omega_{xz}|,\qquad
\omega_{xz}=\tfrac14\bigl(u_z+(-1)^xv_z\bigr),\quad u_z=K(z\mid0)\beta_0,\ v_z=K(z\mid1)\beta_1 .
\end{equation}
\step{3} \emph{One signal.} By the Cauchy--Schwarz inequality in $\mathbb R^2$ and the parallelogram law,
\begin{equation}\label{eq:conf-par}
|u+v|+|u-v|\le\sqrt2\,\sqrt{|u+v|^2+|u-v|^2}=2\sqrt{|u|^2+|v|^2},
\end{equation}
with equality if and only if $|u+v|=|u-v|$, that is $\langle u,v\rangle=0$. With $|\beta_y|\le1$,
$|\omega_{0z}|+|\omega_{1z}|\le\tfrac12\sqrt{K(z\mid0)^2+K(z\mid1)^2}$, and so
$\Pr[\text{win}]\le\tfrac12+\tfrac14\sum_z\sqrt{K(z\mid0)^2+K(z\mid1)^2}$.
\step{4} \emph{A Bell pair reaches it.} Bob measures $B_0=Z$, $B_1=X$; after signal $z$ Alice measures
$A_{xz}=\cos\theta_{xz}Z+\sin\theta_{xz}X$ with $(\cos\theta_{xz},\sin\theta_{xz})$ the unit vector along
$\bigl(K(z\mid0),(-1)^xK(z\mid1)\bigr)$ (any unit vector if both are $0$). By \cref{eq:conf-bellcorr},
$\sum_y\tfrac14K(z\mid y)(-1)^{xy}\langle A_{xz}B_y\rangle=\tfrac14\sqrt{K(z\mid0)^2+K(z\mid1)^2}$ for each $x$ and $z$,
so $\varepsilon=\tfrac12\sum_z\sqrt{K(z\mid0)^2+K(z\mid1)^2}$: the bound is reached. Bob's measurements do not depend
on $K$.
\step{5} \emph{Other forms.} Since
\begin{equation}\label{eq:conf-l2}
K(z\mid0)^2+K(z\mid1)^2=k_z^2\bigl((1+\gamma_z)^2+(1-\gamma_z)^2\bigr)=4k_z^2\,\frac{1+\gamma_z^2}2,
\end{equation}
we get the second form of \cref{eq:conf-input}; for the regime predictor $\tfrac{1+c_r^2}2=p_r^2+(1-p_r)^2$, which
gives \cref{eq:conf-input-reg}.
\step{6} \emph{Comparison.} By \cref{thm:conf-alone} the classical value is
$\tfrac12+\tfrac14\sum_z\max_tK(z\mid t)$, and for each signal
\begin{equation}\label{eq:conf-l2inf}
\sqrt{K(z\mid0)^2+K(z\mid1)^2}\ \ge\ \max_tK(z\mid t),
\end{equation}
with equality if and only if $\min_tK(z\mid t)=0$. So the value with a Bell pair is larger exactly when
$\delta(K)>0$.
\end{proof}

\noindent For $K_p$ this is \cref{thm:both2}, with $\delta=2(1-p)$; \cref{lem:vectors} is the case of two signals.

\subsection{Proofs of \texorpdfstring{\cref{thm:conf-order,cor:conf-erasure,cor:conf-flag}}{the order theorem and its corollaries}
and \texorpdfstring{\cref{rem:conf-bob}}{the remark on who sees the confidence}}\label{app:conf-order}

\renewcommand{\ttlconforder}{equal accuracy, ordered by confidence; restated}\thmconforder*

\begin{proof}
(a) is the last sentence of \cref{thm:conf-alone}. (b), (c), right ends: by \cref{lem:conf-dominate}, $K$ is a garbling of $E_\eta$, and
$E_\eta$, $K^{\mathrm{flag}}_\eta$ are garblings of each other, so \cref{prop:gen-likelihood}(b) gives $\VPQ{j}(K)\le\VPQ{j}(K^{\mathrm{flag}}_\eta)$ in either
case, for every kernel; the values of $K^{\mathrm{flag}}_\eta$ are \cref{cor:conf-erasure}. Left ends: in case~1 Alice may ignore the
forecast, which gives $(2+\sqrt2)/4$ with a Bell pair~\citep{S:tsirelson1980}, or the state, which gives $(1+\pbar)/2$ by
(a). In case~2, $h(\gamma)=\sqrt{(1+\gamma^2)/2}=|(1,\gamma)|/\sqrt2$ is convex, so by \cref{eq:conf-input} and Jensen's
inequality $\VPQ{I}(K)=\tfrac12+\tfrac12\Ex h(\Gamma)\ge\tfrac12+\tfrac12h(\Ex\Gamma)=\tfrac12\bigl(1+\sqrt{\pbar^2+(1-\pbar)^2}\bigr)$,
using $h(2\pbar-1)^2=\pbar^2+(1-\pbar)^2$. (d) The left ends are the values of $K_{\pbar}$ (\cref{thm:both1,thm:both2}).
If $\Gamma$ is below $\Gamma'$ in the increasing convex order, $\Ex h(\Gamma)\le\Ex h(\Gamma')$, since $h$ is increasing
and convex on $[0,1]$, gives the claim in case~2; in case~1, for each $C$, $\gamma\mapsto\max\{C,\gamma\}$ is
increasing and convex on $[0,1]$, so the bracket of \cref{eq:conf-action} for $K$ is at most that for $K'$ at every
$C$; a maximum over $C$ of functionals that are monotone in this order is again monotone, so the same holds for the
maxima. For kernels of equal accuracy, $\Ex\Gamma=\Ex\Gamma'$, and the increasing convex order is the convex
order~\citep{S:shaked2007}.
\end{proof}

\renewcommand{\ttlconferasure}{the flagged AI predictor; restated}\restateshared{cor:conf-erasure}{\corconferasure*}

\begin{proof}
\step{1} \emph{Case 1.} $K^{\mathrm{flag}}_\eta$ is flip-symmetric with $\Gamma=1$ with probability $\eta$ and $\Gamma=0$ otherwise,
so in \cref{eq:conf-action} $g(C)=\eta+(1-\eta)C+\sqrt{1-C^2}$. It is concave on $[0,1]$, with derivative
$(1-\eta)-C/\sqrt{1-C^2}$, which vanishes at $C^*=u/\sqrt{1+u^2}$, $u=1-\eta$; there
$g(C^*)=\eta+\frac{u^2+1}{\sqrt{1+u^2}}=\eta+\sqrt{1+u^2}$. With $\eta=2\pbar-1$, $u=2(1-\pbar)$, this is
\cref{eq:conf-flag}.
\step{2} \emph{Strict separation.} Let $\tfrac12<\pbar<1$, so $0<u<1$. First,
$\VPQ{A}(K^{\mathrm{flag}}_\eta)-\tfrac{1+\pbar}2=\tfrac14\bigl(\sqrt{1+u^2}-1\bigr)>0$, since $\tfrac{1+\pbar}2=\tfrac12+\tfrac14(1+\eta)$.
Second, $\VPQ{A}(K^{\mathrm{flag}}_\eta)-\tfrac{2+\sqrt2}4=\tfrac14\bigl(\psi(u)-\sqrt2\bigr)$ with $\psi(u)=1-u+\sqrt{1+u^2}$; since
$\psi'(u)=-1+u/\sqrt{1+u^2}<0$ and $\psi(1)=\sqrt2$, $\psi(u)>\sqrt2$ for $u<1$. By \cref{thm:both1},
$\VPQ{A}(K_{\pbar})=\max\{(2+\sqrt2)/4,(1+\pbar)/2\}$.
\step{3} \emph{Case 2.} $\Ex h(\Gamma)=\eta+(1-\eta)/\sqrt2$, so $\VPQ{I}(K^{\mathrm{flag}}_\eta)=\tfrac12+\tfrac12\eta+\tfrac{1-\eta}{2\sqrt2}
=\eta+(1-\eta)\bigl(\tfrac12+\tfrac1{2\sqrt2}\bigr)=\eta+(1-\eta)\tfrac{2+\sqrt2}4$.
\end{proof}

\renewcommand{\ttlconfflag}{an AI predictor that sometimes knows nothing; restated}\restateshared{cor:conf-flag}{\corconfflag*}

\begin{proof}
The left side of \cref{eq:conf-anychannel} holds for every action kernel, and by Step 7 of the proof of
\cref{thm:conf-action} it equals $\tfrac{1+\pbar}2+\tfrac14\max_C[\Ex(C-\Gamma)^+-(1-\sqrt{1-C^2})]$. For $C\in[0,1]$,
$\Ex(C-\Gamma)^+\ge P_0C$, and $\sqrt{1-C^2}\ge1-C^2$, so the bracket is at least $P_0C-C^2$, which equals
$P_0^2/4$ at $C=P_0/2$.
\end{proof}

\begin{proof}[Proof of \cref{rem:conf-bob}]
If both players see $R$, it is shared randomness independent of the private bits, and both players' measurements may
depend on it. Given $R=r$ the team plays the game of \cref{thm:both1} (case~1) or \cref{thm:both2} (case~2) at
accuracy $p_r$ with some state and measurements, so its winning probability given $R=r$ is at most $\VPQ{A}(p_r)$ or
$\VPQ{I}(p_r)$; averaging over $R$ gives the upper bound. One Bell pair reaches it: in each regime the team uses the
strategy that reaches $\VPQ{j}(p_r)$ (in case~1 Tsirelson's measurements or the plan of \cref{thm:v1}; in case~2 the
strategy of \cref{thm:both2}), all on the same pair. In case~2 the average is \cref{eq:conf-input-reg}, already reached
without Bob seeing $R$.
\end{proof}

\section{Proofs for the general model and the common-mass bound}\label{app:gen}

Throughout, $G=(X,Y,A,B,\mu,u)$ is a finite common-payoff game, $K$ a kernel on the target $t$, and $\tau(y,b)$ the
target: $\tau(y,b)=b$ for an action predictor and $\tau(y,b)=y$ for an input predictor. For a fixed Bob plan $g$ we
write $\tau_g(y)=\tau(y,g(y))$. All sums are finite.

\subsection{The model}\label{app:gen-model}

\renewcommand{\ttlgenlaw}{the joint laws; restated}\restateshared{lem:gen-law}{\lemgenlaw*}

\begin{proof}
\emph{Classical law.} Every factor of \cref{eq:gen-claw} is nonnegative. Summing in the order $a$, $z$, $b$,
$\lambda$, $(x,y)$, each factor is a probability law in its own variable given the earlier ones: $\sum_aP_A(a\mid
x,z,\lambda)=1$; $\sum_zK(z\mid t)=1$ for each $t$, in particular for $t=b$ once $b$ is fixed; then $\sum_bP_B(b\mid
y,\lambda)=1$, $\sum_\lambda P(\lambda)=1$ and $\sum_{x,y}\mu(x,y)=1$. Given $(x,y,\lambda,b)$ with positive
probability, the conditional law of $z$ is
\begin{equation}\label{eq:app-gen-cond}
\frac{\mu(x,y)P(\lambda)P_B(b\mid y,\lambda)K(z\mid t)\sum_aP_A(a\mid x,z,\lambda)}{\mu(x,y)P(\lambda)P_B(b\mid
y,\lambda)\sum_{z'}K(z'\mid t)\sum_aP_A(a\mid x,z',\lambda)}=K(z\mid t),
\end{equation}
and Bob's answer has the law $P(b\mid x,y)=\sum_\lambda P(\lambda)P_B(b\mid y,\lambda)$, which involves neither $x$ nor
$K$.

\emph{Quantum law.} Since $E^a_{xz}\ge0$, $F^b_y\ge0$ and $\rho\ge0$, the operator $E^a_{xz}\otimes F^b_y$ is positive
and $\Tr[\rho(E^a_{xz}\otimes F^b_y)]\ge0$. As $\sum_aE^a_{xz}=I$,
\begin{equation}\label{eq:app-gen-qmarg}
\sum_a\Tr\bigl[\rho(E^a_{xz}\otimes F^b_y)\bigr]=\Tr\bigl[\rho_BF^b_y\bigr]=:P_B(b\mid y),
\end{equation}
which does not depend on $(x,z)$, and $\sum_bP_B(b\mid y)=\Tr\rho=1$. So summing \cref{eq:gen-qlaw} over $a$, then $z$
(where $t$ is fixed once $b$ is), then $b$ and $(x,y)$ gives $1$. Given $(x,y,b)$ with $P_B(b\mid y)>0$, the forecast
has law $\mu K(z\mid t)P_B(b\mid y)/(\mu P_B(b\mid y))=K(z\mid t)$, and Bob's answer has law $P_B(b\mid y)$. Shared
randomness mixes such laws and keeps all three properties.
\end{proof}

\renewcommand{\ttlgendet}{coins do not help; restated}\restateshared{lem:gen-det}{\lemgendet*}

\begin{proof}
A deterministic seed and deterministic strategies are fixed plans, so $\VP{j}\ge\max_{f,g}U^j_K(f,g)$. Conversely, fix
the seed $\lambda$. The payoff is
\begin{equation}\label{eq:app-gen-behav}
U_\lambda=\sum_{x,y,b}\mu(x,y)P_B(b\mid y,\lambda)\sum_zK\bigl(z\mid\tau(y,b)\bigr)\sum_aP_A(a\mid x,z,\lambda)\,u(x,y,a,b).
\end{equation}
It is linear in each row $P_A(\cdot\mid x,z,\lambda)$ separately; replacing each row by a point mass on a maximizing
answer $f(x,z)$ does not lower $U_\lambda$. With $f$ fixed, $U_\lambda=\sum_y\sum_bP_B(b\mid y,\lambda)\,d(y,b)$ with
$d(y,b)=\sum_x\mu(x,y)\sum_zK(z\mid\tau(y,b))\,u(x,y,f(x,z),b)$, linear in each row $P_B(\cdot\mid y,\lambda)$; a point
mass on $g(y)\in\arg\max_bd(y,b)$ does not lower it. Hence $U_\lambda\le U^j_K(f,g)\le\max_{f,g}U^j_K$, and the
average over $\lambda$ is at most the same.
\end{proof}

\renewcommand{\ttlgenpolicy}{Bob's plan sets Alice's kernel; restated}\restateshared{lem:gen-policy}{\lemgenpolicy*}

\begin{proof}
(a) Substitute $t=g(y)$ in \cref{eq:gen-UA}; the result is \cref{eq:gen-UI} with the kernel $K(\cdot\mid g(y))$.
(b) If $g\equiv b_0$, the forecast law $K(\cdot\mid b_0)$ is the same for every $y$, so
\begin{equation}\label{eq:app-gen-const}
U^{\mathrm A}_K(f,g)=\sum_zK(z\mid b_0)\sum_{x,y}\mu(x,y)\,u\bigl(x,y,f(x,z),b_0\bigr)\le\sum_zK(z\mid b_0)\,\VC(G)=\VC(G),
\end{equation}
because each inner sum is the payoff of the classical plan $(f(\cdot,z),g)$. An optimal fixed plan reaches $\VP{A}(G,K)$ (\cref{lem:gen-det}); if $\VP{A}>\VC$ its Bob is not constant. (c) With the perfect action
kernel, $U^{\mathrm A}_{\mathrm{id}}(f,g)=\sum_{x,y}\mu u(x,y,f(x,g(y)),g(y))=U^{\mathrm I}_{\mathrm{id}}(f',g)$ for
$f'(x,y)=f(x,g(y))$, so it is at most $\VP{I}(\mathrm{id})$.
\end{proof}

\renewcommand{\ttlgenlikelihood}{only the kernel matters; restated}\restateshared{prop:gen-likelihood}{\propgenlikelihood*}

\begin{proof}
(a) In \cref{eq:gen-claw} and \cref{eq:gen-qlaw} the predictor enters only through the factor $K(z\mid t)$, so two
predictors with the same kernel give the same laws and the same values. A predictor whose report $r$ ranges over a
finite set is the kernel $K(r\mid t)$.

(b) Classical: for a fixed plan $(f,g)$ with $K'$, let Alice, given $z$ from $K$, draw $w\sim Q(\cdot\mid z)$ with a
private coin and answer $f(x,w)$. Given $t$, $w$ has law $\sum_zQ(w\mid z)K(z\mid t)=K'(w\mid t)$ and is independent
of everything else, so the payoff is $U^j_{K'}(f,g)$; by \cref{lem:gen-det} it is at most $\VP{j}(G,K)$. Quantum: given
a strategy $(E'^a_{xw},F^b_y,\rho)$ for $K'$, the operators $E^a_{xz}=\sum_wQ(w\mid z)E'^a_{xw}$ form a POVM for each
$(x,z)$, and
\begin{equation}\label{eq:app-gen-qgarble}
\sum_zK(z\mid t)\Tr\bigl[\rho(E^a_{xz}\otimes F^b_y)\bigr]=\sum_wK'(w\mid t)\Tr\bigl[\rho(E'^a_{xw}\otimes F^b_y)\bigr],
\end{equation}
so the strategy with $K$ pays the same.

(c) Let $\pi$ be uniform on $B$, $|B|=m$, $C(\hat b\mid b)$ the kernel from $b$ to the guess, $P(\hat
b)=\sum_b\pi(b)C(\hat b\mid b)$, and $w(b,\hat b)=p$ if $b=\hat b$ and $(1-p)/(m-1)$ otherwise. Calibration says
$\Pr(b\mid\hat b)=w(b,\hat b)$ for every $\hat b$ with $P(\hat b)>0$, that is, by Bayes, $C(\hat b\mid b)=m\,P(\hat
b)\,w(b,\hat b)$ on the support $S$ of $P$. Summing over $\hat b\in S$ for a fixed $b$,
\begin{equation}\label{eq:app-gen-calib}
1=m\sum_{\hat b\in S}P(\hat b)\,w(b,\hat b)=m\Bigl(\frac{1-p}{m-1}+\Bigl(p-\frac{1-p}{m-1}\Bigr)P(b)\ind{b\in S}\Bigr).
\end{equation}
If some $b\notin S$, then $m(1-p)/(m-1)=1$, i.e.\ $p=\tfrac1m$, excluded. So $S=B$, and since $p-\frac{1-p}{m-1}=
\frac{mp-1}{m-1}\ne0$, \cref{eq:app-gen-calib} gives $P(b)=\tfrac1m$ for all $b$ and $C=\Kp$. Conversely, if $C=\Kp$
and $b$ is uniform, Bayes gives the stated posterior. The report is a function of $\hat b$, so its kernel factors
through $\hat b$, and $\hat b$ is sufficient.
\end{proof}

\noindent Part (b) is the easy direction of Blackwell's theorem~\citep{S:blackwell1953}; the converse (a more valuable
kernel in every decision problem is a garbling) is not used.

\subsection{Proof of \texorpdfstring{\cref{thm:worth-mass}}{the common-mass bound}}\label{app:gen-mass}

\renewcommand{\ttlworthmass}{common-mass bound; restated}\thmworthmass*

\begin{proof}
(a) Fix $g$ and $f$. Let $\nu(z)=\min_tK(z\mid t)$ and $R(z\mid t)=K(z\mid t)-\nu(z)\ge0$, so $\sum_z\nu(z)=\delta$ and
$\sum_zR(z\mid t)=1-\delta$ for every $t$. Split the payoff:
\begin{equation}\label{eq:app-gen-split}
U^j_K(f,g)=\sum_z\nu(z)\sum_{x,y}\mu(x,y)u\bigl(x,y,f(x,z),g(y)\bigr)+\sum_{x,y,z}\mu(x,y)R\bigl(z\mid\tau_g(y)\bigr)
u\bigl(x,y,f(x,z),g(y)\bigr).
\end{equation}
The first inner sum is the payoff of the classical plan $(f(\cdot,z),g)$, at most $\beta_{\mathrm C}(g)$, so the first
term is at most $\delta\,\beta_{\mathrm C}(g)$. In the second, group the $y$ by the value $s=\tau_g(y)$:
\begin{equation}\label{eq:app-gen-group}
\begin{aligned}
&\sum_x\sum_s\sum_zR(z\mid s)\sum_{y:\,\tau_g(y)=s}\mu(x,y)u\bigl(x,y,f(x,z),g(y)\bigr)\\
&\qquad\le\sum_x\sum_s(1-\delta)\max_a\sum_{y:\,\tau_g(y)=s}\mu(x,y)u\bigl(x,y,a,g(y)\bigr).
\end{aligned}
\end{equation}
For the input predictor $\tau_g(y)=y$ and the right side is $(1-\delta)\beta^{\mathrm I}_{\mathrm F}(g)$; for the
action predictor $\tau_g(y)=g(y)$ and it is $(1-\delta)\beta^{\mathrm A}_{\mathrm F}(g)$. Maximize over $f$.

(b) $\max_fU^j_{\mathrm{id}}(f,g)=\beta^j_{\mathrm F}(g)$ (take $\delta=0$, $K=\mathrm{id}$ above, with equality for the
maximizing $f$), so $\VP{j}(\mathrm{id})=\max_g\beta^j_{\mathrm F}(g)$ by \cref{lem:gen-det}; likewise $\VC=\max_g\beta_{\mathrm
C}(g)$. Take the maximum of \cref{eq:worth-plan} over $g$ and use \cref{lem:gen-det}.

(c) By (b), $\VP{j}\le \VC+(1-\delta)(\VP{j}(\mathrm{id})-\VC)$, and $\VP{j}<\VQ$ follows when
$(1-\delta)(\VP{j}(\mathrm{id})-\VC)<\VQ-\VC$, which is \cref{eq:worth-RQ}.

(d) For each seed $\lambda$ the strategy is a fixed plan against $K_\lambda$ (after \cref{lem:gen-det} applied seed by
seed), so its payoff is at most $\delta(K_\lambda)\VC+(1-\delta(K_\lambda))\VP{j}(\mathrm{id})$ by (b); average over
$\lambda$. Finally $\min_t\Ex_\Lambda K_\Lambda(z\mid t)\ge\Ex_\Lambda\min_tK_\Lambda(z\mid t)$; sum over $z$.
\end{proof}

\noindent Since the bound in (d) decreases in $\bar\delta$ when $\VP{j}(\mathrm{id})\ge \VC$, it is weaker than the bound with
$\delta(\Ex_\Lambda K_\Lambda)$ would be; the latter is false in general (the example in \cref{thm:worth-mass}(d)). The proof
of (a) is plan by plan: it never uses that Bob is one player, so it holds when Bob's plans are restricted to products
(a team on Bob's side).

\renewcommand{\ttlworthnecessary}{necessary accuracy; restated}\restateshared{cor:worth-necessary}{\corworthnecessary*}

\begin{proof}
For $p\ge\tfrac1m$ every column minimum of $\Kp$ is $(1-p)/(m-1)$, so $\delta(\Kp)=m(1-p)/(m-1)$. If $\VQ\le \VP{j}(G,\Kp)$, \cref{thm:worth-mass}(b) gives $\VQ-\VC\le(1-\delta)(\VP{j}(\mathrm{id})-\VC)$, i.e.\
$R^j_{\mathrm Q}\le1-\delta=(mp-1)/(m-1)$; solve for $p$.
\end{proof}

\renewcommand{\ttlworthtelepathy}{no sure win with positive common mass; restated}\restateshared{cor:worth-telepathy}{\corworthtelepathy*}

\begin{proof}
$\VP{j}(\mathrm{id})\le1$, so \cref{thm:worth-mass}(b) gives $\VP{j}\le1-\delta(K)(1-\VC)<1$.
\end{proof}

\section{Proofs for other games}\label{app:games}

Throughout, by \cref{lem:gen-det} shared and private coins do not raise any of the classical values below, so it
suffices to consider fixed plans; for a fixed plan of Bob's, Alice's best reply is chosen separately at each pair
$(x,z)$ of her input and forecast. All targets are relative to the plan: Alice wins exactly when her answer equals her
\emph{target}, the answer that wins given everything else. For a kernel $K$ on a binary target we use the Bayes success
under a prior $(\pi_0,\pi_1)$,
\begin{equation}\label{eq:app-games-bayes}
\sum_z\max\bigl\{\pi_0K(z\mid0),\,\pi_1K(z\mid1)\bigr\},
\end{equation}
the largest probability with which Alice can name the target from $z$, attained by naming the larger term.

\subsection{Binary-input XOR games}\label{app:games-xor}

\renewcommand{\ttlgamesxor}{binary-input XOR games; restated}\thmgamesxor*

\begin{proof}
Fix a plan of Bob's, $g:\{0,1\}\to\{0,1\}$. Alice's target at $(x,y)$ is $t_x(y)=\tau(x,y)\oplus g(y)$, and at each $x$
she wins with the Bayes success of naming $t_x(y)$ from her forecast, with weights $\mu_{x0},\mu_{x1}$.

\emph{Constant Bob}, $g\equiv k$. At an insensitive $x$ the target is constant and she wins all of $\mu_{x0}+\mu_{x1}$.
At a sensitive $x$ the target is $y\oplus\tau(x,0)\oplus k$, a known relabeling of $y$. In case~1 the forecast is of
$b=k$, so its law does not depend on $y$, and the Bayes success is $\max\{\mu_{x0},\mu_{x1}\}$: she loses
$\min\{\mu_{x0},\mu_{x1}\}$. In case~2 the forecast is $K_p(\cdot\mid y)$, and she loses
$\sum_z\min\{\mu_{x0}K_p(z\mid0),\mu_{x1}K_p(z\mid1)\}=E_x(p)$, \cref{eq:games-Ex}.

\emph{Separating Bob}, $g(y)=y\oplus k$. Now the target is constant at a sensitive $x$, since
$\tau(x,0)\oplus k=\tau(x,1)\oplus1\oplus k$, and is a known relabeling of $y$ at an insensitive $x$. In case~2 the loss
there is $E_x(p)$ as before. In case~1 the forecast is $K_p(\cdot\mid y\oplus k)$; since $K_p$ is symmetric and Alice
knows $k$, this is a forecast of $y$ with kernel $K_p$, and the loss is again $E_x(p)$.

Summing over $x$: in case~1 the constant plans give $V_{\mathrm{const}}$ and the separating plans give
$V_{\mathrm{sep}}(p)$; in case~2 they give $1-\sum_{D_x=1}E_x(p)$ and $V_{\mathrm{sep}}(p)$. These are all four plans,
which proves \cref{eq:games-xor}. If $V_{\mathrm{sep}}(p)>V_{\mathrm{const}}$, a fixed plan with a constant Bob wins at
most $V_{\mathrm{const}}<\VP{A}(G,K_p)$, so every optimal fixed plan has $g(y)=y\oplus k$. An optimal plan is an
equilibrium: the payoff is common and, by \cref{ass:fixed}, the kernel stays fixed under a deviation, so a profitable
deviation would give a plan better than optimal.
\end{proof}

\noindent \emph{Fair $Y$.} With $\mu_{xy}=\nu_x/2$ and $p\ge\tfrac12$, $\min\{\mu_{x0},\mu_{x1}\}=\nu_x/2$ and
$E_x(p)=\nu_x(1-p)$, which gives \cref{eq:games-fair}. Separation is strictly better exactly when
$(1-\sigma)(1-p)<\sigma/2$, which is \cref{eq:games-crossover} for $0<\sigma<1$. If $\sigma\ge\tfrac12$ then $\sigma/(2(1-\sigma))\ge\tfrac12$, so
every $p>\tfrac12$ satisfies it; at $\sigma=1$, $V_{\mathrm{const}}=\tfrac12<1=V_{\mathrm{sep}}(p)$. At $\sigma=0$,
$V_{\mathrm{const}}=1$. A numerical check compares \cref{eq:games-xor} with exhaustive search on $1500$ games in
exact arithmetic ($821$ with $V_{\mathrm{sep}}>V_{\mathrm{const}}$, all of whose optimal Bob plans separate).

\begin{restatable}[\ttlgamesxorvq]{lemma}{lemgamesxorvq}\label{lem:games-xor-vq}
For a binary-input XOR game with weights $w_{xy}=\mu(x,y)(-1)^{\tau(x,y)}$,
\begin{equation}\label{eq:games-xor-vq}
\VQ(G)=\frac12+\frac12\max_{-1\le c\le1}f(c),\qquad f(c)=\sum_{x}\sqrt{w_{x0}^2+w_{x1}^2+2w_{x0}w_{x1}c},
\end{equation}
and $f$ is concave, so for every $c_0\in(-1,1)$, $\max_cf\le f(c_0)+\max\{f'(c_0)(1-c_0),\,-f'(c_0)(1+c_0)\}$. The value
is attained by one Bell pair.
\end{restatable}

\begin{proof}
By Tsirelson's theorem~\citep{S:tsirelson1980} in the form for XOR games~\citep{S:cleve2004}, $\VQ(G)=\tfrac12+
\tfrac12\beta$ with $\beta=\max\sum_{x,y}w_{xy}\langle u_x,v_y\rangle$ over unit vectors $u_x,v_y$ of a real Hilbert space.
For fixed $v_0,v_1$ the best $u_x$ is the unit vector along $w_{x0}v_0+w_{x1}v_1$ (any unit vector if it is $0$), which
gives $\sum_x\|w_{x0}v_0+w_{x1}v_1\|=f(\langle v_0,v_1\rangle)$; every $c\in[-1,1]$ is the inner product of two unit
vectors in the plane. Each term of $f$ is the square root of a nonnegative affine function of $c$, hence concave, and
a concave function lies below each of its tangent lines; the tangent line at $c_0$ is largest at an endpoint. Unit
vectors in a plane are realized on a Bell pair by observables in the $x$--$z$ plane of the Bloch sphere, whose
correlation on $\Phi^+$ is the inner product of their Bloch vectors.
\end{proof}

\subsection{Biased CHSH}\label{app:games-biased}

\renewcommand{\ttlgamesbiased}{biased CHSH; the quantum value is known from Lawson, Linden and Popescu~\citep{S:lawson2010}; restated}\thmgamesbiased*

\begin{proof}
\emph{The AI predictor alone.} Alice's target is $a=xy\oplus g(y)$. For a constant Bob it is constant at $x=0$ and a
relabeling of $y$ at $x=1$; for a separating Bob, $g(y)=y\oplus k$, it is a relabeling of $y$ at $x=0$ and constant at
$x=1$. Each of Alice's inputs has probability $\tfrac12$, so she wins with $\tfrac12(1+s)$, where $s$ is the Bayes
success \cref{eq:app-games-bayes} of naming Bob's bit (or, in case~1, his answer) under the prior $(1-q,q)$. In case~2,
for any kernel, $s=s_q(K)$ whatever Bob does, which proves $\VP{I}(G_q,K)=\tfrac12(1+s_q(K))$. For $K_p$ with
$p\ge\tfrac12\ge q$, the term at $z=0$ is $\max\{(1-q)p,q(1-p)\}=(1-q)p$, and the term at $z=1$ is
$\max\{(1-q)(1-p),qp\}$, which is $(1-q)(1-p)$ for $p\le1-q$ and $qp$ otherwise; so $s_q(K_p)=\max\{1-q,p\}$. In case~1 a
separating Bob makes the forecast a forecast of $y\oplus k$ with the symmetric kernel $K_p$, again success
$\max\{1-q,p\}$, and a constant Bob makes it uninformative, success $1-q$, which is not larger.

\emph{Quantum value.} $G_q$ is a binary-input XOR game with $w_{00}=w_{10}=\tfrac{1-q}2$, $w_{01}=\tfrac q2$,
$w_{11}=-\tfrac q2$. By \cref{lem:games-xor-vq}, with $a=q^2+(1-q)^2$ and $b=q(1-q)$,
\begin{equation}\label{eq:app-games-biased-f}
f(c)=\tfrac12\Bigl[\sqrt{a+2bc}+\sqrt{a-2bc}\Bigr],
\end{equation}
which is concave and even in $c$, hence largest at $c=0$, where it equals $\sqrt a$. This gives $\VQ(G_q)$;
Lawson, Linden and Popescu found the same value for CHSH with independently biased inputs (their Eqs.~(14)--(16), region~2, with Alice's
bit fair)~\citep{S:lawson2010}. A Bell pair attains it with Bob measuring $Z$ and $X$.

\emph{Matching accuracy.} Since $a-(1-q)^2=q^2>0$, $\sqrt a>1-q$, so $\tfrac12(1+\max\{1-q,p\})\ge\tfrac12(1+\sqrt a)$
holds exactly when $p\ge\sqrt a$.
\end{proof}

\noindent Checked numerically: $420$ exact instances ($q=k/20$, $p=j/40$, both cases), the any-kernel formula on
$200$ random rational kernels, and the quantum value against the NPA bound (numerical, agreement $10^{-8}$).

\subsection{Chained games}\label{app:games-chained}

\renewcommand{\ttlgameschained}{chained games; the quantum value is known from Wehner~\citep{S:wehner2006}; restated}\thmgameschained*

\begin{proof}
Indices are mod $n$, and $\tau(x,y)=\ind{(x,y)=(0,n-1)}$. Every input pair has probability $\tfrac1{2n}$.

\emph{Input predictor.} Fix a plan $g$ of Bob's. At Alice's input $x$ her target is $t_x(y)=\tau(x,y)\oplus g(y)$ for
$y\in\{x,x-1\}$. Call $x$ \emph{inconsistent} if $t_x(x)\ne t_x(x-1)$. Then
\begin{equation}\label{eq:app-games-parity}
\sum_x\bigl[t_x(x)\oplus t_x(x-1)\bigr]=\sum_x\bigl[\tau(x,x)\oplus\tau(x,x-1)\bigr]+\sum_x\bigl[g(x)\oplus g(x-1)\bigr]
\equiv1+0\pmod 2,
\end{equation}
since $\tau$ equals $1$ on exactly one pair and each $g(y)$ appears twice in the last sum; so the number of
inconsistent inputs is odd, in particular at least one~\citep{S:pearle1970,S:braunstein1990}. At a consistent input Alice
wins surely. At an inconsistent one she must name which of Bob's two equally likely inputs produced $z$, and her best
loss is $\tfrac1{2n}\sum_z\min\{K(z\mid x),K(z\mid x-1)\}=\delta_x(K)/(2n)$. So every plan loses at least
$\min_x\delta_x(K)/(2n)$. Conversely, for any $x^\ast$ the plan with
$g(x)\oplus g(x-1)=\tau(x,x)\oplus\tau(x,x-1)\oplus\ind{x=x^\ast}=\ind{x=0}\oplus\ind{x=x^\ast}$ exists, because these
parities sum to $0$ around the cycle, and it makes $x^\ast$ the only inconsistent input.

\emph{Action predictor.} Let Bob answer $b=\ind{y=n-1}$. At $x=0$ the target is $0\oplus0=1\oplus1=0$; at
$1\le x\le n-2$ both $y$ differ from $n-1$ and the target is $0$; at $x=n-1$ the target is $b$, which takes both values.
So Alice loses only at $x=n-1$, where she names $b$ from $z\sim K'(\cdot\mid b)$ and loses
$\tfrac1{2n}\sum_z\min_bK'(z\mid b)=\delta(K')/(2n)$. The input part with the trivial kernel gives
$\VC(C_n)=1-\tfrac1{2n}$, and \cref{thm:worth-mass} with $\VP{j}(\mathrm{id})\le1$ gives
$\VP{A}(C_n,K')\le\delta(K')(1-\tfrac1{2n})+1-\delta(K')=1-\delta(K')/(2n)$.

\emph{Symmetric kernels.} For the $n$-ary $K_p$ with $p\ge\tfrac1n$, the two rows $x$ and $x-1$ have common mass
$\tfrac{1-p}{n-1}$ at each of the $n$ signals, so $\delta_x(K_p)=\tfrac{n(1-p)}{n-1}$; for the binary $K_p$,
$\delta(K_p)=2(1-p)$. This gives \cref{eq:games-chained-sym}.

\emph{Quantum value and matching accuracies.} The value over all states is $\cos^2\frac\pi{4n}$~\citep{S:wehner2006}. A
Bell pair attains it: with observables $\cos\theta\,Z+\sin\theta\,X$ at Bloch angles $\theta_x=x\pi/n$ for Alice and
$\theta_y=(2y+1)\pi/(2n)$ for Bob, the correlation on $\Phi^+$ is $\cos(\theta_x-\theta_y)$, which is $\cos\frac\pi{2n}$
on the pairs $y\in\{x,x-1\}$ with $\tau=0$ and $-\cos\frac\pi{2n}$ on the pair $(0,n-1)$, so the team wins with
$\tfrac12(1+\cos\frac\pi{2n})=\cos^2\frac\pi{4n}$. Setting $1-\tfrac{1-p}n$ and $1-\tfrac{1-p}{2(n-1)}$ equal to
$1-\sin^2\frac\pi{4n}$ gives \cref{eq:games-chained-thr}; both lie in the kernels' range, since
$\sin^2\frac\pi{4n}\le\frac{\pi^2}{16n^2}\le\frac1{2n}$. At these accuracies both kernels have common mass
$2n\sin^2\frac\pi{4n}$, and
$R_{\mathrm Q}=\bigl(\cos^2\frac\pi{4n}-1+\frac1{2n}\bigr)\big/\frac1{2n}=1-2n\sin^2\frac\pi{4n}$.
\end{proof}

\noindent Checked numerically: $184$ exact instances for $n=2,\dots,5$ (grids of $p$ and random rational kernels
with two to four signals), the Bell-pair correlations, and the quantum value against the NPA bound (numerical). Wehner's bound is proved for unit-vector strategies, and Tsirelson's step from a unit vector and
$\pm1$ observables to unit vectors gives its operator form, without commutation. Mixed states and two-outcome POVMs
reduce to vectors of length at most one: purify the state to $\psi$; for observables $-I\le A_x,B_y\le I$ the vectors
$(A_x\otimes I)\psi$ and $(I\otimes B_y)\psi$ have length at most one and their inner products are the correlations;
the bias is linear in each vector, so its maximum over such vectors is reached at unit vectors (standard; the value
itself is cited~\citep{S:wehner2006}).

\subsection{The magic square}\label{app:games-magic}

\renewcommand{\ttlgamesmagic}{magic square; the quantum sure win is known~\citep{S:mermin1990,S:peres1990,S:aravind2002}; restated}\restateshared{prop:games-magic}{\propgamesmagic*}

\begin{proof}
A fixed plan of Bob's is a table: a string of odd parity for each column. The sum of its nine bits is odd, so an odd
number of its rows, one or three, have odd parity; call them \emph{conflicting}, and let $N(g)\in\{1,3\}$ be their
number. At a row that does not conflict Alice can copy Bob's row and win in every column. At a conflicting row any
answer of even parity differs from Bob's row in an odd number of cells, and Alice can make it differ in exactly one
cell, in any column she likes. Let $t(c)$ be the target of the forecast: $t(c)=g(c)$ in case~1, $t(c)=c$ in case~2.
At a conflicting row and signal $z$ she loses $\tfrac19\min_cK(z\mid t(c))$ at best, by flipping the cell of the
column she finds least likely. So for every kernel
\begin{equation}\label{eq:app-games-magic-g}
\max_fU(f,g)=1-\frac{N(g)}9\,\sum_z\min_cK\bigl(z\mid t(c)\bigr).
\end{equation}
With no forecast the sum is $1$, and $\VC=8/9$.

\emph{Case~2.} Here $\sum_z\min_cK(z\mid c)=\delta(K)$ for every table, so a table with one conflicting row is optimal
and $\VP{I}(K)=1-\delta(K)/9$. For the ternary $K_p$, $\delta(K_p)=\tfrac32(1-p)$, which gives $1-(1-p)/6$.

\emph{Case~1.} If the table is constant, $K(z\mid g(c))$ does not depend on $c$ and the sum is $1$. If it is not, at
every signal $z$ some column carries a string other than $z$, so $\min_cK_p(z\mid g(c))=\tfrac{1-p}3$ and the sum is
$\tfrac43(1-p)=\delta(K_p)$, the least possible. For $\tfrac14<p<1$ we have $0<\delta(K_p)<1$, so by
\cref{eq:app-games-magic-g} the optimal tables are exactly the non-constant ones with $N(g)=1$, and
$\VP{A}(K_p)=1-\tfrac4{27}(1-p)$. Of the $64$ tables, $48$ have one conflicting row; the constant ones among them are the
three that repeat $001$, $010$ or $100$, leaving $45$. Of the $24$ tables with three distinct strings, the six that use
$100$, $010$ and $001$ have three conflicting rows (each row has a single $1$); the other $18$ are optimal.

\emph{Bounds and matching.} Both formulas equal the common-mass bound $\delta \VC+(1-\delta)\cdot1$ of
\cref{thm:worth-mass}, with $\VC=8/9$ and a perfect forecast worth $1$. Solving $\tfrac4{27}(1-p)=0.017$ and
$\tfrac16(1-p)=0.017$ gives \cref{eq:games-magic-match}, and $\tfrac43(1-0.88525)=\tfrac32(1-0.898)=0.153$. Both values are
below $1$ for $p<1$ and equal $1$ at $p=1$.
\end{proof}

\noindent The quantum sure win with two Bell pairs is cited~\citep{S:mermin1990,S:peres1990,S:aravind2002}, not proved here.
The measured value $0.9830\pm0.0001$ is the mean over the nine row--column pairs, each played $100{,}000$ times, of the
first variation of the protocol in~\citep{S:science2026} (arXiv versions 1 and 2, main text and Fig.~1); its supplement
also reports $0.9773\pm0.0005$ for the same strategy from a separate run with $10{,}000$ rounds per pair, which is
matched at $p_{\mathrm A}=1-\tfrac{27}4\cdot0.0227=0.846775$ and $p_{\mathrm I}=1-6\cdot0.0227=0.8638$.
Checked numerically: both values on $10$ accuracies each, the any-kernel formula on $40$ random kernels and the
$45$/$18$ counts, in exact arithmetic.

\subsection{The GHZ game}\label{app:games-ghz}

\renewcommand{\ttlgamesghz}{GHZ game; the quantum sure win is known~\citep{S:mermin1990ajp}; restated}\restateshared{prop:games-ghz}{\propgamesghz*}

\begin{proof}
On the four input triples $w=x\oplus y$ and $x\vee y\vee w=x\vee y$. Fix plans $a=f(x,z)$, $b=g_B(y)$, $c=g_C(w)$, and
let $t$ be the target of the forecast ($t=y$ in case~2, $t=g_B(y)$ in case~1).

\emph{Classical value.} Without a forecast, adding $a\oplus b\oplus c$ over the four triples counts each answer
twice, so the sum is even, while $x\vee y\vee w$ adds up to $0+1+1+1$, which is odd. So at least one triple is lost, and
$\VC=\tfrac34$ (the plan $a=1$, $b=c=0$ loses only $(0,0,0)$).

\emph{Upper bound.} Let $\nu(z)=\min_tK(z\mid t)$, so $\sum_z\nu(z)=\delta(K)$ and $K(z\mid t)-\nu(z)\ge0$. Writing
$W\in\{0,1\}$ for the win indicator,
\begin{equation}\label{eq:app-games-ghz}
\begin{aligned}
\Pr[\text{win}]&=\sum_z\nu(z)\,\frac14\sum_{(x,y,w)}W\bigl(f(x,z),g_B(y),g_C(w)\bigr)
+\frac14\sum_{(x,y,w)}\sum_z\bigl(K(z\mid t)-\nu(z)\bigr)W\\
&\le\ \delta(K)\cdot\frac34+\bigl(1-\delta(K)\bigr),
\end{aligned}
\end{equation}
since for each $z$ the first inner sum is a classical plan, worth at most $\tfrac34$, and $W\le1$. This is
\cref{thm:worth-mass} for a team of two on Bob's side, proved plan by plan.

\emph{Attainment.} Case~2: let $b=c=0$, $a=1$ when $x=1$, and when $x=0$ let $a$ be Alice's best guess of $y$ from $z$.
At $x=1$ the target is $1$, and she wins; at $x=0$ we have $y=w$ and the target is $y$, which she names with the Bayes
success $\tfrac12\sum_z\max_yK(z\mid y)=1-\tfrac12\delta(K)$. So she wins with
$\tfrac12+\tfrac12(1-\tfrac12\delta(K))=1-\tfrac14\delta(K)$. Case~1: let $b=y$, $c=0$, $a=0$ when $x=0$ (the target
there is $y\oplus b=0$), and when $x=1$ let $a$ be $1\oplus$ her best guess of $b$ (the target is $1\oplus b$); the
forecast of $b=y$ has kernel $K$, and the count is the same. For $K_p$, $\delta(K_p)=2(1-p)$.

\emph{Sure win.} $1-\delta(K)/4=1$ exactly when $\delta(K)=0$, and $\delta(K_p)=0$ exactly when $p=1$.
\end{proof}

\noindent The GHZ state wins surely with each player measuring $X$ on input $0$ and $Y$ on input
$1$~\citep{S:mermin1990ajp}; cited, and checked numerically. We also checked the
values on $21$ accuracies and $200$ random kernels, in both cases, by exhaustive search in exact arithmetic.

\section{Proofs for one accuracy for every game}\label{app:univ}

\subsection{Predictive polytopes and the inclusion criterion}\label{app:univ-incl}

Fix finite alphabets and identify a correlation with its vector $P\in\mathbb R^{X\times Y\times A\times B}$. Each
vertex \cref{eq:univ-Aj} is normalized ($\sum_{a,b}P(a,b\mid x,y)=1$) because $K$ is a kernel, and
$L_G(\text{vertex}(f,g))=U^j_K(f,g)$: substituting \cref{eq:univ-Aj} in \cref{eq:gen-LG} and summing out $a$ and $b$
gives \cref{eq:gen-UA} or \cref{eq:gen-UI}. By \cref{lem:gen-det} and linearity of $L_G$,
\begin{equation}\label{eq:app-univ-max}
\VP{j}(G,K)=\max_{P\in\cA^j(K)}L_G(P).
\end{equation}

\begin{lemma}[the one-way polytope; standard, see Toner and Bacon~\citep{S:toner2003}]\label{lem:univ-oneway}
$\cA^{\mathrm I}(\mathrm{id})=\cF$, the set of correlations whose Bob marginal $\sum_aP(a,b\mid x,y)$ does not depend on
$x$. Hence $\VP{I}(G,\mathrm{id})=V_{\mathrm F}(G)=\max_{P\in\cF}L_G(P)$, and $\Qset(\rho)\subseteq\cF=
\cA^{\mathrm I}(\mathrm{id})$ for every state.
\end{lemma}

This is the familiar observation from the communication cost of Bell correlations~\citep[e.g.,][]{S:toner2003}: once
Bob's input is sent to Alice, she can produce any correlation whose Bob marginal does not depend on $x$. We include the
short proof.

\begin{proof}
Each vertex of $\cA^{\mathrm I}(\mathrm{id})$ has $b=g(y)$, so its Bob marginal is free of $x$, and $\cF$ is convex.
Conversely, let $P\in\cF$ with Bob marginal $P_B(b\mid y)$, and $P(a\mid x,y,b)=P(a,b\mid x,y)/P_B(b\mid y)$ where
$P_B>0$. Draw a seed $(g,h)$ with $g:Y\to B$ and $h:X\times Y\times B\to A$ independent, $\Pr(g)=\prod_yP_B(g(y)\mid
y)$ and $\Pr(h)=\prod_{x,y,b}P(h(x,y,b)\mid x,y,b)$ (any law where $P_B(b\mid y)=0$). Bob answers $g(y)$; Alice, who
sees $z=y$, answers $h(x,y,g(y))$. Given the seed this is a vertex, and the mixture is $P_B(b\mid y)P(a\mid
x,y,b)=P(a,b\mid x,y)$. The quantum marginal \cref{eq:app-gen-qmarg} is free of $x$.
\end{proof}

\renewcommand{\ttlunivinclusion}{inclusion criterion; standard polytope duality, see Brunner et al.~\citep{S:brunner2014}; restated}\thmunivinclusion*

\begin{proof}
If $\Qset(\rho)\subseteq\cA^j(K)$, then $\VQ(G,\rho)=\sup_{\Qset(\rho)}L_G\le\max_{\cA^j(K)}L_G=\VP{j}(G,K)$ by
\cref{eq:app-univ-max}. Conversely, let $P\in\Qset(\rho)\setminus\cA^j(K)$. The polytope $\cA^j(K)$ is compact and
convex, so strict separation~\citep{S:rockafellar1970} gives $c\in\mathbb R^{X\times Y\times A\times B}$ with
$\langle c,P\rangle>\max_{P'\in\cA^j(K)}\langle c,P'\rangle$. All correlations involved are normalized, so adding a
constant to $c$ shifts both sides by the same amount, and $c$ is not constant. Let
$u=(c-\min c)/(\max c-\min c)\in[0,1]$ and $\mu$ uniform on $X\times Y$; then $L_G=\alpha\langle c,\cdot\rangle+\beta$
on normalized correlations with $\alpha>0$, so $\VQ(G,\rho)\ge L_G(P)>\VP{j}(G,K)$. Nothing used the form of
$\Qset(\rho)$ beyond normalization.
\end{proof}

\subsection{Thresholds}\label{app:univ-thr}

\renewcommand{\ttlunivthreshold}{one accuracy for every game; restated}\restateshared{cor:univ-threshold}{\corunivthreshold*}

\begin{proof}
\emph{Monotonicity.} For $\tfrac1m\le p\le p'$ with $p'>\tfrac1m$, $\Kp=Q\,K_{p'}$ with $Q$ the $m$-ary symmetric
kernel of accuracy
\begin{equation}\label{eq:app-univ-garble}
q=\frac{(m-1)p+p'-1}{mp'-1}\in\bigl[\tfrac1m,1\bigr],
\end{equation}
since $q\,p'+(1-q)\frac{1-p'}{m-1}=p$. So $\VP{j}(G,\Kp)\le \VP{j}(G,K_{p'})$ by \cref{prop:gen-likelihood}(b), and the
polytopes are nested, $\cA^j(\Kp)\subseteq\cA^j(K_{p'})$: Alice draws her forecast through $Q$ herself, so each vertex
of $\cA^j(\Kp)$ is a mixture of vertices of $\cA^j(K_{p'})$.

\emph{Order step.} Let $S_G=\{p\in[\tfrac1m,1]:\VP{j}(G,\Kp)\ge \VQ(G,\rho)\}$, upward closed in $[\tfrac1m,1]$ by
monotonicity, and $T=\{p:\Qset(\rho)\subseteq\cA^j(\Kp)\}=\bigcap_GS_G$ by \cref{thm:univ-inclusion}. If $T\neq\emptyset$:
$T\subseteq S_G$ gives $\inf S_G\le\inf T$ for each $G$, so $s=\sup_G\inf S_G\le\inf T$. If $s<\inf T$, take $p$
strictly between; then $p\le1$ (as $\inf T\le1$), and for each $G$, $\inf S_G<p$ gives some $p'\in S_G$ with $p'<p$, so
$p\in S_G$. Thus $p\in T$ and $\inf T\le p$, a contradiction. If $T=\emptyset$, then $1\notin S_G$ for some $G$, so
$S_G=\emptyset$ by upward closure, and both sides are $+\infty$. No continuity of $p\mapsto \VP{j}$ is used.
\end{proof}

\renewcommand{\ttlunivpstar}{no symmetric forecast below accuracy one on CHSH alphabets; restated}\restateshared{cor:univ-pstar}{\corunivpstar*}

\begin{proof}
\emph{Witness.} By \cref{thm:games-biased}, $\VP{A}(G_q,\Kp)=\VP{I}(G_q,\Kp)=\tfrac12(1+\max\{1-q,p\})$ and
$\VQ(G_q,\Phi^+)=\tfrac12(1+\sqrt{q^2+(1-q)^2})$. At $q=1-p$ the first is $\tfrac12(1+p)$, and
$\sqrt{p^2+(1-p)^2}>p$ for $p<1$, which is \cref{eq:univ-witness}. So no $p<1$ lies in $T$ (for either target), and
$p^j_*(\Phi^+)\ge1$.

\emph{Input, $p=1$.} $\Qset(\Phi^+)\subseteq\cA^{\mathrm I}(\mathrm{id})$ by \cref{lem:univ-oneway}.

\emph{Action, $p=1$.} $\Qset(\Phi^+)$ lies in the no-signaling polytope, which on two inputs and two outputs per
player is the convex hull of the $16$ deterministic pairs and the $8$ boxes
$P(a,b\mid x,y)=\tfrac12\ind{a\oplus b=xy\oplus\alpha x\oplus\beta y\oplus\gamma}$, $\alpha,\beta,\gamma\in\{0,1\}$
(Barrett et al.~\citep{S:barrett2005}). A deterministic pair $(f,g)$ is the vertex with Alice ignoring $z$. For a box,
take a shared fair bit $\lambda$; Bob answers $b=y\oplus\lambda$; Alice sees $z=b$, recovers $y=z\oplus\lambda$ and
answers $a=b\oplus xy\oplus\alpha x\oplus\beta y\oplus\gamma$. Given $\lambda$ this is a vertex of
$\cA^{\mathrm A}(\mathrm{id})$; over $\lambda$, $b$ is uniform for each $(x,y)$ and $a\oplus b$ is as required, which is
the box. Convexity of $\cA^{\mathrm A}(\mathrm{id})$ gives the rest. So $1\in T$ and $p^j_*(\Phi^+)=1$.
\end{proof}

\noindent A numerical check confirms the witness values exactly for $p=0.50,\dots,0.95$, reproduces the eight
PR-type boxes exactly by the shared-bit construction, and places $30$ random Bell-pair correlations in both polytopes
(linear programming).

\subsection{Ruling an input out}\label{app:univ-exclude}

In $G_q$ ($x$ uniform, $\Pr(y=1)=q$, win iff $a\oplus b=xy$) write, for an input kernel $K$ on Bob's bit,
\begin{equation}\label{eq:app-univ-sq}
s_q(K)=\sum_z\max\bigl\{(1-q)K(z\mid0),\ qK(z\mid1)\bigr\},
\end{equation}
the probability of guessing $y$ from $z$ with the prior. For every Bob plan $g$, at one of Alice's inputs her winning
answer is constant in $y$ and at the other it is $y$ up to a flip she knows (for $g\equiv b_0$: $a=b_0$ at $x=0$ and
$a=b_0\oplus y$ at $x=1$; for $g(y)=y\oplus c$: $a=y\oplus c$ at $x=0$ and $a=c$ at $x=1$). So against an input kernel
$K'$ her best reply to any $g$ is
\begin{equation}\label{eq:app-univ-reply}
\max_fU^{\mathrm I}_{K'}(f,g)=\tfrac12\bigl(1+s_q(K')\bigr),
\end{equation}
and $\VP{I}(G_q,K)=\tfrac12(1+s_q(K))$, as in \cref{thm:games-biased}; $\VC(G_q)=1-\tfrac q2$ for $q\le\tfrac12$.

\renewcommand{\ttlunivexclude}{ruling an input out; restated}\restateshared{lem:univ-exclude}{\lemunivexclude*}

\begin{proof}
(a) If $K(z\mid0)>0$, then $qK(z\mid1)\le q\,\mathrm{LR}(K)K(z\mid0)\le(1-q)K(z\mid0)$ when $q(1+\mathrm{LR})\le1$; if
$K(z\mid0)=0$, then $K(z\mid1)=0$ by assumption. So $s_q=1-q$ and $\VP{I}(G_q,K)=1-\tfrac q2=\VC(G_q)$, for
every $q\le1/(1+\mathrm{LR})$. And $\VQ(G_q)>\VC(G_q)$ since
$\sqrt{q^2+(1-q)^2}>1-q$ for $q>0$.

(b) Keep, in \cref{eq:app-univ-sq}, the term $qK(z\mid1)$ for the forecasts with $K(z\mid0)=0$ and the term
$(1-q)K(z\mid0)$ for the others: $s_q\ge qe_1+(1-q)$, which is the first claim. For $q\le\tfrac12$ the match
$\tfrac12(2-q+qe_1)\ge\tfrac12(1+\sqrt{q^2+(1-q)^2})$ holds if and only if $e_1\ge\eta_q$ (\cref{eq:univ-etaq}), and
$\eta_q\le\sqrt2-1$ (\cref{prop:univ-erasure-biased}). For $q>\tfrac12$, relabel $y\mapsto1\oplus y$ and $a\mapsto a\oplus
x$: the win condition $a\oplus b=x(1\oplus y)$ becomes $a\oplus b=xy$, so $G_q$ is $G_{1-q}$, $\VQ$ is unchanged,
and $e_0$ and $e_1$ swap. So $\min\{e_0,e_1\}\ge\sqrt2-1$ suffices for every $q\in(0,1)$.
\end{proof}

\renewcommand{\ttlunivbiased}{erasure in biased CHSH; restated}\restateshared{prop:univ-erasure-biased}{\propunivbiased*}

\begin{proof}
\emph{Input.} For $q\le\tfrac12$, $s_q(E_\eta)=(1-q)\eta+q\eta+(1-q)(1-\eta)$ (the forecasts $0$, $1$ and the flag), which
gives \cref{eq:univ-erasure-biased}. \emph{Action.} Under a Bob plan $g$ Alice faces the input kernel $E_\eta(\cdot\mid g(y))$ (\cref{lem:gen-policy}),
and \cref{eq:app-univ-reply} applies. For constant $g$ its rows are identical and $s_q=1-q$; for $g(y)=y\oplus c$ it is
$E_\eta$ with the forecasts $0,1$ relabeled, with the same $s_q$. So $\VP{A}=\tfrac12(1+s_q(E_\eta))$, as $s_q(E_\eta)\ge1-q$. \emph{Match.} The value is $\tfrac12(2-q+q\eta)$, at
least $\tfrac12(1+\sqrt{q^2+(1-q)^2})$ if and only if $q\eta\ge\sqrt{q^2+(1-q)^2}-(1-q)$, i.e.\ $\eta\ge\eta_q$. With
$t=q/(1-q)\in(0,1]$,
\begin{equation}\label{eq:app-univ-etaq}
\eta_q=\frac{\sqrt{1+t^2}-1}t=\frac1{\sqrt{1+t^{-2}}+t^{-1}},
\end{equation}
whose denominator decreases in $t$; so $\eta_q$ increases from $0$ ($t\to0$) to $\sqrt2-1$ ($t=1$, $q=\tfrac12$).
Equivalently, $\eta_q\le\sqrt2-1$ is $\sqrt{q^2+(1-q)^2}\le1-(2-\sqrt2)q$, which holds because
\begin{equation}\label{eq:app-univ-identity}
\bigl(1-(2-\sqrt2)q\bigr)^2-\bigl(q^2+(1-q)^2\bigr)=2q(\sqrt2-1)(1-2q)\ \ge0 .
\end{equation}
For $q>\tfrac12$ use the relabeling in the proof of \cref{lem:univ-exclude}; $E_\eta$ is symmetric in the two inputs.
Finally $\delta(E_{\sqrt2-1})=2-\sqrt2$.
\end{proof}

\subsection{Value versus correlation, and comparing AI predictors}\label{app:univ-more}

\renewcommand{\ttlunivcorr}{value versus correlation; restated}\restateshared{prop:univ-corr}{\propunivcorr*}

\begin{proof}
For a correlation $P$ and $x\in\{0,1\}$ let $S_x(P)=\sum_y\Pr_P[a\oplus b=xy\mid x,y]$; then $S_0(P_2)=S_1(P_2)=2c$.

\emph{Action, lower bound.} Take a vertex $(f,g)$ of $\cA^{\mathrm A}(\Kp)$, \cref{eq:univ-Aj}. If $g\equiv k$, the
forecast's law does not depend on $y$, and at $x=1$ the target $k\oplus y$ takes both values, so $S_1=1$; and
$S_0\le2$. If $g(y)=y\oplus k$, at $x=0$ Alice must guess $b$ from $z\sim\Kp(\cdot\mid b)$, and as $y$ runs over both
values so does $b$, so $S_0\le\sum_z\max_b\Kp(z\mid b)=2p$; and $S_1\le2$. Either way
\begin{equation}\label{eq:univ-corr-ineq}
S_0(P)+2(1-p)\,S_1(P)\ \le\ 4-2p ,
\end{equation}
which is linear in $P$, so it holds on all of $\cA^{\mathrm A}(\Kp)$. At $P_2$ it reads $2c(3-2p)\le4-2p$, that is
$p\ge(3c-2)/(2c-1)=(3-\sqrt2)/2$.

\emph{Action, construction.} Take a shared fair bit $\lambda$ and, independently, a shared choice of branch. With
probability $\alpha=1-\tfrac{\sqrt2}2$, Bob answers $\lambda$, and Alice answers $\lambda$ at $x=0$ and $\lambda\oplus r$
at $x=1$, with $r$ a fair bit of her own. Otherwise Bob answers $y\oplus\lambda$, and Alice answers $z$ at $x=0$ and
$\lambda$ at $x=1$. For each $y$ the team wins with probability $\alpha+(1-\alpha)p$ at $x=0$ and
$\tfrac\alpha2+1-\alpha$ at $x=1$; at $p=(3-\sqrt2)/2$ both equal $c$. Flipping $\lambda$ flips $a$ and $b$ together
(the forecast is $b\oplus e$ with an independent error bit $e$), so $b$ is uniform and independent of the event
$a\oplus b=xy$, and the correlation is $P_2$. The private bit $r$ can be put into the seed, so this is a mixture of
fixed plans, and $P_2\in\cA^{\mathrm A}(K_{(3-\sqrt2)/2})$. For larger $p$ the polytopes are nested
(\cref{app:univ-thr}).

\emph{Input.} If $P_2\in\cA^{\mathrm I}(\Kp)$, then $\VP{I}(\mathrm{CHSH},\Kp)\ge L_{\mathrm{CHSH}}(P_2)=c$, so
$p\ge1/\sqrt2$ by \cref{cor:match1}. Conversely, use the same construction with $\alpha=\tfrac12$, now with a forecast
of $y$: in the first branch Alice answers $\lambda\oplus z$ at $x=1$ (and $\lambda$ at $x=0$), and in the second
$z\oplus\lambda$ at $x=0$ (and $\lambda$ at $x=1$). For each $y$ both columns are won with probability $\tfrac{1+p}2$,
which is $c$ at $p=1/\sqrt2$, and flipping $\lambda$ again gives $P_2$; nesting covers larger $p$.

\emph{The separating game.} Let $\tfrac12\le p_1<(3-\sqrt2)/2$ and let $G'$ be CHSH with $\Pr[x=1]=\pi_1=2(1-p_1)/(3-2p_1)$ and $y$
fair. Its payoff is $\bigl(S_0+2(1-p_1)S_1\bigr)/\bigl(2(3-2p_1)\bigr)$, so by \cref{eq:univ-corr-ineq} at $p_1$ and the
nesting, $\VP{A}(G',\Kp)\le(2-p_1)/(3-2p_1)$ for every $p\le p_1$. Since $\pi_1\le\tfrac12$, the classical value of
$G'$ is $1-\pi_1/2=(2-p_1)/(3-2p_1)$ (a fixed pair wins three of the four cells, and the best loses a cell with $x=1$),
and Alice ignoring the forecast reaches it. The function $p_1\mapsto(2-p_1)/(3-2p_1)$ increases, and equals $c$ at
$(3-\sqrt2)/2$, so it is below $c=L_{G'}(P_2)$.
\end{proof}

\noindent A computer check confirms this proof exactly, with $p$ symbolic: the inequality on all $64$ vertices
of $\cA^{\mathrm A}(\Kp)$ for $p\in[\tfrac12,1]$, the two constructions entry by entry, the separating game's value
at several $p_1$ and $p$, and the garbling \cref{eq:app-univ-garble}. Exact LP certificates, which bracket the action threshold within $2\times10^{-7}$, agree.

\section{Proofs for an AI predictor plus Bell pairs beyond CHSH}\label{app:qb}

\renewcommand{\ttlqbreduction}{reduction to ordinary Bell scenarios; restated}\restateshared{prop:qb-reduction}{\propqbreduction*}

\begin{proof}
A quantum strategy with the forecast is a family of POVMs $E_{xz}$ for Alice and $F_y$ for Bob; read as a strategy in the
scenario where Alice's input is $(x,z)$, it is an arbitrary strategy there, and conversely. By \cref{eq:gen-qlaw} its
payoff is
\begin{equation}\label{eq:app-qb-payoff}
\sum_{x,y,z,a,b}\mu(x,y)\,K\bigl(z\mid\tau(y,b)\bigr)\,u(x,y,a,b)\,\tilde P\bigl(a,b\mid(x,z),y\bigr).
\end{equation}
(a) For $\tau(y,b)=y$ this is $L_{G'}(\tilde P)$ with $\mu'((x,z),y)=\mu(x,y)K(z\mid y)$, a probability law, and payoff $u$;
take the supremum over strategies and shared randomness. If $u=\ind{a\oplus b=c(x,y)}$, the payoff of $G'$ is
$\ind{a\oplus b=c(x,y)}$, again XOR, and the value of an XOR game over all states is given by Tsirelson's vector
program~\citep{S:tsirelson1980,S:cleve2004}. (b) For $\tau(y,b)=b$, \cref{eq:app-qb-payoff} equals $|Z|\,L_{G''}(\tilde P)$
with $\mu''((x,z),y)=\mu(x,y)/|Z|$ and payoff $K(z\mid b)u(x,y,a,b)\in[0,1]$. This payoff depends on $b$ through
$K(z\mid b)$ as well as through $a\oplus b$, so $G''$ is not XOR in general.
\end{proof}

\noindent A numerical check tests both rewritings on $200$ random two-qubit strategies (deviation
$4.4\times10^{-16}$).

\renewcommand{\ttlqbconvex}{convexity and the common-mass bound with Bell pairs; restated}\restateshared{prop:qb-convex}{\propqbconvex*}

\begin{proof}
(a) For a fixed strategy (state, POVMs, shared randomness) the payoff \cref{eq:app-qb-payoff} is linear in $K$, so
$\VPQ{j}(G,K,\rho)$ and $\VPQ{j}(G,K)$ are suprema of affine functions of $K$, hence convex. Garbling: given a strategy for
$K'=QK$, Alice uses $E^a_{xz}=\sum_wQ(w\mid z)E'^a_{xw}$, as in \cref{eq:app-gen-qgarble}.

(b) Fix a strategy and let $\nu$, $R=K-\nu$ be as in the proof of \cref{thm:worth-mass}. Then the payoff is
\begin{equation}\label{eq:app-qb-split}
\sum_z\nu(z)\,L_G\bigl(\tilde P(\cdot,\cdot\mid(\cdot,z),\cdot)\bigr)+\sum_{x,y,z,a,b}\mu(x,y)R\bigl(z\mid\tau(y,b)\bigr)
u(x,y,a,b)\tilde P\bigl(a,b\mid(x,z),y\bigr).
\end{equation}
Each slice $\tilde P(\cdot,\cdot\mid(\cdot,z),\cdot)$ is a correlation of $\rho$ (Alice measures $E_{\cdot z}$), so the first
term is at most $\delta \VQ(G,\rho)$. If $\delta<1$, $K'=R/(1-\delta)$ is a kernel and the second term is
$(1-\delta)$ times the payoff of the same strategy with $K'$. As $K'$ is a garbling of the perfect kernel ($K'=K'\circ\mathrm{id}$),
(a) bounds it by $(1-\delta)\VPQ{j}(G,\mathrm{id},\rho)\le1-\delta$. This is \cref{eq:qb-mass}. With a perfect input
predictor Alice's input is $(x,y)$; by \cref{eq:app-gen-qmarg} Bob's marginal $P_B(b\mid y)$ is free of Alice's input,
so the payoff is at most
\begin{equation}\label{eq:app-qb-perf}
\begin{aligned}
&\sum_y\sum_bP_B(b\mid y)\sum_x\mu(x,y)\max_au(x,y,a,b)\\
&\qquad\le\ \sum_y\max_b\sum_x\mu(x,y)\max_au(x,y,a,b)=\max_g\beta^{\mathrm I}_{\mathrm F}(g)=\VP{I}(G,\mathrm{id}),
\end{aligned}
\end{equation}
and the classical plans reach it.

(c) Let $W(p)=\VPQ{j}(G,K_p)$ and $V(p)=\VP{j}(G,K_p)$. $W$ is convex on $[p_0,1]$ by (a), $V$ is affine there, $W\ge V$
(classical strategies are quantum strategies with a product state) and $W(1)=V(1)$. If $W(p)=V(p)$ and $p<p'\le1$,
write $p'=\alpha p+(1-\alpha)\cdot1$; then $V(p')\le W(p')\le\alpha W(p)+(1-\alpha)W(1)=\alpha V(p)+(1-\alpha)V(1)=V(p')$.
So $\{W=V\}$ is upward closed and contains $1$, and $\{W>V\}$ is an initial segment not containing $1$. For an input
predictor whose $K_1$ reveals $y$, $W(1)=V(1)$ by (b).

(d) If the max law holds, at $p_c$ it reads $W(p_c)=\max\{\VQ,V(p_c)\}=\VQ$. Conversely, let
$W(p_c)=\VQ=\VQ(G)$. ($W$ and $V$ are convex on $[p_0,1]$: each is a supremum of functions affine in
$K_p$, and $p\mapsto K_p$ is affine there; $V$ need not be affine on $[p_0,p_c]$.) Always $W\ge \VQ$ (Alice ignores $z$) and $W\ge V$; and $W(p_0)=\VQ$, because with identical rows $z$ is independent of everything and every strategy is a mixture over $z$ of strategies
without a forecast. On $[p_0,p_c]$ a convex function is at most the larger end value, so $W\le\max\{W(p_0),W(p_c)\}=\VQ$, hence $W=\VQ$; and $V\le\max\{V(p_0),V(p_c)\}=\VQ$ since $V(p_0)=\VC\le \VQ$, so
$W=\max\{\VQ,V\}$ there. On $[p_c,1]$, (c) applied on $[p_c,1]$ (where $V$ is affine and $W(p_c)=V(p_c)$) gives
$W=V$; and $V\ge \VQ$ there, since $p_c$ lies between $p_0$ and $p$ and convexity gives $\VQ=V(p_c)\le
\max\{V(p_0),V(p)\}$, with $V(p)<\VQ$ impossible: it would force $V(p_0)=\VQ$ and then $V(p_c)<\VQ$ by convexity, as $p_c$ is strictly inside. So $W=\max\{\VQ,V\}$ on $[p_0,1]$.
\end{proof}

\subsection{With Bell pairs as well}\label{app:games-qb}

\renewcommand{\ttlqbbiasedinput}{AI predictor of Bob's bit plus Bell pairs in biased CHSH; restated}\restateshared{cor:qb-biased-input}{\corqbbiasedinput*}

\begin{proof}
By \cref{prop:qb-reduction}(a) the game with the forecast is the XOR game with Alice's input $(x,z)$ and weights
$w_{(x,z),y}=\tfrac12\pi_yK(z\mid y)(-1)^{xy}$, $\pi=(1-q,q)$. By Tsirelson's theorem~\citep{S:tsirelson1980,S:cleve2004}
its value is $\tfrac12+\tfrac12\beta$ with $\beta$ the largest value of $\sum w_{(x,z),y}\langle u_{xz},v_y\rangle$ over
unit vectors. For fixed $v_0,v_1$ and with $\alpha_z=(1-q)K(z\mid0)$, $\gamma_z=qK(z\mid1)$, Alice's best vectors give
\begin{equation}\label{eq:app-games-qb-l2}
\sum_z\tfrac12\bigl(\|\alpha_zv_0+\gamma_zv_1\|+\|\alpha_zv_0-\gamma_zv_1\|\bigr)\ \le\ \sum_z\sqrt{\alpha_z^2+\gamma_z^2},
\end{equation}
by the Cauchy--Schwarz inequality and the parallelogram law,
$\tfrac12(\|u+v\|+\|u-v\|)\le\bigl(\tfrac12(\|u+v\|^2+\|u-v\|^2)\bigr)^{1/2}=(\|u\|^2+\|v\|^2)^{1/2}$, with equality for
every $z$ at once when $v_0\perp v_1$; a Bell pair with Bob measuring $Z$ and $X$ realizes this. The upper bound
holds in the commuting-operator model as well, by the argument of \cref{app:conf-input}, Step~2: with $\xi$ the cyclic
vector of the GNS representation of the state $\omega$, the vectors $A_{xz}\xi$ and $B_y\xi$ have length at most one
and real inner products $\omega(A_{xz}B_y)$, and the sum is linear in each of them, so its maximum over vectors of
length at most one is reached at unit vectors and is bounded as above. This is \cref{eq:qb-biased-input}, for any state in any dimension in the
tensor-product and the commuting-operator model; at $q=\tfrac12$ it is
\cref{thm:conf-input}.
By \cref{thm:games-biased}, $\VP{I}(G_q,K)=\tfrac12+\tfrac12\sum_z\max\{\alpha_z,\gamma_z\}$ (stated there for
$q\le\tfrac12$; it holds for every $q\in(0,1)$ by the relabeling $y\mapsto1\oplus y$ in Step~6 of the proof of
\cref{prop:qb-biased-action} below, under which $q$ becomes $1-q$, $\alpha_z$ and $\gamma_z$ exchange roles, and the
formula is unchanged), and
$\sqrt{\alpha_z^2+\gamma_z^2}>\max\{\alpha_z,\gamma_z\}$ exactly when $\alpha_z\gamma_z>0$. By Minkowski's inequality
$\sum_z\|(\alpha_z,\gamma_z)\|\ge\|(\sum_z\alpha_z,\sum_z\gamma_z)\|=\sqrt{q^2+(1-q)^2}$, with equality only if all the
vectors $(\alpha_z,\gamma_z)$ are parallel, that is, $K(z\mid0)/K(z\mid1)$ is the same for every $z$; for $K_p$ with
$\tfrac12<p<1$ it is not, and both signals have $\alpha_z\gamma_z>0$.
\end{proof}

\noindent A numerical check compares \cref{eq:qb-biased-input} with the NPA bound (numerical) at nine
$(q,p)$: agreement $6.3\times10^{-8}$, gains over both resources between $0.0005$ and $0.0203$.

\renewcommand{\ttlqbbiasedaction}{AI predictor of Bob's answer plus Bell pairs in biased CHSH; restated}\restateshared{prop:qb-biased-action}{\propqbbiasedaction*}

\begin{proof}
We use the setting of \cref{app:both1}: no shared coins (they average strategies), a state $\rho$ and
$\langle T\rangle=\Tr[\rho T]$ (or a state $\omega$ in the commuting-operator model), Alice's observables $A_{xz}$ and
Bob's $B_y$, Hermitian, $-I\le A_{xz},B_y\le I$, each $A_{xz}$ commuting with each $B_y$, with elements
$P^a_{xz}=\tfrac12(I+(-1)^aA_{xz})$ and $Q^b_y=\tfrac12(I+(-1)^bB_y)$. Write $w_0=1-q$ and $w_1=q$ for the prior of
Bob's bit, so $w_0+w_1=1$, and
\begin{equation}\label{eq:qbb-notation}
\begin{gathered}
\sigma=\sigma_q=\sqrt{w_0^2+w_1^2},\qquad c=2p-1,\qquad c'=c\,(w_0-w_1),\\
U=w_0B_0+w_1B_1,\qquad V=w_0B_0-w_1B_1 .
\end{gathered}
\end{equation}

\step{1} \emph{The winning probability.} The input pair $(x,y)$ has probability $\tfrac12w_y$. As in
\cref{eq:pwin1,eq:sumb}, for each $(x,y,z)$,
\[
\sum_b\Pr[z\mid b]\,\bigl\langle P^{\,b\oplus xy}_{xz}Q^b_y\bigr\rangle
=\tfrac14\Bigl(1+c(-1)^{z\oplus xy}\langle A_{xz}\rangle+c(-1)^z\langle B_y\rangle+(-1)^{xy}\langle A_{xz}B_y\rangle\Bigr).
\]
Multiply by $\tfrac12w_y$ and add over $x,y,z$. The constant gives $\tfrac12$ (here $w_0+w_1=1$ is used) and Bob's
term cancels in the sum over $z$. Alice's term no longer cancels at $x=1$: $\sum_yw_y(-1)^{xy}$ is $w_0+w_1=1$ at
$x=0$ and $w_0-w_1$ at $x=1$, so it gives $\tfrac c8\sum_z(-1)^z\bigl(\langle A_{0z}\rangle+(w_0-w_1)\langle A_{1z}\rangle\bigr)$.
Since $\sum_yw_y(-1)^{xy}B_y$ is $U$ at $x=0$ and $V$ at $x=1$, the last term gives
$\tfrac18\sum_z\bigl(\langle A_{0z}U\rangle+\langle A_{1z}V\rangle\bigr)$. Together,
\begin{equation}\label{eq:qbb-J}
\Pr[\text{win}]=\frac12+\frac{\langle J\rangle}8,\qquad
J=A_{00}(U+cI)+A_{01}(U-cI)+A_{10}(V+c'I)+A_{11}(V-c'I).
\end{equation}
At $q=\tfrac12$, $c'=0$, $U=\tfrac12B_+$, $V=\tfrac12B_-$, and $J$ is half the operator of \cref{eq:sk-J}.

\step{2} \emph{Bob's measurements may be taken sharp.} Let $S_y=(I-B_y^2)^{1/2}$, defined since $B_y^2\le I$
(\cref{eq:bob4}). On $H\otimes\mathbb C^2$, written as $2\times2$ block operators, let
\[
\tilde B_y=\begin{pmatrix}B_y&S_y\\S_y&-B_y\end{pmatrix},\qquad \tilde A_{xz}=\begin{pmatrix}A_{xz}&0\\0&A_{xz}\end{pmatrix},
\qquad \tilde\rho=\rho\otimes|0\rangle\langle0| .
\]
Since $S_y$ is a continuous function of $B_y$, it commutes with $B_y$ and with every $A_{xz}$; so $\tilde B_y^2=I$,
$\tilde B_y$ is Hermitian, and $\tilde A_{xz}$ commutes with $\tilde B_y$. The upper-left blocks of $\tilde A_{xz}$,
$\tilde B_y$ and $\tilde A_{xz}\tilde B_y$ are $A_{xz}$, $B_y$ and $A_{xz}B_y$, and $\tilde\rho$ sees only upper-left
blocks, so every expectation in \cref{eq:qbb-J} is unchanged. (In the commuting-operator model, replace $\tilde\rho$ by
the state $T\mapsto\omega(T_{00})$, with $T_{00}$ the upper-left block.) The dilated strategy is admissible: Bob's
measurement is the projective $\tilde Q^b_y=\tfrac12(I+(-1)^b\tilde B_y)$ with an ancilla prepared in $|0\rangle$, a
Naimark dilation of $\{Q^0_y,Q^1_y\}$. So it is enough to bound $\langle J\rangle$ when $B_0^2=B_1^2=I$, which we
assume from now on.

\step{3} \emph{A bound on Alice's reply.} By $TK\le|K|$ for $-I\le T\le I$ commuting with a Hermitian $K$
(\cref{app:both1}, Step~2), applied to the four terms of $J$,
\begin{equation}\label{eq:qbb-reply}
J\ \le\ |U+cI|+|U-cI|+|V+c'I|+|V-c'I|=2\max\{|U|,\,c\}+2\max\{|V|,\,|c'|\},
\end{equation}
the right side by the functional calculus, from $|h+r|+|h-r|=2\max\{|h|,|r|\}$ for real $h$, $r$.

\step{4} \emph{Bob alone.} With $B_0^2=B_1^2=I$,
\begin{equation}\label{eq:qbb-UV}
U^2=\sigma^2I+w_0w_1(B_0B_1+B_1B_0),\qquad V^2=\sigma^2I-w_0w_1(B_0B_1+B_1B_0),\qquad U^2+V^2=2\sigma^2I .
\end{equation}
Three consequences. (i) $V^2=2\sigma^2I-U^2$ is a function of $U$, so $|V|=(2\sigma^2I-U^2)^{1/2}$ commutes with $U$,
and the right side of \cref{eq:qbb-reply} is a function of the one operator $U$. ($U$ and $V$ need not commute; only
$V^2$ is needed.) (ii) $B_0B_1+B_1B_0=2I-(B_0-B_1)^2\le2I$, so $V^2\ge(w_0^2+w_1^2-2w_0w_1)I=(w_0-w_1)^2I$: every point
of the spectrum of $V$ has $|v|\ge|w_0-w_1|\ge c|w_0-w_1|=|c'|$, and so $\max\{|V|,|c'|\}=|V|$. (iii)
$\|V\|\le w_0+w_1=1$, so every $u$ in the spectrum of $U$ has $2\sigma^2-u^2\le1$, and $\|U\|\le1$. Hence
\begin{equation}\label{eq:qbb-f}
J\ \le\ 2f(U),\qquad f(u)=\max\{|u|,c\}+\sqrt{2\sigma^2-u^2},
\end{equation}
with $f$ continuous on the spectrum of $U$, which lies in $\{u:\ |u|\le1,\ 0\le2\sigma^2-u^2\le1\}$.

\step{5} \emph{One number.} Let $u$ be in the spectrum of $U$. If $|u|\le c$, then
$f(u)=c+\sqrt{2\sigma^2-u^2}\le c+1=2p$, by (iii). Otherwise, by the Cauchy--Schwarz inequality,
\begin{equation}\label{eq:qbb-scalar}
f(u)=|u|+\sqrt{2\sigma^2-u^2}\ \le\ \sqrt2\,\sqrt{u^2+2\sigma^2-u^2}=2\sigma .
\end{equation}
So $f\le\max\{2p,2\sigma\}$ on the spectrum, $\langle J\rangle\le4\max\{p,\sigma\}$, and by \cref{eq:qbb-J}
\[
\Pr[\text{win}]\ \le\ \frac12+\frac{\max\{p,\sigma\}}2=\frac{1+\max\{p,\sigma_q\}}2 .
\]

\step{6} \emph{Both terms are attained.} \Cref{thm:games-biased} is stated for $q\le\tfrac12$. Relabeling Bob's
bit, $y\mapsto1\oplus y$, turns $G_q$ into $G_{1-q}$ with the winning condition $a\oplus b=x\oplus xy$, and Alice
flipping her answer at $x=1$ turns it back. This bijection between strategies keeps Bob's answer, and so a forecast
of it, and every value (a forecast of $y$ is relabeled with $y$), so \cref{thm:games-biased} holds for every
$q\in(0,1)$ with $q$ replaced by $\min\{q,1-q\}$. By it one Bell pair reaches $\VQ(G_q)=(1+\sigma_q)/2$ with
Alice ignoring the forecast. The classical plan $b=y$, with Alice copying the
forecast at $x=0$ and answering $0$ at $x=1$, wins with probability $\tfrac12p+\tfrac12=(1+p)/2$. By
the same theorem, $\VP{A}(G_q,K_p)=\tfrac12(1+\max\{q,1-q,p\})$, and
$\sigma_q\ge\max\{q,1-q\}$, so the bound is $\max\{\VQ(G_q),\VP{A}(G_q,K_p)\}$; the two terms are equal exactly
at $p=\sigma_q$.
\end{proof}

\noindent In a qubit block of Jordan's decomposition, with Bob's two sharp observables at angle $\theta$, $U$ and $V$
have eigenvalues $\pm\sqrt{\sigma^2+2w_0w_1\cos\theta}$ and $\pm\sqrt{\sigma^2-2w_0w_1\cos\theta}$, which shows
consequences (ii) and (iii) of Step~4 directly. In such a block, equality in Step~5 needs $|u|=\sigma$ (Bob's observables at a right
angle) or $|u|\le c$ with $|v|=1$ (Bob's observables opposite, $B_1=-B_0$), the two cases of \cref{thm:both1}.
Two separate numerical checks test \cref{eq:qbb-J}, the dilation identities and the
bound on random strategies.

\renewcommand{\ttlgamessynergy}{a Bell pair and an AI predictor together beat both; restated}\restateshared{prop:games-xor-synergy}{\propgamessynergy*}

\begin{proof}
\emph{The Bell-pair formula.} Let the team share $\Phi^+$, let Bob measure the observables $B_y=r_y\cdot\sigma$ with
Bloch vectors $r_0,r_1$ in the $x$--$z$ plane, and let $k_z=\tfrac12(K(z\mid0)+K(z\mid1))$, $d_z=\tfrac12(K(z\mid0)-K(z\mid1))$,
so $K(z\mid b)=k_z+(-1)^bd_z$. With $m_x=w_{x0}+w_{x1}$ and $\ind{a\oplus b=\tau}=\tfrac12(1+(-1)^{a\oplus b\oplus\tau})$,
the joint law $\mu(x,y)K(z\mid b)\Tr[\rho(E^a_{xz}\otimes F^b_y)]$ gives, after summing over $a$, $b$ and using
$\sum_zk_z=1$, $\sum_zd_z=0$,
\begin{equation}\label{eq:app-games-steer}
\Pr[\text{win}]=\frac12+\frac12\sum_{x,z}\bigl\langle A_{xz}\otimes\bigl(k_z(w_{x0}B_0+w_{x1}B_1)+d_zm_xI\bigr)\bigr\rangle .
\end{equation}
On $\Phi^+$, $\langle A\otimes B\rangle=\tfrac12\Tr[AB^{\mathsf T}]$, and $B_y^{\mathsf T}=B_y$ for vectors in the $x$--$z$
plane, so Alice's best $-I\le A_{xz}\le I$ gives half the trace norm of $k_zR_x\cdot\sigma+d_zm_xI$, $R_x=w_{x0}r_0+w_{x1}r_1$,
whose eigenvalues are $d_zm_x\pm k_z|R_x|$. Hence
\begin{equation}\label{eq:app-games-bell}
\Pr[\text{win}]=\frac12+\frac12\sum_{x,z}\max\bigl\{k_z|R_x|,\ |d_zm_x|\bigr\},
\end{equation}
which for $K_p$ is $\tfrac12+\tfrac12\sum_x\max\{|R_x|,(2p-1)|m_x|\}$, with $|R_x|^2=w_{x0}^2+w_{x1}^2+2w_{x0}w_{x1}c$ and
$c=r_0\cdot r_1$.

\emph{The numbers, by hand.} Write $W_{xy}=10^6w_{xy}$, the integers of \cref{eq:games-wstar}, $M_x=W_{x0}+W_{x1}$
and $T_x(c)=\sqrt{W_{x0}^2+W_{x1}^2+2W_{x0}W_{x1}c}$; then \cref{eq:app-games-bell} reads
$\tfrac12+\tfrac1{2\cdot10^6}\sum_x\max\{T_x(c),(2p-1)|M_x|\}$, with $2p-1=0.681112$. Each bracket below is checked by
squaring its two ends.

\emph{Lower bound with the Bell pair}, at $c=-\tfrac35$ (Bloch vectors $(1,0)$ and $(-\tfrac35,\tfrac45)$ in the $x$--$z$
plane). $T_x(-\tfrac35)^2=W_{x0}^2+W_{x1}^2-\tfrac65W_{x0}W_{x1}$ is rational, and
\[
T_0\ge233154.141,\quad T_1\ge180557.831,\quad T_2\ge344700.583,\quad T_3\le30627.003,
\]
while $(2p-1)|M_x|$ is $212589.36$, $161774.998$, $66442.48$ (rounded) and exactly $46366.6994$. So Alice reads her qubit at
$x=0,1,2$ and the forecast at $x=3$, and the sum is at least $233154.141+180557.831+344700.583+46366.6994=804779.2544$:
the team wins with probability at least $\tfrac12+0.4023896272=0.9023896272$. (Near the best cosine, $c=-0.603$, the
value is $0.90238976\ldots$; it is not needed.)

\emph{The AI predictor alone}, by \cref{thm:games-xor}. Only $x=2$ is sensitive ($D_x=1$: its two weights differ in
sign), so $V_{\mathrm{const}}=1-0.142369=0.857631$. At the insensitive inputs, with $\mu_{xy}=|w_{xy}|$,
\cref{eq:games-Ex} gives $E_0(p)=(1-p)\mu_{01}+(1-p)\mu_{00}=0.159444\times0.312121=0.049765820724$,
$E_1(p)=(1-p)\mu_{11}+p\mu_{11}=0.037137$ and $E_3(p)=(1-p)\mu_{31}+(1-p)\mu_{30}=0.159444\times0.068075=0.0108541503$ (in
each minimum the smaller side is read off directly). So $V_{\mathrm{sep}}(p)=1-0.0977569710=0.9022430290$, an exact
rational, $56390189311/62500000000$, and it exceeds $V_{\mathrm{const}}$; this is $\VP{A}(G^\ast,K_p)$, and it equals
\cref{eq:app-games-bell} at $c=-1$.

\emph{Upper bound on the Bell pair alone}, by \cref{lem:games-xor-vq} at the rational tangent point
$c_0=-0.142135$. Here
\[
T_0(c_0)\le258230.059,\quad T_1(c_0)\le198533.404,\quad T_2(c_0)\le295871.387,\quad T_3(c_0)\le44673.667,
\]
so $f(c_0)\le797308.517$ in units of $10^{-6}$, and each square root is also bounded below by the same number less
$0.001$. The derivative $f'(c_0)=\sum_xW_{x0}W_{x1}/T_x(c_0)$ has terms in $[52107.9262,52107.9265]$,
$[37482.2310,37482.2313]$, $[-115445.5272,-115445.5267]$ and $[25855.5026,25855.5032]$ (from the brackets of $T_x(c_0)$),
so $0<f'(c_0)\le0.1344$, and the tangent term is $f'(c_0)(1-c_0)\le0.1344\times1.142135<0.154$. Hence
$\max_cf\le797308.671$ and $\VQ(G^\ast)\le\tfrac12+0.3986543355<0.898655$.

\emph{The gap.} $0.9023896272-0.9022430290=1.465982\times10^{-4}$, and the Bell pair alone is lower still. The
brackets are computed in exact rational arithmetic; a separate check recomputes the three values to $40$
digits, and \cref{eq:app-games-bell} is checked against the joint law evaluated directly with explicit matrices
($10^{-12}$).
\end{proof}

\noindent The NPA bound for the combination, $0.90239380$, is numerical; the value over all states is
$0.9023897597\ldots$ by \cref{thm:test-onedim}, whose one-variable maximization we did numerically (no bracket of the maximizer is written; the proposition does not use it). This
game has the rounded weights of a game found by the random search of \cref{rem:qb-computed}; the numbers above are those of
the rounded game.

\renewcommand{\ttlqbrelabel}{a forecast of the answer that is worth nothing; outcome relabeling as in Vieira et al.~\citep{S:Vieira2025outcome}; restated}\restateshared{prop:qb-relabel}{\propqbrelabel*}

\begin{proof}
\emph{One identity.} Take the setting of \cref{app:both1}, with Bob's observable $B_{yh}$ on input $(y,h)$ and Alice's
$A_{xz}$, and first the perfect kernel, $z=b$. Each $(x,y,h)$ has probability $\tfrac18$; write $t=xy\oplus h$, so the
team wins when $a=b\oplus t$. By \cref{eq:PaQb},
\[
\sum_b\bigl\langle P^{\,b\oplus t}_{xb}Q^b_{yh}\bigr\rangle
=\frac12+\frac{(-1)^t}4\Bigl(\langle A_{x0}\rangle-\langle A_{x1}\rangle+\bigl\langle(A_{x0}+A_{x1})B_{yh}\bigr\rangle\Bigr),
\]
Bob's single term cancelling in the sum over $b$. Average over the fair bit $h$, which enters only through
$(-1)^t=(-1)^{xy}(-1)^h$: Alice's single term cancels, and with
\begin{equation}\label{eq:relabel-SB}
\hat S_x=\tfrac12(A_{x0}+A_{x1}),\qquad \hat B_y=\tfrac12(B_{y0}-B_{y1}),
\end{equation}
the winning probability is
\begin{equation}\label{eq:relabel-identity}
\Pr[\text{win}]=\frac12+\frac18\sum_{x,y}(-1)^{xy}\bigl\langle\hat S_x\hat B_y\bigr\rangle .
\end{equation}
The operators $\hat S_x$ and $\hat B_y$ are Hermitian, lie between $-I$ and $I$, and commute. So
\cref{eq:relabel-identity} is the CHSH winning probability of the strategy in which Alice measures $\hat S_x$ and Bob
$\hat B_y$, with no forecast.

\emph{Any action kernel reduces to the perfect one.} For a kernel $K$, the observables
$A'_{xb}=\sum_zK(z\mid b)A_{xz}$ (elements $\sum_zK(z\mid b)E^a_{xz}$) define a strategy with the perfect forecast and,
the law being linear in Alice's elements, the same winning probability. This is \cref{prop:gen-likelihood}(b) and
\cref{prop:qb-convex}(a) for the kernel $\mathrm{id}$, of which every action kernel is a garbling.

\emph{Upper bounds.} With any state, \cref{eq:relabel-identity} is at most $\tfrac{2+\sqrt2}4$: this is
\cref{thm:both1}(i) at $p=\tfrac12$ (or Tsirelson's bound~\citep{S:tsirelson1980}), which holds for observables between
$-I$ and $I$ in the tensor-product and the commuting-operator model. A classical strategy with shared coins is the
case in which, for each value of the coins, $\hat S_x$ and $\hat B_y$ are numbers in $[-1,1]$; then
$\sum_{x,y}(-1)^{xy}\hat S_x\hat B_y\le|\hat B_0+\hat B_1|+|\hat B_0-\hat B_1|=2\max\{|\hat B_0|,|\hat B_1|\}\le2$, and
the winning probability is at most $\tfrac34$. So $\VP{A}(G_h,K)\le\tfrac34$ and
$\VPQ{A}(G_h,K)\le\tfrac{2+\sqrt2}4$ for every action kernel; without a forecast ($A_{x0}=A_{x1}$) the same identity gives $\VC(G_h)\le\tfrac34$
and $\VQ(G_h)\le\tfrac{2+\sqrt2}4$.

\emph{Attainment.} Alice may ignore the forecast, so $\VP{A}(G_h,K)\ge \VC(G_h)$ and
$\VPQ{A}(G_h,K)\ge \VQ(G_h)$. Classically, $a=0$ and $b=h$ win when $xy=0$, with probability
$\tfrac34$. On a Bell pair, let Alice and Bob use Tsirelson's CHSH observables $A_x$ and $B_y$, and Bob answer
$b\oplus h$, that is $B_{yh}=(-1)^hB_y$; then $\hat S_x=A_x$, $\hat B_y=B_y$, and \cref{eq:relabel-identity} is the
CHSH winning probability $\tfrac{2+\sqrt2}4$. This proves (a) and (b).

\emph{The input predictor.} If Alice sees $(y,h)$, Bob answers $0$ and Alice answers $xy\oplus h$: the team always
wins, which proves (c).
\end{proof}

\noindent Alice's forecast enters \cref{eq:relabel-identity} only through the average $\hat S_x$ of her two
observables. Classically the bound also follows by counting: for a deterministic strategy, at an input $x$ where
Alice's answer depends on the forecast, $a=f_x(b)\in\{b,\,1\oplus b\}$, so $a\oplus b$ is fixed while $xy\oplus h$ is a
fair bit, and the team wins with probability $\tfrac12$ at that $x$. If Alice ignores the forecast at both inputs,
the strategy is a classical CHSH strategy for $(x,(y,h))$, worth at most $\tfrac34$; if she uses it at exactly one
input she wins with probability $\tfrac12$ there and at most $1$ at the other, again at most $\tfrac34$. This was checked exhaustively; a separate check confirms the values on $100$ random kernels.

\subsection{Numerical checks and known bounds}\label{app:numerics}
Every number was checked by computer, one check per result, in two sets: one for the values of
\cref{sec:game,sec:count,sec:case1,sec:case2} and \cref{prop:werner}, the other for every other number and value formula.
The checks use exhaustive enumeration in exact rational arithmetic for classical values, explicit strategies for
quantum lower bounds and the NPA hierarchy (numerical) for upper bounds, and every check passed.
The second set also reruns the exact check of \cref{prop:univ-corr} and the exact certificates that bracket its action
threshold. Four further checks retest \cref{cor:conf-spread}, \cref{prop:qb-biased-action}, \cref{prop:qb-relabel} and
a misspecified kernel (\cref{app:mod-tv}) on their own.
Every check also passed for the $80$ random XOR games and the search over $40{,}000$ games of \cref{rem:qb-computed}.
Each instance where the solver reports reduced accuracy is recorded, and such a value is used only as numerical
evidence. The code is available from the author on request.

\paragraph{The NPA values.} The circles in \cref{fig:c-values} are numerical approximations to upper bounds
over all quantum strategies: the values returned by an SDP solver for the hierarchy of Navascu\'es, Pironio and
Ac\'in~\citep{S:npa2007,S:npa2008}, at the level known as $1+AB$. The exact optimum of each relaxation is an upper bound,
also for strategies with commuting operators; the solver approximates it within its tolerance, and we do not supply
certified dual-feasible solutions, so the circles are numerical evidence, not certified bounds. Our values rest on the
proofs. Alice has four measurements, one for each pair $(x,z)$, and Bob has two. The winning probability is a
linear function of the joint probabilities of the answers given these measurements, with weights
\begin{equation}\label{eq:npaweights}
\tfrac14\Pr[z\mid b]\ \ \text{(case 1)},\qquad \tfrac14\Pr[z\mid y]\ \ \text{(case 2)}
\end{equation}
on the winning answers. In case 1 this is legitimate because Alice's and Bob's operators commute, so the joint
probabilities do not depend on who measures first. At $22$ values of $p$ from $\tfrac12$ to $1$ the solver's values agree with
\cref{eq:both1} within $6.8\times10^{-8}$ and with \cref{eq:both2} within $5.6\times10^{-8}$, in either direction (the solver's tolerance).

\paragraph{The other numbers.} The gains $0.012$ and $0.003$ after \cref{thm:both2}, the value $\sqrt2-1\approx0.414$
in \cref{app:channel}, the three thresholds after \cref{prop:werner}, and the value $0.9$ of the example in
\cref{sec:count} (by exact enumeration) are all recomputed by the first set of checks. The capacity
$1-h_2(1/\sqrt2)\approx0.12757$ of \cref{app:channel} is recomputed by the second.

\paragraph{Agreement with known bounds.} Our proofs do not use the following bounds; we show only that they give the
same value $(1+p)/2$. Equation numbers refer to the arXiv versions. Case 1: by Paw{\l}owski et
al.~\citep[Eq.~(4)]{S:pawlowski2010setting} the winning probability is at most the average of the chances of guessing
Bob's answer and of guessing its sum with his private bit. For each fixed plan of Bob, one guess is at most $1$ and
the other at most $p$ (a constant $b$: $1$ and $\tfrac12$; $b=y\oplus k$: $p$ and $1$). Coins only average these, so
the average is at most $(1+p)/2$. Case 2: in the measurement-dependence model of P\"utz et al.~\citep[Eqs.~(3)--(4)]{S:putz2014}, with
$z$ in the hidden variable ($\ell=(1-p)/2$, $h=p/2$), each deterministic plan loses at least one pair $(x,y)$, of
weight at least $\ell$, so it wins at most $1-\ell=(1+p)/2$; their Eq.~(11) gives the same value under their added
nonsignaling constraint. The plan of \cref{thm:v2} reaches it although Bob does not see $z$.

\clearpage
\qcpart{Part IV\quad Testing a coordination problem}

\section{What a predictor adds: the resource bounds}\label{sec:resource}

The main text gathers the common-mass bounds of Part~II, alone and beside a state, into one statement. Here it is
restated and proved from results proved above; it assumes nothing new. As in \cref{sec:gen}, $\VQ$ and $\VPQ{j}$ are
suprema over finite-dimensional states. In the notation of the main text, the split used in
the proof of \cref{thm:worth-mass} is $K=\delta K_0+(1-\delta)K_1$ with $K_0=\nu/\delta$ and $K_1=(K-\nu)/(1-\delta)$
for $0<\delta<1$, where $\nu(z)=\min_tK(z\mid t)$; at $\delta=1$ every row of $K$ is $\nu$, and at $\delta=0$, $K_1=K$.

\coremap{thm:c-resource}
\begin{theorem}[what a predictor adds]\label{thm:resource}
For every finite two-player common-payoff game $G$ and every action or input kernel $K$, with $j$ its target and
$\delta=\delta(K)$,
\begin{align}
\VC(G)\ \le\ \VP{j}(G,K)\ &\le\ \delta\,\VC(G)+(1-\delta)\,\VP{j}(G,\mathrm{id}),\label{eq:resource-cl}\\
\VQ(G)\ \le\ \VPQ{j}(G,K)\ &\le\ \delta\,\VQ(G)+(1-\delta)\,\VPQ{j}(G,\mathrm{id}),\label{eq:resource-q}
\end{align}
and $\VPQ{j}(G,K)\ge\max\{\VP{j}(G,K),\VQ(G)\}$. \Cref{eq:resource-q} also holds on each fixed state $\rho$, with
$\VQ(G,\rho)$, $\VPQ{j}(G,K,\rho)$ and $\VPQ{j}(G,\mathrm{id},\rho)$; and $\VPQ{I}(G,\mathrm{id},\rho)=\VP{I}(G,\mathrm{id})$.
\end{theorem}

\begin{proof}
\emph{Classical.} Alice may ignore $z$, so every plan of $G$ is a plan of $G[K]$ with the same payoff, and
$\VP{j}(G,K)\ge\VC(G)$ (\cref{lem:gen-det}). The right side of \cref{eq:resource-cl} is
\cref{thm:worth-mass}(b).

\emph{A fixed state $\rho$.} A strategy of $G$ on $\rho$ is a strategy of $G[K]$ on $\rho$ in which Alice's measurement
does not depend on $z$, with the same payoff, so $\VPQ{j}(G,K,\rho)\ge\VQ(G,\rho)$. By \cref{prop:qb-convex}(b),
$\VPQ{j}(G,K,\rho)\le\delta\,\VQ(G,\rho)+(1-\delta)\VPQ{j}(G,\mathrm{id},\rho)$, which is
\cref{eq:resource-q} on $\rho$.

\emph{All states.} For every $\rho$, $\VQ(G,\rho)\le\VQ(G)$ and $\VPQ{j}(G,\mathrm{id},\rho)\le\VPQ{j}(G,\mathrm{id})$, so
the bound on $\rho$ gives $\VPQ{j}(G,K,\rho)\le\delta\,\VQ(G)+(1-\delta)\VPQ{j}(G,\mathrm{id})$. Taking the supremum
over $\rho$ gives the upper bound in \cref{eq:resource-q}, and the supremum of $\VPQ{j}(G,K,\rho)\ge\VQ(G,\rho)$ gives
the lower one.

\emph{The last two claims.} Shared coins are allowed in both models, and a classical strategy is a quantum strategy on
a product state whose measurements are fixed by the coins (proof of \cref{prop:qb-convex}(c)), so
$\VPQ{j}(G,K)\ge\VP{j}(G,K)$; and $\VPQ{j}(G,K)\ge\VQ(G)$ was shown above. The identity
$\VPQ{I}(G,\mathrm{id},\rho)=\VP{I}(G,\mathrm{id})$ is the last part of \cref{prop:qb-convex}(b).
\end{proof}

\noindent With the identity, \cref{eq:resource-q} gives, for an input predictor,
$\VPQ{I}(G,K)\le\delta\,\VQ(G)+(1-\delta)\,\VP{I}(G,\mathrm{id})$, since $\VPQ{I}(G,\mathrm{id})$ is the supremum over
$\rho$ of $\VPQ{I}(G,\mathrm{id},\rho)=\VP{I}(G,\mathrm{id})$. In CHSH, at $p=0.8$, the upper end of
\cref{eq:resource-q} is $0.9414$, against the exact $0.9000$ (case~1) and $0.9123$ (case~2) of
\cref{thm:both1,thm:both2} (checked numerically).

\begin{corollary}[certificates]\label{cor:certificates}
In the setting of \cref{thm:resource}:
\begin{enumerate}[label=(\alph*),nosep,leftmargin=*]
\item If $\delta\,\VC(G)+(1-\delta)\,\VP{j}(G,\mathrm{id})<\VQ(G)$, $\delta=\delta(K)$, then $\VP{j}(G,K)<\VQ(G)$. Hence, if
$\VP{j}(G,\mathrm{id})>\VC(G)$ and $\VP{j}(G,K)\ge\VQ(G)$, then
$\delta(K)\le\bigl(\VP{j}(G,\mathrm{id})-\VQ(G)\bigr)/\bigl(\VP{j}(G,\mathrm{id})-\VC(G)\bigr)$.
\item If $\VP{j}(G,\mathrm{id})=\VC(G)$, then $\VP{j}(G,K)=\VC(G)$ for every kernel $K$ of the target $j$.
\item If $\VPQ{j}(G,\mathrm{id})=\VQ(G)$, then $\VPQ{j}(G,K)=\VQ(G)$ for every kernel $K$ of the target $j$; the same
holds on a fixed state $\rho$ with $\VQ(G,\rho)$ and $\VPQ{j}(\cdot,\rho)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The first claim is the right side of \cref{eq:resource-cl}. For the second, $\VQ(G)\le\VP{j}(G,K)\le
\delta\,\VC(G)+(1-\delta)\,\VP{j}(G,\mathrm{id})=\VP{j}(G,\mathrm{id})-\delta\,[\VP{j}(G,\mathrm{id})-\VC(G)]$; rearrange and
divide by the positive number $\VP{j}(G,\mathrm{id})-\VC(G)$. (b) and (c): the two ends of
\cref{eq:resource-cl}, respectively \cref{eq:resource-q}, coincide.
\end{proof}

\noindent Part (a) for a fixed state is \cref{thm:worth-mass}(c). In CHSH the condition in (a) is $\delta\le2-\sqrt2$,
that is $p\ge1/\sqrt2$, which is exact (\cref{cor:match1}); in biased CHSH at $q=0.1$ it asks $p\ge0.5277$, against
the exact $0.9055$ (\cref{thm:games-biased}). In $G_h$, (b) and (c) hold for a forecast of the answer
(\cref{prop:qb-relabel}).

\section{The test and its five outcomes}\label{sec:test}

Parts~I to~III answer the question of the title game by game. This part arranges those answers, and a few results
that extend them, as a test. The input is a coordination problem: a game $G$, the kernel $K$ of a predictor as
measured across Bob's plans (\cref{rem:mod-accuracy}), and its target $j$, Bob's answer or his input. The output says which
resource the problem needs, and by how much. Every proof is in this part.

\begin{definition}[the test]\label{def:test-outcomes}
Let $G$ be a finite common-payoff game and $K$ a kernel of target $j\in\{\mathrm A,\mathrm I\}$. The four values of
the problem, written without their arguments, are
\begin{equation}\label{eq:test-values}
\VC=\VC(G),\qquad \VP{}=\VP{j}(G,K),\qquad \VQ=\VQ(G),\qquad
\VPQ{}=\VPQ{j}(G,K).
\end{equation}
A team may ignore a resource, so $\VC\le \VP{}\le \VPQ{}$ and
$\VC\le \VQ\le \VPQ{}$, and exactly one of four cases holds:
\begin{enumerate}[label=(\roman*),nosep,leftmargin=*]
\item \emph{neither is needed}: $\VPQ{}=\VC$;
\item \emph{the AI predictor is sufficient}: $\VPQ{}=\VP{}>\VC$, so no shared state adds
to the predictor, and $\VP{}\ge \VQ$;
\item \emph{quantum adds value}: $\VPQ{}=\VQ>\VP{}$, so the predictor does not reach the
value of a shared state and adds nothing to it;
\item \emph{the hybrid is better}: $\VPQ{}>\max\{\VP{},\VQ\}$.
\end{enumerate}
A \emph{test} returns one of these four outcomes when the results it uses determine it, together with the values or
the bounds on them that it used; otherwise it returns a fifth outcome, \emph{inconclusive}, with the bounds. For a
fixed state $\rho$ the same definition applies with $\VQ(G,\rho)$ and $\VPQ{j}(G,K,\rho)$.
\end{definition}

\noindent The four cases are exhaustive and exclusive: if $\VPQ{}>\VC$ and (iv) fails, then
$\VPQ{}=\max\{\VP{},\VQ\}$, which is (ii) when $\VP{}\ge \VQ$ and (iii)
otherwise. In (iv) a shared state also adds to the predictor; (iii) is the case in which it does so alone. When
$\VP{}=\VQ=\VPQ{}$ either resource alone suffices, and the case is counted under (ii).
Outcome (iii) is about this predictor: another kernel, or another target, may do better. The sizes
$\VP{}-\VC$, $\VQ-\VC$ and $\VPQ{}-\max\{\VP{},\VQ\}$
say how much each resource is worth. The classical values $\VC$ and $\VP{}$ are maxima over finitely
many fixed plans (\cref{lem:gen-det}); the difficulty is in $\VQ$ and $\VPQ{}$
(\cref{sec:test-limits}). An instance of \emph{inconclusive}: in the chained game $C_3$ with the binary symmetric forecast of Bob's answer
at $p=0.8$, $\VP{}=14/15\approx0.9333$ (\cref{thm:games-chained}) exceeds $\VQ=(2+\sqrt3)/4\approx0.9330$.
\Cref{thm:resource} gives only $\VPQ{}\le\tfrac45+\tfrac{\sqrt3}{10}\approx0.9732$, and the row-sum bound of
\cref{thm:test-bound} ($R_{\mathrm A}=\tfrac23$) exceeds $1$, so these bounds decide neither (ii) nor (iv).
Numerically the AI predictor is sufficient there (\cref{rem:qb-computed}(i)), without a certificate
(values and bounds checked numerically).

\paragraph{The results of Parts I to III as tests.} Each value of Parts~I to~III decides a case of \cref{def:test-outcomes}. The
sections that follow add tests that read the structure of the game: the row sums of an XOR game
(\cref{sec:test-struct}), an exact value when Bob has two inputs (\cref{sec:test-onedim}), and a certificate for a
forecast of the input (\cref{sec:test-input}).

\section{Structural tests for a forecast of the answer}\label{sec:test-struct}

\paragraph{Setting.} Throughout \cref{sec:test-struct,sec:test-onedim}, $G$ is an XOR game with binary answers: finite
input sets $X$ and $Y$, a prior $\mu$ on $X\times Y$, and the team wins when $a\oplus b=\tau(x,y)$. As in
\cref{lem:games-xor-vq} its signed weights are $w_{xy}=\mu(x,y)(-1)^{\tau(x,y)}$, with $\sum_{x,y}|w_{xy}|=1$. We write
\begin{equation}\label{eq:test-RA}
m_x=\sum_{y}w_{xy},\qquad R_{\mathrm A}(G)=\sum_{x}|m_x|
\end{equation}
for the row sums and their total. The predictor is an action kernel $K(z\mid b)$ on a finite set of signals, with
$k_z$, $d_z$ and $\gamma_z$ as in \cref{eq:conf-kd}, so that
\begin{equation}\label{eq:test-kernel}
\begin{gathered}
K(z\mid b)=k_z+(-1)^bd_z,\qquad \sum_zk_z=1,\qquad \sum_zd_z=0,\\
\sum_z|d_z|=\dTV\bigl(K(\cdot\mid0),K(\cdot\mid1)\bigr)=1-\delta(K),
\end{gathered}
\end{equation}
by \cref{eq:conf-acc}; for the binary symmetric kernel, $1-\delta(K_p)=2p-1$. Quantum strategies are as in
\cref{app:both1}: a state, written $\langle\,\cdot\,\rangle$, and Hermitian observables $-I\le A_{xz},B_y\le I$, each
$A_{xz}$ commuting with each $B_y$, with elements $P^a_{xz}=\tfrac12(I+(-1)^aA_{xz})$ and
$Q^b_y=\tfrac12(I+(-1)^bB_y)$. This covers unsharp measurements, ancillas, any dimension, the tensor-product and the
commuting-operator model; the joint law is \cref{eq:gen-qlaw}. Shared coins average such strategies. A classical
strategy is the case in which, for each value of the coins, every observable is a number in $[-1,1]$. Let
\begin{equation}\label{eq:test-H}
H_x=\sum_yw_{xy}B_y,\qquad \bar A_x=\sum_zk_zA_{xz}.
\end{equation}

\begin{lemma}[the bias identity]\label{lem:test-bias}
For every strategy and every action kernel,
\begin{equation}\label{eq:test-bias}
\Pr[\mathrm{win}]=\frac12+\frac12\sum_{x,z}\Bigl\langle A_{xz}\bigl(k_zH_x+d_zm_xI\bigr)\Bigr\rangle
=\frac12+\frac12\sum_x\bigl\langle\bar A_xH_x\bigr\rangle+\frac12\sum_xm_x\sum_zd_z\langle A_{xz}\rangle .
\end{equation}
\end{lemma}

\begin{proof}
By \cref{eq:gen-qlaw}, $\Pr[\mathrm{win}]=\sum_{x,y,z,b}\mu(x,y)K(z\mid b)\langle P^{\,b\oplus\tau}_{xz}Q^b_y\rangle$,
and by \cref{eq:PaQb} with $a=b\oplus\tau$,
\[
\bigl\langle P^{\,b\oplus\tau}_{xz}Q^b_y\bigr\rangle=\tfrac14\Bigl(1+(-1)^b(-1)^\tau\langle A_{xz}\rangle
+(-1)^b\langle B_y\rangle+(-1)^\tau\langle A_{xz}B_y\rangle\Bigr).
\]
Put $K(z\mid b)=k_z+(-1)^bd_z$ and add over $b$. The products with exactly one factor $(-1)^b$ cancel:
\[
\sum_bK(z\mid b)\bigl\langle P^{\,b\oplus\tau}_{xz}Q^b_y\bigr\rangle
=\tfrac12k_z\bigl(1+(-1)^\tau\langle A_{xz}B_y\rangle\bigr)+\tfrac12d_z\bigl((-1)^\tau\langle A_{xz}\rangle+\langle B_y\rangle\bigr).
\]
Multiply by $\mu(x,y)$ and add over $x,y,z$. The constant gives $\tfrac12\sum_zk_z=\tfrac12$. Bob's term gives
$\tfrac12\bigl(\sum_zd_z\bigr)\sum_{x,y}\mu(x,y)\langle B_y\rangle=0$, since $\langle B_y\rangle$ does not depend on
$z$. Alice's term gives $\tfrac12\sum_{x,z}d_zm_x\langle A_{xz}\rangle$ and the last term
$\tfrac12\sum_{x,z}k_z\langle A_{xz}H_x\rangle$.
\end{proof}

\noindent So the forecast enters in two ways. Through $k_z$ it only lets Alice randomize, and through $d_z$ it
pays her own marginal, weighted by the row sum $m_x$; Bob's marginal drops out. \Cref{eq:test-bias} is
\cref{eq:sk-J,eq:qbb-J,eq:app-games-steer,eq:relabel-identity} for any XOR game. The identity uses only linearity
and $\langle I\rangle=1$.

\begin{proposition}[what the row sums measure]\label{prop:test-index}
$0\le R_{\mathrm A}(G)\le1$, and:
\begin{enumerate}[label=(\alph*),nosep,leftmargin=*]
\item $R_{\mathrm A}(G)=0$ if and only if, for every $x$ of positive probability, the required parity $\tau(x,Y)$ is a
fair bit given $X=x$.
\item $\tfrac12+\tfrac12R_{\mathrm A}(G)$ is the best winning probability when Bob's answer is constant, so
\begin{equation}\label{eq:test-const}
\VC(G)\ \ge\ \frac{1+R_{\mathrm A}(G)}2 .
\end{equation}
\item $R_{\mathrm A}$ does not change when Alice relabels her answers input by input, $a\mapsto a\oplus\alpha(x)$.
It can change when Bob relabels his, $b\mapsto b\oplus\beta(y)$, which sends $w_{xy}$ to $(-1)^{\beta(y)}w_{xy}$.
\end{enumerate}
In CHSH, $R_{\mathrm A}=\tfrac12$; in the game $G_h$ of \cref{prop:qb-relabel}, $R_{\mathrm A}=0$.
\end{proposition}

\begin{proof}
$|m_x|\le\sum_y|w_{xy}|$ gives the range. (a) $m_x=\Pr[X=x,\tau=0]-\Pr[X=x,\tau=1]$. (b) With $B_y=1$ for all $y$ and
no forecast, the bias in \cref{eq:test-bias} is $\sum_xA_xm_x$, largest at $A_x=\operatorname{sgn}m_x$, where it is
$\sum_x|m_x|$; $B_y=-1$ gives the same. (c) Alice's relabeling multiplies row $x$ of $(w_{xy})$ by $(-1)^{\alpha(x)}$,
Bob's multiplies column $y$ by $(-1)^{\beta(y)}$. CHSH has $w=\tfrac14\begin{psmallmatrix}1&1\\1&-1\end{psmallmatrix}$
and $m=(\tfrac12,0)$. In $G_h$, $w_{x,(y,h)}=\tfrac18(-1)^{xy\oplus h}$ and the two values of $h$ cancel in each row.
\end{proof}

\noindent By (c), relabeling Bob's answer with a fair key is what takes CHSH, where $R_{\mathrm A}=\tfrac12$, to
$G_h$, where it is $0$. The row sums bound what a forecast of the answer can add; they do not measure how much it
helps. A large $R_{\mathrm A}$ can also mean that nothing is left to add: if $\tau\equiv0$ then $R_{\mathrm A}=1$ and
$\VC=1$.

\coremap{thm:c-rowsum}
\begin{theorem}[zero row sums: the forecast is worth nothing]\label{thm:test-zero}
Let every row sum of $G$ vanish, $m_x=0$ for all $x$. Then for every action kernel $K$, the perfect one included, and
every state $\rho$,
\begin{equation}\label{eq:test-zero}
\VP{A}(G,K)=\VC(G),\qquad \VPQ{A}(G,K,\rho)=\VQ(G,\rho),\qquad
\VPQ{A}(G,K)=\VQ(G),
\end{equation}
in the tensor-product and in the commuting-operator model, with any measurements and shared coins. More generally, in
any XOR game, at every input $x$ with $m_x=0$ Alice loses nothing by ignoring the forecast: replacing her
measurements at $x$ by the single one with observable $\bar A_x$ leaves the winning probability unchanged.
\end{theorem}

\begin{proof}
By \cref{eq:test-bias} the terms of input $x$ are
$\tfrac12\langle\bar A_xH_x\rangle+\tfrac12m_x\sum_zd_z\langle A_{xz}\rangle$, and the second vanishes when $m_x=0$.
The operator $\bar A_x$ is the observable of the measurement with elements $\sum_zk_zP^a_{xz}$: Alice draws $z$ from
the law $k$ herself and measures as if she had received it. It is a two-outcome measurement on the same system,
$-I\le\bar A_x\le I$, and it commutes with every $B_y$. This proves the last sentence. If all row sums vanish, the
strategy $(\rho,\{\bar A_x\},\{B_y\})$ is an admissible strategy of $G$ without a forecast, on the same state, with the
same winning probability; so $\VPQ{A}(G,K,\rho)\le \VQ(G,\rho)$. The reverse inequality holds because
Alice may ignore $z$. Taking the supremum over states gives the third equality. For classical strategies every
observable is a number in $[-1,1]$ for each value of the coins, and so is $\bar A_x$: a plan of Alice that does not
read $z$. So $\VP{A}(G,K)\le \VC(G)$, with equality as before.
\end{proof}

\noindent \Cref{prop:qb-relabel}(b) is the case $G=G_h$. The condition is on the game alone, and it is sufficient,
not necessary ($\tau\equiv0$ has $m_x\ne0$ and no forecast helps). It concerns a forecast of the answer: a perfect
forecast of the input wins $G_h$ surely. When Bob has two inputs, a game with zero row sums has
$w_{x1}=-w_{x0}$ in every row and is won surely by a classical team; the theorem has content when Bob has three or
more inputs.

\coremap{thm:c-rowsum}
\begin{theorem}[the row-sum bound]\label{thm:test-bound}
For every XOR game $G$ with binary answers, every action kernel $K$ and every state $\rho$, in the tensor-product and
in the commuting-operator model, with any measurements and shared coins,
\begin{equation}\label{eq:test-bound}
\begin{gathered}
\VC(G)\le\VP{A}(G,K)\le\VC(G)+\tfrac12(1-\delta)R_{\mathrm A}(G),\\
\VQ(G,\rho)\le\VPQ{A}(G,K,\rho)\le\VQ(G,\rho)+\tfrac12(1-\delta)R_{\mathrm A}(G),
\end{gathered}
\end{equation}
with $\delta=\delta(K)$,
and the second also holds for the values over all states. Moreover
\begin{equation}\label{eq:test-quarter}
\VP{A}(G,K)-\VC(G)\ \le\ \frac12\min\bigl\{(1-\delta)\,R_{\mathrm A},\ 1-R_{\mathrm A}\bigr\}\ \le\
\frac{1-\delta}{2(2-\delta)}\ \le\ \frac14,\qquad \delta=\delta(K),\ R_{\mathrm A}=R_{\mathrm A}(G),
\end{equation}
and the same three bounds hold for the gain beside a state, $\VPQ{A}(G,K,\rho)-\VQ(G,\rho)$, and
for the values over all states.
\end{theorem}

\begin{proof}
Fix a strategy. By \cref{eq:test-bias},
\[
\Pr[\mathrm{win}]=\Bigl[\frac12+\frac12\sum_x\bigl\langle\bar A_xH_x\bigr\rangle\Bigr]+\frac12\sum_xm_x\sum_zd_z\langle A_{xz}\rangle .
\]
The bracket is the winning probability in $G$ of the strategy $(\rho,\{\bar A_x\},\{B_y\})$, which is admissible
without a forecast (proof of \cref{thm:test-zero}); it is at most $\VQ(G,\rho)$, and at most
$\VC(G)$ for a classical strategy. A state is positive and $-I\le A_{xz}\le I$, so
$|\langle A_{xz}\rangle|\le1$ and $\bigl|\sum_zd_z\langle A_{xz}\rangle\bigr|\le\sum_z|d_z|=1-\delta$ by
\cref{eq:test-kernel}. The last term is therefore at most $\tfrac12(1-\delta)\sum_x|m_x|=\tfrac12(1-\delta)R_{\mathrm A}$. Shared coins average strategies, and the
bound is uniform. The lower bounds hold because Alice may ignore $z$; the supremum over states gives the statement
for all states. For \cref{eq:test-quarter}: $\VP{A}\le1$ and \cref{eq:test-const} give a gain of at most
$(1-R_{\mathrm A})/2$, and $\min\{(1-\delta)t,1-t\}$ over $t\in[0,1]$ is largest at $t=1/(2-\delta)$, where it is
$(1-\delta)/(2-\delta)\le\tfrac12$. Beside a state the argument is the same: $\VPQ{A}(G,K,\rho)\le1$, and
$\VQ(G,\rho)\ge \VC(G)$ because a team may ignore the state, so the gain is at most
$1-\VC(G)\le(1-R_{\mathrm A})/2$; it is at most $(1-\delta)R_{\mathrm A}/2$ by \cref{eq:test-bound}.
\end{proof}

\paragraph{How these relate to the common-mass bounds.} \Cref{thm:worth-mass} reads
$\VP{A}(G,K)\le\delta\,\VC+(1-\delta)\,\VP{A}(\mathrm{id})$, that is $\VP{A}(G,K)-\VC\le(1-\delta)(\VP{A}(\mathrm{id})-\VC)$, and
\cref{prop:qb-convex}(b) reads the same with a state. \Cref{eq:test-bound} at $\delta=0$ says that a perfect forecast
gains at most $R_{\mathrm A}/2$. So \cref{eq:test-bound} is implied by the common-mass bounds together with its own
case $\delta=0$, and it is never tighter than they are. What it adds is a closed form, read off the game matrix with
no optimization, and the structural zero of \cref{thm:test-zero}. The classical bound is attained in CHSH for every
kernel, where it is \cref{ex:worth-chsh}: $\tfrac34+\tfrac{1-\delta}4$. The quantum bound is not attained there: it gives
$\VQ+(1-\delta)/4$, and the value is the max law of \cref{thm:both1}. By \cref{eq:test-quarter}, a forecast of the answer never adds more
than $\tfrac14$ in an XOR game, to a classical team or beside a state; $\tfrac14$ is the gain of a perfect
forecast for a classical team in CHSH.

\paragraph{Related results.} We did not find \cref{thm:test-zero,thm:test-bound} in the literature. The closest
results concern a perfect copy of the outcome and local models of correlations, not the value of a game with a noisy
forecast. Vieira et al.\ show that a no-signaling behavior with dichotomic sender outcomes, one of whose marginals is
deterministic, has a local model whenever it has one with outcome communication, and ask the same question for
senders whose measurements come in relabeled pairs~\citep{S:Vieira2025outcome}. Paw{\l}owski et al.\ note that outcome
information alone leaves the CHSH expression at its local bound~\citep{S:pawlowski2010setting}; Brask and Chaves
characterize when outcome communication simulates no-signaling correlations~\citep{S:brask2017}. The zero-row-sum
condition is on the game matrix, not on the behavior. Bounds on XOR games with communication measure a different
resource: bits that may depend on the sender's input~\citep{S:JungePalazuelosVillanueva2018,S:AmrVillanueva2020}, or
noiseless bits~\citep{S:toner2003,S:bacon2003,S:maxwell2014}. The decomposition of a kernel into a common part and an
informative part is Doeblin's~\citep{S:doeblin1940,S:MakurSingh2024}.

\section{Bob with two inputs: the exact value}\label{sec:test-onedim}

Let Bob have two inputs and Alice any finite number, as in \cref{thm:games-xor}. With $w_{x0},w_{x1}$ the weights of
row $x$ and $m_x=w_{x0}+w_{x1}$, let
\begin{equation}\label{eq:test-TF}
T_x(r)=\sqrt{w_{x0}^2+w_{x1}^2+2w_{x0}w_{x1}r},\qquad
F_K(r)=\sum_x\Ex\max\bigl\{T_x(r),\ \Gamma\,|m_x|\bigr\},\qquad -1\le r\le1,
\end{equation}
where $\Gamma$ is the confidence profile of $K$ (\cref{eq:conf-kd}). Here $r$ will be the cosine of the angle between
Bob's two observables, $T_x(r)$ what Alice earns at $x$ from her qubit, and $\Gamma|m_x|$ what she earns there from a
forecast of confidence $\Gamma$.

\newcommand{\ttltestonedim}{Bob with two inputs: the value with a forecast of the answer and any shared state;
without a forecast it is Tsirelson's theorem~\citep{S:tsirelson1980,S:cleve2004}}
\coremapx{sec:c-test}{sec:ext-test}
\begin{restatable}[\ttltestonedim]{theorem}{thmtestonedim}\label{thm:test-onedim}
Let $G$ be an XOR game with binary answers in which Bob has two inputs, and let $K$ be a flip-symmetric action kernel
(\cref{sec:conf}; every regime predictor, in particular $K_p$). With any shared state in any dimension, shared coins
and any measurements, in the tensor-product and in the commuting-operator model,
\begin{equation}\label{eq:test-onedim}
\VPQ{A}(G,K)=\frac12+\frac12\max_{-1\le r\le1}F_K(r).
\end{equation}
The value is reached on one Bell pair. Bob measures two sharp qubit observables whose Bloch vectors $r_0,r_1$ have
inner product $r^\ast$, a maximizer. At each $(x,z)$ Alice measures her qubit along $w_{x0}r_0+w_{x1}r_1$ if
$T_x(r^\ast)\ge|\gamma_z|\,|m_x|$, and otherwise answers from the forecast alone. Classically,
\begin{equation}\label{eq:test-onedim-cl}
\VP{A}(G,K)=\frac12+\frac12\max\bigl\{F_K(-1),\,F_K(1)\bigr\},\qquad F_K(1)=R_{\mathrm A}(G).
\end{equation}
For an action kernel that is not flip-symmetric,
\begin{equation}\label{eq:test-onedim-any}
\frac12+\frac12\max_r\sum_{x,z}\max\bigl\{k_zT_x(r),\,|d_zm_x|\bigr\}\ \le\ \VPQ{A}(G,K)\ \le\
\frac12+\frac12\max_r\sum_x\max_{\sigma=\pm1}\sum_z\bigl|\sigma k_zT_x(r)+d_zm_x\bigr| ,
\end{equation}
and the left side is reached on one Bell pair.
\end{restatable}

\noindent Proof in \cref{app:test-onedim}. Without a forecast ($\Gamma\equiv0$), \cref{eq:test-onedim} is
\cref{lem:games-xor-vq}, which is Tsirelson's theorem with Bob's two unit vectors~\citep{S:tsirelson1980,S:cleve2004}.
For CHSH it is \cref{thm:conf-action}, for biased CHSH with $K_p$ it is \cref{prop:qb-biased-action}, and
\cref{eq:test-onedim-cl} with $K_p$ is \cref{thm:games-xor}; \cref{eq:test-onedim-any} is \cref{prop:conf-anychannel}
for any such game. The lower bound, on a Bell pair, is \cref{eq:app-games-bell}; the theorem adds the matching upper
bound over all states. The proof reduces Bob's two observables to functions of one operator, their anticommutator.
This is the algebraic form of Jordan's lemma on two reflections~\citep{S:jordan1875}, which Masanes uses to show that
two dichotomic observables per site need only qubits~\citep{S:masanes2005extremal}; here only Bob has two observables,
and Alice's side is treated directly. Quantum maxima of two-setting expressions that add one marginal term to an XOR
expression are known for the tilted CHSH family~\citep{S:acin2012randomness,S:bamps2015} and in the framework of Wolfe and
Yelin~\citep{S:wolfe2012}; these have one marginal term on one observable and are not instances of
\cref{eq:test-onedim}, where flip symmetry pairs the signals. The biased CHSH values are those of Lawson, Linden and Popescu~\citep{S:lawson2010}. We did
not find the formula with a forecast in these sources. Bob with three or more
inputs is not covered: there the operators $H_x^2$ involve several anticommutators (the chained games,
\cref{rem:qb-computed}).

\paragraph{A finite test of the max law.} For a game of this class and a flip-symmetric kernel, the max law
\cref{eq:qb-maxlaw} holds exactly when $\max_rF_K(r)=\max\{\max_rF_0(r),\,F_K(-1),\,F_K(1)\}$, with $F_0$ the function
without a forecast: outcome (iv) of \cref{def:test-outcomes} is decided by maximizing two functions of one variable.

\section{A forecast of the input: a certificate}\label{sec:test-input}

With an input kernel $K(z\mid y)$ the game stays an XOR game. By \cref{prop:qb-reduction}(a),
$\VPQ{I}(G,K)=\VQ(G')$ for the game $G'$ with Alice's input $i=(x,z)$ and weights
\begin{equation}\label{eq:test-M}
M_{iy}=w_{xy}\,K(z\mid y),\qquad i=(x,z).
\end{equation}
Its classical bias is $\beta_{\mathrm C}=\max_{s,t}s^{\mathsf T}Mt$ over sign vectors, with
$\VP{I}(G,K)=\tfrac12+\tfrac12\beta_{\mathrm C}$, and its quantum bias is
$\beta_{\mathrm Q}=\max\sum_{i,y}M_{iy}\langle u_i,v_y\rangle$ over unit vectors~\citep{S:tsirelson1980,S:cleve2004},
with $\VPQ{I}(G,K)=\tfrac12+\tfrac12\beta_{\mathrm Q}$ over all states, tensor or commuting
(\cref{sec:gen}). For sign vectors $s,t$ let
\begin{equation}\label{eq:test-L}
L(s,t)=\begin{pmatrix}\operatorname{diag}(s\odot Mt)&-M\\[2pt]-M^{\mathsf T}&\operatorname{diag}(t\odot M^{\mathsf T}s)\end{pmatrix},
\end{equation}
with $\odot$ the entrywise product.

\begin{proposition}[when a state adds to a forecast of the input; Ramanathan, Kay, Murta and Horodecki~\citep{S:RamanathanKayMurtaHorodecki2014}]\label{prop:test-cert}
(a) If $L(s,t)$ is positive semidefinite for some sign vectors $s,t$, then
$\beta_{\mathrm Q}=\beta_{\mathrm C}=s^{\mathsf T}Mt$: no shared state adds to the input predictor, and $(s,t)$ is an
optimal classical plan. (b) Conversely, if $\beta_{\mathrm Q}=\beta_{\mathrm C}$, then $L(s,t)$ is positive
semidefinite at every optimal classical sign pair $(s,t)$.
\end{proposition}

\begin{proof}
This is Theorem~1 of Ramanathan et al.\ and its proof~\citep{S:RamanathanKayMurtaHorodecki2014}, which characterize
the XOR games without quantum advantage through the dual of Tsirelson's program~\citep{S:cleve2008parallel,S:wehner2006};
it applies because $G'$ is an XOR game. Their statement assumes a game matrix without zero rows or columns, which
$M$ need not satisfy (a signal may be impossible at every input of Bob that occurs with $x$), so we repeat the two steps of their
argument in the block form. (a) For unit vectors $u_i,v_y$ let $\Lambda$ be their Gram matrix, rows first. It is
positive semidefinite with unit diagonal, so
\[
0\le\Tr[L(s,t)\,\Lambda]=\sum_is_i(Mt)_i+\sum_yt_y(M^{\mathsf T}s)_y-2\sum_{i,y}M_{iy}\langle u_i,v_y\rangle
=2\,s^{\mathsf T}Mt-2\sum_{i,y}M_{iy}\langle u_i,v_y\rangle .
\]
Hence $\beta_{\mathrm Q}\le s^{\mathsf T}Mt\le\beta_{\mathrm C}\le\beta_{\mathrm Q}$. (b) With
$C=\tfrac12\begin{psmallmatrix}0&M\\M^{\mathsf T}&0\end{psmallmatrix}$, $\beta_{\mathrm Q}$ is the maximum of
$\Tr[C\Lambda]$ over positive semidefinite $\Lambda$ with unit diagonal, and its dual is the minimum of
$\sum_j\lambda_j$ subject to $\operatorname{diag}(\lambda)-C\succeq0$. Both programs have strictly feasible points
($\Lambda=I$; $\lambda$ a large constant), so the optima are equal and attained~\citep{S:cleve2008parallel}. Let
$\lambda^\ast$ be dual optimal and $\sigma=(s;t)$ an optimal classical sign vector. If
$\beta_{\mathrm Q}=\beta_{\mathrm C}$, then $\sigma\sigma^{\mathsf T}$ is primal optimal, and
\[
\sigma^{\mathsf T}\bigl(\operatorname{diag}(\lambda^\ast)-C\bigr)\sigma=\sum_j\lambda^\ast_j-\sigma^{\mathsf T}C\sigma
=\beta_{\mathrm Q}-\beta_{\mathrm C}=0 .
\]
A positive semidefinite matrix $S$ with $\sigma^{\mathsf T}S\sigma=0$ has $S\sigma=0$. So
$\lambda^\ast_j\sigma_j=(C\sigma)_j$, that is $\lambda^\ast=\sigma\odot C\sigma$, and
$\operatorname{diag}(\sigma\odot C\sigma)-C=\tfrac12L(s,t)$ is positive semidefinite.
\end{proof}

\noindent So a shared state adds to a forecast of the input exactly when $L(s,t)$ fails to be positive semidefinite
at one, equivalently every, optimal classical sign pair. The check is exact for a small game: enumerate Bob's sign
vectors $t$, let $s$ be a best reply, and test one matrix. For a large game one solves Tsirelson's program directly.
The certificate is for the value over all states, not for a fixed state, and not for a forecast of the answer, whose
game is not an XOR game. It agrees with \cref{thm:conf-input,cor:qb-biased-input}: in CHSH and in biased CHSH a Bell
pair adds to an input predictor exactly when some signal is possible under both of Bob's bits. Other families
without quantum advantage are known, among them nonlocal computation~\citep{S:linden2007}.

\section{Limits and outlook}\label{sec:test-limits}

\begin{proposition}[no exact test for every game; Ji, Natarajan, Vidick, Wright and Yuen~\citep{S:ji2020mipre}]\label{prop:test-limits}
(a) There is a computable map from Turing machines to finite two-player games whose quantum value $\VQ$
(the supremum over finite-dimensional tensor-product strategies, as in \cref{sec:gen}) is $1$ if the machine halts
and at most $\tfrac12$ otherwise~\citep{S:ji2020mipre}. So no algorithm, given a finite game, returns $\VQ(G)$
to within an additive error below $\tfrac14$ on all games. (b) Consequently no algorithm returns the four values of
\cref{def:test-outcomes} to that accuracy on all finite games and kernels, and none decides, for all of them, whether
$\VPQ{j}(G,K)\ge\tfrac34$.
\end{proposition}

\begin{proof}
(a) is the cited theorem; an approximation within less than $\tfrac14$ would separate $1$ from at most $\tfrac12$ and
decide halting. (b) For a kernel with identical rows the forecast is independent of everything else in the round, so
$\VPQ{j}(G,K)=\VQ(G)$ (proof of \cref{prop:qb-convex}(d)); an algorithm for $\VPQ{}$, or for the
question $\VPQ{}\ge\tfrac34$, would give one for $\VQ$.
\end{proof}

\noindent So a test can be exact on classes and must otherwise return bounds, with \emph{inconclusive} as a
legitimate outcome. The exact classes of this part are: XOR games with a forecast of the input (Tsirelson's program
and \cref{prop:test-cert}); XOR games with zero row sums and a forecast of the answer (\cref{thm:test-zero}); and Bob
with two inputs and a flip-symmetric forecast of the answer (\cref{thm:test-onedim}). Elsewhere explicit strategies
bound $\VPQ{}$ from below and the NPA hierarchy from above; the hierarchy converges to the
commuting-operator value~\citep{S:npa2008}, which for some games differs from the tensor-product
value~\citep{S:ji2020mipre}, so the two bounds need not meet. Three remarks on what the proposition does not say. It
concerns the family of all finite games, with growing alphabets; it does not make any particular small game
undecidable. We do not claim that the question whether some state adds value, $\VQ(G)>\VC(G)$, is
undecidable: that does not follow from (a) without a further reduction. And classical values are computable but hard
in the worst case, so for large games \emph{inconclusive} can also come from computation. The game $G^\ast$ is a
small instance of the gap between bounds: level $1+AB$ of the hierarchy was not tight for it.

\paragraph{Beyond XOR games.} The tests of \cref{sec:test-struct,sec:test-onedim,sec:test-input} are for XOR games:
two players, one bit of answer each, and a winning rule that depends on the answers only through $a\oplus b$. Here
is what holds outside that class, with nothing new claimed.

\emph{What carries over to every finite common-payoff game of two players.} The four values and the five outcomes
(\cref{def:test-outcomes}). The common-mass bounds, alone and beside a state (\cref{thm:worth-mass},
\cref{prop:qb-convex}(b)). The garbling order, by which a perfect forecast is tested first
(\cref{prop:gen-likelihood}(b), \cref{prop:qb-convex}(a)). Robustness in total variation
(\cref{prop:gen-tv}). And the reduction to an ordinary Bell scenario
(\cref{prop:qb-reduction}): after it, explicit strategies bound $\VPQ{}$ from below and the NPA hierarchy
bounds it from above. Such an interval is numerical unless a dual certificate is produced, and the two ends need not
meet.

\emph{What does not carry over.} The bias identity, the row sums, \cref{thm:test-zero,thm:test-bound}, the
one-variable formula of \cref{thm:test-onedim} and the certificate of \cref{prop:test-cert} all use the XOR form.
This part is
stated for two players; the GHZ game, with three, is treated on its own in \cref{prop:games-ghz}. And by
\cref{prop:test-limits} no exact test covers every game.

\emph{Directions.} These are future work, and none is a result of this paper: games whose winning rule depends on the
difference of the answers modulo $d$; more than two players; and dual certificates that would make the upper end of
the interval rigorous.

\subsection{Proof of \texorpdfstring{\cref{thm:test-onedim}}{the theorem on Bob with two inputs}}\label{app:test-onedim}

\renewcommand{\ttltestonedim}{Bob with two inputs; restated}\thmtestonedim*

\begin{proof}
Shared coins average strategies without them, so take none. We use the setting of \cref{sec:test-struct}, with
$H_x=w_{x0}B_0+w_{x1}B_1$.

\step{1} \emph{The winning probability.} By \cref{lem:test-bias}, $\Pr[\mathrm{win}]=\tfrac12+\tfrac12\langle J\rangle$
with
\begin{equation}\label{eq:test-J}
J=\sum_{x,z}A_{xz}\bigl(k_zH_x+d_zm_xI\bigr).
\end{equation}

\step{2} \emph{Bob's measurements may be taken sharp.} Apply the dilation of Step~2 of the proof of
\cref{prop:qb-biased-action}, which uses only $-I\le B_y\le I$ and that each $A_{xz}$ commutes with each $B_y$. It
replaces $B_y$ by $\tilde B_y$ with $\tilde B_y^2=I$ and $A_{xz}$ by $\tilde A_{xz}=A_{xz}\oplus A_{xz}$, which
commutes with $\tilde B_y$, on a state for which the expectations of $\tilde A_{xz}$, $\tilde B_y$ and
$\tilde A_{xz}\tilde B_y$ are those of $A_{xz}$, $B_y$ and $A_{xz}B_y$. So $\langle J\rangle$ is unchanged, the
marginal terms $d_zm_x\langle A_{xz}\rangle$ included, and the dilated strategy is admissible. Assume
$B_0^2=B_1^2=I$ from now on.

\step{3} \emph{Alice's reply, signal by signal.} Signals with $k_z=0$ never occur and have $d_z=0$; drop them. Each
$A_{xz}$ commutes with the Hermitian operator $k_zH_x+d_zm_xI$, so by $TK\le|K|$ (\cref{eq:reply}) and
$d_z=k_z\gamma_z$,
\begin{equation}\label{eq:test-reply}
J\ \le\ \sum_x\sum_zk_z\,\bigl|H_x+\gamma_zm_xI\bigr| .
\end{equation}

\step{4} \emph{Pairing the signals.} Flip symmetry gives $k_{\bar z}=k_z$ and $\gamma_{\bar z}=-\gamma_z$. Reindex
the sum over $z$ by the involution and average the two forms. For real $h,t$, $|h+t|+|h-t|=2\max\{|h|,|t|\}$;
applied through the functional calculus of the one operator $H_x$ (the $m_x$ and $\gamma_z$ are numbers),
\begin{equation}\label{eq:test-pair}
\sum_zk_z\bigl|H_x+\gamma_zm_xI\bigr|=\sum_z\frac{k_z}2\Bigl(\bigl|H_x+\gamma_zm_xI\bigr|+\bigl|H_x-\gamma_zm_xI\bigr|\Bigr)
=\sum_zk_z\max\bigl\{|H_x|,\ |\gamma_z|\,|m_x|\,I\bigr\}.
\end{equation}
The maximum is of $|H_x|$ and a multiple of the identity, which commute: it is the function
$h\mapsto\max\{|h|,|\gamma_z||m_x|\}$ of $H_x$. Since $\Gamma=|\gamma_Z|$ with $Z$ drawn from $k$, the right side is
$\Ex\max\{|H_x|,\Gamma|m_x|I\}$.

\step{5} \emph{Everything is a function of one operator.} Let $R=\tfrac12(B_0B_1+B_1B_0)$. It is Hermitian, and
$(B_0\pm B_1)^2=2I\pm2R\ge0$ gives $-I\le R\le I$. With $B_y^2=I$,
\begin{equation}\label{eq:test-R}
H_x^2=(w_{x0}^2+w_{x1}^2)I+2w_{x0}w_{x1}R,\qquad\text{so}\qquad |H_x|=\sqrt{H_x^2}=T_x(R),
\end{equation}
the function $T_x$ of \cref{eq:test-TF} of the operator $R$; its argument is at least
$(|w_{x0}|-|w_{x1}|)^2\ge0$ on $[-1,1]$. Hence $\max\{|H_x|,\Gamma|m_x|I\}$ is the function
$r\mapsto\max\{T_x(r),\Gamma|m_x|\}$ of $R$, and adding over $x$,
\begin{equation}\label{eq:test-FR}
J\ \le\ F_K(R).
\end{equation}
The operators $H_x$ for different $x$ need not commute; only $|H_x|$ is used, and each $|H_x|$ is a function of the
same $R$. This is where Bob's two inputs matter.

\step{6} \emph{One number.} $F_K$ is continuous on $[-1,1]$, which contains the spectrum of $R$. A continuous
function bounded by a number on the spectrum gives an operator bounded by that number times $I$, and a state is
positive and normalized. So $\langle J\rangle\le\langle F_K(R)\rangle\le\max_{-1\le r\le1}F_K(r)$ for every state,
which is ``$\le$'' in \cref{eq:test-onedim}.

\step{7} \emph{The value is reached, for every kernel.} Fix $r\in[-1,1]$. On $\Phi^+$ let Bob measure
$B_y=r_y\cdot\vec\sigma$ with unit vectors $r_0,r_1$ in the $x$--$z$ plane and $r_0\cdot r_1=r$. The computation that
gives \cref{eq:app-games-bell} holds for any number of inputs of Alice and any action kernel: with Alice's best
reply at each $(x,z)$ the team wins with probability
$\tfrac12+\tfrac12\sum_{x,z}\max\{k_zT_x(r),|d_zm_x|\}$, since $|w_{x0}r_0+w_{x1}r_1|=T_x(r)$. Her reply is the one
in the statement: the operator $k_z(w_{x0}r_0+w_{x1}r_1)\cdot\vec\sigma+d_zm_xI$ has eigenvalues
$d_zm_x\pm k_zT_x(r)$, so its trace norm is $2\max\{k_zT_x(r),|d_zm_x|\}$, reached by the qubit measurement along
$w_{x0}r_0+w_{x1}r_1$ in the first case and by $A_{xz}=\operatorname{sgn}(d_zm_x)I$, an answer read from the signal
alone, in the second. Alice chooses for each $(x,z)$ separately; the one shared choice is Bob's angle. Since
$\sum_zk_z\max\{T,|\gamma_z||m|\}=\Ex\max\{T,\Gamma|m|\}$, this is $\tfrac12+\tfrac12F_K(r)$. Taking $r=r^\ast$ proves
\cref{eq:test-onedim} and the left side of \cref{eq:test-onedim-any}.

\step{8} \emph{Classical.} A fixed plan is optimal (\cref{lem:gen-det}): $B_0,B_1\in\{\pm1\}$, so $R=B_0B_1=\pm1$ and
$H_x$ is a number of absolute value $T_x(\pm1)$. Alice's best $A_{xz}\in\{\pm1\}$ earns $\sum_z|k_zH_x+d_zm_x|$, which
by Step~4 is $\Ex\max\{T_x(\pm1),\Gamma|m_x|\}$. So the value is the larger of $F_K(1)$, a constant Bob, and
$F_K(-1)$, a Bob whose answer separates his inputs. $T_x(1)=|m_x|$ and $\Gamma\le1$ give
$F_K(1)=\sum_x|m_x|=R_{\mathrm A}(G)$.

\step{9} \emph{Without flip symmetry.} After Step~3, the function $g_x(h)=\sum_zk_z|h+\gamma_zm_x|$ is evaluated at
$H_x$, whose spectrum lies in $\{\pm\tau:\tau\in\operatorname{spec}T_x(R)\}$. So $g_x(H_x)\le\max_{\sigma=\pm1}g_x(\sigma|H_x|)$,
a function of $R$, and Steps~5 and~6 give the right side of \cref{eq:test-onedim-any}.
\end{proof}

\noindent The state enters only in Step~6, and only through positivity and $\langle I\rangle=1$. Sharpness is
needed in Step~5: without Step~2, $H_x^2$ contains $w_{x0}^2B_0^2+w_{x1}^2B_1^2$ and is not a function of $R$. Flip
symmetry is needed only in Step~4.

\clearpage
\qcpart{Part V\quad Server routing}

\section{The two-server model}\label{sec:sr-model}

This part supports \cref{sec:c-routing} of the main text. It applies the results of Parts~I to~IV to the two-server
load-balancing model of Ferreira da Silva and Wehner~\citep{S:FerreiraDaSilvaWehner2026}, with the parameters that
Gardiner et al.\ use for it~\citep[App.~H]{S:Gardiner2026Learning}. Gardiner et al.\ learned entangled routing policies
for this model by multi-agent reinforcement learning and plotted their wait in excess of the optimum with
communication against throughput (their Fig.~5), confirming the advantage of Ferreira da Silva and Wehner by other
means; \cref{fig:c-routing} uses the same axes. Every number is computed as described in
\cref{sec:sr-numerics}. All workloads are synthetic, and every Bell-pair correlation is computed by the Born rule, not
measured.

\paragraph{The model.} Pairs of jobs arrive as a Poisson process of rate $\lambda=0.8$. Alice's router receives a job
of size $X$, Bob's a job of size $Y$; $X$ and $Y$ are independent and exponential with mean one. Each router picks a
logical server, $a$ and $b$, without talking. The pair is \emph{split}, one job per server, when $a\oplus b=1$, and
\emph{bunched} otherwise. A fair shared coin, fresh in every round, maps the logical servers to the two physical ones.
Each server works at rate one. An uninterrupted idle interval of length $t$ earns a background reward $T(t)=t^2$; the
\emph{background throughput} is the long-run reward per unit time, summed over the two servers. Ferreira da Silva and
Wehner take $T$ increasing and convex in general; $t^2$ is the choice of Gardiner et al. A routing policy splits the
pair $(x,y)$ with probability $\pi(x,y)$; we write
\begin{equation}\label{eq:sr-w}
w(x,y)=2xy+\frac{x+y}4,\qquad s=\Ex\pi(X,Y),\qquad g=\Ex[\pi(X,Y)\,w(X,Y)].
\end{equation}
Throughout we assume:
(R1)~each server serves its jobs first come, first served, without idling while a job waits, with priority over the
background task;
(R2)~$\pi$ depends only on the current sizes and on randomness fresh in each round, not on the queues;
(R3)~the servers are relabeled by a fair shared coin in every round;
(R4)~the load is below one and the system is stationary;
(R5)~the two jobs of a bunched pair are served in random order.

\begin{proposition}[wait and throughput; Ferreira da Silva and Wehner~\citep{S:FerreiraDaSilvaWehner2026}]\label{prop:sr-formulas}
Under (R1)--(R5), with $\lambda=0.8$ and sizes exponential with mean one, the mean wait of a job before its service and
the background throughput are
\begin{equation}\label{eq:sr-formulas}
W=6.5-g,\qquad \mathcal T=\frac{8(1-\lambda)}{\lambda(1+s)}=\frac2{1+s}.
\end{equation}
\end{proposition}

\noindent The waiting time is the formula of Ferreira da Silva and Wehner (their Appendix~A) specialized to these parameters, and the
throughput is their formula $\mathcal T=\Ex T(I)/\Ex[I+B]$ for this $T$. We give the short derivation as a check.

\begin{proof}
\step{1} \emph{The work a server receives.} Each server sees the Poisson epochs of the pairs, each carrying a batch of
work $B$: under a split, $X$ or $Y$ with probability $\tfrac12$ each; under a bunch, $X+Y$ or $0$ with probability
$\tfrac12$ each, by (R3). So $\Ex[B\mid X,Y]=(X+Y)/2$ and $\Ex[B^2\mid X,Y]=(X^2+Y^2)/2+(1-\pi)XY$, which give
$\Ex B=1$, a load $\rho=\lambda\Ex B=0.8$, and $\Ex B^2=3-\Ex[\pi XY]$.

\step{2} \emph{The wait.} By (R1) and (R4) the workload of a server is that of an M/G/1 queue with batch arrivals; its
mean is $\lambda\Ex B^2/(2(1-\rho))=6-2\Ex[\pi XY]$. By (R2) the routing of a pair does not depend on the workloads it
meets, so by PASTA each job finds this mean workload at its server. In a bunch one of the two jobs also waits for the
other, of mean size $(X+Y)/2$ by (R5); averaged over the two jobs this adds $\Ex[(1-\pi)(X+Y)]/4=\tfrac12-\Ex[\pi(X+Y)]/4$.
The sum is $6.5-\Ex[\pi w]=6.5-g$.

\step{3} \emph{The throughput.} A server receives nonzero work at the epochs where its batch is nonzero, a thinning of
the Poisson epochs with probability $\pi+(1-\pi)/2$ that does not depend on the queue (R2). So these arrivals are
Poisson of rate $\Lambda=\lambda(1+s)/2$, and an idle interval is exponential with mean $1/\Lambda$, so
$\Ex T(I)=\Ex I^2=2/\Lambda^2$. A server is idle a fraction $1-\rho$ of the time, so idle intervals start at rate
$(1-\rho)\Lambda$, and it earns $2(1-\rho)/\Lambda$ per unit time. Two servers earn $4(1-\rho)/\Lambda=
8(1-\lambda)/(\lambda(1+s))$, which is $2/(1+s)$ at $\lambda=0.8$.
\end{proof}

\noindent The formulas need (R2): when job sizes are correlated over time, or when $\pi$ depends on the queues, the
work a server receives is no longer a compound Poisson process with independent batches, and the queues must be
simulated directly. For the saturating reward of Ferreira da Silva and Wehner the same steps give their own
normalized formula.

\paragraph{One round as an XOR game.} Wait and throughput depend on a policy only through $(s,g)$, and $W-W^\ast$ at
equal $s$ is $g^\ast(s)-g$, where $g^\ast(s)$ is the largest $g$ at split rate $s$ for routers that see both sizes. By
Theorem~5 of Ferreira da Silva and Wehner that optimum is the threshold rule $\pi=1\{w>\beta\}$, so $g^\ast(s)-g$ is the
wait in excess of the optimum with communication that Gardiner et al.\ plot against throughput (their Fig.~5). For a
price $\beta$ per split let
\begin{equation}\label{eq:sr-J}
J_\beta=g-\beta s=\Ex\bigl[\pi\,(w-\beta)\bigr]
=\frac12\Bigl(\frac52-\beta+\Ex\bigl[(w-\beta)\,u\,v\bigr]\Bigr),
\end{equation}
where $u=(-1)^a$ and $v=-(-1)^b$ are the two routers' answers as signs (or, with a shared state, their observables), so
that a split is $uv=1$, and $\Ex w=\tfrac52$. A round is thus an XOR game with continuous inputs $X$ and $Y$ and weight
$w-\beta$: the setting of Part~IV with a continuum of inputs. A forecast of $Y$ is case~2, a forecast of Bob's logical
server case~1.

\section{Bounds on the frontiers}\label{sec:sr-bounds}

\begin{proposition}[support functions]\label{prop:sr-duality}
Let a class of policies be closed under mixing with a shared coin, and let $U_\beta\ge\sup J_\beta$ over the class.
Then every policy of the class with split rate $s$ has $g\le\inf_\beta(U_\beta+\beta s)$, so its excess wait is at least
$g^\ast(s)-\inf_\beta(U_\beta+\beta s)$.
\end{proposition}

\begin{proof}
$g=J_\beta+\beta s\le U_\beta+\beta s$ for every $\beta$. Mixing makes the set of pairs $(s,g)$ convex, which is why
explicit policies at many $\beta$, mixed, give the matching lower envelope.
\end{proof}

\noindent This is the standard duality behind the concave envelope of Ferreira da Silva and Wehner (their Theorem~9);
we use it to turn bounds at one $\beta$ into bounds on a frontier.

\begin{proposition}[the classical value; threshold sufficiency is Theorem~3 of Ferreira da Silva and Wehner~\citep{S:FerreiraDaSilvaWehner2026}]\label{prop:sr-classical}
Without a shared state, $\sup J_\beta$ is attained by Bob routing by a threshold on $y$ and Alice by a best reply. With
$q=e^{-\theta}$ for Bob's threshold $\theta$, $m=2q-1$ and $h=2q(1-\log q)-1$,
\begin{equation}\label{eq:sr-jq}
\sup J^{\mathrm C}_\beta=\sup_{0\le q\le1}j_\beta(q),\qquad
j_\beta(q)=\frac12\Bigl(\frac52-\beta+\Ex_X\Bigl|\bigl(2h+\tfrac m4\bigr)X+\tfrac h4-\beta m\Bigr|\Bigr).
\end{equation}
On a grid $0=q_0<q_1<\dots<q_n=1$, $\sup_qj_\beta(q)\le\max_ij_\beta(q_i)+1.125\,e$, with
$e=\max\bigl\{2q_1/\mathrm e,\ \max_{i\ge1}(q_{i+1}-q_i)^2/(4q_i)\bigr\}$.
\end{proposition}

\begin{proof}
Shared coins average deterministic plans, so take $u=u(X)$, $v=v(Y)\in\{\pm1\}$. For fixed $v$ the inner expectation in
\cref{eq:sr-J} is $\Ex_X[u(X)((2X+\tfrac14)\Ex[Yv]+(X/4-\beta)\Ex v)]$, affine in $X$ inside, so Alice's best reply
is the sign of an affine function of $X$: a threshold or a constant. The same holds for Bob. Replacing $u$ and then $v$
by best replies does not lower $J$, so thresholds suffice. For $v=2\cdot1\{y>\theta\}-1$, $\Ex v=2e^{-\theta}-1=m$ and
$\Ex[Yv]=2(1+\theta)e^{-\theta}-1=h$; Alice's best reply gives \cref{eq:sr-jq}. The orientation of Bob's threshold is
immaterial (flip $u$), and $\theta=0,\infty$ are the constants. For the grid: $(m,h)\mapsto j_\beta$ is convex (an
expectation of the absolute value of an affine function) and $1.125$-Lipschitz in $h$ ($\tfrac12\Ex(2X+\tfrac14)$), and
$m$ is affine in $q$. On $[q_i,q_{i+1}]$ the curve $h(q)$ is concave with $|h''|=2/q\le2/q_i$, so it lies above its chord
by at most $(q_{i+1}-q_i)^2/(4q_i)$; on $[0,q_1]$ the gap is $2q\log(q_1/q)\le2q_1/\mathrm e$. A point of the chord is a
convex combination of the end points, where convexity bounds $j_\beta$ by the larger end value.
\end{proof}

\noindent Ferreira da Silva and Wehner certify the classical frontier at each split probability by a grid search over
threshold pairs, the split constraint fixing one threshold from the other, with a Lipschitz bound on the gap between
grid points (their Proposition~7). Working at a price $\beta$ instead, Alice's reply is in closed form and convexity
replaces the Lipschitz constant; this is a variant of their method, not a separate result.

\begin{proposition}[one Bell pair suffices without a forecast]\label{prop:sr-quantum}
With any shared state and two-outcome measurements, in the tensor-product or the commuting-operator model,
\begin{equation}\label{eq:sr-vector}
\sup J^{\mathrm Q}_\beta=\frac12\Bigl(\frac52-\beta+\sup\,\Ex\bigl[(w(X,Y)-\beta)\,\langle u(X),v(Y)\rangle\bigr]\Bigr),
\end{equation}
the supremum over measurable maps $u,v$ into the unit ball of a real Hilbert space; it is the same over maps into a
plane, which one Bell pair realizes. For independent sizes with a common law of mean one and variance $\nu$,
\begin{equation}\label{eq:sr-spectral}
\sup J^{\mathrm Q}_\beta\le\frac12\Bigl(\frac52-\beta+\|K_\beta\|\Bigr),\qquad
K_\beta=\begin{pmatrix}\tfrac52-\beta&\tfrac94\sqrt\nu\\[1pt]\tfrac94\sqrt\nu&2\nu\end{pmatrix},
\end{equation}
with $\|\cdot\|$ the operator norm. For exponential sizes at $\beta=4.5$ this is $\sqrt{145}/8-1\approx0.505199$.
\end{proposition}

\begin{proof}
With observables $A_x$, $B_y$ and state vector $\psi$ (in the commuting-operator model, after the GNS construction),
$u(x)=A_x\psi$ and $v(y)=B_y\psi$ have norm at most one and $\langle A_xB_y\rangle=\langle u(x),v(y)\rangle$, which is
real; this gives ``$\le$'' in \cref{eq:sr-vector}, as in Tsirelson's theorem~\citep{S:tsirelson1980,S:cleve2004}.
\emph{Two dimensions suffice.} Fix $v$. Alice's coefficient at $x$ is $(2x+\tfrac14)\alpha+(x/4-\beta)\gamma$ with
$\alpha=\Ex[Yv(Y)]$ and $\gamma=\Ex v(Y)$, so her best reply, this vector normalized, lies in the plane spanned by
$\alpha$ and $\gamma$. Bob's best reply to such a $u$ lies in the same plane, and a vanishing coefficient takes any unit
vector of it. So every pair $(u,v)$ is weakly improved by a planar pair, and planar unit vectors at angles
$\vartheta_A(x),\vartheta_B(y)$ give the correlation $\cos(\vartheta_A-\vartheta_B)$ of the observables
$\cos\vartheta\,Z+\sin\vartheta\,X$ on $\Phi^+$. \emph{The spectral bound.} In $L^2$ of the size law, $e_0=1$ and
$e_1=(x-1)/\sqrt\nu$ are orthonormal, and $w(x,y)-\beta=\sum_{i,j}(K_\beta)_{ij}e_i(x)e_j(y)$. With
$U_i=\Ex[e_i(X)u(X)]$ and $V_j=\Ex[e_j(Y)v(Y)]$ the objective is $\sum_{ij}(K_\beta)_{ij}\langle U_i,V_j\rangle\le
\|K_\beta\|(\sum_i|U_i|^2)^{1/2}(\sum_j|V_j|^2)^{1/2}$, and Bessel's inequality bounds each sum by
$\Ex|u|^2\le1$. At $\nu=1$, $\beta=4.5$ the eigenvalues of $K_\beta$ are $\pm\sqrt{145}/4$.
\end{proof}

\noindent The reason is that the weight $w-\beta$ has rank two. Ferreira da Silva and Wehner use one entangled pair per
decision with measurement angles polynomial in the size, which gives lower bounds on the quantum value; that one pair is
optimal in every dimension follows from Tsirelson's vector form as above. The spectral bound is loose: at
$\beta=4.5$ the certificate below gives $0.427654$.

\begin{remark}[a forecast breaks the planar argument]\label{rem:sr-hybrid}
If Alice also holds a forecast $z$, her best reply lies in the span of $\Ex[Yv\mid z]$ and $\Ex[v\mid z]$, which depends
on $z$, so the dimension can reach $2|Z|$. Our strategies with a Bell pair and a forecast are planar: they are feasible
strategies, lower bounds, and \cref{prop:sr-quantum} does not bound them.
\end{remark}

\noindent At $\beta=4.5$ a dual certificate puts these planar strategies within $2.5\times10^{-4}$ of the value with
any state (\cref{prop:sr-dual} and the numbers after it).

\begin{proposition}[a dual certificate]\label{prop:sr-dual}
Fix $L>0$ and a grid $0,h,2h,\dots,L$. Let $(p_i,x_i)$ be the atoms of a random rounding of $\min\{X,L\}$ to the grid
that preserves its mean, independent of everything given $X$, and likewise $(q_j,y_j)$ for $Y$; let
$M_{ij}=p_iq_j(w(x_i,y_j)-\beta)$. For all positive weights $D_i,E_j$,
\begin{equation}\label{eq:sr-dual}
\sup J^{\mathrm Q}_\beta\le\frac12\Bigl(\frac52-\beta+\bigl\|D^{-1/2}ME^{-1/2}\bigr\|\sqrt{\operatorname{tr}D\,\operatorname{tr}E}
+\Ex\bigl[w(X,Y)-w(X^L,Y^L)\bigr]\Bigr),
\end{equation}
with $X^L=\min\{X,L\}$; for exponential sizes the last term is $4.5\,e^{-L}$.
\end{proposition}

\begin{proof}
Since $w$ increases in each size and $|\langle u,v\rangle|\le1$, capping the sizes changes the expectation in
\cref{eq:sr-vector} by at most $\Ex[w-w(X^L,Y^L)]$. Let $\tilde X,\tilde Y$ be the roundings. As $w$ is affine in each
argument and the two roundings are independent given $(X,Y)$, $\Ex[w(\tilde X,\tilde Y)\mid X,Y]=w(X^L,Y^L)$. As
$(X,\tilde X)$ is independent of $(Y,\tilde Y)$, conditioning on $(\tilde X,\tilde Y)$ replaces $u(X)$, $v(Y)$ by
$\tilde u=\Ex[u(X)\mid\tilde X]$, $\tilde v=\Ex[v(Y)\mid\tilde Y]$, of norm at most one. So the capped objective is at
most $\sup\sum_{ij}M_{ij}\langle u_i,v_j\rangle$ over unit vectors, and by Cauchy--Schwarz
$\sum_{ij}M_{ij}\langle u_i,v_j\rangle=\sum_{ij}(D^{-1/2}ME^{-1/2})_{ij}\langle\sqrt{D_i}u_i,\sqrt{E_j}v_j\rangle\le
\|D^{-1/2}ME^{-1/2}\|\sqrt{\operatorname{tr}D\,\operatorname{tr}E}$. For exponential sizes,
$\Ex X^L=1-e^{-L}$, so $\Ex[w-w(X^L,Y^L)]=2\bigl(1-(1-e^{-L})^2\bigr)+e^{-L}/2\le4.5\,e^{-L}$.
\end{proof}

\noindent We take $L=20$, $h=0.05$, and $D,E$ the norms of the best replies of a planar strategy on the grid. With
$55$-digit outward interval arithmetic the certificate gives $\sup J^{\mathrm Q}_{4.5}\le0.427654$ and
$\sup J^{\mathrm Q}_3\le0.758015$; planar strategies constant on bins of width $0.05$ reach $0.427466$ and $0.757652$.
The classical value at $\beta=4.5$ is $0.340662$. These numbers are computed, not derived by hand: \cref{eq:sr-dual} is proved, but its evaluation on a $401\times401$ grid is a machine computation (\cref{sec:sr-numerics}), and the lower ends are strategies found by search.

\paragraph{The frontiers.} On $1001$ split rates we bracket the classical frontier within $3.81\times10^{-4}$ and the
one-Bell-pair frontier within $0.001382$ (\cref{fig:c-routing}). At throughput $1.6$ ($s=0.25$) routers that see both
sizes wait $W^\ast=4.752824$ ($g^\ast=1.747176$). Classical routing waits $5.095215$, an excess of $0.342391$, and one
Bell pair has excess in $[0.246175,0.246486]$. The classical excess peaks at $0.3657$, at throughput $1.726$. Rounded
to three digits, the classical excess is $0.342$ and the Bell pair's $0.246$. Ferreira da Silva and Wehner prove a
quantum advantage in this model with their polynomial strategies, on a range of split probabilities that contains
$s=0.25$ (their Theorem~4). Their quantum values are lower bounds, from explicit strategies; ours bracket the one-pair
value, so a larger gain from an optimized pair would not conflict with their result. We have not compared the two
point by point. The brackets, $W^\ast$ and the excesses are numerical evaluations on the grid; the bound of \cref{prop:sr-classical} that they use is proved.

\section{A controlled forecast: case 2 against case 1}\label{sec:sr-predict}

\paragraph{The experiment.} Before routing, Alice reads $M=\log Y+\sigma\varepsilon$, with $\varepsilon$ standard normal
and fresh, for $\sigma\in\{2,1,0.5\}$. From $250{,}000$ training pairs a predictor is learned and then frozen: $32$
quantile bins $Z$ of $M$ and the bin means $\hat m(Z)$ of $Y$. Three policies are compared, each evaluated exactly by
numerical integration of the model.
(i)~\emph{Workload forecast} (case~2): Bob routes to a fixed logical server and Alice splits when
$(2X+\tfrac14)\hat m(Z)+X/4>\beta$.
(ii)~\emph{Action forecast} (case~1): Bob routes by a threshold; Alice receives only the most likely value of his
logical server given $Z$, fitted on the training data, and replies by a threshold rule fitted there.
(iii)~\emph{Both}: one Bell pair, planar measurements, and the bin $Z$ for Alice, found by alternating best replies
(a local search, so a feasible value). Each frontier is the concave envelope over $\beta$ (\cref{prop:sr-duality}).

\begin{table}[!htbp]
\centering\footnotesize
\caption{Excess wait at throughput $1.6$ and the one-round objective at $\beta=4.5$. Classical routing has excess
$0.342$ and one Bell pair $0.246$; the Bell pair's value at $\beta=4.5$ is at most $0.427654$. Accuracy: of the
forecast whether $Y$ exceeds its median, from $Z$.}\label{tab:sr-predict}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lccc@{}}
\toprule
& $\sigma=2$ & $\sigma=1$ & $\sigma=0.5$\\
\midrule
excess wait, action forecast (case~1) & $0.342$ & $0.325$ & $0.258$\\
excess wait, workload forecast (case~2) & $0.252$ & $0.148$ & $0.059$\\
excess wait, Bell pair and workload forecast (local search) &$0.209$ & $0.142$ & $0.059$\\
accuracy of the median forecast & $0.6700$ & $0.7732$ & $0.8697$\\
$J_{4.5}$ of the workload forecast, exact & $0.433059$ & $0.539220$ & $0.635948$\\
held-out mean, $5\times10^6$ samples & $0.431786$ & $0.538236$ & $0.636044$\\
empirical Bernstein lower bound & $0.430217$ & $0.536471$ & $0.634144$\\
$J_{4.5}$ with a Bell pair and the forecast (local search) &$0.470094$ & $0.544485$ & $0.635895$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{What it shows.} A forecast of the input helps far more than a forecast of the answer made from the same
reading (\cref{tab:sr-predict}): as in CHSH, it matters whether the forecast is of his answer or of his input
(\cref{sec:chsh}). The strong workload forecast
lowers the total wait at throughput $1.6$ from $5.095215$ to $4.811580$, by $5.57\%$, and the excess wait by $82.8\%$.
At $\beta=4.5$ each frozen workload forecast beats every Bell-pair strategy: its lower confidence bound on fresh data
is above $0.427654$, jointly for the three at level $0.95$ (\cref{sec:sr-numerics}); at $\sigma=2$ the margin is thin.
With a Bell pair the weakest forecast reaches $0.470094$, above the forecast alone and above the Bell pair's upper
bound. At $\sigma=0.5$ the local search finds no gain from the pair. No theorem of this paper gives the
value with a continuous forecast and a state in closed form (\cref{rem:sr-hybrid}).

\paragraph{What the pair adds to each forecast.} Along the frontier (\cref{fig:c-routing}), the strategies we found
with a Bell pair lower the excess wait of the forecast alone by at most $0.043530$ at $\sigma=2$ ($0.043279$ at
throughput $1.6$, so $0.043$ rounded), at most $0.006225$ at $\sigma=1$ ($0.006$ at $1.6$), and not at all at
$\sigma=0.5$.

\paragraph{How good the forecasts are.} \Cref{tab:sr-quality} measures the forecasts of this section in the units
of published job-size predictors. The fitted $R^2$ of $\log Y$ exceeds the linear one because $\log Y$ is not
Gaussian. The long/short accuracy is that of the Bayes rule, a threshold on $M$, and agrees with the learned
forecast of \cref{tab:sr-predict} to $10^{-3}$. Published values, each on its own workload: predicting a job from
its user's last two jobs gives the accuracy $\overline{\min(P/T,T/P)}$ of $0.60$ to $0.62$ on four traces
(\citep{S:tsafrir2007}, Table~2); a history-based cluster predictor puts $77\%$ to $92\%$ of jobs within a factor $2$
(\citep{S:park2018}, Section~1); learned rankers of LLM output length reach Kendall's $\tau=0.54$ and $0.62$ on two
datasets (\citep{S:fu2024}, Table~3). Rounded, $\sigma=1$ gives $\tau=0.547$, $77\%$, $65\%$ and $0.602$, and
$\sigma=0.5$ gives $87\%$ within a factor $2$. At throughput $1.6$ the pair removes $0.006225$ of the excess wait
$0.147987$ of the forecast at $\sigma=1$, a share of $0.0421$ (about $4\%$), and $0.043279$ of $0.252054$ at $\sigma=2$, a
share of $0.1717$.

\begin{table}[!htbp]
\centering\footnotesize
\caption{How good the job forecasts are: $M=\log Y+\sigma\varepsilon$, $Y\sim\mathrm{Exp}(1)$. Forecast of the size: the
conditional median of $Y$ given $M$ ($200$ quantile bins, fitted on $4\times10^6$ samples, evaluated on $4\times10^6$
fresh ones).}\label{tab:sr-quality}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lccc@{}}
\toprule
& $\sigma=2$ & $\sigma=1$ & $\sigma=0.5$\\
\midrule
$R^2$ of $\log Y$, linear in $M$ (closed form) & $0.2914$ & $0.6219$ & $0.8681$\\
$R^2$ of $\log Y$, conditional mean & $0.3163$ & $0.6467$ & $0.8717$\\
Spearman's $\rho$ of $M$ and $Y$ & $0.4969$ & $0.7409$ & $0.9070$\\
Kendall's $\tau$ of $M$ and $Y$ & $0.3435$ & $0.5467$ & $0.7378$\\
accuracy, above or below the median & $0.6700$ & $0.7736$ & $0.8696$\\
share within a factor $2$ & $0.5185$ & $0.6503$ & $0.8725$\\
mean of $\min(P/T,T/P)$ & $0.5234$ & $0.6021$ & $0.7202$\\
median error, as a factor & $1.942$ & $1.646$ & $1.357$\\
\bottomrule
\end{tabular}
\end{table}

\noindent The bound is for one round and within this class; it is not a bound against the best joint policy, nor for
the queue. It fails if $H$ holds Alice's own past sizes and her stream is persistent, since then $X$ depends on $H$.

\section{Numerics and statistical method}\label{sec:sr-numerics}

\paragraph{Computation.} The routing study is computed in four parts: (a) the model, the frontiers, the certificate
and the queue check, (b) the forecast of \cref{sec:sr-predict}, and two further parts. The figures, the noisy-pair
entries of \cref{tab:ext-routing-noisy}, \cref{tab:sr-quality} and \cref{tab:hardware} are computed from the same code.
Each part ends with its checks; seeds are fixed, and the four parts run in about two minutes, the tests in one.
As in \cref{app:numerics}, the code is available from the author on request.

\paragraph{The queue check.} A discrete-event simulation of the two queues tests \cref{prop:sr-formulas} at three
throughputs for routers that see both sizes, classical routing and one Bell pair: $40$ runs of $500{,}000$ pairs after
$20{,}000$ pairs of warm-up per setting. All nine settings agree with the formulas within pointwise $95\%$ Student
intervals; the largest differences are $0.0098$ in wait and $0.0023$ in throughput (\cref{tab:sr-sim}). For the
workload forecast near throughput $1.6$ ($100$ runs), the simulated wait is $4.9008\pm0.0128$ against $4.9012$ at
$\sigma=1$, and $4.8094\pm0.0103$ against $4.8127$ at $\sigma=0.5$.

\begin{table}[!htbp]
\centering\footnotesize
\caption{Simulated queues against \cref{eq:sr-formulas}: mean wait and throughput with $95\%$ intervals.}\label{tab:sr-sim}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}llcccc@{}}
\toprule
routers & $s$ & wait, simulated & wait, formula & throughput, simulated & formula\\
\midrule
see both sizes & $0.2500$ & $4.7430\pm0.0170$ & $4.7528$ & $1.5998\pm0.0051$ & $1.6000$\\
classical & $0.2510$ & $5.0985\pm0.0255$ & $5.0918$ & $1.5964\pm0.0051$ & $1.5987$\\
Bell pair & $0.2494$ & $4.9959\pm0.0162$ & $5.0012$ & $1.6021\pm0.0043$ & $1.6007$\\
see both sizes & $0.4500$ & $4.3322\pm0.0177$ & $4.3358$ & $1.3810\pm0.0034$ & $1.3793$\\
classical & $0.4513$ & $4.5677\pm0.0180$ & $4.5638$ & $1.3799\pm0.0042$ & $1.3780$\\
Bell pair & $0.4494$ & $4.4871\pm0.0153$ & $4.4922$ & $1.3802\pm0.0038$ & $1.3799$\\
see both sizes & $0.7000$ & $4.0925\pm0.0174$ & $4.0919$ & $1.1762\pm0.0032$ & $1.1765$\\
classical & $0.6983$ & $4.1796\pm0.0164$ & $4.1702$ & $1.1771\pm0.0031$ & $1.1777$\\
Bell pair & $0.7009$ & $4.1619\pm0.0186$ & $4.1577$ & $1.1762\pm0.0029$ & $1.1759$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Statistical method.} Intervals over independent runs or trajectories are Student intervals at $95\%$,
pointwise. The Markov checks use batch means over $400$ batches. The lower confidence bounds of \cref{sec:sr-predict}
are the empirical Bernstein bound of Maurer and Pontil~\citep[Thm.~4]{S:MaurerPontil2009}: for $n$ independent samples in
an interval of length $R$, with probability at least $1-\delta$ the mean is at least the sample mean minus
$\sqrt{2V\log(2/\delta)/n}+7R\log(2/\delta)/(3(n-1))$, with $V$ the sample variance. Each sample is the objective of
one round averaged over $X$ in closed form, which lies in $[-\beta,\infty)$; we clip it at $25$, which can only lower
the mean, so $R=25+\beta$. We use $n=5\times10^6$ fresh samples per $\sigma$ and $\delta=0.05/3$ for the three bounds
together. The value $\beta=4.5$ was fixed before the test samples were drawn, and the samples are independent of the
training data.

\paragraph{Arithmetic.} The proofs above are the claims, and the numbers are floating point except the two
interval-arithmetic certificates.

\section{Limits and future work}\label{sec:sr-limits}

\paragraph{Limits.} The workloads are synthetic; no production trace is used. The Bell-pair correlations are computed
by the Born rule on an ideal pair, not measured on hardware; a noisy pair shifts every boundary toward the forecast
(\cref{prop:werner}). The bounds and the bridge concern one round; the queues are simulated with fixed feasible
policies, and their differences under persistence are not resolved. The twin and the forecasts keep Bob's routing
fixed, a restricted class. The value with a continuous forecast and a state has no exact theorem here
(\cref{rem:sr-hybrid}); the
one-round gains of the hybrid are feasible values, not certified ones.

\paragraph{Future work.} \emph{Production traces}: replay public cluster traces, trained and tested in time order, with
real telemetry delay. \emph{Asynchronous routing}: jobs that do not arrive in pairs, with routing downstream and a
protocol for consuming pairs. \emph{Learning with matched information}: learned policies, such as those of Gardiner et
al.~\citep{S:Gardiner2026Learning}, given the same forecast as input, with or without a Bell pair, and history-aware
classical baselines. \emph{Certified hybrids}: a dual certificate for a forecast and a state
on the whole frontier, in interval arithmetic. \emph{Costs}: the latency and bandwidth of a
forecast against the rate and fidelity of Bell pairs; the paper compares values only.

\qcpart{Part VI\quad Notes on the main text}

\noindent The main text points here for the longer form of claims it makes in words. No result is restated:
each is stated and proved in Parts~I to~V, and the text below refers to those statements. As everywhere in this supplement, a reference without the letter S is to the main text.

\section{The CHSH game: revelation, and why the two cases differ}\label{sec:ext-chsh}

\noindent The main text gives \cref{thm:bob1} in words (\cref{sec:c-replace}). At full length:
so in case~1 an optimal Bob lets his answer reveal his bit, and in the plan of \cref{thm:c-alone} he has no
reason to stop.

\paragraph{Six of eight cells.} The main text gives the idea of the proof of \cref{thm:c-alone} in a few
sentences; \cref{fig:ext-count} draws it, and a longer sketch follows.

\begin{figure}[!htbp]
\centering
\newcommand{\cntcell}[3]{%
  \ifx w#3\fill[green!55!black!22] (#1*0.95,-#2*0.75) rectangle ++(0.85,-0.65);
    \node at (#1*0.95+0.425,-#2*0.75-0.325) {\color{green!45!black}\large$\checkmark$};
  \else\fill[red!20] (#1*0.95,-#2*0.75) rectangle ++(0.85,-0.65);
    \node at (#1*0.95+0.425,-#2*0.75-0.325) {\color{red!70!black}\large$\times$};\fi}
\newcommand{\cntpanel}[3]{%
  \begin{tikzpicture}[font=\small]
    \node[anchor=south west, font=\small\bfseries] at (-2.5,0.75) {#1};
    \node[anchor=east, font=\footnotesize] at (-0.1,0.3) {$(x,y)$};
    \foreach \lab [count=\i from 0] in {00,01,10,11} \node[font=\footnotesize] at (\i*0.95+0.425,0.3) {$\lab$};
    \node[anchor=east, align=right, font=\footnotesize] at (-0.1,-0.325) {right, $e=0$\\[-2pt] weight $p$};
    \node[anchor=east, align=right, font=\footnotesize] at (-0.1,-1.075) {wrong, $e=1$\\[-2pt] weight $1-p$};
    \cntrow{0}#2
    \cntrow{1}#3
  \end{tikzpicture}}
\def\cntrow#1#2#3#4#5{\cntcell{0}{#1}{#2}\cntcell{1}{#1}{#3}\cntcell{2}{#1}{#4}\cntcell{3}{#1}{#5}}
\begin{tabular}{@{}c@{\hspace{1.2em}}c@{}}
\cntpanel{(a) classical plan, $a=b=0$}{wwwl}{wwwl} &
\cntpanel{(b) copying the forecast at $x=0$, case 1}{wwww}{llww}\\[2pt]
\footnotesize lost: column $(1,1)$, in both rows &
\footnotesize lost: $x=0$, only when the forecast is wrong\\
\footnotesize $\Pr[\text{win}]=\tfrac34$ &
\footnotesize $\Pr[\text{win}]=p+\tfrac12(1-p)=\tfrac{1+p}{2}$
\end{tabular}

\caption{Six of eight cells. The forecast's error is a hidden bit $e$ (row $e=0$ has weight $p$, row $e=1$ weight
$1-p$), so a fixed plan meets eight cells $(x,y,e)$, won ($\checkmark$) or lost ($\times$). (a) Without a forecast
every plan loses a column. (b) Copying the forecast at $x=0$ wins the first row and moves both losses into the
second.}\label{fig:ext-count}
\end{figure}
\begin{proof}[Proof sketch of \cref{thm:c-alone}]
Fix the plans. If Alice uses the forecast at some $x$, her two answers differ there, so exactly one row of
\cref{fig:ext-count} wins each column at that $x$. If she ignores it at both, the table is a classical plan written
twice and loses a column. Either way at most six cells are won, and the best plan puts both losses in the row of
weight $1-p$: $\tfrac14\bigl(4p+2(1-p)\bigr)=(1+p)/2$. Coins only average fixed plans. Full proof: \cref{cor:bound,thm:v1,thm:v2}.
\end{proof}

\paragraph{Why the two cases differ.} A forecast of the private bit depends on $y$ alone, so the game stays an XOR
game with Alice's input the pair $(x,z)$. Given $z$, it is a CHSH game with one biased input. A forecast of the
answer depends on Bob's outcome, so the game is no longer an XOR game. The forecast pays when Bob's answer reveals his
bit (\cref{thm:bob1}). On a Bell pair this needs Bob's two measurements opposite on the Bloch sphere. His answer
is then his bit flipped by a coin Alice reads from her qubit. The pair's own gain needs a right angle. These are the
two peaks of \cref{fig:c-values}(c), and the max law says no measurement beats the better one. Baruah, Teli and Kulkarni obtain the numbers of
\cref{thm:c-maxlaw} in a related team problem, for qubit measurements on one fixed Bell
state~\citep{S:BaruahTeliKulkarni2026}. Our bound covers every state and measurement.

\noindent In plain words: once Alice replies best, only Bob's observables remain, and their bound has the two peaks
of \cref{fig:c-values}(c).
\begin{proof}[Proof sketch of \cref{thm:c-maxlaw}]
The figure shows one Bell pair; the proof covers every state and measurement. The
forecast depends on Bob's outcome, so this is not an XOR game; we work with observables. Let $A_{xz}$ and $B_y$ be
Alice's and Bob's observables, $c=2p-1$ and $B_\pm=B_0\pm B_1$. Summing over the forecast,
$\Pr[\text{win}]=\tfrac12+\langle J\rangle/16$ with $J=A_{00}(B_++2cI)+A_{01}(B_+-2cI)+(A_{10}+A_{11})B_-$. Alice's
best reply gives, with $|X|=\sqrt{X^2}$, $J\le|B_++2cI|+|B_+-2cI|+2|B_-|$, and $B_+^2+B_-^2\le4I$ gives $|B_-|\le\sqrt{4I-B_+^2}$. For each
eigenvalue $|s|\le2$ of $B_+$, $|s+2c|+|s-2c|+2\sqrt{4-s^2}\le4\max\{\sqrt2,1+c\}$: the two peaks of the figure, and
nothing above them. Restated as \cref{thm:both1} and proved in \cref{app:both1}. The bound on $|B_-|$ uses the monotonicity of the operator square root, a case of the L\"owner--Heinz inequality~\citep{S:loewner1934,S:heinz1951}. For qubit measurements on one fixed Bell state, the same numbers are due to Baruah, Teli and Kulkarni~\citep{S:BaruahTeliKulkarni2026}.
\end{proof}

\section{The standard nonlocal games}\label{sec:ext-games}

A finite common-payoff game $G$ gives Alice and Bob
inputs $x,y$ from a known law and pays both the same amount in $[0,1]$, a function of inputs and answers. Its classical and quantum values are $\VC(G)$ and $\VQ(G)$, and $\VQ(G,\rho)$ is the best value on a fixed shared state $\rho$. An \emph{action predictor} forecasts Bob's answer, an \emph{input predictor} his input,
through a kernel $K$ as in \cref{def:c-kernel,ass:c-fixed}. $\VP{A}(G,K)$ and $\VP{I}(G,K)$ are the classical values with
them, $\VPQ{A}(G,K)$ and $\VPQ{I}(G,K)$ the values with any shared state too.
Take the symmetric kernel $K_p$ on the target's $m\ge2$ letters: right with probability $p\in[\tfrac1m,1]$, otherwise
uniform on the other $m-1$. The \emph{matching accuracy} of each predictor, $p^{\mathrm A}_c(G)$ or $p^{\mathrm I}_c(G)$, is the least $p$
with $\VP{j}(G,K_p)\ge \VQ(G)$, $j\in\{\mathrm A,\mathrm I\}$.
The common mass $\delta(K)$ of a kernel is \eqref{eq:c-delta} of the main text, \eqref{eq:gen-delta} here.

\begin{table}[!htbp]
\centering\footnotesize
\caption{Beyond CHSH the bar rises, up to $1$. The standard nonlocal games: values, matching accuracies for a forecast of Bob's answer ($p^{\mathrm A}_c$)
or input ($p^{\mathrm I}_c$), and what entanglement (a Bell pair, unless stated) adds to each. $G_q$: biased CHSH with
$\Pr[y=1]=q$, where both matching accuracies are $\sigma_q=\sqrt{q^2+(1-q)^2}$ (\cref{thm:games-biased,prop:qb-biased-action,cor:qb-biased-input}). A forecast that reveals its target
with probability at least $\sqrt2-1$ and otherwise says nothing matches the Bell pair in every $G_q$
(\cref{cor:univ-pstar,prop:univ-erasure-biased}). From
\cref{cor:c-match,thm:c-maxlaw,thm:c-complement,thm:games-biased,prop:qb-biased-action,cor:qb-biased-input,thm:games-chained,prop:games-magic,prop:games-ghz,prop:c-relabel};
numbers in \cref{app:numerics}.}\label{tab:ext-games}
\setlength{\tabcolsep}{3.5pt}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}X c c c c >{\raggedright\arraybackslash}p{0.22\linewidth}>{\raggedright\arraybackslash}p{0.17\linewidth}@{}}
\toprule
Game & $\VC$ & $\VQ$ & $p^{\mathrm A}_c$ & $p^{\mathrm I}_c$ & Entanglement adds (A) & (I)\\
\midrule
CHSH & $0.75$ & $0.8536$ & $0.7071$ & $0.7071$ & max law: only for $p<0.7071$ & adds at every $p<1$\\
biased $G_{0.25}$ & $0.875$ & $0.8953$ & $0.7906$ & $0.7906$ & max law: only for $p<0.7906$ & adds at every $p<1$\\
biased $G_{0.1}$ & $0.95$ & $0.9528$ & $0.9055$ & $0.9055$ & max law: only for $p<0.9055$ & adds at every $p<1$\\
chained $C_3$ & $0.8333$ & $0.9330$ & $0.7990$ & $0.7321$ & open\textsuperscript{a} & adds at $p=0.7$\textsuperscript{b}\\
chained $C_4$ & $0.875$ & $0.9619$ & $0.8478$ & $0.7716$ & open\textsuperscript{a} & open\\
chained $C_n$, $n\to\infty$ & $\to1$ & $\to1$ & $\to1$ & $\to1$ & open\textsuperscript{a} & open\\
magic square & $0.8889$ & $1$ & $1$ & $1$ & two Bell pairs win surely; one: open & two Bell pairs win surely\\
GHZ & $0.75$ & $1$ & $1$ & $1$ & a GHZ state wins surely & a GHZ state wins surely\\
$G_h$ (\cref{prop:c-relabel}) & $0.75$ & $0.8536$ & none & not computed & adds $\VQ-\VC$ at every $p$ (the forecast is worthless) & not computed\\
\bottomrule
\end{tabularx}

\smallskip\raggedright\footnotesize \textsuperscript{a}NPA upper bounds agree with the max law at the accuracies
tested in $C_3$, $C_4$, $C_5$ (\cref{rem:qb-computed}). \textsuperscript{b}At $p=0.7$ an explicit
strategy on one Bell pair wins $0.957858$, against $0.933013$ for the pair and $0.925$ for the predictor (same remark).
\end{table}

\paragraph{Biased CHSH.} In the one-sided biased CHSH game $G_q$ Alice's bit is fair and, independently, Bob's bit
is $1$ with probability $q$. The winning rule is CHSH's (\cref{tab:ext-games}). By symmetry take
$0<q\le\tfrac12$, and let $\sigma_q=\sqrt{q^2+(1-q)^2}$.
For $p\in[\tfrac12,1]$ three statements cover $G_q$. \emph{Replace}: both matching accuracies are $\sigma_q$,
which tends to $1$ as $q\to0$ (\cref{thm:games-biased}). \emph{Collide}: with an action predictor and any shared
state the max law holds (\cref{prop:qb-biased-action}). \emph{Combine}: an input predictor of any kernel has an
exact value with any shared state, which for $K_p$ exceeds both values alone at every $\tfrac12<p<1$
(\cref{cor:qb-biased-input}). The proofs are in \cref{app:games-biased,app:games-qb}. The quantum value of $G_q$ is
that of Lawson, Linden and Popescu~\citep{S:lawson2010}; the third statement uses Tsirelson's theorem for XOR
games~\citep{S:tsirelson1980,S:cleve2004}.

\noindent So the forecast is worth nothing until it beats the prior, $p>1-q$, while the Bell pair keeps a small
advantage at every bias. As in \cref{thm:c-maxlaw}, ``any shared state'' in \cref{prop:qb-biased-action,cor:qb-biased-input} and in \cref{prop:c-relabel}
includes the commuting-operator model.

\paragraph{Chained games, the magic square, the GHZ game.} In the chained game $C_n$~\citep{S:pearle1970,S:braunstein1990}
Alice's input $x\in\{0,\dots,n-1\}$ is uniform and Bob's is $x$ or $x-1$ (mod $n$), equally likely; they win when
$a\oplus b=1$ exactly at $(x,y)=(0,n-1)$. $C_2$ is CHSH, and $\VQ(C_n)=\cos^2\frac{\pi}{4n}$~\citep{S:wehner2006}.
In the magic square Alice fills a uniform row of a $3\times3$ grid with even parity, Bob a uniform column with odd
parity. They win when they agree on the shared cell: classically with probability $8/9$, surely with two Bell
pairs~\citep{S:mermin1990,S:peres1990,S:aravind2002}. In the GHZ game~\citep{S:ghsz1990,S:mermin1990ghz,S:mermin1990ajp} three
players get bits $x,y,w$, uniform over the four triples with $x\oplus y\oplus w=0$, and win when $a\oplus b\oplus
c=x\vee y\vee w$ (classically $\tfrac34$, surely with a GHZ state).

The values with a predictor are in \cref{thm:games-chained} for the chained games, where both matching
accuracies \eqref{eq:games-chained-thr} tend to $1$; in \cref{prop:games-magic} for the magic square, where both
predictors match the quantum sure win only at $p=1$; and in \cref{prop:games-ghz} for the GHZ game, where only
$p=1$ matches the GHZ state. The proofs are in \cref{app:games-chained,app:games-magic,app:games-ghz}. The classical
value of $C_n$ is that of Pearle and of Braunstein and Caves~\citep{S:pearle1970,S:braunstein1990}; the quantum values
are cited, not proved.

\noindent So in both games where entanglement wins surely, a symmetric forecast matches it only when perfect. In
another game even a perfect forecast of the answer is worth nothing (\cref{fig:c-relabel}). Coarse information can
do what accuracy cannot: telling Alice one column that Bob does \emph{not} hold wins the magic square surely
(\cref{S-sec:games}).

\section{The general case}\label{sec:ext-general}

\paragraph{The common mass bounds the value.} The common part of a kernel is a coin and the rest a perfect
forecast. Let $\VP{j}(G,\mathrm{id})$ be the value when Alice sees the target exactly,
and $\delta(K)$ the common mass \eqref{eq:c-delta}.
The bound is \cref{thm:worth-mass}, proved in \cref{app:gen-mass}; with its version beside a state it forms
\cref{thm:resource} (\cref{thm:c-resource} in the main text).

\noindent The split is Doeblin's minorization~\citep{S:doeblin1940,S:Beguinot2024Doeblin,S:HircheShaya2025}; here it
bounds what a predictor is worth in a game. It is attained for every kernel in CHSH, where it is \cref{thm:c-alone},
and in the GHZ game. In the chained games and the magic square it is attained for the kernels of \cref{thm:games-chained,prop:games-magic}.

\paragraph{Necessary accuracy.} The bound sets a necessary accuracy for a symmetric forecast on $m$ letters to match
a state $\rho$ (\cref{cor:worth-necessary}, proved in \cref{app:gen-mass}); $R^j_{\mathrm Q}$ of
\eqref{eq:worth-RQ} is the quantum gain in units of the gain of a perfect forecast.

\noindent In CHSH, $R^j_{\mathrm Q}=\sqrt2-1$ and \eqref{eq:worth-necessary} gives the exact threshold $1/\sqrt2$. It is
also exact in the chained games, the magic square and the GHZ game, but not in biased CHSH. When $R^j_{\mathrm Q}>1$ not even a
perfect forecast matches the state.

\paragraph{Correlation versus value, and no single accuracy.} Each of the following tasks asks for more
accuracy than the one before it.
On CHSH alphabets, with the binary symmetric kernel, a classical team with the predictor reproduces the
correlation of a Bell pair with Tsirelson's measurements exactly when $p\ge(3-\sqrt2)/2\approx0.7929$ for a forecast
of the answer, and when $p\ge1/\sqrt2\approx0.7071$ for a forecast of the input (\cref{prop:univ-corr}, proved in
\cref{app:univ-more}). No accuracy below one serves every game: for every $\tfrac12\le p<1$ the biased CHSH game
with $q=1-p$ is won better by one Bell pair than by a symmetric forecast of accuracy $p$, of either target
(\cref{cor:univ-pstar}). In contrast, a forecast that reveals its target with probability $\eta\ge\sqrt2-1$ and
otherwise says nothing matches the Bell pair in every one-sided biased CHSH game (\cref{prop:univ-erasure-biased}).
The proofs are in \cref{app:univ-thr,app:univ-exclude}; that of \cref{cor:univ-pstar} uses the vertices of the no-signaling polytope
found by Barrett et al.~\citep{S:barrett2005} and standard polytope duality~\citep{S:brunner2014}.

\noindent So what the biased games price is not accuracy but how often the forecast rules an input out. The first
half of \cref{cor:univ-pstar} rests on a polytope inclusion criterion (\cref{thm:univ-inclusion}). For a forecast of the input,
\cref{cor:univ-pstar} is close to a result of Sengupta and Wooltorton~\citep{S:SenguptaWooltorton2026}. We add exact
common-payoff witnesses and the forecast of the answer.

\paragraph{Where the max law fails.} It holds in CHSH and every one-sided biased CHSH game
(\cref{thm:c-maxlaw,prop:qb-biased-action}), but not in every game. In an XOR game with four inputs for Alice and two
for Bob, take $p=0.840556$. A forecast of Bob's answer plus one Bell pair then wins with probability at least $0.9023896$.
Alice reads the forecast at one input and her qubit at the other three. The forecast alone wins $0.902243029$ and the
best quantum strategy at most $0.898655$. So the two together beat both alone by at least $1.46\times10^{-4}$, a
small margin but a proved one (\cref{prop:games-xor-synergy}). \Cref{sec:ext-test} gives the value with any state.

\paragraph{Robustness.} A real predictor is at best close to a model kernel.
For two kernels within total variation $\varepsilon$ of each other, each with the model's
conditional-independence structure, every value moves by at most $\varepsilon$ and the gain of a shared state by at
most $2\varepsilon$, in every finite game and for either target (\cref{prop:gen-tv}, proved in \cref{app:mod-tv}).

\noindent So a predictor that is only close to its model guarantees substitution only approximately. Past the max law's threshold, a
predictor within $\varepsilon$ of the binary symmetric kernel gains at most $2\varepsilon$, not necessarily nothing.

\section{Noisy Bell pairs and real experiments}\label{sec:ext-noisy}

\begin{figure}[!htbp]
\centering
\includegraphics[width=0.78\linewidth]{figures/fig_v224_noisy_values.pdf}
\caption{\Cref{fig:c-values}(a, b) with noisy Bell pairs: one pair per round, under white noise, with the CHSH value
of a perfect pair or of a loophole-free test ($^\ast$), visibility $v=S/(2\sqrt2)$. (a) A forecast of the answer: the
team gets the larger of the pair's level and the forecast's line. (b) A forecast of the private bit: the two
together, until the circle, where the pair stops adding (\cref{prop:werner,tab:hardware}).}\label{fig:ext-noisy-values}
\end{figure}

Real qubits are noisy, so a real Bell pair is weaker than the ideal one above, and any comparison with a predictor
should use the pair one actually has. \Cref{fig:ext-noisy-values} redraws \cref{fig:c-values}(a, b) for pairs with the
CHSH values of the three loophole-free Bell tests. The pair's level drops, so a less accurate forecast matches it. In
case~2 the two still combine, but the gain ends before $p=1$. The rest of this section gives the full map and the published
experiments.

Real Bell pairs are noisy. In the standard model~\citep{S:werner1989} a round's pair is
the Bell pair with probability $v$, its \emph{visibility}, and white noise otherwise, and nobody learns which. Noise
weakens the pair and leaves the forecast as it was, so every boundary moves in the predictor's favor
(\cref{fig:ext-noisy-values}). In CHSH with one such pair per round, the pair adds to the predictor only while
\begin{equation}\label{eq:ext-noisy}
p<\frac{v}{\sqrt2}\quad\text{(forecast of the answer)},\qquad
p<\frac{v}{v+\sqrt{1-v^2}}\quad\text{(forecast of the private bit)}.
\end{equation}
The first is also where the predictor alone overtakes the pair alone: the boundary $1/\sqrt2$ falls to $v/\sqrt2$.
A forecast of the answer still collides with the pair, and the team gets the larger of the two values. A forecast of
the private bit still combines with it, but no longer at every accuracy. At $v=0.9$ the predictor overtakes the pair
at $p=0.6364$, and the pair stops adding at $p=0.6737$; a perfect pair adds up to $p=1$. At $v\le1/\sqrt2$ the pair
adds nothing at any accuracy, although for $v>1/3$ it is still entangled~\citep{S:werner1989,S:peres1996}.

These values are exact for one noisy pair per round with local measurements (\cref{prop:werner}). Other two-qubit states are in \cref{app:werner-horodecki}. The value with
many noisy pairs per round is open.

\paragraph{Against published experiments.} A Bell experiment reports its CHSH value $S$, and its pairs win the CHSH
game with probability $\tfrac12+S/8$. A forecast alone wins with probability $(1+p)/2$. So a forecast of accuracy
$p\ge S/4$ wins at least as often as the experiment did, whatever its noise (\cref{tab:hardware}). The same state, measured
better, could need more, but never more than $1/\sqrt2$ (\cref{rem:hardware}).
The three loophole-free tests, the closest to two distant routers, need only $p\ge0.519$ (superconducting qubits $30$\,m
apart~\citep{S:storz2023}), $0.555$ (atoms $398$\,m apart~\citep{S:rosenfeld2017}) and $0.605$ (electron spins
$1.3$\,km apart~\citep{S:hensen2015}, with a wide error bar). The best pairs, in one trap, need $0.700$~\citep{S:tan2017},
against $0.7071$ for a perfect pair. If the noise is white, the pair adds to a forecast of the private bit only below
$p=0.519$, $0.559$ and $0.623$ in the loophole-free tests, and below $0.875$ for the best pairs (\cref{eq:ext-noisy}).
Speed matters as well: Hensen et al.\ ran $245$ trials in $220$ hours and Storz et al.\ about a million in $20$ minutes,
while a forecast is as fast as its predictor.

\section{Testing a coordination problem: remarks on the tests}\label{sec:ext-test}

\noindent The test and its outcomes are in Part~IV (\cref{sec:test}); the row-sum test is
\cref{thm:test-zero,thm:test-bound} (\cref{thm:c-rowsum} in the main text). \Cref{fig:test-diagram} draws the test, and \cref{tab:c-outcomes} lists its outcomes; the general certificates are
\cref{thm:resource,cor:certificates}.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[font=\footnotesize,
  inp/.style={draw=black, rounded corners=2pt, text width=2.55cm, minimum height=0.95cm, align=center, inner sep=2.5pt},
  stp/.style={draw=fAlice, fill=fAlice!6, thick, rounded corners=2pt, text width=6.1cm, minimum height=1.0cm,
    align=left, inner sep=3pt},
  outc/.style={draw=black, rounded corners=2pt, text width=3.0cm, minimum height=0.46cm, align=center, inner sep=1.5pt},
  lab/.style={font=\scriptsize, inner sep=1.5pt}]
  \node[inp] (g) at (1.4,0.7) {\textbf{Coordination problem}\\ $G=(\mu,u)$};
  \node[inp, draw=fPred, dashed, thick, fill=fPred!10] (k) at (1.4,-0.7) {\textbf{AI predictor}\\ $K(z\mid t)$, target $j$};
  \node[stp] (s1) at (7.0,0.78) {\textbf{1. General bounds} (\cref{thm:resource}): $\VC$, $\VQ$; perfect
    prediction $\VP{j}(\mathrm{id})$, $\VPQ{j}(\mathrm{id})$; common mass $\delta(K)$};
  \node[stp] (s2) at (7.0,-0.9) {\textbf{2. Structure of the game}: XOR row sums (\cref{thm:test-zero,thm:test-bound}); exact
    formulas; certificates; numerical bounds};
  \node[outc]                                          (o1) at (12.95,1.24)  {neither needed};
  \node[outc, draw=fPred, dashed, thick, fill=fPred!10] (o2) at (12.95,0.62)  {AI sufficient};
  \node[outc, draw=fBob, thick, fill=fBob!10]          (o3) at (12.95,0)     {quantum adds value};
  \node[outc, draw=fAlice, thick, fill=fAlice!12]      (o4) at (12.95,-0.62) {hybrid better};
  \node[outc, densely dotted, thick]                   (o5) at (12.95,-1.24) {inconclusive};
  \draw[io] (g.east) -- ++(0.35,0) |- ([yshift=2pt]s1.west);
  \draw[io] (k.east) -- ++(0.35,0) |- ([yshift=-2pt]s1.west);
  \draw[io] (s1.south) -- node[lab, right, xshift=2pt] {not decided} (s2.north);
  \draw[semithick] (s1.east) -| (10.85,0);
  \draw[semithick] (s2.east) -| (10.85,0);
  \node[lab, rotate=90, anchor=south] at (10.85,0) {decided};
  \draw[semithick] (10.85,0) -- (11.1,0);
  \draw[semithick] (11.1,1.24) -- (11.1,-1.24);
  \foreach \o in {o1,o2,o3,o4,o5} \draw[io] (11.1,0 |- \o.west) -- (\o.west);
\end{tikzpicture}
\caption{Testing a coordination problem. The general bounds of \cref{thm:resource} need only the baselines, the
value of a perfect predictor and the common mass; when they do not decide, the structure of the game gives sharper
tests. Colors as in \cref{fig:c-values} of the main text.}\label{fig:test-diagram}
\end{figure}

In an XOR game the team wins when $a\oplus b=\tau(x,y)$. Let $w_{xy}=\mu(x,y)(-1)^{\tau(x,y)}$ be its signed
weights, $m_x=\sum_yw_{xy}$ its row sums and $R_{\mathrm A}(G)=\sum_x|m_x|$. A team whose Bob gives a constant
answer wins at most $\tfrac12+\tfrac12R_{\mathrm A}$. In CHSH the row sums are $\tfrac12$ and $0$; in $G_h$ both
are $0$.

\noindent The game $G_h$ has zero row sums: \cref{prop:c-relabel} is a case of \cref{thm:c-rowsum}. Zero row sums
are an exact condition; small row sums give a small gain. The bound is a closed form of the
common-mass bound (\cref{thm:c-resource}), not a stronger one.

\paragraph{Bob with two inputs.} When Bob has two inputs the value with a flip-symmetric forecast of his answer and
any shared state is exact: one maximization \eqref{eq:test-onedim} over $r$, the cosine of the angle between his two
measurements, reached by one Bell pair; the classical value is the same expression with $r=\pm1$ only
(\cref{thm:test-onedim}, proved in \cref{app:test-onedim}). Without a forecast it is Tsirelson's theorem for XOR
games~\citep{S:tsirelson1980,S:cleve2004}. The step that reduces Bob's two observables to one operator is Jordan's
lemma~\citep{S:jordan1875,S:masanes2005extremal}.

\noindent At each input and signal Alice uses her qubit or the forecast, whichever pays more; one angle of Bob's
serves all her inputs. In CHSH \eqref{eq:test-onedim} is \cref{thm:c-conf}. In the four-input game of
\cref{sec:ext-general} it gives the value with any state, $0.902390$ to six digits. For a forecast of the input a known
certificate decides whether a shared state adds~\citep{S:RamanathanKayMurtaHorodecki2014} (\cref{prop:test-cert}).

\paragraph{Beyond XOR games.} Part of this carries over to every finite common-payoff game of two players. The
common-mass bound and robustness hold there (\cref{thm:c-resource,prop:gen-tv}). A forecast leaves an ordinary Bell
scenario (\cref{prop:qb-reduction}), so explicit strategies bound the value with both resources from
below and the NPA hierarchy from above, numerically. The row-sum test and \eqref{eq:test-onedim}
do not carry over: they use the XOR structure. And no test is exact for every game: no algorithm computes the quantum
value of all finite games~\citep{S:ji2020mipre}. Outside the exact classes the test returns bounds, and
``inconclusive'' is a legitimate outcome. Tests for more answers or players are future work (\cref{sec:test-limits}).

\section{The routing case study}\label{sec:ext-routing}

Ferreira da Silva and Wehner model two routers that each send one job of a pair to one of two servers without
talking, and prove that a shared entangled pair improves the trade-off between wait and background
throughput~\citep{S:FerreiraDaSilvaWehner2026} (\cref{fig:c-servers}). Gardiner et al.\ learned such policies by multi-agent reinforcement
learning~\citep{S:Gardiner2026Learning}; with their parameters, pairs arrive at rate $0.8$, job sizes $x$ and $y$ are
independent exponentials of mean one, and an idle stretch of length $t$ earns $t^2$. A policy that sees only the
current pair and splits it (one job per server) with probability $\pi(x,y)$ has mean wait $W=6.5-\Ex[\pi w]$, where
$w=2xy+(x+y)/4$, and background throughput $2/(1+s)$, where $s=\Ex\pi$ (\cref{prop:sr-formulas}, from~\citep{S:FerreiraDaSilvaWehner2026}). One round is then an XOR game with continuous
inputs; a split ($a\oplus b=1$) earns $w-\beta$, where $\beta$ prices throughput. Workloads are synthetic; the Bell pair is ideal unless stated.

\paragraph{What a forecast is worth.} At throughput $1.6$ the best classical routing waits $0.342$ longer than
routers that see both jobs; one Bell pair cuts the gap to $0.246$ (\cref{fig:c-routing}). Let Alice read $\log y$ plus
Gaussian noise of size $\sigma$ while Bob routes to a fixed server. This forecast of his input
(case~2) cuts the gap to $0.252$, $0.148$ and $0.059$ at $\sigma=2$, $1$ and $0.5$. With a Bell pair as well, the
strategies we found reach $0.209$, $0.142$ and $0.059$: the pair removes $0.043$, $0.006$ and nothing
(\cref{fig:c-routing}, \cref{tab:sr-predict}). A forecast of his routing choice (case~1) leaves $0.342$,
$0.325$ and $0.258$: as in CHSH, it matters whether the forecast is of his answer or of his input.

\paragraph{Is $\sigma=1$ realistic?} At $\sigma=1$ the forecast ranks jobs with Kendall's $\tau=0.547$, tells a job
above the median size from one below it $77\%$ of the time, and puts $65\%$ of jobs within a factor $2$ of their size
(\cref{tab:sr-quality}). Published predictors are of this quality. Predicting each job from its user's
last two scores $0.60$ to $0.62$ on the accuracy of Tsafrir, Etsion and Feitelson~\citep{S:tsafrir2007}; $\sigma=1$ scores
$0.602$. Learned rankers of LLM output length reach $\tau=0.54$ and $0.62$~\citep{S:fu2024}. Cluster predictors put
$77\%$ to $92\%$ of jobs within a factor $2$~\citep{S:park2018}, above $\sigma=1$ ($65\%$) and around $\sigma=0.5$ ($87\%$). Those
workloads are not this model's, so the match is rough. Still, at the quality of today's predictors the Bell pair
removes $0.006$ of the remaining $0.148$, about $4\%$, and with a better one nothing we found. Here a good forecast
leaves the pair little to do.

\paragraph{A noisy Bell pair in the routing game.} The main text draws the model (\cref{fig:c-servers}) and
collects the excess waits above in its routing chart; \cref{tab:ext-routing-noisy} lists them at one operating point, with one more column: a noisy pair.

\begin{table}[!t]
\centering\footnotesize
\caption{Excess wait over routers that see both jobs at one operating point: background throughput $1.6$, a quarter of the pairs split (unit: the
mean job size). Forecasts read Bob's log job size with Gaussian noise
$\sigma$. Pair entries are strategies we found, the last column by bisection (first row) or on a grid of
white-noise visibility $v=S/(2\sqrt2)$, which is $0.86$, $0.79$, $0.73$ in three loophole-free
tests.}\label{tab:ext-routing-noisy}
\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}Xccl@{}}
\toprule
Alice also holds & no pair & ideal Bell pair & noisy pair helps above $v=$\\
\midrule
nothing (classical routing) & $0.342$ & $0.246$ & $0.912$\\
a forecast of Bob's job (case~2), $\sigma=2$ & $0.252$ & $0.209$ & between $0.96$ and $0.97$\\
\qquad the same, $\sigma=1$ & $0.148$ & $0.142$ & between $0.99$ and $0.995$\\
\qquad the same, $\sigma=0.5$ & $0.059$ & $0.059$ & none found\\
\midrule
a forecast of Bob's choice (case~1), $\sigma=2$, $1$, $0.5$ & \multicolumn{3}{@{}l@{}}{$0.342$, $0.325$, $0.258$
without a pair; not computed with one}\\
\bottomrule
\end{tabularx}
\end{table}

Let the routers share one Werner pair of visibility $v$ per round, as in \cref{prop:werner}. A router either
measures its qubit sharply or ignores it and answers by its plan, and two measuring routers see the ideal correlation
scaled by $v$. These are the extreme two-outcome measurements of a qubit (Step~1 of the proof of \cref{prop:werner}),
and the objective is linear in each router's observable, so nothing is lost. The measurements are taken in one plane:
without a forecast this loses nothing, since the game then needs only a plane (\cref{prop:sr-quantum}); beside a
forecast it is a restriction (\cref{rem:sr-hybrid}). As for the ideal
pair, we search strategies by alternating best responses, so every entry with a pair is a strategy found: an upper
end of the excess wait, not a certified optimum.
At the visibilities of the three loophole-free tests, $v=S/(2\sqrt2)=0.86$, $0.79$ and $0.73$
(\cref{tab:hardware}), the strategies found leave the excess wait at throughput $1.6$ where it is without a pair
(\cref{tab:ext-routing-noisy}). Alone, they lower the wait only for $v>0.912$, a CHSH value above $2.58$. Beside the
job forecast the bar is higher: at $\sigma=2$ a gain is found at $v=0.97$ and none at $0.96$; at $\sigma=1$ a gain
is found at $v=0.995$ and none at $0.99$; at $\sigma=0.5$ none is found even at $v=1$.
In CHSH a Werner pair beats classical play at every $v>1/\sqrt2$ (\cref{prop:werner}); here the bar we find is higher because
the routing game leaves the ideal pair a smaller margin. A strategy in which both routers always measure beats
classical play at a price only if $v$ exceeds the ratio of the classical to the quantum value of the correlation at
that price, and on our price grid this ratio is at least $0.903$. A Werner pair is a mixture of the ideal pair and an
unentangled state, so its gain at a price is at most $v$ times the ideal gain; this bound rules no gain out, and the
thresholds above are those of the strategies found. The values are computed as in
\cref{sec:sr-numerics}, and the same computation reproduces every $v=1$ entry; like the rest of the routing study they are
computed.

\paragraph{In sum.} In CHSH a predictor of accuracy $1/\sqrt2$ replaces a Bell pair. A forecast of the partner's answer then collides
with entanglement. A forecast of his private bit, or of his answer that admits when it knows nothing, combines with
it. The standard nonlocal games keep this frame and move the bar up to $1$. Whether a predictor replaces entanglement or adds to it
depends on its accuracy, what it predicts, how it reports doubt, and the game.

\needspace{9\baselineskip}
\begingroup\interlinepenalty=10000

\endgroup

\end{document}